\documentclass[10pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[skip=0.45\baselineskip plus 2pt,indent=0pt]{parskip}
\usepackage{float}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns,calc}
\usepackage{scalerel}
\usepackage{booktabs,array}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\usepackage{hypcap}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\definecolor{ink}{HTML}{184C65}
\definecolor{ochre}{HTML}{D88927}
\definecolor{sample}{HTML}{BD451F}
\tikzset{
  complete pair/.style={draw=ink,line width=.75pt},
  class disk/.style={draw=ink,line width=.68pt,fill=white},
  clique disk/.style={class disk,fill=ink},
  chosen vertex/.style={fill=sample,draw=white,line width=.45pt},
  forward arc/.style={draw=ink,line width=.75pt,-{Stealth[length=4.5pt,width=4pt]}}
}

\definecolor{sea}{HTML}{126F68}
\hypersetup{
  pdftitle={Flag Algebras, Codex, and an Expensive Workstation},
  pdfauthor={Xizhi Liu},
  pdfsubject={Extremal graph and hypergraph theory},
  pdfkeywords={Flag algebras, inducibility, stability, permutation packing, Turan density, feasible region},
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1}
\newcommand{\commitid}{34cf6ba9963e484b727b83a30d01c8213ab6bc9c}
\newcommand{\archiveurl}{https://github.com/xliu2022/xliu2022.github.io/tree/\commitid/flag-algebra-rounding}
\newcommand{\reportfiles}{https://github.com/xliu2022/xliu2022.github.io/blob/\commitid/flag-algebra-rounding}
\newcommand{\indexurl}{\reportfiles/README.md\#verification-by-theorem}
\newcommand{\cycleurl}{\archiveurl/proofs/4-uniform-tight-cycles}
\newcommand{\gturl}{https://github.com/xliu2022/xliu2022.github.io/blob/\commitid/FlagAlgebra\_Certificate/HypergraphGeneralizeTuran/v2}
\newcommand{\gtcheck}[2]{\href{\gturl/checks/#1.tar.xz}{#2}}
\newcommand{\gtmaterials}[1]{\par\smallskip\noindent
  {\footnotesize\href{\reportfiles/README.md\#checking-the-generalized-densities}{\textit{Computational materials}}\enspace #1\par}}

\newcommand{\materials}[1]{\par\smallskip\noindent
  {\footnotesize\href{\indexurl}{\textit{Computational materials}}\enspace #1\par}}
\newcommand{\files}[2]{\href{\archiveurl/proofs/#1}{#2}}
\title{\Large\bfseries Flag Algebras, Codex, and an Expensive Workstation}
\author{Xizhi~Liu\thanks{
    Email:~\texttt{xizhi.liu.ac@gmail.com}.}}
\date{\today}
\begin{document}
\maketitle
\begin{abstract}
In an attempt to put a rather expensive workstation to good use, the author asked OpenAI's Codex to investigate a collection of problems in extremal combinatorics using the mathematical software installed on the machine, in particular Bodn\'ar's \emph{FlagAlgebraToolbox}. This report describes some of the results. The author (sadly) found that using Codex for flag algebra calculations was much faster than writing his own scripts and that Codex often had better ideas about what to calculate.
\end{abstract}

\section{Introduction}\label{sec:intro}

Since its introduction by Razborov~\cite{Razborov2007} in 2007, the flag algebra method has become one of the most powerful tools in extremal combinatorics. Its applications include Tur\'an problems, inducibility, Ramsey multiplicity and the packing densities of permutations.

One appealing feature of the method is that even a numerical calculation can give considerable insight into an extremal problem. For instance, the list of small graphs whose induced densities appear to vanish in an extremal sequence may suggest a construction. When the bound is sharp, an analysis of the equality conditions often yields a stability theorem and sometimes a description of all extremal graphs of sufficiently large order (see, e.g.,~\cite{PikhurkoSliacanTyros2019}).

Despite the availability of several excellent software packages, applying the flag algebra method often requires a fair amount of ingenuity. Which flags should one use? What additional inequalities should one include? If the usual flag algebra bound is not sharp, what else should one try to bound?

The author asked OpenAI's Codex to investigate two collections of problems from earlier joint work, along with several other questions in extremal combinatorics. Codex used Bodn\'ar's \emph{FlagAlgebraToolbox}~\cite{Bodnar2026} and other software installed on the workstation.

The first collection concerns the inducibility of six-vertex graphs. In \cref{sec:graphs} we settle all twelve conjectures in Section~4 of~\cite{BGL+2026} and determine the inducibilities of eighteen further graphs from Table~3 of the same paper.

Consider, for instance, the tree \hyperref[thm:recursive]{$F_{26}$} obtained by attaching a leaf to the middle vertex of a five-vertex path. What is the largest possible proportion of six-vertex sets inducing this tree in a large graph? Zhang~\cite{Zhang2026} and Kyzlasov~\cite{Kyzlasov2026} independently found that the iterated balanced blowup of the Petersen graph gives $\frac{480}{11\,111}$. Eriksson~\cite{Eriksson2026} showed that the usual eight-vertex flag algebra bound is strictly larger.

What else can we learn from eight vertices? Codex used flag algebras to find a partition of an extremal graphon into ten nearly equal classes indexed by the vertices of the Petersen graph. A pair of points in distinct classes is an \emph{error} if its adjacency disagrees with that of the corresponding vertices. The resulting bound on the density of errors is too weak to prove optimality.

A second eight-vertex calculation bounds a weighted sum of the induced densities of the six-vertex path, the bull and the house. None of these graphs occurs in the iterated blowup. Deleting an edge of the Petersen graph creates twelve induced paths on six vertices. Adding an edge creates four such paths, six bulls and two houses. By estimating how often a second error destroys such a copy, we obtain a stronger bound on the density of errors. This allows us to show that the ten classes have equal measure and the error density is zero. Repeating the argument inside each class gives the conjectured value (\cref{sec:recursive}).

The second collection comes from our survey on generalized Tur\'an problems for hypergraphs~\cite{FuzhouGT}. Of the $160$ densities considered there, $63$ were left open. In \cref{sec:gt} we determine $36$ of them.

One of these problems concerns stars with four leaves in triple systems containing no tight five-cycle minus an edge. A star with $t$ leaves consists of $t$ triples sharing a common pair. A sampling argument gives the maximum limiting density for every $t\ge2$ (\cref{thm:gt-stars}). The optimal iterated tripartition is balanced for $t=2,3$ and unbalanced for $t\ge4$.

We also show that the packing density of the permutation $1342$ has degree $144$ over $\mathbb Q$ and that the extremal permuton is unique (\cref{sec:packing}). Even when the extremal limit is unique, there may be many extremal graphs of a given order. We see this in \cref{sec:four}, where we classify, for all sufficiently large $n$, the $n$-vertex graphs with independence number at most three that minimize the number of four-cliques.

The \hyperref[sec:guide]{visual guide on pages~\pageref*{sec:guide}--\pageref*{guide:gt-last}} links the constructions to the theorems. We outline the proofs, emphasizing the role of flag algebras. The \href{\indexurl}{verification index on GitHub} lists the scripts and certificates with instructions. The accompanying manuscripts with full proofs are available from the \href{mailto:xizhi.liu.ac@gmail.com}{author}.

\subsection*{Preliminaries}

Write $P_k$ and $C_k$ for the path and cycle on $k$ vertices and $\sqcup$ for disjoint union. We identify a graph or hypergraph with its edge set and write $uvw$ for $\{u,v,w\}$. An edit adds or deletes an edge or reverses an arc. Unless stated otherwise, $n$ tends to infinity and samples are uniform. For fixed $k$, sampling $k$ vertices with replacement changes the expectation of a bounded statistic by $O_k(1/n)$, since this bounds the probability of a repetition. In particular, for an $r$-graph $G$, the edge densities $|G|/\binom nr$ and $r!|G|/n^r$ have the same limit. We distinguish them in finite statements.

To see what a flag algebra certificate tells us, fix an ordered set of vertices called \emph{roots}. They induce a labeled graph called the \emph{type}. A \emph{flag} is the graph induced by the roots and a further sample, with only the roots labeled. In \cref{sec:fano} we also record which pairs belong to the shadow, since the third vertex of an edge may lie outside the sample. Let $\mathbf v$ be the vector of flag probabilities conditional on the roots. For every positive semidefinite matrix $Q$ we have
\[
                 \mathbb E\bigl[\mathbf v^{\mathsf T}Q\mathbf v\bigr]\ge 0.
\]
We can evaluate the products on two disjoint extensions of the roots at a cost of $O(1/n)$ for flags of fixed order. Averaging over the roots gives a linear combination of small induced densities. Adding such expressions to the quantity to be bounded above, or subtracting them for a lower bound, leaves one inequality per small configuration.

A configuration is \emph{tight} if its inequality holds with equality. When the bound is sharp, every configuration of positive limiting density in an extremal sequence must be tight. The converse can fail. Only $80$ of the $209$ tight six-vertex oriented graphs in \cref{thm:oriented} occur in the extremal limit.

We can also use the matrices themselves. Write $Q=EBE^{\mathsf T}$ with $B$ positive definite. Near equality forces $\mathbb E\|E^{\mathsf T}\mathbf v\|^2=o(1)$, which often imposes useful conditions on degrees and neighborhoods.

The table shows how five proofs use the information supplied by flag algebras.

\begin{center}
\begingroup
\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.29}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.75cm}>{\raggedright\arraybackslash}p{5.63cm}>{\raggedright\arraybackslash}p{6.58cm}@{}}
\toprule
Problem & Information from flag algebras & Remaining argument\\
\midrule
\hyperref[thm:five]{Five vertices spanning five edges} & $465$ tight graphs on eight vertices & Undo a switch and determine the clique sizes.\\
\hyperref[thm:oriented]{Directed $4$-cycle with a chord} & Degree estimates and local transitivity & Order the vertices cyclically and adjust the lengths of the out-neighborhoods.\\
\hyperref[thm:packing]{Packing $1342$} & Few copies of four other patterns & Recover seven blocks and optimize their lengths.\\
\hyperref[thm:double-fano]{Forbidding both $K_4^-$ and $C_5^{(3)}$} & A first split into three or seven parts & Iterate either construction in each part.\\
\hyperref[thm:tight-full]{$4$-uniform tight $7$-cycle} & A score for each seven-vertex $4$-graph & Average over the eight seven-sets of a common eight-set.\\
\bottomrule
\end{tabular}
\endgroup
\end{center}

\clearpage
% Relative width (1-s_*)/3 on either side of the bipartite construction.
\newcommand{\cubewidth}{.241378934406}
\section*{A visual guide to the results}\label{sec:guide}
\addcontentsline{toc}{section}{A visual guide to the results}
\begingroup
\newcommand{\starGT}[1]{%
  \foreach \x/\y in {#1}{
    \filldraw[draw=ink,fill=ink!14,fill opacity=.74,line width=.64pt] (-.85,0)--(\x,\y)--(.85,0)--cycle;}
  \draw[sample,line width=1.35pt] (-.85,0)--(.85,0);
  \foreach \x in {-.85,.85}\fill[sample] (\x,0) circle (2.5pt);
  \foreach \x/\y in {#1}\fill[ink] (\x,\y) circle (2.25pt);}
\newcommand{\threeStarGT}{\starGT{-.46/.75,.46/.75,0/-.75}}
\newcommand{\independentGT}{%
  \threeStarGT
  \filldraw[draw=sea,fill=sea!42,fill opacity=.55,line width=.92pt]
      (-.46,.75)--(.46,.75)--(0,-.75)--cycle;
  \draw[sample,line width=1.35pt] (-.85,0)--(.85,0);
  \foreach \x/\y in {-.46/.75,.46/.75,0/-.75}\fill[sea] (\x,\y) circle (2.4pt);}
\newcommand{\cyclicGT}{%
  \begin{scope}[yshift=-.289cm]
    \foreach \t in {90,210,330}
      \draw[ink,fill=ink!2,line width=.71pt] (\t:1.155) circle (.64);
    \filldraw[draw=ink,fill=ink!18,line width=.74pt] (90:.82)--(210:.82)--(330:.82)--cycle;
    \foreach \t in {0,120,240}{
      \begin{scope}[rotate=\t]
        \filldraw[draw=sea,fill=sea!21,line width=.71pt]
          (-.94,-1.044) .. controls (-.89,-.895) and (-.81,-.78) .. (-.59,-.675)
          .. controls (-.13,-.819) and (.54,-.898) .. (.99,-.89)
          .. controls (.40,-.949) and (-.36,-.91) .. cycle;
        \foreach \x/\y in {-.94/-1.044,-.59/-.675,.99/-.89}
           \fill[ink] (\x,\y) circle (2.42pt);
        \fill[ink] (90:.82) circle (2.42pt);
      \end{scope}}
    \node[font=\footnotesize,inner sep=1pt,right] at (.68,1.28) {$A$};
    \node[font=\footnotesize,inner sep=1pt,left] at (-1.7,-.58) {$B$};
    \node[font=\footnotesize,inner sep=1pt,right] at (1.7,-.58) {$C$};
  \end{scope}}
% Keep the guide's headings, column positions and notes local to these pages.
\setlength{\intextsep}{6pt}
\setlength{\parskip}{3pt}
\newcommand{\guideheading}[3]{%
  \noindent\makebox[\linewidth][l]{\textbf{#1.\enspace #2}\hfill{\small #3}}\par
  \nobreak\vspace{4pt}\nointerlineskip}
\makeatletter
\long\def\@makecaption#1#2{\guideheading{#1}{#2}{\guidewhere}}
\makeatother
\newcommand{\guidenote}[1]{%
  \par\nobreak\vspace{5pt}\nointerlineskip
  \begin{minipage}{\linewidth}\small #1\end{minipage}}
% The row height sets the label baseline. Scale only the construction drawing.
\newcommand{\guidepitch}[1]{%
  \def\pitch{#1}\pgfmathsetmacro{\keydepth}{.382*#1}}
\newcommand{\guiderows}[2]{\guidepitch{#1}\def\sketchscale{#2}}
% Coordinates start at the upper left, except for the permutation plots.
\tikzset{
  graph matrix/.style={shift={(-1.04,1.04)},x=2.08cm,y=-2.08cm},
  link matrix/.style={shift={(-1.22,1.22)},x=2.44cm,y=-2.44cm},
  permutation plot/.style={shift={(-1.22,-1.22)},x=2.44cm,y=2.44cm}}
\def\targetcol{1.81}\def\structurecol{6.35}\def\matrixcol{10.71}\def\valuecol{13.97}
\newcommand{\platebanner}{%
  \fill[ink!5] (0,0) rectangle (15.84,.72);
  \draw[ink,line width=.70pt] (0,.72)--(15.84,.72);
  \draw[ink,line width=.45pt] (0,0)--(15.84,0);}
\newcommand{\platehead}[4]{%
  \platebanner
  \node[text=ink] at (\targetcol,.36) {\strut #1};
  \node[text=ink] at (\structurecol,.36) {\strut #2};
  \node[text=ink] at (\matrixcol,.36) {\strut #3};
  \node[text=ink] at (\valuecol,.36) {\strut #4};}
\def\targetshift{.22}\def\structureshift{.22}\def\targetscale{1}
\newcommand{\platerow}[7]{%
  \begin{scope}[shift={(0,{-(#1-.5)*\pitch})}]
    \begin{scope}[shift={(\targetcol,\targetshift)},scale=\targetscale] #2 \end{scope}
    \node[inner sep=0pt,align=center] at (\targetcol,-\keydepth) {\strut #3};
    \begin{scope}[shift={(\structurecol,\structureshift)},scale=\sketchscale] #4 \end{scope}
    \node[inner sep=0pt,align=center,font=\footnotesize] at (\structurecol,-\keydepth) {\strut #5};
    \begin{scope}[shift={(\matrixcol,0)}] #6 \end{scope}
    \node[align=center] at (\valuecol,0) {#7};
  \end{scope}
  \draw[ink!32,line width=.35pt] (0,{-#1*\pitch})--(15.84,{-#1*\pitch});}
\newcommand{\plateend}[1]{%
  \draw[ink,line width=.70pt] (0,{-#1*\pitch})--(15.84,{-#1*\pitch});}
\newcommand{\plategraph}[2]{%
  \foreach \i/\x/\y in {#1} \coordinate (v\i) at (\x,\y);
  \foreach \i/\j in {#2}\draw[complete pair] (v\i)--(v\j);
  \foreach \i/\x/\y in {#1}\fill[ink] (v\i) circle (2.4pt);}
\newcommand{\platepath}[1]{%
  \foreach \i in {1,...,#1}
    \coordinate (p\i) at ({(\i-1)*2.72/(#1-1)-1.36},{.26*cos(180*\i)});
  \foreach \i [remember=\i as \prev (initially 1)] in {2,...,#1}
    \draw[complete pair] (p\prev)--(p\i);
  \foreach \i in {1,...,#1}\fill[ink] (p\i) circle (2.3pt);}
% The upper triangle gives both the edges of a base graph and its matrix.
\newcommand{\platebase}[4]{%
  \expandafter\def\csname base#1\endcsname{#2}%
  \expandafter\def\csname edges#1\endcsname{#3}%
  \expandafter\def\csname path#1\endcsname{#4}}
% Curves avoid unrelated disks in the dense graphs. Each row has its own scope.
\newcommand{\guidearc}[3]{%
  \expandafter\def\csname guidecurve#1\endcsname{.. controls #2 and #3 ..}}
\newcommand{\guideedges}[3]{%
  \foreach \i/\j in #2{
    \ifcsname guidecurve\i/\j\endcsname
      \draw[#1] (#3\i) \csname guidecurve\i/\j\endcsname (#3\j);
    \else
      \draw[#1] (#3\i)--(#3\j);
    \fi}}
\newcommand{\platecopy}[3]{%
  \edef\ord{\csname base#1\endcsname}
  \edef\links{\csname edges#1\endcsname}
  \edef\walk{\csname path#1\endcsname}
  \guideedges{ink!#2,line width=.37pt}{\links}{b}
  \foreach \i/\j in \walk \draw[sample,line width=1.4pt,preaction={draw=white,line width=2.35pt}] (b\i)--(b\j);
  \foreach \i in {1,...,\ord}
    \draw[ink,fill=ochre!46,line width=.5pt] (b\i) circle (#3);
  \foreach \i/\j in \walk
    \foreach \k in {\i,\j}\filldraw[chosen vertex] (b\k) circle (#3);}
\newcommand{\platematrix}[1]{%
  \edef\ord{\csname base#1\endcsname}
  \edef\links{\csname edges#1\endcsname}
  \begin{scope}[graph matrix,scale=1/\ord]
    \foreach \i/\j in \links
      \fill[ink] (\i,\j) rectangle ++(-1,-1) (\j,\i) rectangle ++(-1,-1);
    \foreach \i in {1,...,\ord}{
      \fill[ochre!46] (\i,\i) rectangle ++(-1,-1);
      \draw[ochre!85!black,line width=.34pt] (\i-1,\i)--(\i,\i-1);}
    \draw[ink,line width=.48pt] (0,0) rectangle (\ord,\ord);
  \end{scope}}

Each target links to its result. Here $I(F)$ denotes inducibility and $\approx$ indicates rounding to six decimal places.

\pdfbookmark[2]{Edge-inducibility}{guide.edge}
\begin{figure}[H]
\capstart
\def\guidewhere{\hyperref[sec:five]{Section~\ref*{sec:five}}}
\caption{Edge-inducibility}\label{fig:edge}
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
\guiderows{1.64}{.697}\def\targetscale{.94}\def\targetshift{.15}\def\structureshift{.15}
\tikzset{graph matrix/.style={shift={(-.658,.658)},x=1.316cm,y=-1.316cm}}
% Each disk shows three representative vertices. The red ones give the sample.
% The class indices in the diagram and in the matrix agree.
\newcommand{\blowup}[5]{%
  \foreach \i/\x/\y/\w/\t/\a in {#2}{
    \coordinate (c\i) at (\x,\y);
    \foreach \j [count=\k from 0] in {a,b,c}
      \coordinate (s\i\j) at ($ (c\i)+({\a+120*\k}:{.57*#1*sqrt(\w)}) $);
    % Angle 360 places two representatives on the horizontal diameter.
    \ifnum\a=360
      \coordinate (s\i a) at ($(c\i)+(.24,0)$);
      \coordinate (s\i b) at ($(c\i)+(-.24,0)$);
      \coordinate (s\i c) at ($(c\i)+(0,.20)$);
    \fi
    \ifnum\a=361
      \coordinate (s\i a) at (c\i);
      \coordinate (s\i b) at ($(c\i)+(0,.127)$);
      \coordinate (s\i c) at ($(c\i)+(0,-.127)$);
    \fi}
  \foreach \i/\j in {#3}
    \draw[ink!25,line width=7.0pt] (c\i)--(c\j);
  \foreach \i/\x/\y/\w/\t/\a in {#2}{
    \if C\t
      \draw[clique disk] (c\i) circle[radius={#1*sqrt(\w)}];
      \draw[white,line width=.72pt] (s\i a)--(s\i b)--(s\i c)--cycle;
      \foreach \j in {a,b,c}\fill[white] (s\i\j) circle (1.53pt);
    \else
      \draw[class disk] (c\i) circle[radius={#1*sqrt(\w)}];
      \foreach \j in {a,b,c}\fill[ink] (s\i\j) circle (1.32pt);
    \fi}
  \foreach \i/\j in {#5}\draw[white,line width=1.98pt] (s\i)--(s\j);
  \foreach \i/\j in {#5}\draw[sample,line width=1.02pt] (s\i)--(s\j);
  \foreach \i in {#4}\filldraw[chosen vertex] (s\i) circle (2.17pt);}
\newcommand{\blockpic}[2]{%
  \begin{scope}[graph matrix]
    \foreach \t [count=\i from 0] in {#1} \coordinate (p\i) at (\t,\t);
    \foreach \i/\j in {#2}{
      \edef\ia{\the\numexpr\i-1\relax}\edef\ja{\the\numexpr\j-1\relax}
      \fill[ink] (p\ia |- p\ja) rectangle (p\i |- p\j)
                 (p\ja |- p\ia) rectangle (p\j |- p\i);}
    \foreach \t in {#1} \draw[ink!36,line width=.26pt] (0,\t)--(1,\t) (\t,0)--(\t,1);
    \draw[ink,line width=.48pt] (0,0) rectangle (1,1);
  \end{scope}}
\platehead{Target $(k,\ell)$}{Construction}{Matrix $W$}{$\lambda_{k,\ell}$}
\platerow{1}{
  \plategraph{1/-1.24/0,2/-.54/0,3/.16/0,4/1.04/.42,5/1.04/-.42}
    {1/2,2/3,3/4,3/5,4/5}}
  {\hyperref[thm:five]{$(5,5)$}}{
  \blowup{1.02}{1/-2.04/0/.25/C/0,2/-.68/0/.25/I/0,
    3/.68/0/.25/I/0,4/2.04/0/.25/C/60}
    {1/2,2/3,3/4}{1a,2a,3a,4a,4c}{1a/2a,2a/3a,3a/4a,3a/4c,4a/4c}}
  {Equal parts, cliques at both ends}
  {\blockpic{0,.25,.5,.75,1}{1/1,1/2,2/3,3/4,4/4}}
  {$\displaystyle\frac{45}{128}$}
\platerow{2}{
  \plategraph{1/-.46/.46,2/.46/.46,3/.46/-.46,4/-.46/-.46,5/-1.29/0,6/1.29/.38,7/1.29/-.38}
    {1/2,2/3,3/4,4/1,6/7}}
  {\hyperref[thm:seven]{$(7,5)$}}{
  \blowup{1.006}{1/-.46/.46/.10198/C/-45,2/.46/.46/.10198/C/-135,
    3/.46/-.46/.10198/C/135,4/-.46/-.46/.10198/C/45,
    5/-1.96/0/.29604/C/0,6/1.96/0/.29604/C/60}
    {1/2,2/3,3/4,4/1}{1a,2a,3a,4a,5a,6a,6c}{1a/2a,2a/3a,3a/4a,4a/1a,6a/6c}}
  {Four cliques on a cycle, two separate cliques}
  {\blockpic{0,.10198,.20396,.30594,.40792,.70396,1}{1/1,2/2,3/3,4/4,5/5,6/6,1/2,2/3,3/4,4/1}}
  {$\displaystyle\max_{\mathbf x} p_{7,5}(B_5(\mathbf x))$\\[5pt]$\approx 0.296519$}
\platerow{3}{
  \plategraph{1/-1.38/.44,2/-1.38/-.44,3/-.56/0,4/.25/.44,5/.25/-.44,6/1.24/.38,7/1.24/-.38}
    {1/2,2/3,3/1,3/4,4/5,5/3,6/7}}
  {\hyperref[thm:seven]{$(7,7)$}}{
  \blowup{1.03}{1/-2.11/0/.271728/C/60,2/.23/0/.271728/C/120,
    3/1.98/0/.420523/C/60,4/-.94/0/.036021/I/361}
    {1/4,2/4}{1a,1c,2a,2b,3a,3c,4a}{1a/1c,1a/4a,1c/4a,2a/2b,2a/4a,2b/4a,3a/3c}}
  {Three cliques, two joined to an independent set}
  {\blockpic{0,.271728,.543456,.963979,1}{1/1,2/2,3/3,1/4,2/4}}
  {$\displaystyle\max_{\mathbf x} p_{7,7}(B_7(\mathbf x))$\\[5pt]$\approx 0.292593$}
\platerow{4}{
  \plategraph{1/-.17/.54,2/-.17/-.54,3/-1.41/0,4/-.66/0,5/.97/.50,6/.48/-.41,7/1.46/-.41}
    {1/2,1/3,1/4,2/3,2/4,5/6,6/7,7/5}}
  {\hyperref[thm:seven]{$(7,8)$}}{
  \blowup{.93}{1/-.82/.49/.176458/I/30,2/-.82/-.49/.176458/I/-30,
     3/-1.6687/0/.176458/I/360,4/1.47/0/.470626/C/90}
    {1/2,1/3,2/3}{1a,2a,3a,3b,4a,4b,4c}{1a/2a,1a/3a,1a/3b,2a/3a,2a/3b,4a/4b,4b/4c,4c/4a}}
  {Complete tripartite graph and a clique}
  {\blockpic{0,.176458,.352916,.529374,1}{1/2,2/3,3/1,4/4}}
  {$\displaystyle\max_{\mathbf x} p_{7,8}(B_8(\mathbf x))$\\[5pt]$\approx 0.353848$}
\plateend{4}
\end{tikzpicture}
\guidenote{Filled disks are cliques, open disks are independent sets and bands are complete joins. In \cref{thm:seven}, $p_{7,\ell}$ is the probability that seven draws span $\ell$ edges.}
\end{figure}

\pdfbookmark[2]{Oriented graphs}{guide.oriented}

\begin{figure}[H]
\capstart
\def\guidewhere{\hyperref[sec:oriented]{Section~\ref*{sec:oriented}}}
\caption{Inducibility of oriented graphs}\label{fig:oriented}
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round,
    point/.style={circle,draw=ink,fill=white,minimum size=9.6pt,inner sep=0pt,font=\scriptsize},
    marked/.style={point,fill=sample,draw=white,text=white},
    dart/.style={draw=ink,line width=.70pt,-{Stealth[length=3.9pt,width=3.6pt]}},
    marked arc/.style={dart,draw=sample,line width=.82pt}]
\guiderows{1.55}{.54}\def\targetscale{.93}\def\targetshift{.135}\def\structureshift{.124}
\tikzset{point/.append style={minimum size=8.35pt},
  dart/.append style={-{Stealth[length=3.25pt,width=3pt]}}}
\tikzset{graph matrix/.style={shift={(-.658,.658)},x=1.316cm,y=-1.316cm}}
\platehead{Target $F$}{Construction}{Arc matrix $W$}{$I(F)$}
\platerow{1}{
    \foreach \i/\x/\y in {1/-.41/.41,2/.41/.41,3/.41/-.41,4/-.41/-.41}
      \node[point] (v\i) at (\x,\y) {$\i$};
    \foreach \i/\j in {1/2,2/3,3/4,4/1,1/3}\draw[dart] (v\i)--(v\j);}
  {\hyperref[thm:oriented]{$D$}}{
    \draw[ink!58,line width=.8pt] (0,0) circle (.865);
    \draw[ink,line width=1.3pt,-{Stealth[length=4pt]}] (90:.865) arc (90:-70:.865);
    \foreach \a/\i in {90/1,18/2,-54/3,-162/4}\node[marked] (z\i) at (\a:.865) {$\i$};
    \foreach \i/\j in {1/2,2/3,3/4,4/1,1/3}\draw[marked arc] (z\i)--(z\j);}
  {Clockwise distance less than $4/9$}{
    \begin{scope}[graph matrix]
      \fill[ink] (0,0)--(1,1)--(1,{1-4/9})--({4/9},0)--cycle
        (0,{1-4/9})--({4/9},1)--(0,1)--cycle;
      \draw[ink] (0,0) rectangle (1,1);
    \end{scope}}
  {$\displaystyle\frac4{27}$}
\platerow{2}{
    \foreach \i/\x/\y in {1/-.408/0,2/0/.408,3/0/-.408,4/.408/0}
      \node[point] (v\i) at (\x,\y) {$\i$};
    \foreach \i/\j in {1/2,1/3,1/4,2/4,3/4}\draw[dart] (v\i)--(v\j);}
  {\hyperref[thm:layers]{$H$}}{
    \begin{scope}[shift={(-2.50,0)},x=5cm]
      \foreach \a/\b/\shade in {0/.042375/5,.042375/.114844/9,.114844/.305095/14,
            .305095/.694905/21,.694905/.885156/14,.885156/.957625/9,.957625/1/5}
        \draw[draw=ink!65,fill=ink!\shade] (\a,-.71) rectangle (\b,.71);
      \foreach \a/\y/\i in {.21/0/1,.5/.43/2,.5/-.43/3,.79/0/4}
        \node[marked] (z\i) at (\a,\y) {$\i$};
      \foreach \i/\j in {1/2,1/3,1/4,2/4,3/4}\draw[marked arc] (z\i)--(z\j);
    \end{scope}}
  {All arcs go from earlier to later layers}{
    \begin{scope}[graph matrix]
      \foreach \a/\b in {0/.015,.015/.042375,.042375/.114844,.114844/.305095,
          .305095/.694905,.694905/.885156,.885156/.957625,.957625/.985,.985/1}
        \fill[ink] (\b,\a) rectangle (1,\b);
      \draw[ink] (0,0) rectangle (1,1);
    \end{scope}}
  {$\displaystyle12\sum_{(s,t)\in\mathcal L}\!s(1-t)(t-s)^2$\\[4pt]$\approx 0.244055$}
\platerow{3}{
    \foreach \i in {1,...,7}\node[point,minimum size=5pt,fill=ink] (v\i) at ({.48*(\i-4)},0) {};
    \foreach \i [evaluate=\i as \j using int(\i+1)] in {1,...,6}
      \draw[dart] (v\i)--(v\j);}
  {\hyperref[thm:path]{$\vec P_7$ in $\vec T_3$-free graphs}}{
    \def\cycleradius{.87}
    \tikzset{point/.append style={minimum size=8.75pt},
             dart/.append style={-{Stealth[length=3.35pt,width=3.1pt]}}}
    \foreach \i in {1,...,7}
      \node[marked] (c\i) at ({135-45*(\i-1)}:\cycleradius) {$\i$};
    \node[point] (c8) at (180:\cycleradius) {};
    \foreach \i/\j in {1/2,2/3,3/4,4/5,5/6,6/7}\draw[marked arc] (c\i)--(c\j);
    \draw[dart] (c7)--(c8);\draw[dart] (c8)--(c1);
    \node at (0,0) {$\vec C_8$};}
  {Omit one of eight equal parts}{
    \begin{scope}[graph matrix]
      \foreach \i in {0,...,7}{
        \pgfmathtruncatemacro{\j}{mod(\i+1,8)}
        \fill[ink] ({\j/8},{\i/8}) rectangle ({(\j+1)/8},{(\i+1)/8});}
      \draw[ink] (0,0) rectangle (1,1);
    \end{scope}}
  {$\displaystyle\frac{315}{16\,384}$}
% The marked vertices give the path. The inset repeats the directed cycle.
\newcommand{\directedrow}[5]{%
  \begingroup
  \pgfmathtruncatemacro{\cycleorder}{#2+1}
  \platerow{#1}{
    \foreach \i in {1,...,#2}
      \node[point,minimum size=5pt,fill=ink] (v\i) at ({2.56*((\i-1)/(#2-1)-.5)},0) {};
    \foreach \i [evaluate=\i as \j using int(\i-1)] in {2,...,#2}
      \draw[dart] (v\j)--(v\i);}
  {#3}{
    \begin{scope}[xshift=-1.39cm]
      \foreach \i in {1,...,#2}
        \node[marked] (b\i) at ({-360*\i/\cycleorder}:.864) {$\i$};
      \node[circle,draw=sea,fill=sea!8,minimum size=10.4pt,inner sep=0pt] (rep) at (.864,0) {};
      \foreach \i [evaluate=\i as \j using int(\i-1)] in {2,...,#2}
        \draw[marked arc] (b\j)--(b\i);
      \draw[dart] (b#2)--(rep);\draw[dart] (rep)--(b1);
      \foreach \i in {1,...,\cycleorder}
        \fill[sea] ($(rep.center)+({-360*\i/\cycleorder}:.132)$) circle (.65pt);
    \end{scope}
    \begin{scope}[xshift=1.27cm]
      \draw[sea!70,thin,densely dashed] (rep.112)--(112:.902) (rep.248)--(248:.902);
      \draw[sea,line width=.52pt,fill=sea!3] (0,0) circle (.902);
      \foreach \i in {1,...,\cycleorder}
        \node[circle,draw=sea,fill=sea!9,minimum size=5pt,inner sep=0pt] (u\i) at ({-360*\i/\cycleorder}:.64) {};
      \foreach \i [evaluate=\i as \j using {int(mod(\i,\cycleorder)+1)}] in {1,...,\cycleorder}
        \draw[dart,draw=sea,-{Stealth[length=2.7pt,width=2.55pt]}] (u\i)--(u\j);
    \end{scope}}
  {Repeat the #4-cycle in each part}{
    \begin{scope}[graph matrix,scale=1/\cycleorder]
      \foreach \i in {0,...,#2}{
        \pgfmathtruncatemacro{\j}{mod(\i+1,\cycleorder)}
        \fill[ink] (\j,\i) rectangle ++(1,1);
        \foreach \k in {0,...,#2}{
          \pgfmathtruncatemacro{\l}{mod(\k+1,\cycleorder)}
          \fill[ink] ({\i+\l/\cycleorder},{\i+\k/\cycleorder}) rectangle ++({1/\cycleorder},{1/\cycleorder});}}
      \draw[ink] (0,0) rectangle (\cycleorder,\cycleorder);
    \end{scope}}
  {$\displaystyle #5$}
  \endgroup}
\directedrow{4}{4}{\hyperref[thm:directed-four]{$\vec P_4$}}{five}{\frac{6}{31}}
\directedrow{5}{5}{\hyperref[thm:directed-five]{$\vec P_5$}}{six}{\frac{24}{259}}
\directedrow{6}{6}{\hyperref[thm:directed-six]{$\vec P_6$}}{seven}{\frac{120}{2801}}
% The three directed Hamilton cycles partition all 21 arcs.
\begin{scope}[shift={(0,{-6*\pitch})}]
\guiderows{2.66}{1}\def\targetscale{1}
\def\targetshift{.18}\def\structureshift{.18}
\tikzset{graph matrix/.style={shift={(-.992,.992)},x=1.984cm,y=-1.984cm}}
\newcommand{\sevenTournament}[3]{%
  \begin{scope}[shift={(#1,0)}]
    \foreach \i in {0,...,6}{
      \coordinate (t\i) at ({90-360*\i/7}:#2);}
    \foreach \d/\col in {4/sample,2/sea,1/ink}{
      \foreach \i in {0,...,6}{
        \pgfmathtruncatemacro{\j}{mod(\i+\d,7)}
        \draw[draw=\col,line width=.57pt,-{Stealth[length=3.15pt,width=2.85pt]},
          shorten <=#3,shorten >=#3] (t\i)--(t\j);}}
  \end{scope}}
\platerow{1}{
  \sevenTournament{0}{.91}{4.4pt}
  \foreach \i in {0,...,6}
    \node[point,minimum size=8.35pt] at (t\i) {$\i$};}
  {\hyperref[thm:paley]{Paley tournament $T$}}{
  \sevenTournament{-.99}{.88}{5.1pt}
  \foreach \i in {0,...,6}{
    \draw[ink,fill=ink!3,line width=.64pt] (t\i) circle (4.9pt);
    \foreach \j in {0,...,6}
      \fill[ink] ($(t\i)+({90-360*\j/7}:2.88pt)$) circle (.58pt);}
  \coordinate (enlarge) at (1.40,0);
  \draw[sea!78,densely dashed,line width=.48pt]
    ($(t2)+(78:4.9pt)$)--($(enlarge)+(126:.99)$)
    ($(t2)+(-66:4.9pt)$)--($(enlarge)+(-114:.99)$);
  \draw[sea,fill=sea!3,line width=.68pt] (enlarge) circle (.99);
  \sevenTournament{1.40}{.744}{2.68pt}
  \foreach \i in {0,...,6}
    \draw[ink,fill=white,line width=.57pt] (t\i) circle (2.45pt);}
  {Repeat $T$ inside each of seven equal parts}{
    \begin{scope}[graph matrix,scale=1/7]
      \foreach \i in {0,...,6}{
        \foreach \d in {1,2,4}{
          \pgfmathtruncatemacro{\j}{mod(\i+\d,7)}
          \fill[ink] (\j,\i) rectangle ++(1,1);
          \foreach \k in {0,...,6}
            \fill[ink] ({\k+\j/7},{\k+\i/7}) rectangle ++({1/7},{1/7});}}
      \draw[ink] (0,0) rectangle (7,7);
    \end{scope}}
  {$\displaystyle\frac{5}{817}$}
\plateend{1}
\end{scope}
\end{tikzpicture}
\guidenote{Rows send arcs to columns. In \hyperref[sec:paley]{$T$} the steps are $\textcolor{ink}{+1},\textcolor{sea}{+2},\textcolor{sample}{+4}$ modulo $7$. For \hyperref[sec:long-directed-paths]{longer paths} see \hyperref[cor:directed-paths]{Corollary~\ref*{cor:directed-paths}}.}
\end{figure}

\clearpage
% The 28 rows of Figure 3 share the same key and the same four columns.
\begingroup
\tikzset{complete/.style={fill=ink}, partial/.style={fill=teal!36,postaction={pattern=dots,pattern color=ink!70}},
  repeat part/.style={fill=ochre!46}, frame/.style={draw=ink,line width=.48pt}}
\newcommand{\cuts}[1]{%
  \foreach \t [count=\i from 0] in {#1} \coordinate (cut\i) at (\t,\t);}
\newcommand{\equalcuts}[1]{%
  \foreach \i in {0,...,#1} \coordinate (cut\i) at ({\i/#1},{\i/#1});}
% Classes are indexed from 1. An entry i/i specifies a clique.
\newcommand{\pairs}[2][complete]{%
  \edef\edgelist{#2}
  \foreach \i/\j in \edgelist{
    \edef\il{\the\numexpr\i-1\relax}\edef\jl{\the\numexpr\j-1\relax}
    \fill[#1] (cut\il |- cut\jl) rectangle (cut\i |- cut\j);
    \ifnum\i=\j\else
      \fill[#1] (cut\jl |- cut\il) rectangle (cut\j |- cut\i);
    \fi
  }}
\newcommand{\recur}[1]{%
  \foreach \i in {#1}{
    \edef\il{\the\numexpr\i-1\relax}
    \fill[repeat part] (cut\il) rectangle (cut\i);
    \draw[ochre!76!black,line width=.4pt] (cut\il |- cut\i)--(cut\i |- cut\il);
  }}
\newcommand{\twocopies}[2]{%
  \begin{scope}[scale=#1]#2\end{scope}
  \begin{scope}[shift={(#1,#1)},scale={1-#1}]#2\end{scope}}
\newcommand{\multipartite}[1]{%
  \fill[complete] (0,0) rectangle (1,1);
  \foreach \i in {1,...,#1}
    \fill[white] ({(\i-1)/#1},{(\i-1)/#1}) rectangle ({\i/#1},{\i/#1});}
\newcommand{\joinsides}[1]{%
  \cuts{0,.788675,1}\pairs{1/2}
  \foreach \s/\t in {0/.788675,.788675/1}
    \foreach \i in {1,...,#1}{
      \pgfmathsetmacro{\lo}{\s+(\t-\s)*(\i-1)/#1}
      \pgfmathsetmacro{\hi}{\s+(\t-\s)*\i/#1}
      \fill[complete] (\lo,\lo) rectangle (\hi,\hi);
    }}
\newcommand{\petersen}{%
  \equalcuts{10}
  \pairs{1/2,2/3,3/4,4/5,5/1,1/6,2/7,3/8,4/9,5/10,6/8,7/9,8/10,9/6,10/7}
  \recur{1,...,10}}
\newcommand{\threebranches}{%
  \cuts{0,.111112,.222225,.333337,.555558,.777779,1}
  \pairs{1/2,1/3,2/3,1/5,1/6,2/4,2/6,3/4,3/5}
  \recur{1,2,3}}
% Within a drawing the area of a disk is proportional to the class weight.
% Each entry in a class list gives x/y/weight/type (I, C or R).
\tikzset{
  I/.style={draw=ink,fill=white,line width=.55pt},
  C/.style={draw=ink,fill=ink,line width=.22pt},
  R/.style={draw=ink,fill=ochre!46,line width=.48pt},
  full pair/.style={draw=ink,line width=1.22pt},
  quasi/.style={draw=teal!80!black,dash pattern=on 2pt off 1.45pt,line width=1.12pt},
  fine/.style={draw=ink!78,line width=.38pt},
  base edge/.style={draw=ink!65,line width=.58pt},
  copy edge/.style={draw=sample,line width=1.41pt}}
\newcommand{\classdisk}[3]{%
  \pgfmathsetmacro{\rad}{#2}
  \draw[#3] (#1) circle[radius=\rad cm];
  \if R#3\relax
    \node[inner sep=0pt,transform shape,text=ink] at (#1)
      {\resizebox{\rad cm}{!}{\sffamily\bfseries R}};
  \fi}
\newcommand{\classedges}[2][full pair]{%
  \edef\edgelist{#2}
  \foreach \i/\j in \edgelist \draw[#1] (v\i)--(v\j);}
\newcommand{\classgraph}[3]{%
  \foreach \x/\y/\w/\kind [count=\i] in {#2} \coordinate (v\i) at (\x,\y);
  #3
  \foreach \x/\y/\w/\kind [count=\i] in {#2} {\classdisk{v\i}{#1*sqrt(\w)}{\kind}}}
% Two copies of a construction, with relative areas 1-x and x.
\newcommand{\disjoint}[3]{%
  \begin{scope}[xshift=#1cm]#3\end{scope}
  \begin{scope}[xshift=#2cm,scale=.44898]#3\end{scope}}
\newcommand{\fivecliques}{%
  \foreach \i in {1,...,5}{
    \coordinate (u\i) at ({.37*(\i-3)},-.42);
    \coordinate (v\i) at ({.37*(\i-3)},.50);}
  \foreach \i in {1,...,5} \foreach \j in {1,...,5}
    \draw[fine] (u\i)--(v\j);
  \foreach \i in {1,...,5}{
    \classdisk{u\i}{.40*sqrt(.788675/5)}{C}
    \classdisk{v\i}{.40*sqrt(.211325/5)}{C}}}
\newcommand{\splitgraph}[2]{%
  \classgraph{.51}{-.67/0/#1/C,.67/0/#2/I}{\classedges[quasi]{1/2}}}
\newcommand{\pentagon}[1]{%
  \foreach \i in {1,...,5} \coordinate (v\i) at ({162-72*\i}:.584);
  \draw[full pair] (v1)--(v2)--(v3)--(v4)--(v5)--cycle;
  \foreach \i in {1,...,5} {\classdisk{v\i}{.41*sqrt(.2)}{#1}}}
\newcommand{\branchgraph}[1]{%
  \classgraph{.40}{0/.384/.111112/R,-.3031/-.141/.111112/R,.3031/-.141/.111112/R,
    0/-.566/.222221/#1,.5196/.334/.222221/#1,-.5196/.334/.222221/#1}
    {\classedges{1/2,1/3,2/3,1/5,1/6,2/4,2/6,3/4,3/5}}}
% The highlighted edges induce the graph shown in the first column.
\newcommand{\petersenpattern}[1]{%
  \begin{scope}[yshift=-.067cm]
    \foreach \i in {1,...,5}{
      \coordinate (v\i) at ({162-72*\i}:.735);
      \pgfmathtruncatemacro{\j}{\i+5}
      \coordinate (v\j) at ({162-72*\i}:.352);}
  \end{scope}
  \classedges[base edge]{1/2,2/3,3/4,4/5,5/1,1/6,2/7,3/8,4/9,5/10,6/8,7/9,8/10,9/6,10/7}
  \classedges[copy edge]{#1}
  \foreach \i in {1,...,10} {\classdisk{v\i}{.122}{R}}}
\newcommand{\rookpattern}{%
  \foreach \i in {1,...,9} \coordinate (v\i)
    at ({.51*(mod(\i-1,3)-1)},{.51*(1-floor((\i-1)/3))});
  \classedges[base edge]{1/2,2/3,4/5,5/6,7/8,8/9,1/4,4/7,2/5,5/8,3/6,6/9}
  \draw[base edge] (v4) to[bend left=42] (v6) (v7) to[bend right=42] (v9)
    (v1) to[bend right=42] (v7) (v2) to[bend left=42] (v8);
  \classedges[copy edge]{1/2,2/3,1/4,2/5,4/5}
  \draw[copy edge] (v1) to[bend left=42] (v3) (v3) to[bend left=42] (v9);
  \foreach \i in {1,...,9} {\classdisk{v\i}{.134}{R}}}
% The same list of 135 edges defines the drawing and matrix of the
% complement of the Schlaefli graph. The six roots are placed inside.
\def\schlafliedges{1/8,1/9,1/10,1/11,1/12,1/13,1/14,1/15,1/16,1/17,
          2/7,2/9,2/10,2/11,2/12,2/13,2/18,2/19,2/20,2/21,
          3/7,3/8,3/10,3/11,3/12,3/14,3/18,3/22,3/23,3/24,
          4/7,4/8,4/9,4/11,4/12,4/15,4/19,4/22,4/25,4/26,
          5/7,5/8,5/9,5/10,5/12,5/16,5/20,5/23,5/25,5/27,
          6/7,6/8,6/9,6/10,6/11,6/17,6/21,6/24,6/26,6/27,
          7/13,7/14,7/15,7/16,7/17,
          8/13,8/18,8/19,8/20,8/21,
          9/14,9/18,9/22,9/23,9/24,
          10/15,10/19,10/22,10/25,10/26,
          11/16,11/20,11/23,11/25,11/27,
          12/17,12/21,12/24,12/26,12/27,
          13/22,13/23,13/24,13/25,13/26,13/27,
          14/19,14/20,14/21,14/25,14/26,14/27,
          15/18,15/20,15/21,15/23,15/24,15/27,
          16/18,16/19,16/21,16/22,16/24,16/26,
          17/18,17/19,17/20,17/22,17/23,17/25,
          18/25,18/26,18/27,
          19/23,19/24,19/27,
          20/22,20/24,20/26,
          21/22,21/23,21/25,
          22/27,
          23/26,
          24/25}
\newcommand{\schlaflipattern}{%
  \foreach \i [count=\k from 0] in {14,19,17,22,15,8,12,9,23,13,21,4,5,24,6,26,11,25,16,18,27}
    \coordinate (v\i) at ({90-360*\k/21}:.714);
  \foreach \i/\x/\y in {2/-.19/.114,10/.19/.114,7/-.19/-.266,3/.19/-.266,20/-.378/.324,1/.378/.324}
    \coordinate (v\i) at (\x,\y);
  \guidearc{1/11}{(.0079,.261)}{(-.3554,.1707)}
  \guidearc{3/14}{(.0992,.0553)}{(.0496,.3847)}
  \guidearc{4/15}{(.2053,-.4274)}{(.4405,-.0876)}
  \guidearc{4/22}{(.2727,-.4133)}{(.47,-.0156)}
  \guidearc{5/8}{(.0781,-.4805)}{(.4108,-.2367)}
  \guidearc{5/27}{(-.2906,-.2004)}{(-.2855,.2436)}
  \guidearc{6/8}{(-.1997,-.1399)}{(.252,-.0299)}
  \guidearc{6/11}{(-.5677,-.2015)}{(-.6125,-.0679)}
  \guidearc{6/17}{(-.2496,-.0721)}{(.0906,.2435)}
  \guidearc{6/27}{(-.4172,-.0361)}{(-.2552,.3)}
  \guidearc{7/14}{(-.1129,.058)}{(-.0358,.382)}
  \guidearc{8/20}{(.3554,.1707)}{(-.0079,.261)}
  \guidearc{9/18}{(.2496,-.0721)}{(-.0906,.2435)}
  \guidearc{10/22}{(.3689,.1619)}{(.4823,.2827)}
  \guidearc{10/25}{(-.0901,.1905)}{(-.375,.2395)}
  \guidearc{11/16}{(-.5826,.1533)}{(-.5443,.289)}
  \guidearc{11/23}{(-.4039,-.3281)}{(.0075,-.4951)}
  \guidearc{12/24}{(.3187,-.3339)}{(-.0752,-.4554)}
  \guidearc{13/25}{(.0135,-.3111)}{(-.3303,-.0303)}
  \guidearc{13/27}{(.0452,-.2372)}{(-.1283,.2046)}
  \guidearc{14/26}{(-.1883,.3881)}{(-.4312,.1059)}
  \guidearc{15/18}{(.342,.4776)}{(-.0177,.5739)}
  \guidearc{15/20}{(.3129,.212)}{(-.0338,.2471)}
  \guidearc{15/24}{(.3128,-.0468)}{(-.0628,-.3198)}
  \guidearc{15/27}{(.3851,.4266)}{(.0934,.567)}
  \guidearc{16/21}{(-.47,-.0156)}{(-.2727,-.4133)}
  \guidearc{16/26}{(-.5632,.2345)}{(-.6092,.0331)}
  \guidearc{17/23}{(.5138,.2251)}{(.5137,-.1481)}
  \guidearc{17/25}{(.0177,.5739)}{(-.342,.4776)}
  \guidearc{18/25}{(-.435,.4366)}{(-.5115,.3182)}
  \guidearc{19/23}{(.2885,.2773)}{(.3803,-.1246)}
  \guidearc{19/24}{(.0027,.2664)}{(-.2172,-.1425)}
  \guidearc{19/27}{(.0702,.6123)}{(-.0702,.5983)}
  \guidearc{21/22}{(.2701,-.3274)}{(.4207,.0563)}
  \guidearc{21/23}{(.2025,-.5821)}{(.3228,-.5086)}
  \guidearc{21/25}{(-.2053,-.4274)}{(-.4405,-.0876)}
  \guidearc{23/26}{(.0752,-.4554)}{(-.3187,-.3339)}
  \guideedges{ink!42,line width=.24pt}{\schlafliedges}{v}
  \classedges[copy edge]{20/2,2/10,10/1,2/7,7/3,3/10}
  \foreach \i in {1,...,27} {\classdisk{v\i}{.067}{R}}}
% Each graph row gives the target, its value, vertices, edges, construction,
% a short description, and the corresponding matrix in the same class order.
\def\vertexscale{.275}
\newcommand{\comparison}[8]{%
  \platerow{#1}{
    \begin{scope}[scale=\vertexscale]
      \foreach \v/\a/\b in {#4} \coordinate (p\v) at (\a,\b);
    \end{scope}
    \foreach \u/\v in {#5} \draw[complete pair] (p\u)--(p\v);
    \foreach \v/\a/\b in {#4} \fill[ink] (p\v) circle (2.35pt);}
  {#2}{#6}{#7}{
    \begin{scope}[graph matrix]
      #8
      \draw[frame] (0,0) rectangle (1,1);
    \end{scope}}
  {#3}}
\newcommand{\graphkey}[1]{%
  \begin{scope}[shift={(0,{-#1*\pitch-.38})},font=\footnotesize,
      every node/.style={inner sep=0pt}]
    \foreach \x/\kind/\style/\labeltext in {
        .16/I/white/Independent set,3.07/C/complete/Clique,4.76/R/repeat part/Recursive class}{
      \coordinate (ex) at (\x,0);
      \classdisk{ex}{.125}{\kind}
      \filldraw[\style,frame] ({\x+.223},-.115) rectangle ({\x+.453},.115);
      \if R\kind\relax
        \draw[ochre!76!black,line width=.45pt] ({\x+.223},-.115)--({\x+.453},.115);
      \fi
      \node[anchor=west] at ({\x+.56},0) {\labeltext};}
    \foreach \x/\kind/\style/\labeltext in {
        7.46/full pair/complete/Complete pair,10.24/quasi/partial/Quasirandom pair}{
      \draw[\kind] (\x,0)--({\x+.38},0);
      \filldraw[\style,frame] ({\x+.481},-.115) rectangle ({\x+.711},.115);
      \node[anchor=west] at ({\x+.82},0) {\labeltext};}
    \draw[copy edge] (13.59,0)--(13.97,0);
    \node[anchor=west] at (14.08,0) {Induced copy};
  \end{scope}}

\pdfbookmark[2]{Graph inducibility, F9 to F30}{guide.graphs}
\begin{figure}[H]
\capstart
\def\guidewhere{\hyperref[sec:graphs]{Section~\ref*{sec:graphs}}}
\caption[Graph inducibility]{Six-vertex graphs \textnormal{(1 of 3)}}\label{fig:targets}
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
\guiderows{2.12}{.96}\def\targetshift{.18}\def\vertexscale{.256}
\tikzset{graph matrix/.style={shift={(-.97,.97)},x=1.94cm,y=-1.94cm}}
\platebase{6}{10}{%
  1/2,1/5,1/6,2/3,2/7,3/4,3/8,4/5,4/9,5/10,6/7,6/10,7/8,8/9,9/10}{6/1,1/2,2/3,3/4,4/9}
\platehead{Target $F$}{Construction}{Matrix $W$}{$I(F)$}
\comparison{1}{\hyperref[thm:blowups]{$F_{9}$}}{$\displaystyle \frac{25\sqrt{10}-70}{54}$\\[4pt]$\approx 0.167721$}
  {0/-1/0,1/-3/2,2/-3/-2,3/3/0,4/1/2,5/1/-2}{0/1,0/2,0/4,0/5}
  {\disjoint{-.435}{.71}{\classgraph{.43}{0/.303/.788675/I,0/-.511/.211325/I}{\classedges{1/2}}}}
  {Two complete bipartite graphs}
  {\twocopies{.832234}{\cuts{0,.788675,1}\pairs{1/2}}}
\comparison{2}{\hyperref[thm:random]{$F_{11}$}}{$\displaystyle\max_{b,q} p(F_{11},W_{b,q})$\\[5pt]$\approx 0.126583$}
  {0/-1/0,1/1/2,2/3/1.7,3/-3/0,4/3/-1.7,5/1/-2}{0/1,0/3,0/5,1/5}
  {\splitgraph{.492901}{.507099}}
  {Clique weight $b$, cross density $q\approx0.121150$}
  {\cuts{0,.492901,1}\pairs{1/1}\pairs[partial]{1/2}}
\comparison{3}{\hyperref[thm:isolates]{$F_{18}$}}{$\displaystyle \frac{20\sqrt{10}-56}{75}$\\[4pt]$\approx 0.096607$}
  {0/-.8/0,1/-3.25/1.9,2/-3.25/-1.9,3/1.65/1.9,4/1.65/-1.9,5/3.3/0}{0/1,0/2,0/3,0/4,1/2}
  {\disjoint{-.483}{.928}{\fivecliques}}
  {Two copies of the construction for \hyperref[fig:moregraphs]{$H$}}
  {\twocopies{.832234}{\joinsides{5}}}
\comparison{4}{\hyperref[thm:blowups]{$F_{19}$}}{$\displaystyle\max_{\mathbf z} p(F_{19},W_{\mathbf z})$\\[5pt]$\approx 0.087382$}
  {0/-1.05/0,1/1.15/0,2/-2.9/1.9,3/-3.45/0,4/-2.9/-1.9,5/3.45/0}{0/1,0/2,0/3,0/4,1/5}
  {\classgraph{.466}{0/.48/.395072/I,.53735/.08959/.114119/I,
       .33210/-.54209/.189303/I,-.33210/-.54209/.218049/I,-.53735/.08959/.083456/I}
       {\classedges{1/2,2/3,3/4,4/5,5/1}}}
  {A weighted blowup of $C_5$}
  {\cuts{0,.395072,.509191,.698494,.916543,1}\pairs{1/2,2/3,3/4,4/5,5/1}}
\comparison{5}{\hyperref[thm:random]{$F_{20}$}}{$\displaystyle\max_{b,q} p(F_{20},W_{b,q})$\\[5pt]$\approx 0.054321$}
  {0/-1/1.5,1/1/1.5,2/0/-0.75,3/0/-2.5,4/-3/2.5,5/3/2.5}{0/1,0/2,0/4,1/2,1/5}
  {\splitgraph{.473210}{.526790}}
  {Clique weight $b$, cross density $q\approx0.262633$}
  {\cuts{0,.473210,1}\pairs{1/1}\pairs[partial]{1/2}}
\comparison{6}{\hyperref[thm:recursive]{$F_{22}$}}{$\displaystyle 60a^2b^3$\\[4pt]$\approx 0.061731$}
  {0/-1/0,1/1/0,2/3/1.8,3/-3/1.8,4/-3/-1.8,5/3/-1.8}{0/1,0/3,0/4,1/2,1/5}
  {\classgraph{.434}{.366/0/.166681/R,-.366/0/.166681/R,
       -1.034/0/.333319/I,1.034/0/.333319/I}{\classedges{1/2,1/4,2/3}}}
  {Repeat in the two middle classes}
  {\cuts{0,.166681,.333362,.666681,1}\pairs{1/2,1/4,2/3}\recur{1,2}}
\comparison{7}{\hyperref[thm:random]{$F_{23}$}}{$\displaystyle\max_{x,p,q} p(F_{23},W_{x,p,q})$\\[5pt]$\approx 0.111621$}
  {0/-0.3/1.6,1/2.7/-1.6,2/2.7/1.6,3/-2.7/-1.6,4/-2.7/1.6,5/-0.3/-1.6}{0/2,0/4,0/5,1/2,1/5}
  {\classgraph{.444}{-.687/.288/.073032/I,-.687/-.288/.073032/I,
       .439/.461/.426968/I,.439/-.461/.426968/I}{\classedges[quasi]{1/2,3/4}}}
  {Balanced components of weights $x,1-x$}
  {\cuts{0,.073032,.146063,.573032,1}\pairs[partial]{1/2,3/4}}
\comparison{8}{\hyperref[thm:recursive]{$F_{26}$}}{$\displaystyle \frac{480}{11\,111}$\\[4pt]$\approx 0.043200$}
  {0/0/0.65,1/-2.45/-0.55,2/0/2.55,3/-2.45/-2.45,4/2.45/-2.45,5/2.45/-0.55}{0/1,0/2,0/5,1/3,4/5}
  {\petersenpattern{1/2,1/5,1/6,2/3,5/10}}
  {Iterated Petersen graph}
  {\petersen}
\comparison{9}{\hyperref[thm:pentagon-isolate]{$F_{29}$}}{$\displaystyle\frac{3(1+778\alpha-1561\alpha^3)}{20\,306}$\\[4pt]$\approx 0.015531$}
  {0/-.7/2.5,1/-2.17/-2.02,2/2.95/0,3/-3.08/.77,4/1.68/.77,5/.77/-2.02}{0/3,0/4,1/3,1/5,4/5}
  {\begin{scope}[xshift=-.47cm]\pentagon{R}\end{scope}
     \begin{scope}[xshift=.80cm,scale=.44810]\pentagon{R}\end{scope}}
  {Two disjoint iterated five-cycles}
  {\twocopies{.832784}{\equalcuts{5}\pairs{1/2,2/3,3/4,4/5,5/1}\recur{1,...,5}}}
{\def\sketchscale{.695}
\platerow{10}{\platepath{6}}{\hyperref[thm:prism]{$F_{30}=P_6$}}{
  \begin{scope}[yshift=-.094cm]
    \foreach \i in {1,...,5}{
      \pgfmathtruncatemacro{\j}{\i+5}
      \coordinate (b\i) at ({90-72*\i}:1.02);
      \coordinate (b\j) at ({90-72*\i}:.49);}
  \end{scope}
  \platecopy{6}{100}{3.65pt}}
  {Pentagonal prism}{\platematrix{6}}{$\displaystyle\frac{480}{11\,111}$}
}
\plateend{10}
\graphkey{10}
\end{tikzpicture}
\guidenote{Numbering follows~\cite[Table~1]{BGL+2026}. Disk areas and block widths give class weights. Read $\mathbf z$ clockwise from the top in $F_{19}$. Use $r=2$ in \cref{thm:recursive} for $F_{22}$. In $F_{23}$ the left and right pairs have densities $p$ and $q$. The component weights for $F_{29}$ have product $\alpha$, the smaller root of $4683\alpha^2-6239\alpha+778=0$.}
\end{figure}
\clearpage

\pdfbookmark[2]{Graph inducibility, F33 to F46}{guide.graphs2}
\begin{figure}[H]
\guideheading{Figure~\ref*{fig:targets}}{Six-vertex graphs \textnormal{(2 of 3)}}{\hyperref[sec:graphs]{Section~\ref*{sec:graphs}}}
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
\guiderows{2.12}{.96}\def\targetshift{.18}\def\vertexscale{.256}
\tikzset{graph matrix/.style={shift={(-.97,.97)},x=1.94cm,y=-1.94cm}}
% Vertex i of the line graph is the i-th pair of [8] in lexicographic order.
% The same 168 pairs give the drawing and the off-diagonal blocks.
\def\linegraphpairs{%
  1/2,1/3,1/4,1/5,1/6,1/7,1/8,1/9,1/10,1/11,1/12,1/13,%
  2/3,2/4,2/5,2/6,2/7,2/8,2/14,2/15,2/16,2/17,2/18,3/4,%
  3/5,3/6,3/7,3/9,3/14,3/19,3/20,3/21,3/22,4/5,4/6,4/7,%
  4/10,4/15,4/19,4/23,4/24,4/25,5/6,5/7,5/11,5/16,5/20,5/23,%
  5/26,5/27,6/7,6/12,6/17,6/21,6/24,6/26,6/28,7/13,7/18,7/22,%
  7/25,7/27,7/28,8/9,8/10,8/11,8/12,8/13,8/14,8/15,8/16,8/17,%
  8/18,9/10,9/11,9/12,9/13,9/14,9/19,9/20,9/21,9/22,10/11,10/12,%
  10/13,10/15,10/19,10/23,10/24,10/25,11/12,11/13,11/16,11/20,11/23,11/26,%
  11/27,12/13,12/17,12/21,12/24,12/26,12/28,13/18,13/22,13/25,13/27,13/28,%
  14/15,14/16,14/17,14/18,14/19,14/20,14/21,14/22,15/16,15/17,15/18,15/19,%
  15/23,15/24,15/25,16/17,16/18,16/20,16/23,16/26,16/27,17/18,17/21,17/24,%
  17/26,17/28,18/22,18/25,18/27,18/28,19/20,19/21,19/22,19/23,19/24,19/25,%
  20/21,20/22,20/23,20/26,20/27,21/22,21/24,21/26,21/28,22/25,22/27,22/28,%
  23/24,23/25,23/26,23/27,24/25,24/26,24/28,25/27,25/28,26/27,26/28,27/28}
\newcommand{\linegraphpattern}{%
  \begin{scope}[xshift=-1.20cm]
    \foreach \i in {1,...,8} \coordinate (k\i) at ({135-45*\i}:.686);
    \foreach \i in {1,...,7} \foreach \j in {2,...,8}{
      \ifnum\i<\j \draw[ink!38,line width=.36pt] (k\i)--(k\j);\fi}
    \foreach \i/\j in {1/2,1/8,2/3,1/5,6/7,7/8}
      \draw[copy edge] (k\i)--(k\j);
    \foreach \i in {1,...,8} \fill[ink] (k\i) circle (2.05pt);
  \end{scope}
  \draw[forward arc] (-.265,0)--(.265,0);
  \begin{scope}[xshift=1.16cm]
    \foreach \i [count=\k from 0] in {14,19,24,25,5,27,20,21,17,18,22,3,6,12,13,9,2,15,10,23,11,16}
      \coordinate (v\i) at ({90-360*\k/22}:.715);
    \foreach \i/\x/\y in {1/-.2513/-.046,7/0/-.046,8/-.469/-.1717,4/-.1257/.1717,26/.469/-.1717,28/.2177/-.1717}
      \coordinate (v\i) at (\x,\y);
    \guidearc{1/9}{(-.3247,-.2245)}{(-.4652,-.2963)}
    \guidearc{2/5}{(-.2629,.058)}{(.1977,.1641)}
    \guidearc{2/7}{(-.4828,.0564)}{(-.2491,.1029)}
    \guidearc{2/17}{(-.3469,-.412)}{(.077,-.5073)}
    \guidearc{2/18}{(-.3895,-.3702)}{(-.0131,-.5113)}
    \guidearc{3/14}{(.126,-.2383)}{(.112,.2383)}
    \guidearc{5/6}{(.4405,-.0948)}{(.146,-.4134)}
    \guidearc{5/20}{(.5864,.1521)}{(.6193,.0212)}
    \guidearc{6/24}{(.0073,-.2627)}{(.2033,.1665)}
    \guidearc{9/10}{(-.6084,-.099)}{(-.5944,.099)}
    \guidearc{9/12}{(-.5095,-.3527)}{(-.411,-.445)}
    \guidearc{9/19}{(-.4299,.0857)}{(-.1248,.395)}
    \guidearc{9/20}{(-.1598,-.4952)}{(.2969,-.4579)}
    \guidearc{10/11}{(-.499,.3435)}{(-.4216,.4542)}
    \guidearc{10/12}{(-.3878,.0488)}{(-.3133,-.2547)}
    \guidearc{11/12}{(-.3726,.2005)}{(-.3726,-.2005)}
    \guidearc{11/13}{(-.521,.2569)}{(-.5861,-.0977)}
    \guidearc{12/24}{(-.1995,-.1551)}{(.0582,.2459)}
    \guidearc{13/25}{(-.2168,-.1138)}{(.1251,.2196)}
    \guidearc{13/27}{(-.1476,-.2273)}{(.2684,-.0373)}
    \guidearc{14/17}{(.1419,.3031)}{(.3093,-.0971)}
    \guidearc{14/18}{(.196,.2959)}{(.3249,-.1429)}
    \guidearc{15/17}{(-.315,-.1392)}{(.1127,-.3037)}
    \guidearc{15/23}{(-.5755,.189)}{(-.5325,.317)}
    \guidearc{16/18}{(.1474,.3266)}{(.3434,-.1025)}
    \guidearc{16/23}{(-.2766,.5545)}{(-.382,.4702)}
    \guidearc{17/24}{(.5861,-.0977)}{(.521,.2569)}
    \guidearc{18/25}{(.3408,-.231)}{(.4059,.1236)}
    \guidearc{19/22}{(.1034,.2287)}{(.1034,-.2287)}
    \guidearc{19/25}{(.269,.5428)}{(.3895,.4819)}
    \guidearc{21/22}{(.4732,-.395)}{(.3144,-.514)}
    \guidearc{21/28}{(.4984,-.2821)}{(.358,-.2269)}
    \guidearc{22/27}{(.3938,-.4386)}{(.5861,-.1911)}
    \guidearc{23/26}{(-.1589,.3259)}{(.17,.1007)}
    \guidearc{25/27}{(.5197,.3112)}{(.5883,.1948)}
    \guideedges{ink!36,line width=.23pt}{\linegraphpairs}{v}
    \classedges[copy edge]{1/4,1/7,1/8,4/7,7/28,26/28}
    \foreach \i in {1,...,28} {\classdisk{v\i}{.065}{R}}
  \end{scope}}
% Complement of J(6,3), with triples in lexicographic order as in the drawing of the Johnson graph.
\def\housepairs{%
  1/8,1/9,1/10,1/14,1/15,1/16,1/17,1/18,1/19,1/20,2/6,2/7,2/10,2/12,
  2/13,2/16,2/17,2/18,2/19,2/20,3/5,3/7,3/9,3/11,3/13,3/15,3/17,3/18,
  3/19,3/20,4/5,4/6,4/8,4/11,4/12,4/14,4/17,4/18,4/19,4/20,5/10,5/12,
  5/13,5/14,5/15,5/16,5/19,5/20,6/9,6/11,6/13,6/14,6/15,6/16,6/18,6/20,
  7/8,7/11,7/12,7/14,7/15,7/16,7/17,7/20,8/11,8/12,8/13,8/15,8/16,8/18,
  8/19,9/11,9/12,9/13,9/14,9/16,9/17,9/19,10/11,10/12,10/13,10/14,10/15,10/17,
  10/18,11/16,11/19,11/20,12/15,12/18,12/20,13/14,13/17,13/20,14/18,14/19,15/17,15/19,
  16/17,16/18}
\newcommand{\housepattern}[1]{%
  \foreach \i [count=\k from 0] in {5,12,18,16,4,20,2,6,7,17,14,19,3,13,10}
    \coordinate (v\i) at ({90-24*\k}:.70);
  \foreach \i/\a/\b in {1/-.202/.052,8/.202/.052,15/0/.402,9/-.202/-.352,11/.202/-.352}
    \coordinate (v\i) at (\a,\b);
  \guidearc{1/16}{(.082,.1343)}{(.3687,.2028)}
  \guidearc{2/7}{(.2141,-.551)}{(.0285,-.5905)}
  \guidearc{2/10}{(.2643,-.1154)}{(-.1618,.1746)}
  \guidearc{2/13}{(.2362,-.0996)}{(-.0952,.2265)}
  \guidearc{2/19}{(-.0432,-.5938)}{(-.4124,-.4294)}
  \guidearc{3/18}{(-.2355,.136)}{(.1598,.22)}
  \guidearc{3/20}{(-.2816,-.062)}{(.1481,-.238)}
  \guidearc{4/14}{(.2591,-.1518)}{(-.1779,-.2303)}
  \guidearc{4/17}{(.4124,-.4294)}{(.0432,-.5938)}
  \guidearc{4/18}{(.5843,.09)}{(.5256,.2706)}
  \guidearc{5/13}{(-.1506,.5716)}{(-.324,.4944)}
  \guidearc{5/14}{(-.2384,.371)}{(-.4163,.007)}
  \guidearc{5/20}{(.2384,.371)}{(.4163,.007)}
  \guidearc{6/13}{(-.1006,-.3143)}{(-.3468,.056)}
  \guidearc{6/18}{(.3636,-.3306)}{(.4619,.0624)}
  \guidearc{6/20}{(.2662,-.5278)}{(.4197,-.4163)}
  \guidearc{7/14}{(-.2662,-.5278)}{(-.4197,-.4163)}
  \guidearc{7/16}{(.0521,-.3188)}{(.3329,-.0278)}
  \guidearc{8/19}{(-.0877,-.0591)}{(-.389,-.0869)}
  \guidearc{9/12}{(-.0272,-.0277)}{(.1476,.2966)}
  \guidearc{10/11}{(-.1476,.2966)}{(.0272,-.0277)}
  \guidearc{10/12}{(-.0949,.5835)}{(.0949,.5835)}
  \guidearc{13/20}{(-.153,.1843)}{(.2143,-.0999)}
  \guidearc{14/18}{(-.2225,-.0885)}{(.1612,.1729)}
  \guidearc{15/17}{(-.3433,.1668)}{(-.4547,-.1669)}
  \guidearc{16/17}{(.3643,-.1238)}{(.0052,-.3847)}
  \guideedges{ink!41,line width=.23pt}{\housepairs}{v}
  \ifnum#1=1
    \classedges[copy edge]{1/8,1/9,1/15,8/11,8/15,9/11}
  \fi
  \foreach \i in {1,...,20} {\classdisk{v\i}{.081}{R}}
  \ifnum#1=2 \filldraw[draw=white,fill=sample,line width=.35pt] (v15) circle (.145);\fi}
\platehead{Target $F$}{Construction}{Matrix $W$}{$I(F)$}
{\def\sketchscale{.695}
\platerow{1}{
  \plategraph{1/-.56/0,2/.56/0,3/0/.72,4/0/-.72,5/-1.41/0,6/1.41/0}
    {1/2,1/3,2/3,1/4,2/4,1/5}}
  {\hyperref[thm:f33]{$F_{33}$}}{
  \draw[complete pair] (-1,0)--(.04,.68)--(.04,-.68)--cycle;
  \draw[teal!85!black,densely dashed,line width=1pt] (-2.22,0)--node[above] {$q$} (-1,0);
  \foreach \x/\y/\r in {-2.22/0/.38,.04/.68/.30,.04/-.68/.30}
    \draw[class disk] (\x,\y) circle (\r);
  \draw[clique disk] (-1,0) circle (.34);
  \draw[complete pair] (1.72,.57)--(1.72,-.57);
  \foreach \y in {-.57,.57}{
    \draw[ink!60,fill=ink!4,rounded corners=2pt] (.92,\y-.36) rectangle (2.52,\y+.36);
    \foreach \d in {-.16,.16}{
      \draw[complete pair] (1.21,\y+\d)--(2.23,\y+\d);
      \foreach \x in {1.21,2.23} \draw[class disk] (\x,\y+\d) circle (2.25pt);}}}
  {Two components, $q\approx0.550743$}{
  \begin{scope}[graph matrix,scale=1/12]
    \fill[ink] (0,0) rectangle (1,1) (4,8) rectangle (8,12) (8,4) rectangle (12,8);
    \foreach \i/\j in {0/2,0/3,2/3,4/5,6/7,8/9,10/11}
      \fill[ink] (\i,\j) rectangle ++(1,1) (\j,\i) rectangle ++(1,1);
    \fill[teal!36,postaction={pattern=dots,pattern color=ink!70}]
      (0,1) rectangle (1,2) (1,0) rectangle (2,1);
    \draw[ink] (0,0) rectangle (12,12);
  \end{scope}}
  {$\displaystyle\max_{a,b,c,e,q} p(F_{33},W_{a,b,c,e,q})$\\[5pt]$\approx 0.075964$}
}
\comparison{2}{\hyperref[thm:recursive]{$F_{34}$}}{$\displaystyle 480a^2b^3$\\[4pt]$\approx 0.065031$}
  {0/-1.25/0.2,1/1.15/0.2,2/-0.05/-2,3/-3.25/2,4/-3.25/-1.6,5/3.25/1.6}{0/1,0/2,0/3,0/4,1/2,1/5}
  {\branchgraph{I}}
  {Three independent sets outside the triangle}
  {\threebranches}
{\def\sketchscale{.695}
\platerow{3}{
    \plategraph{1/-1.43/0,2/-.72/0,3/0/.66,4/.72/0,5/0/-.66,6/1.43/0}
      {1/2,2/3,3/4,4/5,5/2,4/6}}
    {\hyperref[thm:cube]{$F_{35}$}}{
    \begin{scope}[xshift=-1.48cm]
      \foreach \x/\y in {-1/-1,-1/1,1/1,1/-1}
        \draw[complete pair] (.84*\x,.84*\y)--(.39*\x,.39*\y);
      \foreach \a in {.84,.39}{
        \draw[complete pair] (-\a,-\a) rectangle (\a,\a);
        \foreach \x/\y in {-1/-1,-1/1,1/1,1/-1}
           \draw[class disk] (\a*\x,\a*\y) circle (.116);}
      \foreach \a in {-.84,.39}\filldraw[sea,fill=sea!24,line width=1.2pt] (\a,\a) circle (.135);
    \end{scope}
    \draw[forward arc] (-.36,0)--(.12,0);
    \foreach \y in {-.68,.68}
      \draw[sea,fill=sea!8,rounded corners=4pt] (.32,\y-.22) rectangle (2.69,\y+.22);
    \foreach \i in {0,...,6}{
      \draw[sea,line width=1.15pt] (.545+.32*\i,.68)--(.545+.32*\i,-.68);
      \foreach \y in {-.68,.68}\draw[sea,fill=sea!24] (.545+.32*\i,\y) circle (.103);}}
    {Split each marked class into seven}{
    \begin{scope}[graph matrix,scale=1/2]
      \foreach \x/\y in {0/1,1/0}{
        \begin{scope}[shift={(\x,\y)}]
          \fill[ink] (0,0) rectangle (1,1);
          \foreach \i in {0,1,2}\fill[white] ({\cubewidth*\i},{\cubewidth*\i}) rectangle ++(\cubewidth,\cubewidth);
          \pgfmathsetmacro{\cut}{3*\cubewidth}
          \fill[white] (\cut,\cut) rectangle (1,1);
          \foreach \i in {0,...,6}{
            \pgfmathsetmacro{\u}{\cut+(1-\cut)*\i/7}
            \fill[sea] (\u,\u) rectangle ++({(1-\cut)/7},{(1-\cut)/7});}
        \end{scope}}
      \draw[ink] (0,0) rectangle (2,2);
    \end{scope}}
    {$p(F_{35},W_{s_*/2,7})$\\[5pt]$\approx 0.065924$}
}
\comparison{4}{\hyperref[thm:isolates]{$F_{39}$}}{$\displaystyle \frac{25\sqrt{10}-70}{144}$\\[4pt]$\approx 0.062895$}
  {0/-.8/0,1/-3.25/1.9,2/-3.25/-1.9,3/1.65/1.9,4/1.65/-1.9,5/3.3/0}{0/1,0/2,0/3,0/4,1/2,3/4}
  {\disjoint{-.44}{.855}{\classgraph{.455}{-.515/0/.394338/C,.515/0/.394338/C,
       0/.522/.105662/C,0/-.522/.105662/C}{\classedges{1/3,1/4,2/3,2/4}}}}
  {Two components, two cliques on each side}
  {\twocopies{.832234}{\joinsides{2}}}
{\def\sketchscale{.695}
\platerow{5}{
  \plategraph{0/-.34/0,1/.47/0,2/-.34/-.74,3/1.32/0,4/-1.23/.62,5/-1.23/-.62}
    {0/1,0/2,0/4,0/5,1/3,4/5}}
  {\hyperref[thm:blowups]{$F_{40}$}}{
  \foreach \x/\kind in {-1.49/0,1.36/1}{
    \begin{scope}[shift={(\x,-.105)}]
      \foreach \i in {1,...,5}\coordinate (c\i) at ({162-72*\i}:.725);
      \draw[complete pair] (c1)--(c2)--(c3)--(c4)--(c5)--cycle;
      \foreach \i/\w in {1/.395072,2/.114119,3/.189303,4/.218049,5/.083456}{
        \pgfmathsetmacro{\r}{.46*sqrt(\w)}
        \ifnum\kind=0
          \draw[class disk] (c\i) circle (\r);
        \else
          \draw[draw=ink!50,fill=white,line width=.45pt] (c\i)
             ellipse ({1.45*\r+.04} and {.74*\r+.035});
          \foreach \d in {-1,1}
            \fill[ink] ($(c\i)+({.71*\r*\d},0)$) circle ({.59*\r});
        \fi}
    \end{scope}}
  \draw[forward arc] (-.37,0)--(.21,0);}
  {Two disjoint equal cliques per $F_{19}$ class}{
  \begin{scope}[graph matrix]
    \foreach \u [count=\i from 0] in {0,.395072,.509192,.698494,.916544,1}
      \coordinate (d\i) at (\u,\u);
    \foreach \i/\j in {1/2,2/3,3/4,4/5,5/1}{
      \edef\p{\the\numexpr\i-1\relax}\edef\q{\the\numexpr\j-1\relax}
      \fill[ink] (d\p |- d\q) rectangle (d\i |- d\j) (d\q |- d\p) rectangle (d\j |- d\i);}
    \foreach \i [count=\j from 0] in {1,...,5}{
      \coordinate (mid) at ($(d\i)!.5!(d\j)$);
      \fill[ink] (d\j) rectangle (mid) (mid) rectangle (d\i);}
    \draw[ink] (0,0) rectangle (1,1);
  \end{scope}}
  {$\displaystyle\frac34 I(F_{19})$\\[3pt]$\approx 0.065536$}
}
\comparison{6}{\hyperref[thm:blowups]{$F_{41}$}}{$\displaystyle \frac{80\sqrt{10}-224}{375}$\\[4pt]$\approx 0.077286$}
  {0/-0.35/1.6,1/2.75/1.6,2/-2.75/1.6,3/-2.75/-1.6,4/2.75/-1.6,5/-0.35/-1.6}{0/1,0/2,0/5,1/4,1/5,4/5}
  {\disjoint{-.47}{.80}{\pentagon{C}}}
  {Two balanced clique blowups of $C_5$}
  {\twocopies{.832234}{\equalcuts{5}\pairs{1/2,2/3,3/4,4/5,5/1,1/1,2/2,3/3,4/4,5/5}}}
\comparison{7}{\hyperref[thm:blowups]{$F_{42}$}}{$\displaystyle\max_{a,b,c}2160ab^2c(a^2+bc)$\\[4pt]$\approx 0.065727$}
  {0/-1.15/0,1/1.25/0,2/-3.25/1.8,3/-3.25/-1.8,4/3.25/1.8,5/3.25/-1.8}{0/1,0/2,0/3,1/4,1/5,4/5}
  {\classgraph{.39}{0/.22/.063514/I,.33775/-.365/.063514/I,-.33775/-.365/.063514/I,
       0/.57/.162687/C,.64086/-.54/.162687/C,-.64086/-.54/.162687/C,0/-.17/.321396/I}
       {\classedges{1/4,2/5,3/6,1/7,2/7,3/7,4/5,4/6,5/6}}}
  {A clique and four independent sets}
  {\cuts{0,.063514,.127028,.190542,.353229,.515916,.678603,1}
     \pairs{1/4,2/5,3/6,1/7,2/7,3/7,4/4,4/5,4/6,5/5,5/6,6/6}}
\comparison{8}{\hyperref[thm:f44]{$F_{44}$}}{$\displaystyle \max_t\Phi(t)$\\[4pt]$\approx 0.040854$}
  {0/-2.04/.19,1/.64/.19,2/2.95/0,3/-.70/2.51,4/-2.04/-2.49,5/.64/-2.49}{0/1,0/3,0/4,1/3,1/5,4/5}
  {\begin{scope}[xshift=-.475cm]\housepattern{1}\end{scope}
   \begin{scope}[xshift=.921cm,scale=.428906]\housepattern{2}\end{scope}}
  {Two disjoint iterated copies of $\overline{J(6,3)}$}
  {\twocopies{.844623}{\equalcuts{20}\pairs{\housepairs}\recur{1,...,20}}}
\comparison{9}{\hyperref[thm:schlafli]{$F_{45}$}}{$\displaystyle \frac{345\,600}{7\,174\,453}$\\[4pt]$\approx 0.048171$}
  {0/-1.36/1.22,1/1.36/1.22,2/-1.36/-1.50,3/1.36/-1.50,4/-3.04/2.52,5/3.04/2.52}{0/1,0/2,0/4,1/3,1/5,2/3}
  {\schlaflipattern}
  {Iterated complement of the Schl\"afli graph}
  {
     \equalcuts{27}
     \pairs{\schlafliedges}
     \recur{1,...,27}}
\comparison{10}{\hyperref[thm:f46]{$F_{46}$}}{$\displaystyle \frac{38\,400}{637\,421}$\\[4pt]$\approx 0.060243$}
  {0/-1.77/-.324,1/0/-.324,2/-3.303/-1.209,3/-.885/1.209,4/3.303/-1.209,5/1.533/-1.209}{0/1,0/2,0/3,1/3,1/5,4/5}
  {\linegraphpattern}
  {Iterated blowup of $L(K_8)$}
  {\equalcuts{28}\pairs{\linegraphpairs}\recur{1,...,28}}
\plateend{10}
\graphkey{10}
\end{tikzpicture}
\guidenote{The $F_{33}$ matrix uses equal widths for clarity. The first four weights are $a,b,c,c$ and the rest sum to $e$. For $F_{34}$ use $r=3$ in \cref{thm:recursive}. In $F_{35}$ green cells join corresponding parts. In $F_{42}$ the small open disks, filled disks and central disk have weights $a,b,c$, respectively. See \cref{thm:cube} for $s_*$ and \cref{thm:f44} for $\Phi$.}
\end{figure}
\clearpage

\pdfbookmark[2]{Graph inducibility, F47 to F76}{guide.graphs3}
\begin{figure}[H]
\guideheading{Figure~\ref*{fig:targets}}{Six-vertex graphs \textnormal{(3 of 3)}}{\hyperref[sec:graphs]{Section~\ref*{sec:graphs}}}
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
\guiderows{2.12}{.96}\def\targetshift{.18}\def\vertexscale{.256}
\tikzset{graph matrix/.style={shift={(-.97,.97)},x=1.94cm,y=-1.94cm}}
\platehead{Target $F$}{Construction}{Matrix $W$}{$I(F)$}
\comparison{1}{\hyperref[thm:recursive]{$F_{47}$}}{$\displaystyle \frac{480}{11\,111}$\\[4pt]$\approx 0.043200$}
  {0/-1/0,1/2.95/1.35,2/-3.35/0,3/.5/2.2,4/.5/-2.2,5/2.95/-1.35}{0/2,0/3,0/4,1/3,1/5,4/5}
  {\petersenpattern{1/2,2/3,3/4,4/5,5/1,1/6}}
  {Iterated Petersen graph}
  {\petersen}
\comparison{2}{\hyperref[thm:paw-diamond]{$F_{48}$}}{$\displaystyle \frac{125}{576}$\\[4pt]$\approx 0.217014$}
  {0/-1.27/1.8,1/-1.27/-1.8,2/-3.15/0,3/.61/0,4/2.75/1.68,5/2.75/-1.68}{0/1,0/2,0/3,1/2,1/3,4/5}
  {\foreach \shift in {-.687,.687}{
       \begin{scope}[xshift=\shift cm]
         \foreach \i in {1,...,6} \coordinate (v\i) at ({90-60*\i}:.518);
         \foreach \i in {2,...,6} \foreach \j in {1,...,5}{
           \ifnum\j<\i \draw[fine] (v\i)--(v\j);\fi}
         \foreach \i in {1,...,6} {\classdisk{v\i}{.123}{I}}
       \end{scope}}}
  {Two equal complete six-partite graphs}
  {\twocopies{.5}{\multipartite{6}}}
\comparison{3}{\hyperref[thm:isolates]{$F_{52}$}}{$\displaystyle \frac{175(5\sqrt{10}-14)}{1536}$\\[4pt]$\approx 0.206376$}
  {0/-3.5/-2.15,1/2/-2.15,2/-.75/2.85,3/-.75/.05,4/-.75/-1.15,5/3.3/.4}{0/1,0/2,0/3,0/4,1/2,1/3,1/4,2/3,3/4}
  {\disjoint{-.474}{.863}{
       \foreach \i in {1,...,8} \coordinate (v\i) at ({112.5-45*\i}:.665);
       \foreach \i in {2,...,8} \foreach \j in {1,...,7}{
         \ifnum\j<\i \draw[fine] (v\i)--(v\j);\fi}
       \foreach \i in {1,...,8} {\classdisk{v\i}{.150}{I}}}}
  {Two complete eight-partite graphs}
  {\twocopies{.832234}{\multipartite{8}}}
\comparison{4}{\hyperref[thm:random]{$F_{57}$}}{$\displaystyle\max_{b,q} p(F_{57},W_{b,q})$\\[5pt]$\approx 0.129787$}
  {0/-1.1/0,1/3/2.2,2/-3.1/2.2,3/-3.1/-1,4/3/-2.2,5/1.6/0}{0/1,0/3,0/4,0/5,1/4,1/5,4/5}
  {\splitgraph{.666005}{.333995}}
  {Clique weight $b$, cross density $q\approx0.126425$}
  {\cuts{0,.666005,1}\pairs{1/1}\pairs[partial]{1/2}}
\comparison{5}{\hyperref[thm:recursive]{$F_{62}$}}{$\displaystyle 480a^2b^3$\\[4pt]$\approx 0.065031$}
  {0/-1.05/-0.25,1/1.15/1.45,2/3.45/1.95,3/1.15/-1.95,4/-3.45/1.45,5/-3.45/-1.95}{0/1,0/3,0/4,0/5,1/2,1/3,4/5}
  {\branchgraph{C}}
  {Three cliques outside the triangle}
  {\threebranches\pairs{4/4,5/5,6/6}}
{\def\sketchscale{.695}
% The first five parts induce a blowup of K5, the other four a blowup of K4.
\def\gridpairs{1/2,1/3,1/4,1/5,2/3,2/4,2/5,3/4,3/5,4/5,%
               6/7,6/8,6/9,7/8,7/9,8/9,2/6,3/7,4/8,5/9}
\platerow{6}{
  \plategraph{0/-.17/0,1/1.43/0,2/.63/.68,3/.63/-.68,4/-1.56/0,5/-.865/0}
    {0/1,0/2,0/3,0/5,1/2,1/3,4/5}}
  {\hyperref[thm:f63]{$F_{63}$}}{
  \foreach \k in {1,...,5}
    \coordinate (g\k) at ({.86*(\k-3)},.32);
  \foreach \k in {6,...,9}
    \coordinate (g\k) at ({.86*(\k-7)},-.54);
  \foreach \i/\j in \gridpairs{
    \pgfmathtruncatemacro{\spanlength}{\j-\i}
    \ifnum\i<6
      \ifnum\j>5
        \draw[sea,line width=1.1pt] (g\i)--(g\j);
      \else
        \ifnum\spanlength=1 \draw[complete pair] (g\i)--(g\j);
        \else \draw[complete pair] (g\i) to[bend left={31+4*\spanlength}] (g\j);\fi
      \fi
    \else
      \ifnum\spanlength=1 \draw[complete pair] (g\i)--(g\j);
      \else \draw[complete pair] (g\i) to[bend right={35+4*\spanlength}] (g\j);\fi
    \fi}
  \foreach \k/\w/\lab in {1/.188876622/c,2/.080845031/a,3/.080845031/a,
    4/.080845031/a,5/.080845031/a,6/.121935813/b,7/.121935813/b,8/.121935813/b,9/.121935813/b}{
    \draw[class disk] (g\k) circle ({.81*sqrt(\w)});
    \node[inner sep=0pt,font=\scriptsize,text=ink] at (g\k) {$\lab$};}
  }
  {Blowup of $K_5$ and $K_4$ joined by a matching}{
  \begin{scope}[graph matrix]
    \foreach \u [count=\i from 0] in {0,.188876622,.269721653,.350566684,.431411715,
      .512256746,.634192560,.756128373,.878064187,1}
      \coordinate (d\i) at (\u,\u);
    \foreach \i/\j in \gridpairs{
      \edef\p{\the\numexpr\i-1\relax}\edef\q{\the\numexpr\j-1\relax}
      \fill[ink] (d\p |- d\q) rectangle (d\i |- d\j) (d\q |- d\p) rectangle (d\j |- d\i);}
    \draw[ink] (0,0) rectangle (1,1);
  \end{scope}}
  {$\displaystyle\max_{a,b,c} p(F_{63},U_{a,b,c})$\\[5pt]$\approx 0.089911$}
}
\comparison{7}{\hyperref[thm:isolates]{$F_{66}$}}{$\displaystyle \frac{116(5\sqrt{10}-14)}{1875}$\\[4pt]$\approx 0.112065$}
  {0/-2.65/.41,1/1.35/.41,2/-.65/2.70,3/3.22/0,4/1.35/-2.04,5/-2.65/-2.04}{0/1,0/2,0/4,0/5,1/2,1/4,1/5,4/5}
  {\disjoint{-.48}{.842}{
       \classgraph{.341}{0/.6/.1/C,0/-.6/.1/C,.5196/.3/.2/C,
                   -.5196/-.3/.2/C,-.5196/.3/.2/C,.5196/-.3/.2/C}
       {\classedges[base edge]{1/3,1/4,1/5,1/6,2/3,2/4,2/5,2/6,3/5,3/6,4/5,4/6}}}}
  {Two components of six cliques each}
  {\twocopies{.832234}{\cuts{0,.1,.2,.4,.6,.8,1}
       \pairs{1/1,2/2,3/3,4/4,5/5,6/6,1/3,1/4,1/5,1/6,2/3,2/4,2/5,2/6,3/5,3/6,4/5,4/6}}}
\comparison{8}{\hyperref[thm:random]{$F_{67}$}}{$\displaystyle\max_{b,q} p(F_{67},W_{b,q})$\\[5pt]$\approx 0.039089$}
  {0/-0.275/2.35,1/2.425/-0.35,2/2.425/2.35,3/-2.425/2.35,4/1.075/-2.35,5/-0.275/-0.35}{0/2,0/3,0/5,1/2,1/4,1/5,4/5}
  {\classgraph{.475}{-.445/.445/.237293/C,.445/.445/.237293/C,
       .445/-.445/.262707/I,-.445/-.445/.262707/I}
       {\classedges{1/2,3/4}\classedges[quasi]{1/4,2/3}}}
  {Clique of weight $2b$ and a balanced biclique}
  {\cuts{0,.237293,.474586,.737293,1}\pairs{1/1,1/2,2/2,3/4}\pairs[partial]{1/4,2/3}}
\comparison{9}{\hyperref[thm:recursive]{$F_{74}$}}{$\displaystyle \frac{360}{7381}$\\[4pt]$\approx 0.048774$}
  {0/-1.25/-.15,1/0/.90,2/0/2.65,3/1.25/-.15,4/-1.25/-2.65,5/1.25/-2.65}{0/1,0/3,0/4,1/2,1/3,3/5,4/5}
  {\rookpattern}
  {Iterated $3\times3$ rook graph}
  {\equalcuts{9}\pairs{1/2,1/3,2/3,4/5,4/6,5/6,7/8,7/9,8/9,
                      1/4,1/7,4/7,2/5,2/8,5/8,3/6,3/9,6/9}\recur{1,...,9}}
\comparison{10}{\hyperref[thm:components]{$F_{76}$}}{$\displaystyle \frac{100\sqrt{10}-280}{243}$\\[4pt]$\approx 0.149085$}
  {0/-1.075/0,1/-3.075/2,2/3.075/0,3/0.925/2,4/-3.075/-2,5/0.925/-2}{0/1,0/3,0/4,0/5,1/3,1/4,3/5,4/5}
  {\disjoint{-.476}{.838}{\classgraph{.447}{0/.425/.333333/I,
       -.49075/-.425/.333333/I,.49075/-.425/.333333/I}{\classedges{1/2,2/3,3/1}}}}
  {Two complete tripartite graphs}
  {\twocopies{.832234}{\multipartite{3}}}
\plateend{10}
\graphkey{10}
\end{tikzpicture}
\guidenote{For $F_{22},F_{34},F_{62}$ take $r=2,3,3$, respectively (\cref{thm:recursive}). Recursive classes have weight $a$ and the others $b=1/r-a$, where $2ra^6-3ra+1=0$ and $0<a<1/r$. For $F_{63}$ green edges join matched parts and $4a+4b+c=1$ (\cref{thm:f63}). Dashed pairs have density $q$.}
\end{figure}
\clearpage

\pdfbookmark[2]{Five-vertex graphs and paths}{guide.paths}
\begin{figure}[H]
\capstart
\def\guidewhere{\hyperref[sec:graphs]{Section~\ref*{sec:graphs}}}
\caption{Five-vertex graphs and induced paths}\label{fig:moregraphs}
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
\guiderows{2.64}{1.12}
% One-based labels. The Johnson triples are in lexicographic order.
\platebase{5}{20}{%
  1/2,1/3,1/4,1/5,1/6,1/7,1/11,1/12,1/13,2/3,2/4,2/5,2/8,2/9,2/11,%
  2/14,2/15,3/4,3/6,3/8,3/10,3/12,3/14,3/16,4/7,4/9,4/10,4/13,4/15,4/16,%
  5/6,5/7,5/8,5/9,5/11,5/17,5/18,6/7,6/8,6/10,6/12,6/17,6/19,7/9,7/10,%
  7/13,7/18,7/19,8/9,8/10,8/14,8/17,8/20,9/10,9/15,9/18,9/20,10/16,10/19,10/20,%
  11/12,11/13,11/14,11/15,11/17,11/18,12/13,12/14,12/16,12/17,12/19,13/15,13/16,13/18,13/19,%
  14/15,14/16,14/17,14/20,15/16,15/18,15/20,16/19,16/20,17/18,17/19,17/20,18/19,18/20,19/20}{1/3,3/8,8/17,17/19}
\platebase{6}{10}{%
  1/2,1/5,1/6,2/3,2/7,3/4,3/8,4/5,4/9,5/10,6/7,6/10,7/8,8/9,9/10}{6/1,1/2,2/3,3/4,4/9}
\platebase{7}{8}{%
  1/2,1/8,2/3,3/4,4/5,5/6,6/7,7/8}{1/2,2/3,3/4,4/5,5/6,6/7}
\platebase{8}{9}{%
  1/2,1/9,2/3,3/4,4/5,5/6,6/7,7/8,8/9}{1/2,2/3,3/4,4/5,5/6,6/7,7/8}
\platebase{4}{32}{%
  1/2,1/3,1/4,1/5,1/6,1/7,1/9,1/10,1/11,1/13,1/17,1/18,1/22,1/24,1/25,%
  1/28,2/3,2/4,2/5,2/6,2/8,2/9,2/10,2/12,2/14,2/17,2/18,2/21,2/23,2/26,%
  2/27,3/4,3/5,3/7,3/8,3/9,3/11,3/12,3/15,3/18,3/19,3/27,3/28,3/30,3/32,%
  4/6,4/7,4/8,4/10,4/11,4/12,4/16,4/17,4/20,4/27,4/28,4/29,4/31,5/6,5/7,%
  5/8,5/9,5/13,5/14,5/15,5/17,5/19,5/23,5/24,5/29,5/32,6/7,6/8,6/10,6/13,%
  6/14,6/16,6/18,6/20,6/23,6/24,6/30,6/31,7/8,7/11,7/13,7/15,7/16,7/22,7/23,%
  7/25,7/27,7/29,7/30,8/12,8/14,8/15,8/16,8/21,8/24,8/26,8/28,8/29,8/30,9/10,%
  9/11,9/12,9/13,9/14,9/15,9/22,9/23,9/26,9/28,9/31,9/32,10/11,10/12,10/13,10/14,%
  10/16,10/21,10/24,10/25,10/27,10/31,10/32,11/12,11/13,11/15,11/16,11/18,11/20,11/21,11/22,%
  11/29,11/32,12/14,12/15,12/16,12/17,12/19,12/21,12/22,12/30,12/31,13/14,13/15,13/16,13/18,%
  13/19,13/25,13/26,13/29,13/31,14/15,14/16,14/17,14/20,14/25,14/26,14/30,14/32,15/16,15/19,%
  15/20,15/21,15/23,15/25,15/28,16/19,16/20,16/22,16/24,16/26,16/27,17/18,17/19,17/20,17/21,%
  17/22,17/23,17/25,17/26,17/27,17/29,18/19,18/20,18/21,18/22,18/24,18/25,18/26,18/28,18/30,%
  19/20,19/21,19/23,19/24,19/25,19/27,19/28,19/31,20/22,20/23,20/24,20/26,20/27,20/28,20/32,%
  21/22,21/23,21/24,21/25,21/29,21/30,21/31,22/23,22/24,22/26,22/29,22/30,22/32,23/24,23/27,%
  23/29,23/31,23/32,24/28,24/30,24/31,24/32,25/26,25/27,25/28,25/29,25/30,25/31,26/27,26/28,%
  26/29,26/30,26/32,27/28,27/29,27/31,27/32,28/30,28/31,28/32,29/30,29/31,29/32,30/31,30/32,%
  31/32}{11/7,7/27,27/31}
\platehead{Target $F$}{Construction}{Matrix $W$}{$I(F)$ or bounds}
\comparison{1}{\hyperref[thm:components]{$P_3\sqcup 2K_1$}}{$\displaystyle \frac{174}{625}$\\[4pt]$=0.278400$}
  {0/-2/1.5,1/0/-0.5,2/2/1.5,3/-3/-1.5,4/3/-1.5}{0/1,1/2}
  {\classgraph{.521}{-.81/.423/.1/I,-.81/-.423/.1/I,
       0/.423/.2/I,0/-.423/.2/I,.81/.423/.2/I,.81/-.423/.2/I}
       {\classedges{1/2,3/4,5/6}}}
  {Three complete bipartite graphs}
  {\cuts{0,.1,.2,.4,.6,.8,1}\pairs{1/2,3/4,5/6}}
\comparison{2}{\hyperref[thm:isolates]{$H$}}{$\displaystyle \frac{6}{25}$\\[4pt]$=0.240000$}
  {0/0/0,1/-2.65/1.9,2/-2.65/-1.9,3/2.65/1.9,4/2.65/-1.9}{0/1,0/2,0/3,0/4,1/2}
  {\begin{scope}[scale=1.20]\fivecliques\end{scope}}
  {Complete join of two sets of five cliques}
  {\joinsides{5}}
\comparison{3}{\hyperref[thm:paw-diamond]{$J$}}{$\displaystyle \frac5{32}$\\[4pt]$=0.156250$}
  {0/-.86/0,1/1.12/1.9,2/1.12/-1.9,3/-3.25/0,4/3.21/0}{0/1,0/2,1/2,0/3}
  {\foreach \shift/\ratio in {-.466/1,.806/.517638}{
       \begin{scope}[xshift=\shift cm,scale=\ratio]
         \classgraph{.372}{-.52/0/.25/C,.52/0/.25/C,0/.52/.25/C,0/-.52/.25/C}
           {\classedges{1/3,1/4,2/3,2/4}}
       \end{scope}}}
  {Two balanced clique blowups of $C_4$}
  {\twocopies{.788675}{\equalcuts{4}\pairs{1/1,2/2,3/3,4/4,1/3,1/4,2/3,2/4}}}
{\def\sketchscale{.835}
\platerow{4}{\platepath{4}}{\hyperref[prop:path-four]{$P_4$}}{
    \foreach \i in {1,...,32}
      \coordinate (b\i) at ({1.38*(2*int((\i-1)/16)-1)+.955*cos(90-22.5*(\i-1))},
        {.955*sin(90-22.5*(\i-1))});
    \platecopy{4}{20}{2.4pt}}
    {Lower bound from a $32$-vertex graph}{\platematrix{4}}
    {$\displaystyle\ge\frac{6600}{32\,767}$\\[5pt]$<0.203323591543$\\[4pt]
     \hyperref[prop:path-four]{\footnotesize Averaging on $12$ vertices}}
}
{\def\sketchscale{.835}
\platerow{5}{\platepath{5}}{\hyperref[thm:johnson]{$P_5$}}{
  % Keep the matrix order. The five marked triples occupy every fourth position.
  \foreach \i [count=\k from 0] in {1,7,18,20,3,4,11,5,8,10,16,12,17,9,15,13,19,6,14,2}
    \coordinate (b\i) at ({126-18*\k}:.952);
  \guidearc{1/6}{(-.653,.4944)}{(-.7838,.2377)}
  \platecopy{5}{39}{2.58pt}}
  {Johnson graph $J(6,3)$}{\platematrix{5}}{$\displaystyle\frac{720}{7619}$}
}
{\def\sketchscale{.835}
\platerow{6}{\platepath{6}}{\hyperref[thm:prism]{$P_6=F_{30}$}}{
  \begin{scope}[yshift=-.094cm]
    \foreach \i in {1,...,5}{
      \pgfmathtruncatemacro{\j}{\i+5}
      \coordinate (b\i) at ({90-72*\i}:1.02);
      \coordinate (b\j) at ({90-72*\i}:.49);}
  \end{scope}
  \platecopy{6}{100}{3.65pt}}
  {Pentagonal prism}{\platematrix{6}}{$\displaystyle\frac{480}{11\,111}$}
}
{\def\sketchscale{.835}
\platerow{7}{\platepath{7}}{\hyperref[thm:paths]{$P_7$}}{
  \foreach \i in {1,...,8} \coordinate (b\i) at ({90-45*\i}:.954);
  \platecopy{7}{100}{4.1pt}}
  {Eight-cycle $C_8$}{\platematrix{7}}{$\displaystyle\frac{80}{4161}$}
}
{\def\sketchscale{.835}
\platerow{8}{\platepath{8}}{\hyperref[thm:paths]{$P_8$}}{
  \foreach \i in {1,...,9} \coordinate (b\i) at ({90-40*\i}:.954);
  \platecopy{8}{100}{4.1pt}}
  {Nine-cycle $C_9$}{\platematrix{8}}{$\displaystyle\frac{5040}{597\,871}$}
}
\plateend{8}
\graphkey{8}
\end{tikzpicture}
\guidenote{For $P_4,\ldots,P_8$ iterate the balanced blowup of the graph shown.}
\end{figure}
\clearpage
\endgroup

\pdfbookmark[2]{Permutation packing}{guide.permutations}
\begin{figure}[H]
\capstart
\def\guidewhere{\hyperref[sec:permutations]{Section~\ref*{sec:permutations}}}
\caption{Packing densities of permutations}\label{fig:perms}
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round,
  support/.style={draw=ink,line width=1.25pt},
  repeat box/.style={draw=ochre!83!black,fill=ochre!18,densely dashed,line width=.66pt}]
\guiderows{2.37}{.705}\def\targetshift{.22}
\tikzset{permutation plot/.style={shift={(-1.02,-1.02)},x=2.04cm,y=2.04cm}}
\newcommand{\rankdots}[2]{%
  \begin{scope}[shift={(-.757,-.757)},x=1.514cm,y=1.514cm,scale=1/#1]
    \foreach \i in {1,...,#1}
      \draw[ink!19] (\i-.5,0)--(\i-.5,#1) (0,\i-.5)--(#1,\i-.5);
    \foreach \v [count=\i] in {#2}
      \node[fill=ink,draw=white,line width=.45pt,circle,minimum size=4.9pt,inner sep=0pt] at (\i-.5,\v-.5) {};
  \end{scope}}
\newcommand{\unitplot}[2]{%
  \begin{scope}[permutation plot]
    \draw[ink!62] (0,0) rectangle (1,1);
    #1
    \foreach \x/\y in {#2}\filldraw[chosen vertex] (\x,\y) circle (1.86pt);
  \end{scope}}
\newcommand{\risingtail}{%
  \foreach \i in {0,...,5}{
    \pgfmathsetmacro{\u}{.3660254^\i}
    \pgfmathsetmacro{\v}{.3660254*\u}
    \fill[sea!10] (1-\u,\v) rectangle (1-\v,\u);
    \draw[sea,line width=.92pt] (1-\u,\v)--(1-\v,\u);}}
\newcommand{\stepblock}[4]{%
  \draw[ink!46,fill=ink!5] (#1,#2) rectangle ++(#3,#3);
  \ifnum#4=1 \draw[support] (#1,#2)--++(#3,#3);
  \else \draw[support] (#1,#2+#3)--++(#3,-#3);\fi}
\platehead{Target $\tau$}{Construction}{Permuton}{$p(\tau)$}
\platerow{1}{\rankdots{4}{1,3,2,4}}{\hyperref[sec:1324]{$1324$}}{
  \begin{scope}[shift={(-1.09,-1.09)},x=2.18cm,y=2.18cm]
    \foreach \a/\b in {0/.042375,.042375/.114844,.114844/.305095,.305095/.694905,
                       .694905/.885156,.885156/.957625,.957625/1}{
      \draw[ink!50,fill=ink!5] (\a,\a) rectangle (\b,\b);
      \draw[support] (\a,\b)--(\b,\a);}
    \node[left] at (0,0) {$\cdots$};\node[right] at (1,1) {$\cdots$};
  \end{scope}}
  {Decreasing layers in increasing order}{
  \unitplot{
    \foreach \a/\b in {0/.015,.015/.042375,.042375/.114844,.114844/.305095,
          .305095/.694905,.694905/.885156,.885156/.957625,.957625/.985,.985/1}
      \draw[support] (\a,\b)--(\b,\a);}
    {.21/.209939,.41/.59,.59/.41,.79/.790061}}
  {\hyperref[thm:layers]{$I(H)$ from Figure~\ref*{fig:oriented}}\\[4pt]$\approx 0.244055$}
\platerow{2}{\rankdots{4}{1,3,4,2}}{\hyperref[thm:packing]{$1342$}}{
  \begin{scope}[shift={(-2.43,-1.05)},scale=.30]
    \draw[repeat box] (0,0) rectangle (1,1);
    \foreach \i/\j in {1/2,2/4,3/6,4/5,5/3}{\stepblock{\i}{\j}{1}{1}}
    \draw[sea,fill=sea!10] (6,1) rectangle (7,2);
    \draw[sea!65,densely dotted] (7,2)--(10,6.5) (7,1)--(10,.5);
  \end{scope}
  \begin{scope}[shift={(.57,-.90)},scale=1.8]
    \draw[sea!60] (0,0) rectangle (1,1);
    \risingtail
  \end{scope}}
  {Seven blocks in the order $1357642$}{
  \unitplot{
    \draw[repeat box] (0,0) rectangle (.217413,.217413);
    \foreach \s in {1,.217413,.047268}{
      \begin{scope}[scale=\s]
        \foreach \x/\y/\w in {.217413/.272822/.017060,.234473/.366328/.051610,
            .286083/.565928/.434072,.720155/.417938/.147990,.868145/.289882/.076446}
          \draw[ink,line width=.98pt] (\x,\y)--++(\w,\w);
        \begin{scope}[shift={(.944590,.217413)},scale=.05541]\risingtail\end{scope}
      \end{scope}}}
    {.10133/.16217,.4/.679845,.62/.899845,.91/.331737}}
  {$\displaystyle\max_{\mathbf w}\frac{v(\mathbf w)}{1-w_0^4}$\\[6pt]$\approx 0.198837$\\[5pt]Degree $144$ over $\mathbb Q$}
\platerow{3}{\rankdots{4}{2,4,1,3}}{\hyperref[thm:2413]{$2413$}}{
  \begin{scope}[shift={(-1.14,-1.14)},scale=2.28]
    \draw[ink!50] (0,0) rectangle (1,1);
    \draw[ink!36,dashed] (0,1)--(1,0);
    \draw[sea,line width=1.3pt] plot[domain=.32955:.98048,samples=28]
      (\x,{1.703094/(2-\x)-1});
    \draw[ochre!85!black,line width=1.3pt] (0,0)--(.32916,0)--(.32916,.01954)--(.32955,.01954)
      (.98046,.67045)--(.98046,.67084)--(1,.67084)--(1,1);
  \end{scope}}
  {One path determines four strips}{
  \unitplot{
    \begin{scope}[scale=.25]
      \foreach \i in {1,3}\draw[ink!22,dashed] (\i,0)--(\i,4) (0,\i)--(4,\i);
      \foreach \a in {0,90,180,270}{
        \begin{scope}[rotate around={\a:(2,2)}]
          \draw[sea,line width=1pt] plot[domain=.32955:.98048,samples=28]
             (\x,{\x+1.703094/(2-\x)});
          \draw[repeat box] (0,1) rectangle (.32916,1.32916);
          \begin{scope}[shift={(0,1)},scale=.08229]
            \foreach \b in {0,90,180,270}
              \draw[ink,rotate around={\b:(2,2)},line width=.36pt]
                plot[domain=.32955:.98048,samples=12] (\x,{\x+1.703094/(2-\x)});
          \end{scope}
        \end{scope}}
    \end{scope}}
    {.15/.454124,.454124/.85,.545876/.15,.85/.545876}}
  {$\displaystyle\max_P\frac{v(P)}{1-\sum_i s_i^4}$\\[6pt]$\approx 0.104740$}
\platerow{4}{\rankdots{5}{1,4,5,2,3}}{\hyperref[thm:14523]{$14523$}}{
  \begin{scope}[shift={(-1.14,-1.14)},scale=.76]
    \draw[repeat box] (0,0) rectangle (1,1);
    \node at (.5,.5) {$R$};
    \stepblock{1}{2}{1}{1}\stepblock{2}{1}{1}{1}
  \end{scope}}
  {Recurse in the first block}{
  \unitplot{
    \draw[repeat box] (0,0) rectangle (.200258,.200258);
    \foreach \s in {1,.200258,.040103,.008031}{
      \begin{scope}[scale=\s]
        \draw[support] (.200258,.600129)--(.600129,1) (.600129,.200258)--(1,.600129);
      \end{scope}}}
    {.08/.160077,.30/.699871,.50/.899871,.70/.300129,.90/.500129}}
  {$\displaystyle\frac32 a(1-a)^3$\\[5pt]$\approx 0.153649$}
\platerow{5}{\rankdots{5}{2,3,1,5,4}}{\hyperref[thm:direct-sums]{$23154$}}{
  \begin{scope}[shift={(-1.14,-1.14)},scale=2.28]
    \draw[sea!60] (0,0) rectangle (.6,.6);
    \begin{scope}[scale=.6]\risingtail\end{scope}
    \stepblock{.6}{.6}{.4}{0}
    \node[left] at (0,.30) {$3/5$};
    \node[right] at (1,.80) {$2/5$};
  \end{scope}}
  {$U$ and a decreasing block}{
  \unitplot{
    \begin{scope}[scale=.6]\risingtail\end{scope}
    \draw[support] (.6,1)--(1,.6);}
    {.09/.309615,.29/.509615,.45/.15,.7/.9,.9/.7}}
  {$\displaystyle\frac{216}{625}(2\sqrt3-3)$\\[5pt]$\approx 0.160394$}
\platerow{6}{\rankdots{6}{2,3,1,6,5,4}}{\hyperref[thm:direct-sums]{$231654$}}{
  \begin{scope}[shift={(-1.14,-1.14)},scale=2.28]
    \draw[sea!60] (0,0) rectangle (.5,.5);
    \begin{scope}[scale=.5]\risingtail\end{scope}
    \stepblock{.5}{.5}{.5}{0}
    \node[left] at (0,.25) {$1/2$};
    \node[right] at (1,.75) {$1/2$};
  \end{scope}}
  {$U$ and a decreasing block}{
  \unitplot{
    \begin{scope}[scale=.5]\risingtail\end{scope}
    \draw[support] (.5,1)--(1,.5);}
    {.055/.238013,.248/.431013,.373/.123,.57/.93,.75/.75,.93/.57}}
  {$\displaystyle\frac{5}{16}(2\sqrt3-3)$}
\platerow{7}{\rankdots{6}{2,3,1,5,6,4}}{\hyperref[thm:direct-sums]{$231564$}}{
  \begin{scope}[shift={(-1.14,-1.14)},scale=2.28]
    \draw[sea!60] (0,0) rectangle (.5,.5) (.5,.5) rectangle (1,1);
    \begin{scope}[scale=.5]\risingtail\end{scope}
    \begin{scope}[shift={(.5,.5)},scale=.5]\risingtail\end{scope}
    \node[left] at (0,.25) {$1/2$};
    \node[right] at (1,.75) {$1/2$};
  \end{scope}}
  {Two copies of $U$}{
  \unitplot{
    \begin{scope}[scale=.5]\risingtail\end{scope}
    \begin{scope}[shift={(.5,.5)},scale=.5]\risingtail\end{scope}}
    {.055/.238013,.248/.431013,.373/.123,.555/.738013,.748/.931013,.873/.623}}
  {$\displaystyle\frac{5}{16}(2\sqrt3-3)^2$}
\platerow{8}{\rankdots{6}{2,3,1,6,4,5}}{\hyperref[thm:direct-sums]{$231645$}}{
  \begin{scope}[shift={(-1.14,-1.14)},scale=2.28]
    \draw[sea!60] (0,0) rectangle (.5,.5) (.5,.5) rectangle (1,1);
    \begin{scope}[scale=.5]\risingtail\end{scope}
    \begin{scope}[shift={(.5,.5)},scale=.5,cm={0,1,1,0,(0,0)}]\risingtail\end{scope}
    \node[left] at (0,.25) {$1/2$};
    \node[right] at (1,.75) {$1/2$};
  \end{scope}}
  {$U$ and its reflection $U^{-1}$}{
  \unitplot{
    \begin{scope}[scale=.5]\risingtail\end{scope}
    \begin{scope}[shift={(.5,.5)},scale=.5,cm={0,1,1,0,(0,0)}]\risingtail\end{scope}}
    {.055/.238013,.248/.431013,.373/.123,.623/.873,.738013/.555,.931013/.748}}
  {$\displaystyle\frac{5}{16}(2\sqrt3-3)^2$}
\platerow{9}{\rankdots{6}{2,1,5,6,3,4}}{\hyperref[cor:inversion]{$215634$}}{
  \plategraph{1/-2/0,2/-.96/0,3/.37/.72,4/1.81/.72,5/1.81/-.72,6/.37/-.72}
    {1/2,3/4,4/5,5/6,6/3}}
  {\hyperref[sec:inversion]{Inversion graph $F_{31}=K_2\sqcup C_4$}}{
  \unitplot{
    \begin{scope}[scale=1/3]
      \stepblock{0}{0}{1}{0}\stepblock{1}{2}{1}{1}\stepblock{2}{1}{1}{1}
    \end{scope}}
    {.08/.25333,.25/.08333,.42/.75333,.58/.91333,.75/.41667,.92/.58667}}
  {$\displaystyle\frac{10}{81}$}
\plateend{9}
\end{tikzpicture}
\guidenote{Read the red points from left to right. For $1342$ and $2413$ the denominator is the probability that the four points do not all lie in one recursive square (orange). The numerator $v$ also requires the target pattern (\cref{thm:packing,thm:2413}). For $14523$ the first width $a\approx0.200258$ solves $4(a+a^2+a^3+a^4)=1$. In \hyperref[sec:direct-sums]{$U$} the successive widths are $(1-\rho)\rho^j$ for $j\ge0$, where $\rho=(\sqrt3-1)/2$.}
\end{figure}
\clearpage

% The two joins are drawn with a bipartite graph inside each part.
\newcommand{\platejoin}[4]{%
  \coordinate (A) at (0,.67);
  \coordinate (B) at (-.745,-.62);
  \coordinate (C) at (.745,-.62);
  \draw[complete pair] (A)--(B)--(C)--cycle;
  \foreach \v/\r/\w in {A/#1/#3,B/#2/#4,C/#2/#4}{
    \draw[class disk,fill=sea!7] (\v) circle (\r);
    \begin{scope}[shift={(\v)},scale=\r]
      \foreach \x/\y in {-.54/0,0/-.54,0/.54,.54/.54}
          \draw[sea,line width=.85pt] (\x,.40)--(\y,-.40);
      \foreach \x in {-.54,0,.54}
         \foreach \y in {-.40,.40}\fill[sea] (\x,\y) circle (3.1pt);
    \end{scope}}
  \node[right=17pt] at (A) {$#3$};
  \node[left=15pt] at (B) {$#4$};
  \node[right=15pt] at (C) {$#4$};}
\newcommand{\joinmatrix}[1]{%
  \begin{scope}[link matrix]
    \fill[ink] (0,0) rectangle (1,1);
    \foreach \a/\b/\shade in {#1}{
      \pgfmathsetmacro{\m}{(\a+\b)/2}
      \fill[white] (\a,\a) rectangle (\b,\b);
      \fill[sea!\shade,postaction={pattern=dots,pattern color=sea!75!black}]
        (\a,\m) rectangle (\m,\b) (\m,\a) rectangle (\b,\m);}
    \draw[ink] (0,0) rectangle (1,1);
  \end{scope}}
\newcommand{\equaljoin}{\joinmatrix{0/.333333/23,.333333/.666667/23,.666667/1/23}}
\newcommand{\trianglecount}{%
  \foreach \a/\b in {145/50,15/-57,-87/-164}{
    \filldraw[draw=ink,fill=ink!8,line width=.73pt] (0,0)--(\a:1.03)--(\b:1.03)--cycle;
    \foreach \c in {\a,\b}\fill[ink] (\c:1.03) circle (2.2pt);}
  \filldraw[chosen vertex] (0,0) circle (3.6pt);}
\pdfbookmark[2]{Four-cliques and triangle-degrees}{guide.cliques}
\begin{figure}[H]
\capstart
\def\guidewhere{\hyperref[sec:counts]{Section~\ref*{sec:counts}}}
\caption{Four-cliques and triangle-degrees}\label{fig:counts}
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
\guiderows{2.322}{.706}\def\targetscale{.752}
\def\targetshift{.18}\def\structureshift{.18}
\tikzset{link matrix/.style={shift={(-.90,.90)},x=1.8cm,y=-1.8cm}}
\platehead{Target}{Construction}{Matrix $W$}{Value or bound}
\platerow{1}{
  \plategraph{1/-.77/.77,2/.77/.77,3/.77/-.77,4/-.77/-.77}{1/2,2/3,3/4,4/1,1/3,2/4}}
  {\hyperref[thm:four]{$K_4$ density, $\alpha(G)\le3$}}{
  \foreach \i in {1,...,8}\coordinate (v\i) at ({112.5-45*\i}:1.08);
  \draw[complete pair] (v1)--(v2)--(v3)--(v4)--(v5)--(v6)--(v7)--(v8)--cycle
     (v1)--(v5) (v2)--(v6);
  \foreach \i in {1,2,5,6}\fill[ink] (v\i) circle (5.5pt) node[white,font=\scriptsize] {$\i$};
  \foreach \i in {3,4,7,8}\fill[sea] (v\i) circle (6.17pt) node[white,font=\scriptsize] {$\i$};}
  {Eight cliques of two sizes}{
  \begin{scope}[link matrix]
    \foreach \u [count=\i from 0] in {0,.110623,.221247,.360623,.5,.610623,.721247,.860623,1}
      \coordinate (d\i) at (\u,\u);
    \foreach \i/\j in {1/2,2/3,3/4,4/5,5/6,6/7,7/8,8/1,1/5,2/6}{
      \edef\p{\the\numexpr\i-1\relax}\edef\q{\the\numexpr\j-1\relax}
      \fill[ink] (d\p |- d\q) rectangle (d\i |- d\j) (d\q |- d\p) rectangle (d\j |- d\i);}
    \foreach \i/\colorname [count=\j from 0] in {1/ink,2/ink,3/sea,4/sea,5/ink,6/ink,7/sea,8/sea}
      \fill[\colorname] (d\i) rectangle (d\j);
    \draw[ink] (0,0) rectangle (1,1);
  \end{scope}}
  {$\displaystyle\frac{14\sqrt[3]{2}-11}{192}$\\[5pt]Stability exponent $1/3$}
\platerow{2}{\trianglecount}
  {\hyperref[thm:tau]{$\tau(19/27)$}}
  {\platejoin{.46}{.46}{\frac{1}{3}}{\frac{1}{3}}}
  {\hyperref[thm:join]{Balanced join, internal degree $n/27$}}
  {\equaljoin}
  {$\displaystyle\frac{8}{27}$\\[5pt]\hyperref[thm:join]{Equality iff $54\mid n$}}
\platerow{3}{\trianglecount}
  {\hyperref[thm:interval]{$\tau(13/18)$}}
  {\platejoin{.53}{.419}{\frac{4}{9}}{\frac{5}{18}}}
  {Internal degrees $(67,4,4)n/432$}
  {\joinmatrix{0/.444444/68,.444444/.722222/9,.722222/1/9}}
  {$\displaystyle\le\frac{215}{648}<\frac13$\\[5pt]Counterexample}
\plateend{3}
\end{tikzpicture}
\guidenote{Green cliques have $\sqrt[3]2$ times the size of blue ones. For $\tau(\rho)$ we minimize the maximum normalized triangle-degree at edge density at least $\rho$. Dotted blocks represent triangle-free graphs. The equality criterion uses the normalization of \cref{thm:join}.}
\end{figure}

% Hypergraph constructions and the associated density or bound.
\begingroup
\def\targetcol{1.98}\def\structurecol{7.88}\def\valuecol{13.82}
\newcommand{\hghead}[2]{%
  \platebanner
  \node[text=ink] at (\targetcol,.36) {\strut #1};
  \node[text=ink] at (\structurecol,.36) {\strut Construction};
  \node[text=ink] at (\valuecol,.36) {\strut #2};}
\newcommand{\hgrow}[5]{%
  \begin{scope}[shift={(0,{-(#1-.5)*\pitch})}]
    \begin{scope}[shift={(\targetcol,\targetshift)},scale=\targetscale] #2 \end{scope}
    \node[inner sep=0pt,align=center] at (\targetcol,-\keydepth) {\strut #3};
    \begin{scope}[shift={(\structurecol,0)}] #4 \end{scope}
    \node[align=center] at (\valuecol,0) {#5};
  \end{scope}}
\newcommand{\hgrule}[1]{%
  \draw[ink!32,line width=.35pt] (0,{-#1*\pitch})--(15.84,{-#1*\pitch});}
\newcommand{\hgsketch}[4]{%
  \begin{scope}[shift={(#1,0)}]
    \begin{scope}[shift={(0,\structureshift)},scale=#2] #3 \end{scope}
    \node[inner sep=0pt,align=center,font=\footnotesize] at (0,-\keydepth) {\strut #4};
  \end{scope}}
\pdfbookmark[2]{Extremal problems for triple systems}{guide.triples}
\begin{figure}[H]
\capstart
\def\guidewhere{\hyperref[sec:triples]{Section~\ref*{sec:triples}}}
\caption{Extremal problems for triple systems}\label{fig:triples}
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
\guidepitch{2.436}\def\targetscale{.752}
\def\targetshift{.18}\def\structureshift{.18}
\tikzset{link matrix/.style={shift={(-.76,.76)},x=1.52cm,y=-1.52cm}}
\hghead{Target}{Density}
\hgrow{1}{
  \coordinate (x) at (0,1.02);
  \coordinate (a) at (-1,-.53);\coordinate (b) at (1,-.53);\coordinate (c) at (0,-1);
  \filldraw[draw=ink,fill=ink!12] (x)--(a)--(b)--cycle;
  \filldraw[draw=ink,fill=ink!6] (x)--(a)--(c)--cycle;
  \filldraw[draw=ink,fill=ink!18] (x)--(b)--(c)--cycle;
  \draw[ink,dashed] (a)--(b);
  \foreach \i in {a,b,c} \fill[ink] (\i) circle (2.55pt);
  \fill[sample] (x) circle (3pt) node[right=3pt] {$x$};}
  {\hyperref[thm:cover]{$K_4^{(3)}$ through $x$}}{
  \hgsketch{-1.98}{1}{
    % A transversal triangle in the join of three equal triangle-free parts.
    \foreach \p/\x/\y in {a/0/.54,b/-1.02/-.43,c/1.02/-.43}
      \coordinate (j\p) at (\x,\y);
    \draw[ink!30,line width=4pt] (ja)--(jb)--(jc)--cycle;
    \foreach \p/\angle in {a/0,b/122,c/-122}{
      \draw[ink,fill=ink!3,line width=.7pt] (j\p) circle (.395);
      \begin{scope}[shift={(j\p)},rotate=\angle]
        \draw[sea,line width=.64pt] (-.22,.12)--(.04,-.02)--(.14,.21)--(.255,.01);
        \foreach \u/\v in {-.22/.12,.04/-.02,.14/.21,.255/.01}
          \fill[sea] (\u,\v) circle (1.45pt);
      \end{scope}}
    \coordinate (a) at (0,.315);\coordinate (b) at (-.811,-.319);\coordinate (c) at (.811,-.319);
    \filldraw[fill=ink!13,draw=ink,line width=.85pt] (a)--(b)--(c)--cycle;
    \foreach \p in {a,b,c}\fill[ink] (\p) circle (2.14pt);
    \node[font=\scriptsize] at (0,.074) {$a$};
    \node[font=\scriptsize] at (-.357,-.190) {$b$};
    \node[font=\scriptsize] at (.357,-.190) {$c$};}
    {A triangle $abc$ in $G$}
  \draw[forward arc] (-.29,.19)--(.52,.19)
    node[midway,above=2pt,font=\footnotesize] {add $x$};
  \hgsketch{2.06}{1}{
    \coordinate (x) at (0,.82);\coordinate (a) at (0,-.04);
    \coordinate (b) at (-1.13,-.63);\coordinate (c) at (1.13,-.63);
    \filldraw[ink,fill=ink!14] (x)--(b)--(c)--cycle;
    \filldraw[ink,fill=sea!17] (x)--(a)--(b)--cycle;
    \filldraw[ink,fill=sea!32] (x)--(a)--(c)--cycle;
    \filldraw[draw=sample,fill=white,densely dashed,line width=.98pt] (a)--(b)--(c)--cycle;
    \foreach \p/\anchor in {a/above right,b/left,c/right}
      \fill[ink] (\p) circle (2.2pt) node[\anchor,inner sep=2.65pt,font=\footnotesize] {$\p$};
    \fill[sample] (x) circle (2.6pt) node[right,inner sep=3.54pt] {$x$};
    \node[sample,inner sep=0pt,font=\scriptsize] at (0,-.414) {$abc\notin H$};}
    {Three faces through $x$}}
  {$\displaystyle c_1(K_4^{(3)})=\frac{19}{27}$}
\hgrule{1}
\hgrow{2}{
  \foreach \h/\i in {-.84/9,.84/10}{
    \begin{scope}[shift={(\h,.08)}]
      \foreach \j/\x/\y in {2/-.52/.52,3/.52/.52,4/.52/-.52,5/-.52/-.52}
        \node[circle,class disk,inner sep=1.55pt,font=\scriptsize] (v\j) at (\x,\y) {$\j$};
      \draw[complete pair] (v2)--(v3)--(v4)--(v5);
      \ifnum\i=9 \draw[sample,line width=1.25pt] (v3)--(v5);
      \else \draw[sample,line width=1.25pt] (v2)--(v4);\fi
      \node[font=\footnotesize] at (0,-1.02) {$L_6(H_{\i})$};
    \end{scope}}}
  {\hyperref[thm:bt]{Forbid $H_9$ or $H_{10}$}}{
  \hgsketch{0}{.57}{\cyclicGT}{Equal parts, with triples $ABC$, $AAB$, $BBC$, $CCA$}}
  {$\displaystyle\pi(H_9)=\pi(H_{10})=\frac59$}
\hgrule{2}
\hgrow{3}{
  % The two forbidden symmetric differences for a cancellative triple system.
  \foreach \x/\c in {-.87/0,.87/1}{
    \begin{scope}[shift={(\x,.05)}]
      \filldraw[fill=ink!9,draw=ink] (0,.91)--(-.62,-.03)--(.62,-.03)--cycle;
      \filldraw[fill=ink!16,draw=ink] (0,-.97)--(-.62,-.03)--(.62,-.03)--cycle;
      \ifnum\c=0 \draw[sample,line width=.95pt] (0,.91)--(0,-.97)--(.62,-.03)--cycle;
      \else \draw[sample,line width=.95pt] (0,.91)--(0,-.97)--(.73,.49)--cycle;
        \fill[sample] (.73,.49) circle (2.4pt);\fi
      \foreach \a/\b in {0/.91,0/-.97,-.62/-.03,.62/-.03}\fill[ink] (\a,\b) circle (2.35pt);
    \end{scope}}}
  {\hyperref[thm:fano]{Cancellative triples}}{
  \hgsketch{-1.53}{.704}{
  \begin{scope}[shift={(0,-.29)}]
    \draw[complete pair] (90:1.29)--(210:1.29)--(330:1.29)--cycle;
    \draw[sample,line width=1.08pt] (0,0) circle (.645);
    \foreach \a in {90,210,330}\draw[complete pair] (\a:1.29)--(\a:-.645);
    \foreach \a in {90,210,330}{
      \draw[class disk] (\a:1.29) circle (4.5pt);
      \draw[sample,fill=sample!10] (\a:-.645) circle (6.364pt);}
    \draw[class disk] (0,0) circle (4.5pt);
  \end{scope}}
    {\hyperref[thm:fano-stability]{$1/5$ on the circle, $1/10$ elsewhere}}
  \hgsketch{2.27}{1}{
  \begin{scope}[link matrix]
    \fill[ink] (0,0) rectangle (1,1);
    \foreach \a/\b in {0/.2,.2/.4,.4/.6,.6/.7,.7/.8,.8/.9,.9/1}
      \fill[white] (\a,\a) rectangle (\b,\b);
    \draw[ink] (0,0) rectangle (1,1);
  \end{scope}}
    {Shadow}}
  {$\displaystyle g\Bigl(\frac{21}{25}\Bigr)=\frac{3}{25}$\\[5pt]Strict local minimum}
\hgrule{3}
\hgrow{4}{
  \begin{scope}[scale=1.12]\independentGT\end{scope}}
  {\hyperref[thm:f32]{$F_{3,2}$}}{
  % Read from left to right. Only A is split again.
  \begin{scope}[yshift=.19cm]
    \foreach \dx/\step in {-1.99/0,2.03/1}{
      \begin{scope}[xshift=\dx cm]
        \draw[sea,fill=sea!4,line width=.74pt] (-.80,0) circle (.812);
        \draw[ink,fill=ink!3,line width=.74pt] (.86,0) circle (.672);
        \ifnum\step=0
          \node[sea,font=\footnotesize] at (-.85,.54) {$B$};
          \node[ink,font=\footnotesize] at (1.13,.04) {$A$};
        \else
          \node[sea,font=\footnotesize] at (-.85,.54) {$B'$};
          \node[ink,font=\footnotesize] at (1.13,.04) {$A'$};
        \fi
        \filldraw[draw=ink,fill=ink!21,line width=.82pt]
          (.69,.41) .. controls (.54,.21) and (.13,.08) .. (-.30,0)
          .. controls (.13,-.08) and (.54,-.21) .. (.69,-.41)
          .. controls (.56,-.18) and (.56,.18) .. cycle;
        \foreach \y in {-.41,.41}\fill[ink] (.69,\y) circle (2.2pt);
        \fill[ink] (-.30,0) circle (2.2pt);
        \filldraw[draw=sea,fill=sea!27,line width=.8pt]
          (-1.23,.285)--(-.62,.20)--(-.96,-.415)--cycle;
        \foreach \p in {(-1.23,.285),(-.62,.20),(-.96,-.415)}
          \fill[sea] \p circle (2.2pt);
      \end{scope}}
    \draw[ink,thin,densely dashed] (-1.13,.672)--(1.23,.812)
                                  (-1.13,-.672)--(1.23,-.812);
    \draw[forward arc] (-.36,0)--(.32,0);
  \end{scope}
  \node[font=\footnotesize,inner sep=0pt] at (-1.99,-\keydepth)
    {All $BBB$ and $AAB$ triples};
  \node[font=\footnotesize,inner sep=0pt] at (2.03,-\keydepth)
    {Repeat inside $A$ only};}
  {$\displaystyle\frac{10\xi^2(1-\xi)^3}{1-\xi^5}$\\[5pt]$\approx 0.349326$}
\hgrule{4}
\hgrow{5}{
  \begin{scope}[shift={(-1.06,0)}]
    \foreach \i in {-1,0,1}{
      \foreach \j in {-1,0,1}\draw[ink,line width=.58pt] (-.48,.57*\i)--(.48,.57*\j);}
    \foreach \i in {-1,0,1}{
      \fill[sea] (-.48,.57*\i) circle (2.3pt);
      \fill[ink] (.48,.57*\i) circle (2.3pt);}
  \end{scope}
  \begin{scope}[shift={(.96,0)},scale=.86]
    \independentGT
    \draw[sample,line width=1.25pt] (-.92,-.95)--(.92,.95);
  \end{scope}}
  {\hyperref[thm:circle]{\footnotesize Bipartite links, no $F_{3,2}$}}{
  % Fix the same chord in all three panels. Moving the third point
  % across the opposite arc changes whether the center is enclosed.
  \foreach \dx/\j in {-2.49/8,0/6,2.49/2}{
    \begin{scope}[shift={(\dx,.18)}]
      \draw[ink!72,line width=.70pt] (0,0) circle (.783);
      \foreach \i in {0,...,10}
        \coordinate (p\i) at ({90-360*(\i-2)/11}:.783);
      \ifnum\j=2
        \filldraw[sample,line width=.88pt,densely dashed,fill=sample!5]
          (p0)--(p\j)--(p4)--cycle;
      \else
        \filldraw[sea,fill=sea!21,line width=.88pt] (p0)--(p\j)--(p4)--cycle;
      \fi
      \draw[ink,line width=1.06pt] (p0)--(p4);
      \foreach \i in {0,...,10}\fill[ink] (p\i) circle (1.47pt);
      \foreach \i in {0,4}\fill[ink] (p\i) circle (2.38pt);
      \ifnum\j=2 \draw[sample,fill=white,line width=.85pt] (p\j) circle (2.38pt);
      \else \fill[sea] (p\j) circle (2.38pt);\fi
      \filldraw[sample,draw=white,line width=.38pt] (0,0) circle (2.51pt);
    \end{scope}}
  \node[font=\footnotesize,inner sep=0pt] at (-1.245,-\keydepth)
    {Edges enclose the center};
  \node[font=\footnotesize,inner sep=0pt] at (2.49,-\keydepth) {Nonedge};}
  {$\displaystyle\frac14$}
\plateend{5}
\end{tikzpicture}
\guidenote{Let $G$ be the balanced join at $\rho=19/27$ in \cref{fig:counts}. Take $xuv$ for $uv\in G$. Away from $x$ omit just the triangles of $G$. The red pair distinguishes $H_9$ and $H_{10}$. The three heavy classes form a line of the Fano plane. For $F_{3,2}$, part $A$ has weight $\xi$ from \cref{thm:f32}.}
\end{figure}
\clearpage

\pdfbookmark[2]{Balanced mixed blowups}{guide.mixed}
\begin{figure}[H]
\capstart
\def\guidewhere{\hyperref[sec:double-fano]{Section~\ref*{sec:double-fano}}}
\caption{Balanced mixed blowups}\label{fig:mixed}
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round,
  first plane/.style={draw=sea,line width=.88pt},
  second plane/.style={draw=sample,line width=.88pt}]
\guidepitch{3.36}\def\targetscale{.86}
\def\targetshift{.18}\def\structureshift{.18}
\hghead{Target}{Result}
\hgrow{1}{
  \begin{scope}[shift={(-.87,0)}]
    \filldraw[draw=ink,fill=ink!9] (0,.95)--(-.63,-.56)--(.63,-.56)--cycle;
    \filldraw[draw=ink,fill=ink!20] (0,.95)--(.63,-.56)--(0,-.98)--cycle;
    \filldraw[draw=ink,fill=ink!13] (0,.95)--(-.63,-.56)--(0,-.98)--cycle;
    \draw[ink,densely dashed] (-.63,-.56)--(.63,-.56);
    \foreach \x/\y in {0/.95,-.63/-.56,.63/-.56,0/-.98}\fill[ink] (\x,\y) circle (2.4pt);
  \end{scope}
  \begin{scope}[shift={(.87,0)}]
    \foreach \a in {0,72,...,288}{
      \draw[ink!66,line width=.54pt] (90+\a:.81)--(234+\a:.81);
      \draw[complete pair] (90+\a:.81)--(162+\a:.81);}
    \filldraw[ink,fill=ink!15] (18:.81)--(90:.81)--(162:.81)--cycle;
    \foreach \a in {0,72,...,288}\fill[ink] (90+\a:.81) circle (2.4pt);
  \end{scope}}
  {\hyperref[thm:double-fano]{Forbid $K_4^-$ and $C_5^{(3)}$}}{
  \begin{scope}[shift={(-2.99,.08)}]
    \filldraw[ink,fill=ink!11,line width=.80pt] (90:.84)--(210:.84)--(330:.84)--cycle;
    \foreach \i/\ang in {0/210,1/330,2/90}
      \node[circle,class disk,inner sep=0pt,minimum size=10.7pt,font=\footnotesize] at (\ang:.84) {$\i$};
  \end{scope}
  \node at (-1.90,.11) {or};
  \foreach \dx/\eps/\col/\pen in {-.48/1/sea/first plane,2.36/-1/sample/second plane}{
    \begin{scope}[shift={(\dx,-.085)}]
      \draw[\pen] (90:1.19)--(210:1.19)--(330:1.19)--cycle (0,0) circle (.595);
      \foreach \ang in {90,210,330}\draw[\pen] (\ang:1.19)--(\ang:-.595);
      \foreach \i/\ang/\rad in {3/90/1.19,6/210/1.19,5/330/1.19,1/270/.595,2/30/.595,4/150/.595,0/0/0}{
        \pgfmathtruncatemacro{\lab}{mod(7+\eps*\i,7)}
        \node[draw=\col,fill=white,circle,inner sep=0pt,line width=.70pt,
          minimum size=10.3pt,font=\footnotesize] at (\ang:\rad) {$\lab$};}
    \end{scope}}
  \node[font=\large] at (.94,.16) {$\cup$};
  \node[font=\footnotesize,inner sep=0pt] at (-2.99,-\keydepth) {$B_3$};
  \node[font=\footnotesize,inner sep=0pt] at (.94,-\keydepth)
    {$B_7$\enspace Identify points with equal labels};}
  {$\displaystyle\pi(K_4^-,C_5^{(3)})=\frac14$\\[7pt]$\displaystyle |G|\le\frac{n^3-n}{24}$\\[7pt]Tight iff $n=3^a7^b$}
\hgrule{1}
\hgrow{2}{
  \filldraw[ink,fill=ink!9] (-1,0)--(0,1)--(1,0)--cycle;
  \filldraw[ink,fill=ink!16] (-1,0)--(0,-1)--(1,0)--cycle;
  \draw[sample,line width=1.65pt] (-1,0)--(1,0);
  \foreach \x in {-1,1}{
    \fill[sample] (\x,0) circle (3pt);
    \fill[ink] (0,\x) circle (2.6pt);}
  \node[above] at (0,0) {$x_1x_2$};}
  {\hyperref[cor:codegree-spectrum]{Mean square $q$}}{
  % In either picture the sampled pair is in classes 0 and 1.
  % Each class carries a fresh independent choice of the two templates.
  \foreach \dx/\r in {-1.93/3,1.93/7}{
    \begin{scope}[shift={(\dx,.20)}]
      \ifnum\r=3
        \coordinate (c0) at (-.94,-.43);\coordinate (c1) at (.94,-.43);
        \coordinate (c2) at (0,.66);
        \def\clist{0/1/3,1/1/7,2/2/3}
        \def\adjlist{2}
        \def\crad{.408}
      \else
        \foreach \v [count=\n from 0] in {5,6,0,2,3,1,4}
          \coordinate (c\v) at ({-90-360*\n/7}:.955);
        \def\clist{0/1/3,1/1/7,2/0/3,3/2/3,4/0/7,5/2/7,6/0/3}
        \def\adjlist{3,5}
        \def\crad{.294}
      \fi
      \foreach \v in \adjlist
        \filldraw[draw=sea,fill=sea!16,line width=.83pt] (c0)--(c1)--(c\v)--cycle;
      \draw[sample,line width=1.35pt] (c0)--(c1);
      \foreach \v/\kind/\suborder in \clist{
        \ifcase\kind \def\clr{ink}\or\def\clr{sample}\or\def\clr{sea}\fi
        \draw[draw=\clr,fill=\clr!6,line width=.86pt] (c\v) circle (\crad);
        \begin{scope}[shift={(c\v)},scale=\crad]
          \ifnum\suborder=3
            \filldraw[draw=ink,fill=ink!16,line width=.41pt]
              (90:.58)--(210:.58)--(330:.58)--cycle;
            \foreach \ang in {90,210,330}\fill[ink] (\ang:.58) circle (2.47pt);
          \else
            \foreach \ang in {0,...,6}
              \fill[ink] ({90-360*\ang/7}:.574) circle (2.05pt);
          \fill[ink] (0,0) circle (2pt);
          \fi
        \end{scope}}
      \node[sample,font=\footnotesize,inner sep=0pt] at ($(c0)+(-\crad-.135,0)$) {$0$};
      \node[sample,font=\footnotesize,inner sep=0pt] at ($(c1)+(\crad+.135,0)$) {$1$};
      \ifnum\r=3
        \node[sea,font=\footnotesize,inner sep=0pt] at ($(c2)+(.59,0)$) {$2$};
      \else
        \node[sea,font=\footnotesize,inner sep=0pt] at ($(c3)+(.44,.088)$) {$3$};
        \node[sea,font=\footnotesize,inner sep=0pt] at ($(c5)+(.433,-.067)$) {$5$};
      \fi
    \end{scope}}
  \node[font=\footnotesize,inner sep=0pt] at (-1.93,-\keydepth)
    {$B_3$\enspace Relative codegree $1/3$};
  \node[font=\footnotesize,inner sep=0pt] at (1.93,-\keydepth)
    {$B_7$\enspace Relative codegree $2/7$};}
  {$B_3$ first\enspace $478$ intervals\\[5pt]$B_7$ first\enspace $236$ intervals\\[7pt]$714$ in total}
\plateend{2}
\end{tikzpicture}
\guidenote{In each part choose $B_3$ or $B_7$ and split equally. Three or seven points indicate the next split. The green parts complete the red pair to an edge. If $q$ is the mean square of the normalized codegree and $\bar q$ its average over the parts, then $q=(2+\bar q)/27$ for $B_3$ and $q=(24+\bar q)/343$ for $B_7$. The intervals are closed and pairwise disjoint.}
\end{figure}

\pdfbookmark[2]{Tight cycles in 4-uniform hypergraphs}{guide.cycles}
\begin{figure}[H]
\capstart
\def\guidewhere{\hyperref[sec:tight-cycles]{Section~\ref*{sec:tight-cycles}}}
\caption{Tight cycles in 4-uniform hypergraphs}\label{fig:cycles}
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
\def\targetshift{.20}\def\structureshift{.19}
% A shaded edge has its four vertices at the tips of its boundary.
\definecolor{cycleblue}{RGB}{78,121,167}
\definecolor{cycleorange}{RGB}{242,142,43}
\tikzset{
  cycle edge/.style={draw=black,draw opacity=.82,line width=.68pt,fill=#1,fill opacity=.36},
  part outline/.style={draw=black,line width=.71pt}}
\newcommand{\cyclewindow}[3]{%
  \begin{scope}[shift={(#2,0)}]
    \draw[ink!54,line width=.75pt] (0,0) circle (#3);
    \foreach \i in {0,...,3}
      \coordinate (w\i) at ({90+(1.5-\i)*360/#1}:#3);
    \ifnum\omitwindow=1
      \tikzset{window/.style={sample,densely dashed,line width=.82pt}}
    \else
      \tikzset{window/.style={cycle edge=cycleblue}}
    \fi
    \path[draw,window] (w0)--(w1)--(w2)--(w3)
      .. controls ($(w3)!.60!(w1)$) and ($(w0)!.60!(w2)$) .. cycle;
    \pgfmathtruncatemacro{\last}{#1-1}
    \foreach \i in {4,...,\last}\fill[ink] ({90+(1.5-\i)*360/#1}:#3) circle (2.45pt);
    \foreach \i in {0,...,3}{
      \ifnum\omitwindow=1 \draw[sample,fill=white,line width=.8pt] (w\i) circle (2.45pt);
      \else \fill[sample] (w\i) circle (2.45pt);\fi}
  \end{scope}}
\newcommand{\cycleparts}{%
  \foreach \x in {-1.52,1.52}\draw[part outline] (\x,0) circle (1.20);}
\newcommand{\oddedge}[1]{%
  \draw[cycle edge=#1] (-1.52,.36)
    .. controls (-.60,.36) and (.44,.60) .. (1.43,.86)
    .. controls (.84,.66) and (.85,.48) .. (1.62,.37)
    .. controls (.90,.42) and (.88,.18) .. (1.47,-.12)
    .. controls (.58,.17) and (-.62,.31) .. cycle;
  \foreach \p in {(-1.52,.36),(1.43,.86),(1.62,.37),(1.47,-.12)}
    \fill \p circle (2.05pt);}
\newcommand{\twoeach}[2]{%
  \draw[cycle edge=#1] (-#2,.31)
    .. controls (-.36*#2,.14) and (.36*#2,.14) .. (#2,.31)
    .. controls (.68*#2,.09) and (.68*#2,-.09) .. (#2,-.31)
    .. controls (.36*#2,-.14) and (-.36*#2,-.14) .. (-#2,-.31)
    .. controls (-.68*#2,-.09) and (-.68*#2,.09) .. cycle;
  \foreach \x in {-#2,#2}\foreach \y in {-.31,.31}\fill (\x,\y) circle (2.06pt);}
\hghead{Target $4$-graph}{Density or bounds}
% The odd bipartition gives both lower bounds.
\guidepitch{2.58}\def\targetscale{.90}
\def\omitwindow{0}
\hgrow{1}{\cyclewindow{6}{-.92}{.79}\cyclewindow{9}{.92}{.79}}
  {\hyperref[thm:tight-full]{$C_6^{(4)}$\hspace{.98cm}$C_9^{(4)}$}}{}
  {$\displaystyle\pi(C_\ell^{(4)})=\frac12$\\[5pt]$\ell=6$ or $\ell\ge9$\\[2pt]with $4\nmid\ell$}
\draw[ink!32,line width=.35pt] (0,-\pitch)--(3.94,-\pitch) (11.82,-\pitch)--(15.84,-\pitch);
\hgrow{2}{\cyclewindow{7}{0}{.91}}
  {\hyperref[thm:tight-full]{$C_7^{(4)}$}}{}
  {$\frac12\le\pi(C_7^{(4)})\le 0.515235$}
\begin{scope}[shift={(\structurecol,-\pitch)}]
  \begin{scope}[yshift=.31cm,scale=1.246]
    \cycleparts
    \oddedge{cycleorange}
    \begin{scope}[rotate=180]\oddedge{cycleblue}\end{scope}
  \end{scope}
  \node[font=\footnotesize,align=center] at (0,-1.84)
    {Take all $1+3$ and $3+1$ edges.\\[2pt]For $C_7^{(4)}$ this gives the lower bound.};
\end{scope}
\hgrule{2}
\begin{scope}[shift={(0,{-2*\pitch})}]
  \guidepitch{3.59}\def\targetscale{1.02}
  \def\omitwindow{1}
  \hgrow{1}{\cyclewindow{7}{0}{1.12}}
    {\hyperref[thm:tight-minus]{$D_\ell=C_\ell^{(4)}-e$}}{
    \hgsketch{0}{1.04}{
      \cycleparts
      \foreach \x in {-1.52,1.52}{
        \draw[black!58,densely dashed,line width=.56pt] (\x,-1.20)--(\x,1.20);
        \begin{scope}[shift={(\x,-.49)},scale=.84]
          \twoeach{cycleorange}{.70}
        \end{scope}}
      \begin{scope}[yshift=.49cm]\twoeach{cycleblue}{1.20}\end{scope}}
      {Take all $2+2$ edges and repeat inside each part.}}
    {$\displaystyle\frac37$\\[6pt]Odd $\ell\ge7$}
  \hgrule{1}
  \hgrow{2}{\cyclewindow{5}{0}{1.12}}
    {\hyperref[thm:five-four]{$D_5$ in $K_5^{(4)}$-free $G$}}{
    \foreach \dx/\neg in {-2.60/0,0/1,2.60/2}{
      \begin{scope}[shift={(\dx,.13)}]
        \foreach \x in {-.665,.665}
          \draw[part outline] (\x,.16) ellipse (.485 and .965);
        \ifnum\neg=0
          \draw[cycle edge=cycleorange]
            (-.665,.12) .. controls (-.17,.18) and (.16,.37) .. (.61,.83)
            .. controls (.36,.45) and (.33,.22) .. (.815,.12)
            .. controls (.33,.02) and (.36,-.21) .. (.61,-.59)
            .. controls (.16,-.13) and (-.17,.06) .. cycle;
          \foreach \p in {(-.665,.12),(.61,.83),(.815,.12),(.61,-.59)}
            \fill \p circle (2.37pt);
        \else
          \coordinate (a) at (-.665,.701);\coordinate (b) at (-.665,-.381);
          \coordinate (c) at (.665,.701);\coordinate (d) at (.665,-.381);
          \ifnum\neg=1 \tikzset{edge status/.style={cycle edge=cycleblue}}
          \else \tikzset{edge status/.style={draw=sample,densely dashed,line width=.82pt}}\fi
          \draw[edge status] (a)
            .. controls (-.24,.48) and (.24,.48) .. (c)
            .. controls (.45,.30) and (.45,-.06) .. (d)
            .. controls (.24,-.16) and (-.24,-.16) .. (b)
            .. controls (-.45,-.06) and (-.45,.30) .. cycle;
          \tikzset{sign/.style={inner sep=0pt,font=\small}}
          \draw[sample,line width=1.08pt] (a)--node[sign,above=2pt] {$-$} (c);
          \ifnum\neg=2 \draw[sample,line width=1.08pt] (b)--node[sign,below=2pt] {$-$} (d);
          \else \draw[ink,line width=.71pt] (b)--node[sign,below=2pt] {$+$} (d);\fi
          \draw[ink,line width=.74pt] (a)--(d) (b)--(c);
          \foreach \p/\q in {a/d,c/b}
            \node[sign,text=ink,fill=white,inner sep=.29pt,font=\footnotesize]
              at ($(\p)!.28!(\q)$) {$+$};
          \foreach \p in {a,b,c,d}\fill[black] (\p) circle (2.29pt);
        \fi
      \end{scope}}
    \foreach \dx/\txt in {-2.60/{$3+1$ or $1+3$},0/{$2+2$, product $-1$},2.60/{$2+2$, product $+1$}}
      \node[font=\footnotesize,inner sep=0pt] at (\dx,-.983) {\txt};
    \foreach \dx/\txt in {-2.60/{Edge},0/{Edge},2.60/{Nonedge}}
      \node[font=\footnotesize,inner sep=0pt] at (\dx,-\keydepth) {\txt};}
    {$\displaystyle\pi_{D_5}(K_5^{(4)})=\frac{25}{32}$}
  \plateend{2}
\end{scope}
\end{tikzpicture}
\guidenote{The bipartitions are balanced. Dashed outlines mark missing edges. In \hyperref[sec:five-four]{Giraud's construction} each cross pair gets an independent fair sign. A five-set split $4+1$ always spans $D_5$. A $3+2$ split does so when two of its three sign products are negative. Averaging over eight vertices gives the upper bound for $C_7^{(4)}$.}
\end{figure}
\endgroup
\clearpage

\begingroup
\def\gtTarget{1.26}\def\gtForbid{4.28}\def\gtModel{9.10}\def\gtValue{14.02}
\tikzset{
  part/.style={draw=ink,fill=ink!3,line width=.68pt},
  triple/.style={draw=ink,line width=.74pt,fill=ink!21},
  added/.style={draw=sea,line width=.8pt,fill=sea!20},
  absent/.style={draw=sample,densely dashed,line width=1.1pt},
  pt/.style={draw=ink,fill=white,line width=.63pt},
  letter/.style={inner sep=1.2pt,font=\footnotesize},
  note/.style={font=\footnotesize,inner sep=0pt,align=center}}
% A target and a forbidden system use the same scale and the same label baseline.
\newcommand{\rowGT}[9]{%
  \pgfmathtruncatemacro{\gtLine}{\gtLine+1}
  \begin{scope}[shift={(0,{-(\gtLine-.5)*\pitch})}]
    \node[anchor=west,inner sep=0pt,font=\footnotesize\bfseries,text=ink] at (.07,{.5*\pitch-.255}) {#1};
    \begin{scope}[shift={(\gtTarget,.20)}] #2 \end{scope}
    \node[inner sep=0pt] at (\gtTarget,-\keydepth) {\strut #3};
    \begin{scope}[shift={(\gtForbid,.20)}] #4 \end{scope}
    \node[inner sep=0pt] at (\gtForbid,-\keydepth) {\strut $#5$};
    \begin{scope}[shift={(\gtModel,.20)}] #6 \end{scope}
    \node[note] at (\gtModel,-\keydepth) {\strut #7};
    \node[inner sep=0pt] at (\gtValue,.17) {$\displaystyle #8$};
    \node[note] at (\gtValue,-.60) {#9};
  \end{scope}
  \draw[ink!30,line width=.36pt] (0,{-\gtLine*\pitch})--(15.84,{-\gtLine*\pitch});}
\newcommand{\beginGTrows}[1]{%
  \begin{tikzpicture}[font=\small,line cap=round,line join=round]
  \def\gtLine{0}\guiderows{#1}{1}
  \let\targetcol\gtTarget\let\structurecol\gtForbid
  \let\matrixcol\gtModel\let\valuecol\gtValue
  \platehead{Target $Q$}{Forbidden family $\mathcal F$}{An extremal construction}{$\pi_Q(\mathcal F)$}}
\newcommand{\finishGTrows}{\plateend{\gtLine}\end{tikzpicture}}
% In the two paired drawings, 0 omits the indicated face and 1 keeps it.
\newcommand{\tetraGT}[1]{%
  \coordinate (u) at (0,.76);\coordinate (v) at (-.81,-.58);
  \coordinate (w) at (.81,-.58);\coordinate (z) at (0,-.12);
  \fill[ink!11] (u)--(v)--(z)--cycle;
  \fill[ink!23] (v)--(w)--(z)--cycle;
  \fill[ink!34] (w)--(u)--(z)--cycle;
  \draw[complete pair] (u)--(z)--(v) (w)--(z);
  \ifnum#1=0 \draw[absent] (u)--(v)--(w)--cycle;
  \else \draw[complete pair] (u)--(v)--(w)--cycle;\fi
  \foreach \p in {u,v,w,z}\fill[ink] (\p) circle (2.45pt);}
\newcommand{\cycleGT}[1]{%
  \foreach \i in {1,...,5}\coordinate (p\i) at ({162-72*\i}:.82);
  \foreach \i/\j/\k in {1/2/3,2/3/4,3/4/5,4/5/1}
    \filldraw[draw=ink,fill=ink!19,fill opacity=.7,line width=.59pt] (p\i)--(p\j)--(p\k)--cycle;
  \ifnum#1=0 \draw[white,line width=1.1pt] (p5)--(p1)--(p2)--cycle;
    \draw[absent] (p5)--(p1)--(p2)--cycle;
  \else \filldraw[draw=ink,fill=ink!19,fill opacity=.7,line width=.59pt] (p5)--(p1)--(p2)--cycle;\fi
  \foreach \i in {1,...,5}\fill[ink] (p\i) circle (2.35pt);}
% Representatives of the two orbits of triples under the cyclic group of order five.
\newcommand{\fiveCliqueGT}{%
  \foreach \offset/\mode in {-.99/0,.99/1}{
    \begin{scope}[shift={(\offset,0)}]
      \foreach \i in {1,...,5}\coordinate (p\i) at ({162-72*\i}:.715);
      \draw[ink!52] (p1)--(p2)--(p3)--(p4)--(p5)--cycle;
      \ifnum\mode=0 \filldraw[triple] (p5)--(p1)--(p2)--cycle;
      \else \filldraw[added] (p1)--(p3)--(p4)--cycle;\fi
      \foreach \i in {1,...,5}\fill[ink] (p\i) circle (2.15pt);
    \end{scope}}
  \node[inner sep=0pt] at (0,0) {$+$};}
% Each pair in the base forms a triple with the apex.
\newcommand{\coneGT}[1]{%
  \coordinate (apex) at (0,.74);
  \ifnum#1=4
    \foreach \i in {1,...,4}\coordinate (q\i) at ({.95*cos(45+90*\i)},{.49*sin(45+90*\i)-.35});
    \fill[sample!16] (apex)--(q4)--(q1)--cycle;
  \else
    \foreach \i in {1,...,5}\coordinate (q\i) at ({.86*cos(162-72*\i)},{.46*sin(162-72*\i)-.29});
    \fill[sample!16] (apex)--(q1)--(q2)--cycle;
  \fi
  \foreach \i in {1,...,#1}{
    \foreach \j in {1,...,#1}{
      \ifnum\j>\i \draw[ink,line width=.67pt] (q\i)--(q\j);\fi}
    \draw[sample,line width=.63pt] (apex)--(q\i);}
  \foreach \i in {1,...,#1}\fill[ink] (q\i) circle (2.2pt);
  \fill[sample] (apex) circle (2.65pt);}
\newcommand{\sixGT}[1]{%
  \foreach \offset/\mode in {-1.35/0,1.35/1}{
    \begin{scope}[shift={(\offset,-.054)}]
      \foreach \i in {1,...,5}\coordinate (p\i) at ({162-72*\i}:.654);
      \coordinate (p6) at (0,0);
      \draw[ink!42] (p1)--(p2)--(p3)--(p4)--(p5)--cycle;
      \ifnum\mode=0 \filldraw[triple] (p5)--(p1)--(p2)--cycle;
      \else \filldraw[added] (p6)--(p5)--(p2)--cycle;\fi
      \foreach \i in {1,...,6}{\seedGT{#1}{p\i}}
      \foreach \i in {1,...,5}\node[font=\scriptsize,inner sep=0pt] at ({162-72*\i}:.94) {$\i$};
      \node[font=\scriptsize,inner sep=0pt] at (0,-.275) {$6$};
    \end{scope}}
  \node at (0,0) {$+$};}
% Circle areas represent the class weights at each level.
% Left, a transversal edge. Right, the same construction in each of the three parts.
\newcommand{\threePartsGT}[2]{%
  \ifdim#1pt>1pt
    \def\sm{.289}\def\topY{.304}\def\baseY{-.59}\def\spread{.656}
  \else
    \def\sm{.397}\def\topY{.51}\def\baseY{-.487}\def\spread{.576}
  \fi
  \pgfmathsetmacro{\bigpart}{\sm*sqrt(#1)}
  \foreach \x/\y/\r in {0/\topY/\bigpart,-\spread/\baseY/\sm,\spread/\baseY/\sm}
    \draw[part] (\x,\y) circle (\r);
  \ifnum#2=0
    \coordinate (up) at (0,{\topY-.35*\bigpart});
    \coordinate (le) at ({-\spread+.31*\sm},{\baseY+.18*\sm});
    \coordinate (ri) at ({\spread-.31*\sm},{\baseY+.18*\sm});
    \filldraw[triple] (up)--(le)--(ri)--cycle;
    \foreach \p in {up,le,ri}\fill[ink] (\p) circle (2.1pt);
  \else
    \foreach \x/\y/\r in {0/\topY/\bigpart,-\spread/\baseY/\sm,\spread/\baseY/\sm}{
      \begin{scope}[shift={(\x,\y)},scale=\r]
        \ifdim#1pt>1pt
          \def\R{.466}\def\rs{.218}\def\ty{.371}\def\bx{.471}\def\by{-.472}
        \else
          \def\R{.313}\def\rs{.313}\def\ty{.541}\def\bx{.469}\def\by{-.27}
        \fi
        \draw[sea,line width=.50pt] (0,\ty) circle (\R)
          (-\bx,\by) circle (\rs) (\bx,\by) circle (\rs);
        \filldraw[draw=sea,fill=sea!26,line width=.52pt] (0,\ty)--(-\bx,\by)--(\bx,\by)--cycle;
        \foreach \p/\q in {0/\ty,-\bx/\by,\bx/\by}\fill[sea] (\p,\q) circle (2.9pt);
      \end{scope}}
  \fi}
\newcommand{\splitGT}[1]{%
  \begin{scope}[xshift=-1.42cm]\threePartsGT{#1}{0}\end{scope}
  \draw[forward arc] (-.32,0)--(.32,0);
  \begin{scope}[xshift=1.42cm]\threePartsGT{#1}{1}\end{scope}}
\newcommand{\bipGT}{%
  \foreach \x in {-1.18,1.18}\draw[part] (\x,0) ellipse (.46 and .85);
  \node[letter,left] at (-1.68,0) {$A$}; \node[letter,right] at (1.68,0) {$B$};
  \foreach \a in {0,180}{
    \begin{scope}[rotate=\a]
      \filldraw[triple] (-1.18,.64) .. controls (-.95,.28) and (.61,.24) .. (1.18,.25)
        .. controls (.35,.16) and (-.78,.25) .. (-1.18,.11)
        .. controls (-1.07,.3) and (-1.07,.44) .. cycle;
      \foreach \x/\y in {-1.18/.64,-1.18/.11,1.18/.25}\fill[ink] (\x,\y) circle (2pt);
    \end{scope}}}
% Two possible choices of the partition of B, with the same x and y.
\newcommand{\centersGT}{%
  \foreach \dx/\mode in {-1.594/0,1.594/1}{
    \begin{scope}[shift={(\dx,0)}]
      \draw[ink,fill=ink!5,line width=.65pt] (0,.72) circle (.321);
      \foreach \x in {-1.08,-.36,.36,1.08}
        \draw[part] (\x,-.531) circle (.321);
      \coordinate (u) at (-.125,.725);\coordinate (v) at (.125,.725);
      \coordinate (x) at (-.490,-.430);
      \ifnum\mode=0
        \coordinate (y) at (-.230,-.430);
        \filldraw[draw=sample,densely dashed,line width=.79pt,fill=sample!5] (u)--(x)--(y)--cycle;
        \fill[sample] (u) circle (2.35pt) node[left=4pt,font=\footnotesize] {$u$};
        \fill[ink!49] (v) circle (1.62pt);
        \fill[ink!49] (.230,-.531) circle (1.62pt);
      \else
        \coordinate (y) at (.230,-.430);
        \filldraw[added] (v)--(x)--(y)--cycle;
        \fill[sea] (v) circle (2.35pt) node[right=4pt,font=\footnotesize] {$v$};
        \fill[ink!49] (u) circle (1.62pt);
        \fill[ink!49] (-.211,-.602) circle (1.62pt);
      \fi
      \fill[ink!49] (.490,-.531) circle (1.62pt);
      \foreach \p in {x,y}
        \fill[ink] (\p) circle (2.13pt) node[below=3.2pt,inner sep=.7pt,font=\scriptsize] {$\p$};
      \foreach \x in {-.125,.125}{
        \fill[ink!49] ({-1.08+\x},-.531) circle (1.62pt);
        \fill[ink!49] ({ 1.08+\x},-.531) circle (1.62pt);}
    \end{scope}}}
% In a forbidden family the drawings follow the order of the labels.
\newcommand{\pairGT}[2]{%
  \begin{scope}[shift={(-1.00,0)},scale=.90]#1\end{scope}
  \begin{scope}[shift={( 1.00,0)},scale=.90]#2\end{scope}}
\newcommand{\threeForbidGT}{%
  \begin{scope}[shift={(-1.29,0)},scale=.64]\tetraGT{0}\end{scope}
  \begin{scope}[scale=.64]\cycleGT{1}\end{scope}
  \begin{scope}[shift={(1.29,0)},scale=.64]\independentGT\end{scope}}
\newcommand{\twoStarGT}{\starGT{0/.75,0/-.75}}
\newcommand{\fourStarGT}{\starGT{-.46/.75,.46/.75,-.46/-.75,.46/-.75}}
% A ring at a template point means that the construction is iterated there.
\newcommand{\seedGT}[2]{%
  \ifnum#1=1 \draw[draw=sea,line width=.52pt,fill=white] (#2) circle (3.85pt);\fi
  \fill[ink] (#2) circle (2.13pt);}
\newcommand{\sevenGT}[1]{%
  \foreach \offset/\mode in {-1.35/0,1.35/1}{
    \begin{scope}[shift={(\offset,0)}]
      \foreach \i in {0,1,2,3,4,5,6}\coordinate (h\i) at ({90-360*\i/7}:.825);
      \draw[ink!45] (h0)--(h1)--(h2)--(h3)--(h4)--(h5)--(h6)--cycle;
      \ifnum\mode=0 \filldraw[triple] (h0)--(h1)--(h3)--cycle;
      \else \filldraw[added] (h0)--(h6)--(h4)--cycle;\fi
      \foreach \i in {0,1,2,3,4,5,6}{\seedGT{#1}{h\i}}
    \end{scope}}
  \node at (0,0) {$+$};}
% The same four or five equal classes, before and after the next split.
\newcommand{\oneSplitGT}[1]{\threePartsGT{#1}{0}}
\newcommand{\cliqueStepGT}[2]{%
  \ifnum#1=4
    \coordinate (s1) at (0,.66);\coordinate (s2) at (-.84,-.592);
    \coordinate (s3) at (.84,-.592);\coordinate (s4) at (0,-.141);
  \else
    \foreach \i in {1,...,5}
      \coordinate (s\i) at ($({162-72*\i}:.738)+(0,-.06)$);
  \fi
  \foreach \i in {1,...,#1}\draw[part] (s\i) circle (.323);
  \ifnum#2=0
    \ifnum#1=4
      \filldraw[draw=ink,fill=ink!11,line width=.77pt] (s1)--(s2)--(s4)--cycle;
      \filldraw[draw=ink,fill=ink!23,line width=.77pt] (s2)--(s3)--(s4)--cycle;
      \filldraw[draw=ink,fill=ink!34,line width=.77pt] (s3)--(s1)--(s4)--cycle;
    \else
      \foreach \i/\j in {1/3,1/4,2/4,2/5,3/5}\draw[ink!59,line width=.55pt] (s\i)--(s\j);
      \draw[ink,line width=.69pt] (s1)--(s2)--(s3)--(s4)--(s5)--cycle;
      \filldraw[triple] (s5)--(s1)--(s2)--cycle;
      \filldraw[draw=sea,fill=sea!28,fill opacity=.8,line width=.77pt] (s1)--(s3)--(s4)--cycle;
    \fi
    \foreach \i in {1,...,#1}\fill[ink] (s\i) circle (2.14pt);
  \else
    \foreach \i in {1,...,#1}{
      \begin{scope}[shift={(s\i)}]
        \ifnum#1=4
          \coordinate (z1) at (0,.188);\coordinate (z2) at (-.17,-.126);
          \coordinate (z3) at (.17,-.126);\coordinate (z4) at (0,-.007);
          \filldraw[draw=sea,fill=sea!16,line width=.43pt] (z1)--(z2)--(z3)--cycle;
          \draw[sea,line width=.44pt] (z1)--(z4)--(z2) (z4)--(z3);
        \else
          \foreach \j in {1,...,5}\coordinate (z\j) at ({162-72*\j}:.202);
          \filldraw[draw=sea,fill=sea!10,line width=.44pt] (z1)--(z2)--(z3)--(z4)--(z5)--cycle;
          \draw[sea,line width=.39pt] (z1)--(z3)--(z5)--(z2)--(z4)--cycle;
        \fi
        \foreach \j in {1,...,#1}\draw[draw=sea,line width=.41pt,fill=white] (z\j) circle (1.18pt);
      \end{scope}}
  \fi}
\newcommand{\cliqueGT}[1]{%
  \begin{scope}[xshift=-1.47cm]\cliqueStepGT{#1}{0}\end{scope}
  \draw[forward arc] (-.253,0)--(.253,0);
  \begin{scope}[xshift=1.47cm]\cliqueStepGT{#1}{1}\end{scope}}
% A single split. Once the common pair is fixed, each of the four
% leaves can be anywhere in either of the two remaining parts.
\newcommand{\starSplitGT}{%
  \foreach \x in {-1.81,1.81}\draw[part] (\x,0) circle (.459);
  \foreach \y in {-.516,.516}\draw[sea,fill=sea!6,line width=.74pt] (0,\y) circle (.459);
  \foreach \y in {-.55,.55}{
    \foreach \x in {-.241,.241}
      \filldraw[draw=ink,line width=.59pt,fill=ink!22,fill opacity=.72]
        (-1.81,0)--(\x,\y)--(1.81,0)--cycle;
    \foreach \x in {-.241,.241}\fill[sea] (\x,\y) circle (2.48pt);}
  \draw[sample,line width=1.3pt] (-1.81,0)--(1.81,0);
  \foreach \x in {-1.81,1.81}\fill[sample] (\x,0) circle (2.92pt);}
% For AAB the second partition is inside B only.
\newcommand{\semiGT}[1]{%
  \pgfmathsetmacro{\rb}{.875*sqrt((1-#1)/#1)}
  \draw[part] (-1.05,0) circle (.875);
  \draw[part] (1.08,0) circle (\rb);
  \node[letter,left] at (-1.95,0) {$A$};
  \node[letter,right] at ({1.12+\rb},0) {$B$};
  \filldraw[triple] (-.875,.48) .. controls (-.57,.11) and (.43,.09) .. (.83,0)
    .. controls (.43,-.09) and (-.57,-.11) .. (-.875,-.48)
    .. controls (-.701,-.14) and (-.701,.14) .. cycle;
  \foreach \x/\y in {-.875/.48,-.875/-.48,.83/0}\fill[ink] (\x,\y) circle (2pt);
  \begin{scope}[shift={(1.08,0)},scale=\rb]
    \draw[sea,fill=sea!10] (.1,.265) circle (.45);
    \draw[sea,fill=sea!10] (.1,-.52) circle ({.45*sqrt((1-#1)/#1)});
    \filldraw[added] (-.1,.26)--(.3,.26)--(.1,-.52)--cycle;
    \foreach \x/\y in {-.1/.26,.3/.26,.1/-.52}\fill[sea] (\x,\y) circle (1.24pt);
  \end{scope}}
% Read the three panels from left to right: allowed third points,
% a transversal edge and the next split, then a copy of Q.
\newcommand{\planeGrid}[1]{%
  \ifnum#1=2
    \def\pts{T,W,E,L,R,B,O}
    \def\abline{T,O,B}\def\offLine{W,E,L,R}
    \def\pa{T}\def\pb{B}\def\pc{W}
    \foreach \p/\ang/\rad in {T/90/1.10,W/210/1.10,E/330/1.10,L/150/.55,R/30/.55,B/270/.55,O/0/0}
      \coordinate (pg\p) at ($(\ang:\rad)+(0,-.265)$);
    \draw[ink!47,line width=.57pt] (pgT)--(pgW)--(pgE)--cycle
      (pgO) circle (.55) (pgT)--(pgB) (pgW)--(pgR) (pgE)--(pgL);
  \else
    \ifnum#1=3
      \def\pts{0,1,2,3,4,5,6,7,8,9,10,11,12}
      \def\abline{9,10,11,12}\def\offLine{0,1,2,3,4,5,6,7,8}
      \def\pa{9}\def\pb{12}\def\pc{3}\def\origin{-.975}
      \foreach \i in {9,10,11,12}\coordinate (pg\i) at (.998,{-.81+.54*(\i-9)});
      \draw[ink!54,line width=.65pt] (pg9)--(pg12);
    \else
      \def\pts{0,1,2,3,4,5,6,7,8}
      \def\abline{0,1,2}\def\offLine{3,4,5,6,7,8}
      \def\pa{0}\def\pb{2}\def\pc{7}\def\origin{-.716}
    \fi
    \foreach \i in {0,...,8}
      \coordinate (pg\i) at ({\origin+.716*mod(\i,3)},{.716*(floor(\i/3)-1)});
    \foreach \i/\j in {0/2,3/5,6/8,0/6,1/7,2/8}
      \draw[ink!36,line width=.55pt] (pg\i)--(pg\j);
  \fi}
\newcommand{\planeDots}{%
  \foreach \p in \pts\draw[pt,draw=ink!76,line width=.48pt] (pg\p) circle (2.28pt);}
\newcommand{\planeClass}[2]{%
  \begin{scope}[shift={(pg#2)}]
    \draw[part,fill=white,line width=.55pt] (0,0) circle (.216);
    \ifnum#1=2
      \begin{scope}[shift={(0,-.034)}]
        \draw[ink!71,line width=.36pt] (90:.157)--(210:.157)--(330:.157)--cycle (0,0) circle (.0785);
        \foreach \a in {90,210,330}{
          \draw[ink!71,line width=.34pt] (\a:.157)--(\a:-.0785);
          \fill[ink] (\a:.157) circle (.78pt) (\a:-.0785) circle (.78pt);}
        \fill[ink] (0,0) circle (.78pt);
      \end{scope}
    \else
      \ifnum#1=3
        \def\xmid{-.036}\def\unit{.085}
        \draw[sea,line width=.36pt] (.135,-.108)--(.135,.108);
        \foreach \i in {-3,-1,1,3}\fill[sea] (.135,{.036*\i}) circle (.625pt);
      \else
        \def\xmid{0}\def\unit{.111}
      \fi
      \foreach \i in {-1,0,1}\foreach \j in {-1,0,1}
        \fill[ink] ({\xmid+\i*\unit},{\j*\unit}) circle (.77pt);
    \fi
  \end{scope}}
\newcommand{\planePanels}[2]{%
  \begin{scope}[shift={(-2.82,0)},scale=.898]
    \planeGrid{#1}
    \draw[sample,densely dashed,line width=.88pt] (pg\pa)--(pg\pb);
    \foreach \p in \offLine \fill[sea] (pg\p) circle (3pt);
    \foreach \p in \abline \draw[sample,fill=white,line width=.76pt] (pg\p) circle (2.74pt);
    \foreach \p in {\pa,\pb}\fill[sample] (pg\p) circle (3.76pt);
  \end{scope}
  \draw[forward arc] (-1.74,0)--(-1.34,0);
  \begin{scope}
    \planeGrid{#1}
    \filldraw[draw=sea,fill=sea!21,line width=.82pt]
      (pg\pa)--(pg\pb)--(pg\pc)--cycle;
    \foreach \p in \pts{\planeClass{#1}{\p}}
    \foreach \p in {\pa,\pb}\draw[sample,line width=.99pt] (pg\p) circle (.216);
    \draw[sea,line width=.99pt] (pg\pc) circle (.216);
  \end{scope}
  \begin{scope}[shift={(2.82,0)},scale=1.10]
    \planeGrid{#1}#2
  \end{scope}}
\newcommand{\planeKey}[3]{%
  \makebox[0pt][c]{\hspace*{-5.64cm}#1 neighbors}%
  \makebox[0pt][c]{#2}%
  \makebox[0pt][c]{\hspace*{5.64cm}#3}}
\newcommand{\planeFace}[3]{%
  \filldraw[draw=sea!87!black,fill=sea!26,fill opacity=.62,line width=.60pt]
    (pg#1)--(pg#2)--(pg#3)--cycle;}
\newcommand{\pgStarGT}[2]{%
  \planePanels{#1}{%
    \ifnum#1=2 \def\leaves{W,E,L,R}\else\def\leaves{0,6,2,8}\fi
    \foreach \p [count=\j] in \leaves{
      \ifnum\j>#2\else \planeFace{\pa}{\pb}{\p}\fi}
    \draw[sample,line width=1.18pt] (pg\pa)--(pg\pb);
    \planeDots
    \foreach \p in {\pa,\pb}\fill[sample] (pg\p) circle (3.05pt);
    \foreach \p [count=\j] in \leaves{\ifnum\j>#2\else
      \fill[sea] (pg\p) circle (3.04pt);\fi}}}
\newcommand{\pgConeGT}[3]{%
  \planePanels{#1}{%
    \foreach \i [count=\k] in {#3}
      \foreach \j [count=\l] in {#3}
        {\ifnum\k<\l \planeFace{#2}{\i}{\j}\fi}
    \ifnum#1=2 \draw[absent] (pgW)--(pgE);
    \else \ifnum#2=7 \draw[absent] (pg0)--(pg2);\fi\fi
    \planeDots
    \foreach \p in {#3}\fill[sea] (pg\p) circle (3.18pt);
    \fill[sample] (pg#2) circle (3.27pt);}}
\newcommand{\pgCycleGT}[3]{%
  \planePanels{#1}{%
    \foreach \p [count=\j] in {#2}\coordinate (q\j) at (pg\p);
    \foreach \i/\j/\k in {1/2/3,2/3/4,3/4/5,4/5/1}{
      \filldraw[draw=sea!85!black,fill=sea!26,fill opacity=.65,line width=.61pt]
        (q\i)--(q\j)--(q\k)--cycle;}
    \ifnum#3=1
      \filldraw[draw=ink,fill=ink!30,fill opacity=.78,line width=.9pt] (q5)--(q1)--(q2)--cycle;
    \else
      \ifnum#1=2 \draw[absent] (pgO) circle (.55);
      \else \draw[absent] (q2)--(q5);\fi
    \fi
    \planeDots
    \foreach \j in {1,...,5}
      \node[circle,draw=sea,fill=white,line width=.68pt,text=sea!70!black,
        inner sep=0pt,minimum size=9.5pt,font=\scriptsize] at (q\j) {$\j$};}}
\newcommand{\affineGT}{%
  \planePanels{9}{%
    \foreach \i/\j/\k in {0/2/6,0/2/8,0/6/8,2/6/8}\planeFace{\i}{\j}{\k}
    \planeDots
    \foreach \p in {0,2,6,8}\fill[sea] (pg\p) circle (3.15pt);}}

\pdfbookmark[2]{Generalized Turan densities (1 of 5). Forbidding a tetrahedron minus one edge}{guide.gt}
\begin{table}[H]
\capstart
\def\guidewhere{Forbidding $K_4^-$}
\caption{Generalized Tur\'an densities \textnormal{(1 of 5)}}\label{tab:gt}
\centering
\beginGTrows{2.60}
% Survey entry 02.02
\rowGT{1}{\twoStarGT}{\hyperref[thm:gt-designs]{$S_2$}}
  {\tetraGT{0}}{K_4^-}
  {\sixGT{1}}{Iterate the six-point system $H_6$}
  {\frac{24}{43}}{\cref{thm:gt-designs}}
% Survey entry 02.08
\rowGT{2}{\cycleGT{0}}{\hyperref[thm:gt-designs]{$C_5^{(3)}-e$}}
  {\tetraGT{0}}{K_4^-}
  {\sixGT{1}}{Iterate the six-point system $H_6$}
  {\frac{120}{259}}{\cref{thm:gt-designs}}
% Survey entry 12.08
\rowGT{3}{\cycleGT{0}}{\hyperref[thm:gt-designs]{$C_5^{(3)}-e$}}
  {\pairGT{\tetraGT{0}}{\independentGT}}{\{K_4^-,F_{3,2}\}}
  {\sixGT{0}}{One balanced blowup of $H_6$}
  {\frac{25}{54}}{\cref{thm:gt-designs}}
% Survey entry 02.09
\rowGT{4}{\cycleGT{1}}{\hyperref[thm:gt-designs]{$C_5^{(3)}$}}
  {\tetraGT{0}}{K_4^-}
  {\sixGT{1}}{Iterate the six-point system $H_6$}
  {\frac{24}{259}}{\cref{thm:gt-designs}}
% Survey entry 12.09
\rowGT{5}{\cycleGT{1}}{\hyperref[thm:gt-designs]{$C_5^{(3)}$}}
  {\pairGT{\tetraGT{0}}{\independentGT}}{\{K_4^-,F_{3,2}\}}
  {\sixGT{0}}{One balanced blowup of $H_6$}
  {\frac{5}{54}}{\cref{thm:gt-designs}}
% Survey entry 07.03
\rowGT{6}{\threeStarGT}{\hyperref[thm:gt-designs]{$S_3$}}
  {\pairGT{\tetraGT{0}}{\cycleGT{1}}}{\{K_4^-,C_5^{(3)}\}}
  {\splitGT{1}}{Repeat the equal split in each part}
  {\frac{1}{4}}{\cref{thm:gt-designs}}
% Survey entry 07.08
\rowGT{7}{\cycleGT{0}}{\hyperref[thm:gt-designs]{$C_5^{(3)}-e$}}
  {\pairGT{\tetraGT{0}}{\cycleGT{1}}}{\{K_4^-,C_5^{(3)}\}}
  {\sevenGT{1}}{Iterate the union $B_7$ of two Fano planes}
  {\frac{3}{20}}{\cref{thm:gt-designs}}
% Survey entry 14.08
\rowGT{8}{\cycleGT{0}}{\hyperref[thm:gt-designs]{$C_5^{(3)}-e$}}
  {\threeForbidGT}{\{K_4^-,C_5^{(3)},F_{3,2}\}}
  {\sevenGT{0}}{One balanced blowup of $B_7$}
  {\frac{360}{2401}}{\cref{thm:gt-designs}}
\finishGTrows
\guidenote{The $36$ numbered rows give the new values in \cref{sec:gt}. We count copies of $Q$ per $|V(Q)|$-set, allowing extra edges. Dashes mark missing triples and rings indicate iteration. Rotate the shaded triples of $H_6$ around $6$ and those of $B_7$ around the center. For rows 6 and 7 see \hyperref[cor:gt-tradeoff]{Corollary~\ref*{cor:gt-tradeoff}}.}
\end{table}
\clearpage

\pdfbookmark[2]{Generalized Turan densities (2 of 5). Complete blowups}{guide.gt2}
\begin{table}[H]
\guideheading{Table~\ref*{tab:gt}}{Generalized Tur\'an densities \textnormal{(2 of 5)}}{Blowups of complete triple systems}
\centering
\beginGTrows{2.71}
% Survey entry 05.03
\rowGT{$\ast$}{\threeStarGT}{\hyperref[thm:gt-stars]{$S_3$}}
  {\cycleGT{0}}{C_5^{(3)}-e}
  {\splitGT{1}}{Iterate with weights $1:1:1$}
  {\frac{1}{4}}{\cref{thm:gt-stars}}
% Survey entry 05.04
\rowGT{9}{\fourStarGT}{\hyperref[thm:gt-stars]{$S_4$}}
  {\cycleGT{0}}{C_5^{(3)}-e}
  {\splitGT{4.5587931}}{Iterate with weights $r:1:1$}
  {\max_{r\ge1}\frac{30(r^4+2r)}{(r+2)^6-r^6-2}}{\cref{thm:gt-stars}}
% Survey entry 13.04
\rowGT{10}{\fourStarGT}{\hyperref[thm:gt-stars]{$S_4$}}
  {\pairGT{\cycleGT{0}}{\independentGT}}{\{C_5^{(3)}-e,F_{3,2}\}}
  {\oneSplitGT{3.6690791}}{One split with weights $s:1:1$}
  {\max_{s\ge1}\frac{30(s^4+2s)}{(s+2)^6}}{\cref{thm:gt-stars}}
% Survey entry 06.06
\rowGT{11}{\tetraGT{1}}{\hyperref[thm:gt-planes]{$K_4^{(3)}$}}
  {\cycleGT{1}}{C_5^{(3)}}
  {\cliqueGT{4}}{Iterate with four equal parts}
  {\frac{2}{21}}{\cref{thm:gt-planes}}
% Survey entry 10.06
\rowGT{12}{\tetraGT{1}}{\hyperref[thm:gt-planes]{$K_4^{(3)}$}}
  {\coneGT{4}}{J_4}
  {\cliqueGT{4}}{Iterate with four equal parts}
  {\frac{2}{21}}{\cref{thm:gt-planes}}
% Survey entry 11.07
\rowGT{13}{\begin{scope}[scale=.63]\fiveCliqueGT\end{scope}}{\hyperref[thm:gt-planes]{$K_5^{(3)}$}}
  {\coneGT{5}}{J_5}
  {\cliqueGT{5}}{Iterate with five equal parts}
  {\frac{1}{26}}{\cref{thm:gt-planes}}
% Survey entry 15.04
\rowGT{14}{\fourStarGT}{\hyperref[thm:gt-centers]{$S_4$}}
  {\pairGT{\coneGT{4}}{\independentGT}}{\{J_4,F_{3,2}\}}
  {\starSplitGT}{Four equal parts, with no further split}
  {\frac{45}{64}}{\cref{thm:gt-centers}}
% Survey entry 16.04
\rowGT{15}{\fourStarGT}{\hyperref[thm:gt-centers]{$S_4$}}
  {\pairGT{\coneGT{5}}{\independentGT}}{\{J_5,F_{3,2}\}}
  {\starSplitGT}{Four equal parts, with no further split}
  {\frac{45}{64}}{\cref{thm:gt-centers}}
\finishGTrows
\guidenote{Take every triple meeting three distinct parts. Arrows indicate iteration. Compare the balanced split in the starred row with row 9. In row 13 the two shaded triples give all ten by rotation. In rows 14 and 15 each leaf of $S_4$ can lie in either green part. In $J_t$ the apex forms a triple with each pair of base vertices.}
\end{table}
\clearpage

\pdfbookmark[2]{Generalized Turan densities (3 of 5). Partitions}{guide.gt3}
\begin{table}[H]
\guideheading{Table~\ref*{tab:gt}}{Generalized Tur\'an densities \textnormal{(3 of 5)}}{Cyclic tripartitions and bipartitions}
\centering
\beginGTrows{3.003}
% Survey entry 03.03
\rowGT{16}{\threeStarGT}{\hyperref[thm:gt-tetra]{$S_3$}}
  {\tetraGT{1}}{K_4^{(3)}}
  {\begin{scope}[scale=.606]\cyclicGT\end{scope}}{Equal parts, $ABC$, $AAB$, $BBC$, $CCA$}
  {\frac{170}{81}}{\cref{thm:gt-tetra}}
% Survey entry 04.08
\rowGT{17}{\cycleGT{0}}{\hyperref[thm:gt-cycles]{$C_5^{(3)}-e$}}
  {\fiveCliqueGT}{K_5^{(3)}}
  {\bipGT}{Equal parts, all $AAB$ and $ABB$ triples}
  {\frac{45}{2}}{\cref{thm:gt-cycles}}
% Survey entry 04.09
\rowGT{18}{\cycleGT{1}}{\hyperref[thm:gt-cycles]{$C_5^{(3)}$}}
  {\fiveCliqueGT}{K_5^{(3)}}
  {\bipGT}{Equal parts, all $AAB$ and $ABB$ triples}
  {\frac{15}{4}}{\cref{thm:gt-cycles}}
% Survey entry 06.03
\rowGT{19}{\threeStarGT}{\hyperref[thm:gt-cycles]{$S_3$}}
  {\cycleGT{1}}{C_5^{(3)}}
  {\semiGT{.78521634}}{Take $AAB$ and repeat inside $B$}
  {\max_{0<b\le1}\frac{10(b^2a^3+2b^4a)}{1-a^5}}{\cref{thm:gt-cycles}}
% Survey entry 06.04
\rowGT{20}{\fourStarGT}{\hyperref[thm:gt-cycles]{$S_4$}}
  {\cycleGT{1}}{C_5^{(3)}}
  {\semiGT{.83123038}}{Take $AAB$ and repeat inside $B$}
  {\max_{0<b\le1}\frac{15(b^2a^4+2b^5a)}{1-a^6}}{\cref{thm:gt-cycles}}
% Survey entry 06.10
\rowGT{21}{\coneGT{4}}{\hyperref[thm:gt-cycles]{$J_4$}}
  {\cycleGT{1}}{C_5^{(3)}}
  {\semiGT{.79974235}}{Take $AAB$ and repeat inside $B$}
  {\max_{0<b\le1}\frac{5b^4a}{1-a^5}}{\cref{thm:gt-cycles}}
% Survey entry 16.10
\rowGT{22}{\coneGT{4}}{\hyperref[thm:gt-centers]{$J_4$}}
  {\pairGT{\coneGT{5}}{\independentGT}}{\{J_5,F_{3,2}\}}
  {\centersGT}{$uxy\notin G$\hspace{2.16cm}$vxy\in G$}
  {\frac{24}{625}}{\cref{thm:gt-centers}}
\finishGTrows
\guidenote{A triple of type $AAB$ has two vertices in $A$ and one in $B$. In rows 19--21 the weights of $A$ and $B$ are $b$ and $a=1-b$. In row 22 one fifth of the vertices are centers. Each center partitions the remaining vertices into four equal parts and takes all pairs from distinct parts. Here $u$ puts $x,y$ together and $v$ separates them.}
\end{table}
\clearpage

\def\gtForbid{3.66}\def\gtModel{8.73}\def\gtValue{14.36}
\pdfbookmark[2]{Generalized Turan densities (4 of 5). Stars in two projective planes}{guide.gt4}
\begin{table}[H]
\guideheading{Table~\ref*{tab:gt}}{Generalized Tur\'an densities \textnormal{(4 of 5)}}{Stars and a suspension in projective planes}
\centering
\beginGTrows{3.055}
% Survey entry 10.02
\rowGT{23}{\twoStarGT}{\hyperref[thm:gt-planes]{$S_2$}}
  {\coneGT{4}}{J_4}
  {\pgStarGT{2}{2}}{\planeKey{4}{$\mathrm{PG}(2,2)$, $7$ parts}{A copy of $S_2$}}
  {\frac{32}{19}}{\cref{thm:gt-planes}}
% Survey entry 11.02
\rowGT{24}{\twoStarGT}{\hyperref[thm:gt-planes]{$S_2$}}
  {\coneGT{5}}{J_5}
  {\pgStarGT{3}{2}}{\planeKey{9}{$\mathrm{PG}(2,3)$, $13$ parts}{A copy of $S_2$}}
  {\frac{162}{61}}{\cref{thm:gt-planes}}
% Survey entry 10.03
\rowGT{25}{\threeStarGT}{\hyperref[thm:gt-planes]{$S_3$}}
  {\coneGT{4}}{J_4}
  {\pgStarGT{2}{3}}{\planeKey{4}{$\mathrm{PG}(2,2)$, $7$ parts}{A copy of $S_3$}}
  {\frac{8}{5}}{\cref{thm:gt-planes}}
% Survey entry 11.03
\rowGT{26}{\threeStarGT}{\hyperref[thm:gt-planes]{$S_3$}}
  {\coneGT{5}}{J_5}
  {\pgStarGT{3}{3}}{\planeKey{9}{$\mathrm{PG}(2,3)$, $13$ parts}{A copy of $S_3$}}
  {\frac{729}{238}}{\cref{thm:gt-planes}}
% Survey entry 10.04
\rowGT{27}{\fourStarGT}{\hyperref[thm:gt-planes]{$S_4$}}
  {\coneGT{4}}{J_4}
  {\pgStarGT{2}{4}}{\planeKey{4}{$\mathrm{PG}(2,2)$, $7$ parts}{A copy of $S_4$}}
  {\frac{3840}{2801}}{\cref{thm:gt-planes}}
% Survey entry 11.04
\rowGT{28}{\fourStarGT}{\hyperref[thm:gt-planes]{$S_4$}}
  {\coneGT{5}}{J_5}
  {\pgStarGT{3}{4}}{\planeKey{9}{$\mathrm{PG}(2,3)$, $13$ parts}{A copy of $S_4$}}
  {\frac{98415}{30941}}{\cref{thm:gt-planes}}
% Survey entry 11.10
\rowGT{29}{\coneGT{4}}{\hyperref[thm:gt-planes]{$J_4$}}
  {\coneGT{5}}{J_5}
  {\pgConeGT{3}{4}{5,7,0,2}}{\planeKey{9}{$\mathrm{PG}(2,3)$, $13$ parts}{A copy of $J_4$}}
  {\frac{81}{238}}{\cref{thm:gt-planes}}
\finishGTrows
\guidenote{Take all noncollinear triples and repeat in each equal part. The four points beside the grid form the line at infinity. On the left, the green points complete the red pair to an edge. In rows 23--28 leaves may come from the same green part. In row 29 the red vertex is the apex.}
\end{table}
\clearpage

\pdfbookmark[2]{Generalized Turan densities (5 of 5). Tetrahedra and tight cycles in finite planes}{guide.gt5}
\begin{table}[H]
\phantomsection\label{guide:gt-last}
\guideheading{Table~\ref*{tab:gt}}{Generalized Tur\'an densities \textnormal{(5 of 5)}}{Tetrahedra and tight cycles in finite planes}
\centering
\beginGTrows{3.055}
% Survey entry 10.05
\rowGT{30}{\tetraGT{0}}{\hyperref[thm:gt-planes]{$K_4^-$}}
  {\coneGT{4}}{J_4}
  {\pgConeGT{2}{T}{W,B,E}}{\planeKey{4}{$\mathrm{PG}(2,2)$, $7$ parts}{A copy of $K_4^-$}}
  {\frac{32}{57}}{\cref{thm:gt-planes}}
% Survey entry 11.05
\rowGT{31}{\tetraGT{0}}{\hyperref[thm:gt-planes]{$K_4^-$}}
  {\coneGT{5}}{J_5}
  {\pgConeGT{3}{7}{0,1,2}}{\planeKey{9}{$\mathrm{PG}(2,3)$, $13$ parts}{A copy of $K_4^-$}}
  {\frac{72}{61}}{\cref{thm:gt-planes}}
% Survey entry 10.08
\rowGT{32}{\cycleGT{0}}{\hyperref[thm:gt-planes]{$C_5^{(3)}-e$}}
  {\coneGT{4}}{J_4}
  {\pgCycleGT{2}{B,L,T,O,R}{0}}{\planeKey{4}{$\mathrm{PG}(2,2)$, $7$ parts}{A copy of $C_5^{(3)}-e$}}
  {\frac{24}{5}}{\cref{thm:gt-planes}}
% Survey entry 11.08
\rowGT{33}{\cycleGT{0}}{\hyperref[thm:gt-planes]{$C_5^{(3)}-e$}}
  {\coneGT{5}}{J_5}
  {\pgCycleGT{3}{1,0,3,4,2}{0}}{\planeKey{9}{$\mathrm{PG}(2,3)$, $13$ parts}{A copy of $C_5^{(3)}-e$}}
  {\frac{1458}{119}}{\cref{thm:gt-planes}}
% Survey entry 10.09
\rowGT{34}{\cycleGT{1}}{\hyperref[thm:gt-planes]{$C_5^{(3)}$}}
  {\coneGT{4}}{J_4}
  {\pgCycleGT{2}{B,L,T,R,O}{1}}{\planeKey{4}{$\mathrm{PG}(2,2)$, $7$ parts}{A copy of $C_5^{(3)}$}}
  {\frac{3}{5}}{\cref{thm:gt-planes}}
% Survey entry 11.09
\rowGT{35}{\cycleGT{1}}{\hyperref[thm:gt-planes]{$C_5^{(3)}$}}
  {\coneGT{5}}{J_5}
  {\pgCycleGT{3}{0,1,5,7,3}{1}}{\planeKey{9}{$\mathrm{PG}(2,3)$, $13$ parts}{A copy of $C_5^{(3)}$}}
  {\frac{216}{119}}{\cref{thm:gt-planes}}
% Survey entry 11.06
\rowGT{36}{\tetraGT{1}}{\hyperref[thm:gt-affine]{$K_4^{(3)}$}}
  {\coneGT{5}}{J_5}
  {\affineGT}{\planeKey{6}{$\mathbb F_3^2$, $9$ parts}{A copy of $K_4^{(3)}$}}
  {\frac{18}{91}}{\cref{thm:gt-affine}}
\finishGTrows
\guidenote{Take all noncollinear triples and repeat in each equal part. The red pair has all points off its line as neighbors. In rows 30 and 31 the base triple is collinear. In rows 32--35 the cycle uses $123,234,345,451$ and, for the full cycle, $512$. Deleting the line at infinity leaves the affine plane in row 36. Its four corners form a tetrahedron.}
\end{table}
\clearpage

\endgroup
\endgroup

\section{Edge-inducibility}\label{sec:five}

For a graph $G$ and integers $k,\ell$ with $1\le k\le |V(G)|$ and $0\le\ell\le\binom{k}{2}$, let $p_{k,\ell}(G)$ be the probability that a uniformly chosen $k$-set of vertices spans exactly $\ell$ edges. Alon, Hefetz, Krivelevich, and Tyomkyn~\cite{AHKT2020} introduced the problem of determining the \emph{edge-inducibility}
\[
    \lambda_{k,\ell}\coloneqq\lim_{n\to\infty}\max_{|V(G)|=n}p_{k,\ell}(G).
\]
Averaging over vertex deletions shows that the maximum is nonincreasing in $n$. By complementation, $\lambda_{k,\ell}=\lambda_{k,\binom{k}{2}-\ell}$.

The first column of \cref{fig:edge} shows one successful sample in each problem. Other graphs with the same numbers of vertices and edges count just as much. In the first row, for instance, sampling all four classes gives five edges regardless of which class is sampled twice.

\subsection{Five vertices spanning five edges}

Bodn\'ar and Pikhurko~\cite[Section~6]{BP2026} conjectured that a balanced blowup of the path $0123$ with loops at its endpoints is optimal. The four classes differ in size by at most one. The end classes are cliques, the middle classes are independent sets, and the edges between classes join consecutive classes completely.

\begin{theorem}\label{thm:five}
We have $\lambda_{5,5}=\frac{45}{128}$. If $p_{5,5}(G_n)\to\frac{45}{128}$ for a sequence of $n$-vertex graphs $G_n$, then $o(n^2)$ edits suffice to turn $G_n$ into a balanced blowup of the four-vertex path with loops at its endpoints.
\end{theorem}

Of the $4^5$ equally likely sequences of class labels in the limit, all $240$ using every label give five edges. The other successful sequences are the $30$ permutations of each of $00113$, $00122$, $02233$, and $11233$. This gives $\frac{240+120}{4^5}=\frac{45}{128}$.

For the upper bound, order the vertices of an eight-vertex graph $H$. Take the first $2$, $4$, or $6$ as roots and split the rest into two equal sets. For each of the $169$ rational positive semidefinite matrices, take the entry indexed by the two flags if the roots have the prescribed type, and zero otherwise. Write $S(H)$ for the sum averaged over all orderings. By complement symmetry it suffices to verify, for each of the $12\,346$ graphs $H$, that
\begin{align*}
    p_{5,5}(H)+\frac{S(H)+S(\overline H)}{2}\le\frac{45}{128}.
\end{align*}
Averaging over eight-sets in $G$ gives $p_{5,5}(G)\le\frac{45}{128}+o(1)$.

To round the matrices, we use the \emph{phantom pairs} of Bodn\'ar and Pikhurko~\cite{BP2026}. Fix an edge in class $0$. Of the $4^3$ choices for the remaining labels, $12$ give five edges before deleting this edge and $12$ do so afterward. Deleting edges in this class independently with probability $p$ thus changes the density by $O(p^2)$. Every eight-vertex graph occurring with probability $\Theta(p)$ must be tight.

The $465$ tight graphs are precisely the graphs obtained, up to complementation, by \emph{switching} a disjoint union of cliques across a cut, that is, by reversing all adjacencies across it. In \cref{fig:switch} the cut splits the clique into classes $0$ and $3$ and the isolated vertices into classes $1$ and $2$.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,scale=1,line cap=round,line join=round,
  class/.style={circle,draw=ink,line width=.7pt,fill=white,minimum size=16pt,inner sep=0pt},
  complete pairs/.style={draw=ink,line width=.95pt}]
\foreach \shift/\stage in {-3.38/0,3.38/1}{
  \begin{scope}[shift={(\shift,0)}]
    \draw[densely dashed,black!55] (-2.28,0)--(2.28,0);
    \node[class,fill=ink,text=white] (p0) at (-1.12,.77) {$0$};
    \node[class] (p2) at (1.12,.77) {$2$};
    \node[class] (p1) at (-1.12,-.77) {$1$};
    \node[class,fill=ink,text=white] (p3) at (1.12,-.77) {$3$};
    \ifnum\stage=0
       \draw[complete pairs] (p0)--(p3);
       \node at (0,-1.58) {A clique and isolated vertices};
    \else
       \draw[complete pairs] (p0)--(p1)--(p2)--(p3);
       \node at (0,-1.58) {The balanced blowup of $0123$};
    \fi
  \end{scope}
}
\draw[-{Stealth[length=5pt]},black!75,line width=.65pt] (-.78,0)--(.78,0) node[midway,above=3pt] {switch};
\end{tikzpicture}
\caption{Switching across the dashed cut. Each class has weight $\frac14$. Filled disks are cliques and open disks are independent sets.}
\label{fig:switch}
\end{figure}

To recover the four classes, we first test for this switching structure. Fix a vertex $v$ and join two other vertices $x,y$ if $v,x,y$ span an even number of edges. The test succeeds if and only if the resulting graph or its complement is complete multipartite apart from isolated vertices. Failure of each condition has a witness on at most four vertices, giving at most nine vertices together with $v$. Checking all $465\cdot 2^8$ extensions by one vertex reduces nine to eight. Hence the induced removal lemma~\cite{AFKS2000} gives this form for $G_n$ after $o(n^2)$ edits.

The $156$ matrices with six roots force the normalized degrees to converge in mean square to $\frac{1}{2}$. Thus the cut asymptotically bisects each clique of positive limiting proportion and the remaining vertices collectively. The only exception would give two disjoint cliques up to $o(n^2)$ edits and hence $p_{5,5}(G_n)\to0$.

\Needspace{7\baselineskip}
Pass to a subsequence along which the ordered clique proportions converge. Let $X$ be the limiting proportion of the clique containing a uniform random vertex, taking value zero for the mass in cliques of order $o(n)$. Only the multiplicities $(3,1,1)$ and $(2,1,1,1)$ among the cliques can give five edges. In each case $18$ of the $32$ assignments to the sides of the cut do so. Expanding the two probabilities gives
\begin{align*}
    \lim_{n\to\infty}\left(\frac{45}{128}-p_{5,5}(G_n)\right)
    =\frac{45}{8}\,\mathbb E\!\left[\left(2X^2-X+\frac{1}{4}-\mathbb E X\right)^2\right].
\end{align*}
The quadratic must vanish on the support of $X$. If $X$ were a positive constant, it would equal $\frac{1}{k}$ for some integer $k$ with $k^2-8k+8=0$. If two distinct positive roots $a,b$ occur, then $a+b=\frac{1}{2}$ and $\mathbb E X=a^2+b^2$. Since $\mathbb E X$ is the sum of the squared clique proportions, this leaves just one clique of each size, accounting for only half the vertices. Hence zero is a root, $\mathbb E X=\frac{1}{4}$, and the other root is $\frac{1}{2}$. Thus one clique contains half the vertices asymptotically and all others have order $o(n)$. Deleting the $o(n^2)$ edges of the smaller cliques before switching gives the four classes in \cref{fig:switch}. Moving $o(n)$ vertices balances the four classes, proving \cref{thm:five}. Complementation only permutes the classes.

In particular, the resulting graphon is \emph{size-forcible}~\cite[Section~6]{BP2026}. The probability $\frac{45}{128}$ of spanning five edges on five vertices determines it up to cut distance zero.

\subsection{Seven vertices}

Bodn\'ar and Pikhurko~\cite[Table~4]{BP2026} gave constructions and numerical bounds for several values of $\lambda_{7,\ell}$. We determine three of these values. \Cref{fig:edge} shows the extremal constructions. We leave all unspecified pairs of classes empty.

For $\ell=5$, take six cliques. Join the first four along a $4$-cycle, putting in all edges between consecutive cliques. For $\ell=7$, take three disjoint cliques and an independent set. Join the independent set completely to the first two cliques. For $\ell=8$, take the disjoint union of a complete tripartite graph and a clique, listing the three independent sets first.

Let $B_\ell(\mathbf x)$ denote the corresponding blowup with class proportions $\mathbf x$, and write $p_{7,\ell}(B_\ell(\mathbf x))$ for the probability of seeing $\ell$ edges when the seven class labels are sampled independently with distribution $\mathbf x$. For any density $p$ on $n$-vertex graphs, write $\delta=\max_{|V(H)|=n}p(H)-p(G)$. We say that the problem is \emph{perfectly stable} with respect to a construction if, for all sufficiently large $n$, every $G$ can be turned into a graph of this form, with arbitrary class sizes, by $O(\delta n^2)$ edits~\cite{PikhurkoSliacanTyros2019}.

\Needspace{13\baselineskip}
\begin{theorem}\label{thm:seven}
For $\ell\in\{5,7,8\}$, we have $\lambda_{7,\ell}=\max_{\mathbf x}p_{7,\ell}(B_\ell(\mathbf x))$. All three problems are perfectly stable and the maximizing proportions are unique up to symmetries of the construction. The values and proportions are approximately
\begin{center}
\begin{tabular}{@{}ccl@{}}
\toprule
$\ell$ & $\lambda_{7,\ell}$ & Class proportions\\
\midrule
$5$ & $0.296518829262$ & $(a,a,a,a,b,b)$, \ $a\approx0.101980$, \ $b\approx0.296039$\\
$7$ & $0.292592702711$ & $(a,a,b,c)$, \ $a\approx0.271728$, \ $b\approx0.420522$, \ $c\approx0.036021$\\
$8$ & $0.353847617433$ & $(a,a,a,b)$, \ $a\approx0.176458$, \ $b\approx0.470625$\\
\bottomrule
\end{tabular}
\end{center}
For $\ell=5,7$, the edited graph has class sizes $nx_i+O(n\sqrt\delta+1)$, where $\mathbf x$ is optimal and $p=p_{7,\ell}$.
\end{theorem}

\Needspace{7\baselineskip}
To compute the values in \cref{thm:seven}, sum $\frac{7!}{\prod_i s_i!}\prod_i x_i^{s_i}$ over the class sizes $s_i$ of a seven-set spanning $\ell$ edges. For instance, for $\ell=8$ this gives
\[
    \lambda_{7,8}=630a^3(1-2a)(1-3a)(7a^2-5a+1),
\]
where $a$ is the root of $294a^4-390a^3+190a^2-40a+3=0$ in $(0.176,0.177)$. We use the stationary points to round the eight-vertex certificates over real number fields. The tight graphs are exactly those occurring in the constructions, numbering $88$, $69$ and $40$, respectively.

To apply the perfect stability criterion of Bodn\'ar and Pikhurko~\cite[Theorem~2.2]{BP2026}, we use $P_3\sqcup K_1$ as a root graph for $\ell=5,8$ and $K_{1,3}$ for $\ell=7$. The matrix for the empty root forces the limiting four-vertex distribution and hence a positive density of the chosen root graph. Its placement is unique up to symmetry, and the neighborhood of an additional vertex on the roots determines its class. The corresponding matrix has rank $271$ out of $272$. Its kernel determines the class proportions. For $\ell=5,7$ the Hessian at the optimum is negative definite on the tangent space of the simplex. The finite sampling polynomial and its first two derivatives differ from their limits by $O(1/n)$, giving the stated bound on the class sizes by Taylor's theorem.

\materials{\files{five}{Five vertices}, \files{stability}{switching}, \files{edge75-77}{five or seven edges}, \files{edge78}{eight edges}.}

\section{Inducibility of graphs}\label{sec:graphs}

In \cref{sec:five} we prescribed the number of edges on a random set of vertices. We now prescribe every adjacency. Let $p(F,G)$ be the probability that a random $|V(F)|$-set in $G$ induces a copy of $F$. The \emph{inducibility} of $F$ is $I(F)\coloneqq\lim_{n\to\infty}\max_{|V(G)|=n}p(F,G)$.

We use the numbering of Bodn\'ar, Gao, Le\'on, Liu, Pikhurko, and Sun~\cite{BGL+2026} for the six-vertex graphs. We settle all twelve conjectures in Section~4 of that paper and determine the inducibilities of eighteen further graphs in Table~3, namely $F_{18},F_{26},F_{30},F_{33},F_{35},F_{39},F_{40},F_{41},F_{42},F_{44},F_{45},F_{46},F_{47},F_{48},F_{52},F_{63},F_{66}$ and $F_{74}$.

We describe the constructions by graphons~\cite{Lovasz2012}. For a symmetric measurable $W\colon[0,1]^2\to[0,1]$, sample independent uniform points $x_i$ and join each pair independently with probability $W(x_i,x_j)$, conditional on the points. Write $p(F,W)$ for the probability of obtaining $F$ up to isomorphism on $|V(F)|$ points. We identify graphons at cut distance zero. Write $\delta_1(W,U)$ for the infimum of $\mathbb E[|W(X,X')-U(Y,Y')|]$ over all joint distributions of $(X,Y)$ with uniform marginals, where $(X',Y')$ is an independent copy. For a construction with prescribed class proportions we round the class sizes to integers with sum $n$.

\Cref{fig:targets} shows the six-vertex graphs in the order of~\cite[Table~1]{BGL+2026}, from \hyperlink{guide.graphs.2}{$F_9$ to $F_{30}$}, \hyperlink{guide.graphs2.2}{$F_{33}$ to $F_{46}$} and \hyperlink{guide.graphs3.2}{$F_{47}$ to $F_{76}$}. For five-vertex graphs and paths see \cref{fig:moregraphs}.

Let $H$ be a triangle with two leaves attached to the same vertex and let $J$ be the disjoint union of a paw (a triangle with a pendant edge) and an isolated vertex.

\subsection{Finite blowups}\label{sec:blowups}

\subsubsection{Components and isolated vertices}

Even-Zohar and Linial~\cite[Table~2]{EL2015} obtained the lower bound $\frac{174}{625}$ for $P_3\sqcup 2K_1$ by taking three disjoint complete bipartite graphs with pairs of class proportions $(\frac1{10},\frac1{10})$, $(\frac15,\frac15)$ and $(\frac15,\frac15)$. A related construction was conjectured to be optimal for $F_{76}=K_{1,2,2}\sqcup K_1$ in~\cite[Conjecture~4.12]{BGL+2026}. For $F_{76}$ take two disjoint balanced complete tripartite graphs of proportions $x$ and $1-x$, where
\[
    x(1-x)=\frac{4-\sqrt{10}}6,\qquad 0<x<\frac12.
\]

\Needspace{9\baselineskip}
\begin{theorem}\label{thm:components}
We have
\[
    I(P_3\sqcup 2K_1)=\frac{174}{625}
    \qquad\text{and}\qquad
    I(F_{76})=\frac{100\sqrt{10}-280}{243}.
\]
In each case every asymptotically extremal graph can be turned into the corresponding construction by $o(n^2)$ edits.
\end{theorem}

The two eight-vertex certificates have $37$ and $53$ tight graphs, respectively. These are exactly the graphs that occur in the two constructions. In each case a graph outside the family of blowups with arbitrary class sizes contains an induced obstruction on at most eight vertices. Thus the induced removal lemma~\cite{AFKS2000} gives the required partition up to $o(n^2)$ edits. For $P_3\sqcup 2K_1$, the empty and edge roots force edge density $\frac9{50}$ and equal limiting degrees at the ends of almost every edge, either $\frac1{10}$ or $\frac15$. Thus one component has proportion $\frac15$ and the other two have proportion $\frac25$ each. For $F_{76}$, balancing the three classes in each component maximizes the density of $K_{1,2,2}$ there. The resulting density of $F_{76}$ is $\frac{20}{9}(u-4u^2+2u^3)$, where $u$ is the product of the two component proportions. Maximizing over $0\le u\le\frac14$ gives \cref{thm:components}.

\subsubsection{Why the same two proportions recur}\label{sec:isolate}
The computation for $F_{76}$ raises two questions. Which graph belongs in each component, and how large should the components be? The second question has a common answer whenever the isolated vertex must come from the other component.

Let $D$ be a connected $k$-vertex graph and let $U$ be a graphon with $p(D\sqcup K_1,U)=0$. In two disjoint copies of $U$ of proportions $z$ and $1-z$, the isolated vertex must lie outside the copy containing $D$. Hence the density of $D\sqcup K_1$ is
\[
    (k+1)z(1-z)\bigl(z^{k-1}+(1-z)^{k-1}\bigr)p(D,U).
\]
For $k=5$, writing $u=z(1-z)$ gives the factor $6(u-4u^2+2u^3)$. The stationary equation $1-8u+6u^2=0$ has just one solution in $[0,1/4]$. Thus we may take $z=x$, giving $\frac{10\sqrt{10}-28}{9}p(D,U)$. For $k=4$ we may take $z=y$, where $y(1-y)=\frac16$.

Let $B$ be the butterfly formed by two triangles sharing exactly one vertex. For $r\in\{2,5\}$, form $U_r$ by completely joining two sides of proportions $y$ and $1-y$, each consisting of $r$ disjoint cliques of equal size. The complement of $U_5$ gives the lower bound of Even-Zohar and Linial~\cite[Table~2]{EL2015} for $\overline H$, so $I(H)\ge\frac6{25}$. Bodn\'ar and Pikhurko~\cite[Theorem~3.14]{BP2026} proved that $I(B)=\frac5{32}$, attained by $U_2$. Liu, Pikhurko, Sharifzadeh, and Staden~\cite[Theorem~1.5]{LPSS2023} proved that $I(K_5-e)=\frac{525}{1024}$, attained by the balanced complete eight-partite graph.

The graphs $F_{18},F_{39},F_{52},F_{66}$ are $D\sqcup K_1$ for $D=H,B,K_5-e,\overline{P_3\sqcup 2K_1}$, respectively. In the last case take the complement of the first construction in \cref{fig:moregraphs}. It consists of six cliques, completely joined except for three disjoint pairs. Zhang~\cite[Table~1 and Conjecture~6.4]{Zhang2026} took two disjoint copies of each construction (see \cref{fig:targets}) and conjectured optimality for $F_{39}$.

\begin{theorem}\label{thm:isolates}
We have $I(H)=\frac6{25}$ and
\begin{align*}
    I(F_{18})&=\frac{20\sqrt{10}-56}{75}, & I(F_{39})&=\frac{25\sqrt{10}-70}{144},\\
    I(F_{52})&=\frac{175(5\sqrt{10}-14)}{1536}, & I(F_{66})&=\frac{116(5\sqrt{10}-14)}{1875}.
\end{align*}
In all five cases every asymptotically extremal graph is within $o(n^2)$ edits of the given construction.

For $H,F_{18},F_{52},F_{66}$ we have perfect stability. For all sufficiently large $n$, the extremal graphs are precisely the blowups with optimal integer class sizes. For $H,F_{18}$ the five cliques on each side differ in size by at most one. For $F_{52}$ both components are balanced complete eight-partite graphs. For $F_{66}$ class sizes differ from their prescribed values by $O(1)$ and within each nonadjacent pair by at most one.
\end{theorem}

For $H$ and $F_{18}$ we supplement flag squares with inequalities on vertices selected by their neighborhoods on four or five roots. For instance, four vertices sampled from the same selected set span exactly one edge with probability at most $\frac{72}{125}$. The eight-vertex certificates over $\mathbb Q$ and $\mathbb Q(\sqrt{10})$ give
\[
    p(H,W)+\frac34p(F_{18},W)\le\frac6{25}
    \qquad\text{and}\qquad
    p(F_{18},W)\le\frac{20\sqrt{10}-56}{75}.
\]
The $83$ and $236$ tight graphs are exactly those in the respective constructions. In a near-extremal graph we select one representative of each clique from a random sample in which every eight-set is tight. Adjacency to the representatives recovers the partition up to $o(n^2)$ edits.

For $F_{39}$ and $F_{52}$ we first separate the larger component. In the case of $F_{39}$ we group vertices adjacent to exactly three vertices of an induced $C_4$ according to the vertex they miss. Eight-vertex inequalities give a cycle for which the four classes cover more than half the graph and require few edits. At a maximum, varying one neighborhood bounds the errors at each vertex. Pairwise changes then exclude edges to the rest of the graph and force the prescribed adjacencies within the four classes.

For $F_{52}$ we add a small positive multiple of the density of connected seven-vertex graphs containing an induced $F_{52}$. In a maximizing weighted graph, rooted densities exclude degrees in $[0.19,0.54]$. Deleting all edges between the two degree classes gives a strict gain if any are present. In the larger class, transferring weight between nonadjacent vertices forces their neighborhoods to coincide, giving a complete multipartite graph.

In both cases the larger component contains no induced $D\sqcup K_1$. To control copies in the smaller component, we prove
\[
    p(B,W)+\frac16p(F_{39},W)\le\frac5{32},
    \qquad
    p(K_5-e,W)+\frac1{12}p(F_{52},W)\le\frac{525}{1024}.
\]
If this part has proportion $t$, the coefficients of $p(D\sqcup K_1,\cdot)$ and $p(D,\cdot)$ are $t^6$ and $6t^5(1-t)$. Their ratio is at most $\frac16$ for $F_{39}$. For $F_{52}$ we have $t<0.19$, so even with the extra term the ratio is less than $\frac1{12}$. This reduces both problems to the cubic for $F_{76}$.

For the first inequality we subtract $\frac16p(F_{39},G)$ from the slack of each seven-vertex graph $G$ in the certificate of Bodn\'ar and Pikhurko~\cite{BP2026}, after complementation. Five graphs have negative slack. Since a negative average requires a vertex deletion with negative average, we extend only the negative cases. None remain on thirteen vertices. For the second inequality, convexity under weight transfers between nonadjacent vertices reduces the problem to complete multipartite graphs.

For $F_{66}$ the partition comes from a path. An eight-vertex inequality gives an induced $P_3$ whose common nonneighbors form the smaller side of a cut with few crossing edges. We then regroup the vertices by their degrees into the larger side. Rooted estimates show that deleting all crossing edges would increase the density if any were present. To count copies within a component, we apply the certificate for $P_3\sqcup 2K_1$ to the complement of the component and add further flag squares. This gives
\[
    p(D,W)+c\,p(F_{66},W)\le\frac{174}{625},
    \qquad D=\overline{P_3\sqcup 2K_1},
\]
with $c=\frac3{25}$ in general and $c=\frac{169}{200}$ when the minimum degree is at least $0.085$. We use the stronger inequality on the larger side and the first on the smaller side. Bounding the remaining copies inside the larger side reduces the problem to the same cubic.

For $H,F_{18},F_{52},F_{66}$ in \cref{thm:isolates}, we bound the loss at vertices far from every prescribed neighborhood. On the remaining vertices the loss is linear in the number of incorrect pairs, giving perfect stability.
\Needspace{19\baselineskip}
\subsubsection{A paw with an isolated vertex and a diamond with an edge}

For $J$, the paw with an isolated vertex, Even-Zohar and Linial~\cite[Table~2]{EL2015} took two disjoint balanced clique blowups of $C_4$ of proportions $y$ and $1-y$ (see \cref{fig:moregraphs}). For $F_{48}=(K_4-e)\sqcup K_2$, Zhang~\cite[Section~5.1]{Zhang2026} took two disjoint balanced complete six-partite graphs of equal order. Write $T_6(m)$ for the balanced complete six-partite graph on $m$ vertices.

\begin{theorem}\label{thm:paw-diamond}
We have
\[
    I(J)=\frac5{32}
    \qquad\text{and}\qquad
    I(F_{48})=\frac{125}{576}.
\]
Both problems are perfectly stable and the constructions above give the unique extremal graphons.

For $J$, $O((\delta+1/n)^{1/4}n^2)$ edits suffice to obtain the construction with the prescribed class sizes rounded to integers. The exponent $\frac14$ is best possible. For all sufficiently large $n$, the two components of every extremal graph have orders $yn+O(1)$ and $(1-y)n+O(1)$. In a component of order $m$ the two cliques in each opposite pair differ in size by at most one, but the totals of the two pairs differ by $\sqrt{2m}+O(1)$.

For $F_{48}$ and all sufficiently large $n$, the unique extremal graph up to isomorphism is
\[
    T_6(\lfloor n/2\rfloor)\sqcup T_6(\lceil n/2\rceil).
\]
\end{theorem}

In a clique blowup of $C_4$ every paw meets both pairs of opposite cliques, so no vertex is isolated from it. Let $a,b$ be the relative sizes of one such pair and $c,d$ those of the other. With $u=a+b$ the paw density $h$ satisfies
\[
    \frac38-h=6\Bigl(u-\frac12\Bigr)^4
        +3u(1-u)\bigl((a-b)^2+(c-d)^2\bigr).
\]
Taking four equal cliques in each component gives $h=\frac38$. The formula for $k=4$ now gives $I(J)\ge\frac5{32}$. Varying $u$ while keeping $a=b$ and $c=d$ changes degrees to first order but decreases the density only to fourth order. For a fixed component order $m$, let $s$ be the total size of one pair. After balancing within each pair, the number of paws is a constant minus $\frac14\bigl((s-m/2)^2-m/2\bigr)^2$ and a parity correction. This explains the difference between the two totals.

The quartic loss forces the constant and quadratic terms of each averaged flag square to vanish along this variation. We impose these constraints before rounding the $13$ blocks of the eight-vertex certificate over $\mathbb Q$. The $99$ tight eight-vertex graphs are precisely those in the construction. Every minimal induced obstruction to this family has at most eight vertices, so the induced removal lemma applies.

For $F_{48}$ we add to $p(F_{48},W)$ a small positive multiple of the sum of the induced densities of $P_4$, the paw, $2K_2\sqcup K_1$ and $K_7$. In a maximizing weighted graph, an eight-vertex inequality with $170$ blocks gives two disjoint triangles with no edges between them. Assigning each vertex to the triangle in which it has more neighbors and splitting ties equally gives two nearly equal sides with few crossing edges. Rooted estimates show that deleting all crossing edges gives a strict gain if any are present. Transferring weight between nonadjacent vertices on the same side then forces their neighborhoods to coincide. Thus each side is complete multipartite.

Balancing within each side and comparing the possible numbers of parts forces two equal sides with six equal parts each. The densities of $K_4-e$ and $K_2$ within either side are $\frac59$ and $\frac56$, giving $\frac{15}{32}\cdot\frac59\cdot\frac56$ for $F_{48}$. For both graphs in \cref{thm:paw-diamond}, strict losses for incorrect neighborhoods and pairs give perfect stability. For $F_{48}$ we balance the parts within each component and compare the exact counts for each pair of component orders modulo six.

\subsubsection{Five further templates}

We next consider the constructions of Bodn\'ar et al.~\cite[Conjectures~4.1 and 4.3]{BGL+2026} for $F_9,F_{19}$ and of Zhang~\cite{Zhang2026} for $F_{41},F_{42}$. For $F_9$ take two disjoint complete bipartite graphs of proportions $x$ and $1-x$ as above. The two sides have relative proportions $y$ and $1-y$. For $F_{41}$ use the same component proportions and replace each component by a balanced blowup of $C_5$ with all five classes cliques.

For $F_{42}$ take a clique partitioned into $B_1,B_2,B_3$ and four independent sets $A_1,A_2,A_3,D$. Join each $A_i$ completely to $B_i$ and $D$, with no other edges outside the clique. Give $A_i,B_i,D$ proportions $a,b,c$, respectively, where $3a+3b+c=1$. For $F_{19}$ take a blowup of $C_5$ with independent classes of proportions $z_1,\ldots,z_5$ in cyclic order.

Joining two of the three leaves adjacent to the vertex of degree four in $F_{19}$ gives $F_{40}$. Bodn\'ar et al.~\cite[Table~3]{BGL+2026} gave the numerical upper bound $0.0655364347$. To obtain our construction for $F_{40}$, replace each independent class of the $F_{19}$ blowup by two equal cliques with no edges between them. Keep all edges between consecutive classes (see \hyperlink{guide.graphs2.2}{Figure~\ref*{fig:targets}}).

\Needspace{16\baselineskip}
\begin{theorem}\label{thm:blowups}
The five constructions above are optimal. More precisely,
\begin{align*}
    I(F_9)&=\frac{25\sqrt{10}-70}{54},\qquad I(F_{41})=\frac{80\sqrt{10}-224}{375},\\
    I(F_{42})&=\max_{a,b,c}2160ab^2c(a^2+bc)\approx0.065726754455,\\
    I(F_{19})&=\max_{\mathbf z}120\sum_{i=1}^5 z_i z_{i+1} z_{i+2} z_{i+3}(z_i^2+z_{i+3}^2)\approx0.087381910951,\\
    I(F_{40})&=\frac34 I(F_{19})=0.06553643321361593749\ldots,
\end{align*}
where the maxima are over the indicated proportions and indices are taken modulo five. The optimal proportions are unique up to symmetries. For $F_9,F_{41},F_{42}$ we have perfect stability, with class sizes within $O(n\sqrt\delta+1)$ of the prescribed sizes, where $\delta$ is defined using $p(F,\cdot)$. For $F_{19}$ and $F_{40}$ every asymptotically extremal graph is within $o(n^2)$ edits of the corresponding optimal blowup. For $F_{40}$ the optimal blowup $U_{40}$ is the unique extremal graphon and every graphon $W$ satisfies
\[
    \delta_1(W,U_{40})=O\bigl(\sqrt{I(F_{40})-p(F_{40},W)}\bigr).
\]
\end{theorem}

For $F_{42}$ the middle disk in \cref{fig:targets} represents $D$, and $(a,b,c)\approx(0.063514,0.162687,0.321396)$. For $F_{19}$ and $F_{40}$ we obtain $\mathbf z\approx(0.395072,0.114119,0.189303,0.218049,0.083456)$.

For $F_{19}$ we isolate the stationary point in four free coordinates using rational intervals. To round the matrices we set the slacks of the graphs occurring in the construction equal to zero. The distribution of these graphs and its derivatives in the free coordinates give linear dependencies among the equations. After deleting the dependent equations, interval arithmetic certifies an invertible minor and bounds the corrections needed to preserve positive semidefiniteness.

For the first three graphs in \cref{thm:blowups}, the eight-vertex certificates have $25$, $138$ and $278$ tight graphs, respectively. To use the perfect stability criterion in~\cite[Theorem~2.3]{BGL+2026}, we add one common root and average over its deletion. A nine-vertex graph is now tight precisely when all nine deletions are tight. Checking the one-vertex extensions shows that each such graph occurs in the corresponding construction. In each case a fixed induced subgraph distinguishes all classes, and deleting any class decreases the maximum. The class size estimate follows as in \cref{thm:seven}.

For $F_{19}$ the certificate determines the distribution on the $41$ tight eight-vertex graphs. In particular, an induced $C_5$ occurs with positive density. Relative to this cycle each additional vertex has one of five possible neighborhoods, and the two-vertex extensions determine all edges between the classes. The probabilities that two or three further vertices have identical neighborhoods on the cycle give $\sum z_i^2$ and $\sum z_i^3$. Together with the densities of $P_4$ and $C_5$ these determine the five proportions. The edge density distinguishes the optimal cyclic order from the other eleven.

To see where the factor $\frac34$ comes from, observe that in every copy of $F_{19}$ in the five-cycle blowup the three leaves at the vertex of degree four lie in one class. If we split that class into two cliques in proportions $t$ and $1-t$, the three leaves span exactly one edge with probability $3t(1-t)\le\frac34$. Checking the $160$ multisets of clique labels that induce $F_{40}$ shows that every copy arises this way. Thus equal splits are optimal for fixed $\mathbf z$, and the two problems have the same optimal weights.

Let $L=\frac34 I(F_{19})$. A flag algebra certificate with $169$ blocks gives an upper bound of $L+10^{-27}$ on all $12\,346$ eight-vertex graphs. For the $12\,089$ graphs that cannot occur in the construction, the bound is below $L-5\cdot10^{-6}$. Thus a sample of eight vertices from a maximizing graphon $W$ induces one of these graphs with probability less than $2\cdot10^{-22}$.

Rooting at $F_{40}$ distinguishes eight cliques and leaves one pair unresolved. The extension counts give $p(C_5,W)>1/2000$. We can therefore root at an induced $C_5$ to distinguish all ten cliques. Each class sees both neighbors of its representative on the cycle. Adjacency to the representative separates the two cliques. The bound on exceptional samples gives a partition with few incorrect pairs. A one-vertex variation puts almost every neighborhood close to one of the ten prescribed neighborhoods. Correcting any remaining set of pairs of positive measure would then increase the density. Near the optimum the loss is at least linear in the proportion of incorrect pairs and quadratic in the deviations of the weights. This gives the square-root bound.

\materials{\files{p3isolates}{$P_3\sqcup2K_1$}, \files{f76}{$F_{76}$}, \files{f18}{$H,F_{18}$}, \files{f39}{$F_{39}$}, \files{f52}{$F_{52}$}, \files{f66}{$F_{66}$}, \files{paw-isolate}{$J$}, \files{f48}{$F_{48}$}, \files{six}{finite blowups}, \files{f19-23-67}{$F_{19}$}, \files{f40}{$F_{40}$}.}

\Needspace{18\baselineskip}
\subsubsection{A diamond with a pendant path}\label{sec:f63}

Attach a path of length two to a vertex of degree three in a diamond $K_4-e$. The resulting graph is $F_{63}$. Bodn\'ar et al.~\cite[Table~3]{BGL+2026} reported the numerical upper bound $0.0905122900$. The extremal construction is a blowup of a $K_5$ and a $K_4$ joined by a matching of size four (\hyperlink{guide.graphs3.2}{Figure~\ref*{fig:targets}}).

Replace each vertex by an independent set and join two sets completely if the corresponding vertices are adjacent. Give each matched vertex of the $K_5$ weight $a$, each vertex of the $K_4$ weight $b$ and the unmatched vertex weight $c$, where $4a+4b+c=1$. Denote the resulting graphon by $U_{a,b,c}$. In an induced diamond the two triangles come from the same clique and the two nonadjacent vertices lie in the same class. The path crosses a matching edge and ends in a class with no neighbors in the diamond. Counting these choices gives
\[
 p(F_{63},U_{a,b,c})=8640ab^2\big(a^3+a^2c+ab^2+ac^2+b^2c\big).
\]
At the optimum, $t=b/a$ is the unique root in $(1.50826,1.50827)$ of
\[
 6t^7-18t^6+14t^5+47t^4-150t^3+184t^2-126t+39=0.
\]
The corresponding weights are
\[
 a=-\frac{16t^3-26t^2+26}{2t^5-86t^4+48t^3+119t^2-122t-91},
 \qquad b=ta,\qquad c=1-4a-4b.
\]

\Needspace{7\baselineskip}
\begin{theorem}\label{thm:f63}
For the weights above, $U_*=U_{a,b,c}$ is the unique extremal graphon for $F_{63}$. We have
\[
 I(F_{63})=p(F_{63},U_*)=0.08991073600177990580\ldots
\]
and, for every graphon $W$, $\delta_1(W,U_*)=O\big(\sqrt{I(F_{63})-p(F_{63},W)}\big)$.
\end{theorem}

For the stability argument, extend the $K_4$ to a $K_5$ and complete the matching. This gives the $2\times5$ rook graph, with the cliques as rows and the matched pairs as columns. The extra vertex has weight zero in $U_*$. Let $L=p(F_{63},U_*)$ and let $\delta(W)$ be the minimum edit distance from $W$ to a blowup of this graph with arbitrary weights. Up to symmetry, there are $15\,120$ ways to order the ten weights. Bounding the density polynomial on each of the corresponding simplices gives the unique optimum $U_*$. To extend this to nearby graphons we maximize $p(F_{63},W)+10^{-4}\delta(W)$ subject to $\delta(W)\le10^{-5}$. Comparing the gains and losses from correcting neighborhoods gives
\[
 \delta(W)\le 10^{-5}\quad\Longrightarrow\quad p(F_{63},W)+10^{-4}\delta(W)\le L.
\]

It remains to show that every maximizer $W$ of $p(F_{63},W)$ lies in this neighborhood. We use three graphs absent from all blowups of the rook graph. Recall that $J$ is a paw and an isolated vertex. Let $B$ be $K_5$ with two incident edges removed and put
\[
 Q=p(J,W)+\tfrac32 p(B,W)+p(2K_3,W).
\]
Mark three vertices. By maximality, joining the first to exactly those vertices adjacent to at least two of the three cannot increase its expected contribution to $p(F_{63},W)$. We use seven such comparisons in eight flag algebra inequalities on eight vertices. Each bounds a multiple of $Q$ plus a linear combination of the deviations of the edge, induced $P_3$ and triangle densities from fixed rational values. The $48$ seven-vertex certificates give two-sided bounds on the three coefficients in each inequality. For each sign pattern of the deviations, we take a convex combination that makes all three terms nonnegative. This leaves $0.004Q<10^{-14}$, so $Q<2.5\cdot10^{-12}$.

Let $R$ consist of a $K_4$ and a $K_3$ joined by a matching of size three. A seven-vertex flag inequality gives $p(R,W)>0.00422195$. Place the two cliques in different rows with matched vertices in the same column. Adjacencies to these seven vertices distinguish the ten cells. Assign a vertex with an unrecognized pattern to a uniformly random cell. Counting errors over the $2^{15}$ possible extensions by two vertices gives
\[
 \delta(W)\le\frac{7Q}{p(R,W)}<4.15\cdot10^{-9}.
\]
Since $p(F_{63},W)\ge L$, the local bound forces $\delta(W)=0$ and hence $W=U_*$. By compactness and uniqueness, near maximizers are close to $U_*$ in cut distance. This also holds in edit distance since $W-U_*$ has constant sign on each of the $9^2$ blocks of $U_*$. The local bound controls the cost of correcting adjacencies, and the quadratic loss from changing the weights gives the square-root bound.

\materials{\files{f63}{A diamond with a pendant path}.}

\Needspace{7\baselineskip}
\subsection{Quasirandom pairs}\label{sec:random}

In the next six examples the extremal graphon is unique. On pairs of classes with edge probability strictly between zero and one, we measure the discrepancy over all cuts.

The five constructions in~\cite[Conjectures~4.2, 4.4, 4.6, 4.9 and 4.11]{BGL+2026} have pairs of classes $A,B$ with edge probability $q\in(0,1)$. Such a pair is \emph{quasirandom} if
\[
    \max_{S\subseteq A,\,T\subseteq B}\big|e(S,T)-q|S||T|\big|=o(n^2),
\]
where $e(S,T)$ counts edges between $S$ and $T$. The dashed lines in \cref{fig:targets} indicate quasirandom pairs. All unspecified probabilities are zero.

For $F_{11},F_{20},F_{57}$ take a clique of proportion $b$ and an independent set of proportion $1-b$, with edge probability $q$ between them. For $F_{23}$ take two disjoint balanced bipartite graphs of proportions $x$ and $1-x$, with edge probabilities $p$ and $q$ between their respective sides. For $F_{67}$ take four classes $A_0,A_1,B_0,B_1$ of proportions $b,b,\frac12-b,\frac12-b$. Make $A_0\cup A_1$ a clique and $B_0,B_1$ the sides of a complete bipartite graph. Give the pairs $A_0,B_1$ and $A_1,B_0$ edge probability $q$.

\Needspace{15\baselineskip}
\begin{theorem}\label{thm:random}
For each $F$ below the maximum of $p(F,W)$ in the corresponding family is $I(F)$, and the maximizer is the unique extremal graphon. The values and parameters are approximately
\begin{center}
\begin{tabular}{@{}ccl@{}}
\toprule
$F$ & $I(F)$ & Parameters\\
\midrule
$F_{11}$ & $0.126583110512$ & $(b,q)\approx(0.492901,0.121150)$\\
$F_{20}$ & $0.054320698232$ & $(b,q)\approx(0.473210,0.262633)$\\
$F_{57}$ & $0.129787276825$ & $(b,q)\approx(0.666005,0.126425)$\\
$F_{23}$ & $0.111621257873$ & $(x,p,q)\approx(0.146063,0.832503,0.796813)$\\
$F_{67}$ & $0.039089437510$ & $(b,q)\approx(0.237293,0.468005)$\\
\bottomrule
\end{tabular}
\end{center}
Every asymptotically extremal sequence admits partitions with the indicated limiting proportions, $o(n^2)$ errors on the prescribed complete and empty pairs, and quasirandomness on the remaining pairs.
\end{theorem}

For $F_{11},F_{20},F_{57}$ put $h=\delta+1/n$, with $\delta$ defined using $p(F,\cdot)$. The error in the clique proportion, the number of incorrect pairs within classes and the cut discrepancy are $O(\sqrt h)$, $O(\sqrt h\,n^2)$ and $O(h^{1/16}n^2)$, respectively.

The certificates determine the eight-vertex distribution. For the first three cases in \cref{thm:random}, the flag products give $554$ independent equations on the probabilities of the $557$ tight graphs. Adding the four-vertex distribution from the empty root gives rank $557$. For $F_{23},F_{67}$ the ranks are $303$ and $999$.

The first four moments of the degree $d$ determine its two possible values in each extremal graphon. Indeed, if the predicted degrees are $d_1,d_2$, the mean of $(d-d_1)^2(d-d_2)^2$ is zero. The linear function $(d-d_2)/(d_1-d_2)$ now distinguishes the two classes. For $F_{11},F_{20},F_{57}$, counting four-cycles with two vertices in each class forces the bipartite part to be constant. The quantitative estimate follows by bounding the same four-cycle integral after subtracting $q$. 

For $F_{67}$ the two degree classes induce a clique and a balanced complete bipartite graph, and a triangle count forces almost every clique vertex to have neighbors on just one side of the bipartition. The same four-cycle argument then applies to each allowed pair. 

For $F_{23}$ the degree classes are the two components. In each component the fourth and sixth spectral moments, together with regularity and triangle-freeness, force the only nonzero eigenvalues to be the relative degree and its negative. This gives the balanced bipartition and the constant cross density.

\materials{\files{six}{Split graphs}, \files{f19-23-67}{four-class constructions}.}

The graph $J$ from \cref{thm:paw-diamond} appears again in $F_{33}=\overline J\sqcup K_1$. Bodn\'ar et al.~\cite[Table~3]{BGL+2026} reported the numerical upper bound $0.0759651323$. Zhang~\cite[Section~5.3]{Zhang2026} obtained the lower bound $0.0757017270$ from a six-part construction.

Take classes $A,B,C,D,E$ of masses $a,b,c,c,e$, respectively, where $a,b,c,e\ge0$ and $a+b+2c+e=1$. Make $A$ a clique, join $A,C,D$ pairwise completely and give $AB$ edge probability $q\in[0,1]$. Leave all other pairs empty. Write $U$ for this graphon.

Inside $E$ put the complement of the extremal graphon for $J$. Thus we join two parts $E_1,E_2$ of relative masses $(3\pm\sqrt3)/6$, each a balanced blowup of $2K_2$ with independent classes. In the resulting graphon $W$ (see \hyperlink{guide.graphs2.2}{Figure~\ref*{fig:targets}}) every new copy has $\overline J$ in $E$ and the isolated vertex outside. Hence
\[
 p(F_{33},W)=p(F_{33},U)+6e^5(1-e)I(J)=p(F_{33},U)+\frac{15}{16}e^5(1-e).
\]

\begin{theorem}\label{thm:f33}
We have $I(F_{33})=\max p(F_{33},W)=0.075964192686636139\ldots$, where $W$ ranges over the family above. The maximizing parameters are unique and satisfy
\[
 (a,b,c,e,q)\approx(0.245753,0.305330,0.187654,0.073609,0.550743).
\]
The corresponding graphon $W_*$ is the unique extremal graphon. Every graphon $V$ satisfies
\[
 \delta_\square(V,W_*)=O\bigl((I(F_{33})-p(F_{33},V))^{1/4}\bigr),
\]
where $\delta_\square$ denotes the cut distance. The exponent $\frac14$ is best possible.
\end{theorem}

In an extremal graphon, rooted flag inequalities restrict almost every degree to $(0.77,1]$, $(0.415,0.45)$ or $[0,0.25)$. Write $A,M,L$ for the corresponding sets. An induced four-cycle suggests a bipartition of $M$. Counting gains and losses under edge changes shows that $M$ is bipartite and $ML$ is empty.

The main difficulty is to split $L$ into $B$ and $E$. Deleting all edges inside $L$ may destroy copies of $\overline J$. The slack in a certificate for $J$ gives the stronger inequality
\[
 p(\overline J,V)+\frac{27}{125}p(F_{33},V)\le\frac5{32}.
\]
We sample vertices of $A$ and group vertices of $L$ by their first sampled neighbor, keeping the rest together. Within each group we apply the inequality with weights depending on the degrees into $A$. For copies meeting several groups we count edges whose ends a sampled vertex separates.

Two further flag inequalities bound degrees in $L$ and triangles with one vertex in $A$ and two in $L$. Each uses $5\,096$ rooted types and passes $156$ coefficients to a check on all $12\,346$ eight-vertex graphs. For a path of length two in $L$, the common neighbors of its ends in $A$ let us bound the losses from both edges together. Rational interval estimates then force $AM$ to be complete and every edge of $L$ to lie in $E\coloneqq\{x\in L\colon d_A(x)=0\}$. Thus $B=L\setminus E$ is independent and $E$ is separated from the rest.

The remaining estimates force $A$ to be a clique and $M$ to be balanced complete bipartite. Common neighborhood counts force $AB$ to be constant, and equality in the five-vertex bound determines $E$. Bernstein coefficients localize the maximum to one box where the Hessian is negative definite.

Near $W_*$ the deficit controls the four-cycle integral on $AB$ after subtracting the mean, hence the fourth power of the cut norm. Compactness and uniqueness extend the estimate to all graphons. For sharpness, replace the optimal $q$ on $AB$ by $q+s\phi(x)\psi(y)$, where each function takes the values $\pm1$ equally often. Terms of orders one to three vanish since every bipartite graph with one to three edges has a leaf. The cut distance is of order $|s|$ since degrees distinguish $A$ and $B$ from the other classes.

\materials{\files{f33}{The twelve-part construction for $F_{33}$}.}

\subsection{Recursive constructions}\label{sec:recursive}

For three of the next six graphs we repeat the construction inside some classes and for the other three we repeat it inside every class. In both cases the main difficulty is to find the first partition of an arbitrary extremal graphon.

For $F_{22},F_{34},F_{62}$ we use the constructions of Bodn\'ar et al.~\cite[Conjectures~4.5, 4.8 and 4.10]{BGL+2026}, with the proportions determined by Zhang~\cite[Theorem~3.1]{Zhang2026}.

Put $r=2$ for $F_{22}$ and $r=3$ for $F_{34},F_{62}$. Let $a$ be the unique root of $2ra^6-3ra+1=0$ in $(0,\frac1r)$ and put $b=\frac1r-a$. Take classes $R_1,\ldots,R_r$ of proportion $a$ each and $T_1,\ldots,T_r$ of proportion $b$ each. Join distinct $R$-classes completely and join $R_i$ to $T_j$ completely if $i\ne j$. There are no other edges between classes. Each $T_i$ is independent for $F_{22},F_{34}$ and a clique for $F_{62}$. Repeat the construction inside each $R_i$.

For the three balanced constructions, Zhang~\cite[Conjectures~6.3 and~6.5]{Zhang2026} proposed the Petersen graph for both the tree $F_{26}$ and the five-cycle with a pendant edge $F_{47}$, and the $3\times3$ rook graph for $F_{74}$. Kyzlasov~\cite{Kyzlasov2026} independently found the Petersen construction for $F_{26}$. The Petersen graph joins disjoint two-subsets of $\{1,\ldots,5\}$. The rook graph joins cells in the same row or column. In each case the top-level classes have equal measure.

\Needspace{8\baselineskip}
\begin{theorem}\label{thm:recursive}
With $a,b$ as above for the corresponding value of $r$, we have
\begin{align*}
    I(F_{22})&=60a^2b^3\approx0.061731041964, & I(F_{26})&=I(F_{47})=\frac{480}{11111},\\
    I(F_{34})&=I(F_{62})=480a^2b^3\approx0.065031104299, & I(F_{74})&=\frac{360}{7381}.
\end{align*}
Each construction gives the unique extremal graphon. Every asymptotically extremal graph is within $o(n^2)$ edits of the corresponding construction with class sizes rounded at each step.
\end{theorem}

We count copies according to the first level at which their vertices fall into different classes. Call a copy meeting several classes \emph{mixed} (see \cref{fig:recursive}). A mixed $F_{22}$ has one center in each $R_i$ and two leaves in each $T_i$. A mixed $F_{34}$ or $F_{62}$ uses $R_i,R_j$ once each for $i\ne j$, all three $T$-classes and a second vertex in $T_i$ or $T_j$. Summing over the levels gives $180a^2b^4/(1-2a^6)$ and $2160a^2b^4/(1-3a^6)$, respectively.
\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round,
    terminal/.style={draw=ink,fill=ink!3,line width=.64pt},
    branch/.style={draw=ochre!90!black,fill=ochre!22,line width=.64pt},
    selected/.style={draw=sample,line width=1pt}]
  \foreach \x/\sign/\i/\j in {-1.53/-1/1/2,1.53/1/2/1}{
    \draw[terminal] (\x,.06) circle (.49);
    \node at (\x,-.71) {$T_{\i}$};
    \coordinate (r\j) at ({.51*\sign},.06);
    \draw[branch] (r\j) circle (.30);
    \node at ({.51*\sign},-.56) {$R_{\j}$};
    \foreach \s in {-1,1}{
      \draw[selected] (\x,{.06+.24*\s})--(r\j);
      \fill[sample] (\x,{.06+.24*\s}) circle (2.36pt);}}
  \draw[selected] (r1)--(r2);
  \foreach \i in {1,2}\fill[sample] (r\i) circle (2.36pt);
  \node at (0,-1.66) {$F_{22}$};
  \foreach \dx/\F in {5.18/34,10.36/62}{
    \begin{scope}[xshift=\dx cm]
      \coordinate (u) at (-.74,.03);\coordinate (v) at (.74,.03);
      \coordinate (t) at (0,1.04);\coordinate (w) at (-1.61,-.71);
      \coordinate (a) at (1.41,-.86);\coordinate (b) at (1.78,-.56);
      \draw[terminal] (t) circle (.40) (w) circle (.40) (1.595,-.71) circle (.46);
      \foreach \p in {u,v}\draw[branch] (\p) circle (.30);
      \draw[selected] (t)--(u)--(v)--(t) (w)--(u) (a)--(v)--(b);
      \ifnum\F=62 \draw[selected] (a)--(b);\fi
      \foreach \p in {u,v,t,w,a,b}\fill[sample] (\p) circle (2.36pt);
      \foreach \x/\y/\lab in {-.55/-.51/R_1,.55/-.51/R_2,1.59/.04/T_1,-1.59/.04/T_2,.80/1.12/T_3}
        \node at (\x,\y) {$\lab$};
      \node at (0,-1.66) {$F_{\F}$};
    \end{scope}}
\end{tikzpicture}
\caption{Mixed copies at the first split, showing only occupied classes. The two vertices in $T_1$ are nonadjacent for $F_{34}$ and adjacent for $F_{62}$.}
\label{fig:recursive}
\end{figure}
In each of $F_{26},F_{47},F_{74}$ every set of two to five vertices has an outside vertex adjacent to some but not all of them. Thus a mixed copy uses six distinct classes. If the base graph has $m$ vertices and $N$ such copies, the density $L$ of its iterated balanced blowup satisfies
\[
 L=\frac{6!N}{m^6}+\frac{m}{m^6}L,
 \qquad L=\frac{6!N}{m^6-m}.
\]
The second term accounts for six points in a common class. The Petersen graph has $60$ copies of each of $F_{26}$ and $F_{47}$. In the rook graph the triangle of $F_{74}$ fills a row or column. For a row, choose one further cell in each column, using both remaining rows. This gives $6(2^3-2)=36$ copies.

\paragraph{Finding the first partition.}
Eriksson~\cite{Eriksson2026} showed that the standard eight-vertex flag algebra bound exceeds $\frac{480}{11111}$ for both $F_{26}$ and $F_{47}$. Following Bodn\'ar, Le\'on, Liu, and Pikhurko~\cite{BLLP}, we use eight vertices to find a partition of an extremal graphon $W$. An \emph{error} is a pair violating a prescribed adjacency or nonadjacency. Pairs within a recursive class are left unspecified. Balancing the classes also matters, since a partition with most vertices in just one recursive class could otherwise have very few errors. Put
\[
    \Psi\coloneqq e+s,\qquad e\coloneqq\tfrac12\Pr(\text{two random points form an error}),\qquad s\coloneqq\sum_i(x_i-u_i)^2,
\]
where $\mathbf x=(x_i)_i$ records the class proportions and $\mathbf u=(u_i)_i$ is a reference vector. Take $u_i=\frac1{3r}$ on $R$-classes and $u_i=\frac2{3r}$ on $T$-classes. For the Petersen and rook graphs take $u_i=\frac1{10}$ and $u_i=\frac19$, respectively.

Label a random induced copy of $F$ as in a mixed copy, retaining only a $P_4$ for the double star. Assign each new vertex to the class giving the fewest discrepancies with the roots, ignoring unspecified pairs and breaking ties in a fixed order. For the double star also ignore the root in the proposed class. Two further vertices test for an error, and their classes $i,j$ give an unbiased estimate $\mathbf1_{\{i=j\}}-u_i-u_j+\sum_k u_k^2$ of the second term. For $F_{26},F_{47}$ and $F_{74}$ the certificates bound $\mathbb E[\Psi]$ by $0.000647$, $0.000020$ and $0.000050$, respectively. For $F_{22}$ the edge density exceeds $0.29$.

\paragraph{Correcting the errors.}
To control the errors at individual vertices, minimize $\Psi$ over fractional assignments and use an extra uniform coordinate to realize the partition. Fix a vertex and sample five others. The probability of obtaining $F$ is at most $I(F)$ for any neighborhood of the fixed vertex, since otherwise adding a small class with this neighborhood increases the density to first order. The average is $I(F)$, so almost every vertex attains equality. Comparing its neighborhood with each prescribed one gives polynomial inequalities in its degrees into the classes and their sizes. Together with the minimality of $\Psi$, these bound the error probability at almost every vertex by $0.0165$ for $F_{47}$ and $0.065$ for $F_{74}$.

Correct all errors to obtain $W^*$. For the double star we bound the number of lost copies by exposing a matching of errors and using the vertex bound along a forest. In the other cases we interpolate linearly between $W$ and $W^*$. The derivative compares the two choices for one erroneous pair after sampling four more vertices. Except for $F_{26}$ we obtain $p(F,W^*)-p(F,W)\ge\frac7{100}e$, so extremality forces $e=0$.

For $F_{26}$ the initial bound on $\Psi$ is too weak for this argument. We use a second eight-vertex inequality to bound a weighted sum of the induced densities of $P_6$, the bull and the house. None occurs in the iterated Petersen blowup. Deleting an edge of the Petersen graph creates twelve induced copies of $P_6$, while adding an edge creates four copies of $P_6$, six bulls and two houses. Comparing a vertex with each of the ten prescribed neighborhoods on the same sample of five other vertices bounds its error probability by $0.179$ almost everywhere. This controls how often a second error destroys one of these copies. We obtain $e<0.000110$ and $s<0.000029$. Since $e+s<0.000150$, the gain from correcting the errors together with the loss due to unequal class sizes forces $e=s=0$.

\paragraph{Iterating the construction.}
Once the errors have been eliminated, every copy is mixed or lies in a single recursive class. Writing $A(\mathbf x)$ for the probability of a mixed copy and summing over recursive classes $R$, we get
\[
    I(F)=A(\mathbf x)+\sum_R x_R^6 p(F,W[R])\le A(\mathbf x)+I(F)\sum_R x_R^6.
\]
Repeating the partition attains $A(\mathbf x)/(1-\sum_R x_R^6)$, so equality holds and each $W[R]$ is extremal. Zhang~\cite{Zhang2026} gives the unique optimal proportions for $F_{22},F_{34},F_{62}$. For $F_{47}$ and $F_{74}$, expand $L(1-\sum_R x_R^6)-A(\mathbf x)$ in successive differences of the ordered proportions, where $L$ is the balanced density. For the rook graph all coefficients are nonnegative in all $5\,040$ orders up to symmetry. For the Petersen graph we use AM--GM to absorb the negative terms. In both cases equality for positive proportions forces balance.

After $k$ steps only a fraction $(\sum_R x_R^2)^k$ of pairs remains undetermined. On each prescribed rectangle the limit is zero or one, so cut convergence implies edit convergence there. Let $k\to\infty$ to obtain \cref{thm:recursive}.

\materials{\files{f22}{Double star}, \files{f34-62}{six classes}, \files{f26}{Petersen tree}, \files{f47}{pendant edge}, \files{f74}{rook graph}.}

\Needspace{17\baselineskip}
\subsection{Induced paths}\label{sec:paths}

Let $N_t(G)$ count the $t$-sets inducing $P_t$ and let $M_t(n)$ be its maximum over graphs of order $n$. A \emph{module} is a vertex set to which each outside vertex is complete or anticomplete. For $t\ge4$, a proper module in $P_t$ has size at most two by connectivity and the degree bound, and no pair is a module. Thus in a blowup of a graph $B$ of order $m\ge2$, each induced $P_t$ lies in one class or meets $t$ distinct classes. The limiting density $L$ in the iterated balanced blowup satisfies
\[
 L=\frac{t!\,N_t(B)}{m^t}+\frac{L}{m^{t-1}},
 \qquad\text{so}\qquad L=\frac{t!\,N_t(B)}{m^t-m}.
\]

Taking $B$ extremal gives $M_t(m)\le I(P_t)(m^t-m)/t!$. For $t=k-1$, Exoo~\cite{Exoo1986} took $B=C_k$. Deleting any vertex leaves a path, giving $L=(k-1)!/(k^{k-2}-1)$. Li, Liu and Zhang~\cite[Theorem~1.2]{LLZ2026} proved that this bound is sharp for all sufficiently large $k$. We prove it for $k=8,9$ (see \cref{fig:moregraphs}).

\begin{theorem}\label{thm:paths}
We have
\[
  I(P_7)=\frac{7!}{8^6-1}=\frac{80}{4161}
  \qquad\text{and}\qquad
  I(P_8)=\frac{8!}{9^7-1}=\frac{5040}{597871}.
\]
For $k\in\{8,9\}$ the unique extremal graphon for $P_{k-1}$ is the iterated balanced blowup of $C_k$. If $|V(G_n)|=n$ and $p(P_{k-1},G_n)\to I(P_{k-1})$, then $o(n^2)$ edits suffice to turn $G_n$ into this construction.
\end{theorem}

Let $W$ maximize the path density. Write $r\coloneqq p(P_{k-1},W)$ and $c\coloneqq p(C_k,W)$. Flag algebra certificates give $r\le A+Bc$ with $A<L$ and $B>0$. Since $r\ge L$, we have $c>0$ and $r/c\le BL/(L-A)$. For $P_7$ we obtain $r/c<8.173$ using eight and ten vertices, and for $P_8$ we obtain $r/c<9.18$ using eight and nine vertices.

Sample an induced $C_k$ with a uniformly chosen cyclic ordering. Assign a new point to class $i$ if it can replace vertex $i$, that is, if its neighbors on the cycle are $i-1,i+1$ and possibly $i$. These events are disjoint. Given the cycle, let $a_i$ be the probability of assignment to class $i$ and put $z\coloneqq1-\sum_i a_i$. Deleting vertex $i$ samples an induced path with probability proportional to its chance $a_i$ of closing to a cycle. Thus $\mathbb E[1/a_i]\le r/c$ and
\[
   \mathbb E\left[z+\sum_{i=1}^k\frac{(a_i-1/k)^2}{a_i}\right]
   =\frac{1}{k^2}\sum_{i=1}^k\mathbb E[1/a_i]-1
   \le \frac{r}{kc}-1.
\]

A pair in distinct classes is incorrect if its adjacency disagrees with the cycle. For $P_7$ a ten-vertex certificate bounds the expected proportion of incorrect pairs. For $P_8$ we compare single and double replacements on the cycle. In both cases we obtain a partition with few incorrect pairs and few unassigned points.

After minimizing a cost that penalizes both errors, we count cycles by the number of unassigned vertices and the maximum size of a matching of incorrect pairs. For a fixed unassigned point, sample one representative per class and record its neighbors among them. We bound several counts jointly since the distribution of this record is the same in each.

If no partition satisfies the local bound on the errors, we obtain $\frac{k^k c}{k!}<\frac{8000}{8173}$ for $k=8$ or $\frac{k^k c}{k!}<\frac{50}{51}$ for $k=9$. Both contradict $r\ge L$ and the bounds on $r/c$. Comparing the paths gained and lost by correcting the errors now forces a balanced cyclic partition with no errors.

Replacing the graphon inside a class leaves all mixed copies unchanged. Thus each class is extremal and $r=L$. After $d$ steps only a fraction $k^{-d}$ of pairs remains undetermined. As in \cref{sec:recursive}, this gives uniqueness and edit stability.

\materials{\files{paths/p7}{$P_7$}, \files{paths/p8}{$P_8$}.}

\Needspace{18\baselineskip}
For $P_6=F_{30}$ the iterated seven-cycle gives $\frac{120}{2801}$, the optimum for the \hyperref[sec:directed-six]{directed path}. Zhang~\cite[Section~5.2]{Zhang2026} improved this bound using the $60$ induced copies of $P_6$ in the pentagonal prism $C_5\square K_2$. This gives $480/11111$, as for $F_{26}$ and $F_{47}$ in \cref{thm:recursive}. Label the cycles of the prism $01234$ and $56789$ and join $i$ to $i+5$ for $0\le i\le4$ (see \cref{fig:prism}). Let $U$ be the iterated balanced blowup of the prism.

\begin{theorem}\label{thm:prism}
The unique extremal graphon for $P_6$ is $U$. We have
\[
 I(P_6)=\frac{6!\cdot60}{10^6-10}=\frac{480}{11111}
 \qquad\text{and}\qquad
 \delta_1(W,U)\le 130\,000\bigl(I(P_6)-p(P_6,W)\bigr)^{1/5}.
\]
Here $W$ is any graphon and the exponent $\frac15$ is sharp. For an asymptotically extremal sequence, $o(n^2)$ edits suffice to obtain recursively balanced blowups of the prism.

For $n=10m+r\ge10^{10}$ with $0\le r<10$, the extremal graphs are precisely the prism blowups with sizes as in \cref{fig:prism} up to symmetry and each class extremal for its order.
\end{theorem}

\begin{figure}[H]
\centering
\begin{tikzpicture}[line join=round,line cap=round,font=\small]
  % Outer vertices 0,...,4 and their matched inner vertices 5,...,9.
  \newcommand{\prismvertices}{%
    \foreach \i [evaluate=\i as \j using int(\i+5)] in {0,...,4}{
      \coordinate (p\i) at ({198-72*\i}:1.40);
      \coordinate (p\j) at ({198-72*\i}:.67);
    }}
  \newcommand{\prismedges}[1]{%
    \draw[#1] (p0)--(p1)--(p2)--(p3)--(p4)--cycle
              (p5)--(p6)--(p7)--(p8)--(p9)--cycle;
    \foreach \i [evaluate=\i as \j using int(\i+5)] in {0,...,4}
      \draw[#1] (p\i)--(p\j);}
  % For each remainder, show the unique orbit of the larger classes.
  \foreach \r/\larger in {0/{},1/{0},2/{0,7},3/{0,1,8},4/{0,1,7,8},5/{0,1,2,8,9},
                          6/{0,1,2,5,8,9},7/{0,1,2,3,5,8,9},8/{0,1,2,3,5,6,8,9},9/{0,1,2,3,4,5,6,7,8}}{
\begin{scope}[shift={({3.07*mod(\r,5)},{-3.32*floor(\r/5)})}]
      \begin{scope}[scale=.796]
        \prismvertices
        \prismedges{draw=ink!90,line width=.62pt}
      \end{scope}
\foreach \i in {0,...,9}
        \node[circle,class disk,minimum size=10.2pt,inner sep=0pt,font=\scriptsize] at (p\i) {$\i$};
      \ifnum\r>0
        \foreach \i in \larger
          \node[circle,draw=sample,fill=sample,text=white,minimum size=10.2pt,inner sep=0pt,font=\scriptsize] at (p\i) {$\i$};
      \fi
      \node at (0,-1.60) {$r=\r$};
    \end{scope}
  }
\end{tikzpicture}
\caption{Optimal prism blowups for $n=10m+r\ge10^{10}$, up to symmetry. Filled vertices denote classes of size $m+1$ and open vertices classes of size $m$.}
\label{fig:prism}
\end{figure}

For nearly extremal $W$, $28$ eight-vertex flag inequalities yield six roots. Assign a point to class $i$ if its adjacencies to the designated roots match row $i$ of the prism outside position $i$.

We count paths with zero or one unassigned point in the same optimized partition. This preserves cancellations between terms for incorrect pairs sharing a vertex. Writing $x_i$ for the class proportions and $p_i$ for the path densities inside them, we obtain $x_i<0.11$ and
\[
 p(P_6,W)\le\frac{480}{11111}\left(1-\sum_i x_i^6\right)+\sum_i x_i^6p_i-E,
\]
where $E$ is at least a positive constant times the sum of the incorrect pair density, the unassigned proportion and the squared deviations from balance. Since $p_i\le I(P_6)$, taking the supremum gives the upper bound. Equality forces a balanced partition with no errors and each class extremal.

The path deficit inside a class of mass $x$ has weight $x^6$ and the edit distance has weight $x^2$. Iterating and applying Cauchy--Schwarz to classes of comparable mass gives the exponent $\frac15$. Stopping at depth $d$ with independent classes lowers the path density by $I(P_6)10^{-5d}$ and the edge density by $10^{-d}/3$.

We have $M_6(n)=2(n^6-n)/33333$ exactly when $n=10^d$. The unique extremal graph then is the $d$-fold lexicographic power of the prism. Indeed, at equality the $n$ classes of the iterated blowup are modules in $U$. Since the prism has no nontrivial modules, each must be a whole part at some depth.

For $n\ge10^{10}$, rounding gives $I(P_6)-6!M_6(n)/n^6\le0.9/n^2$. The estimates above then imply that correcting any remaining errors between classes would increase the path count. Expanding about equal sizes leaves $25\,373$ integer vectors to check. For $r=2$ the larger classes are at distance three.

\materials{\files{paths/p6}{Six-vertex path}.}

\Needspace{14\baselineskip}
For $P_5$, Even-Zohar and Linial~\cite[Table~2]{EL2015} improved the cycle bound $\frac{24}{259}$ to $\frac{1968}{20995}$. We use the Johnson graph $J(6,3)$ on the triples of $[6]$. Two triples are adjacent if they share two elements. The graph has $20$ vertices and $2520$ induced copies of $P_5$.

\begin{theorem}[with Wanfang Chen]\label{thm:johnson}
The iterated balanced blowup of $J(6,3)$ is the unique extremal graphon for $P_5$, and
\[
 I(P_5)=\frac{5!\cdot2520}{20^5-20}=\frac{720}{7619}.
\]
For $n\ge10^{14}$ every extremal graph is a blowup of $J(6,3)$ in which each class has size $n/20+O(1)$ and induces an extremal graph of its order.
\end{theorem}

An induced pentagon suffices to distinguish all twenty classes. Take the triples $123,124,146,156,135$ in this order (\cref{fig:johnson}). Record a vertex's five adjacencies, allowing either bit at its own position. The twenty rows give $25$ distinct words, each identifying one class. The seven remaining words leave a vertex unassigned.

\begin{figure}[H]
\centering
\begin{minipage}[c]{.293\linewidth}\centering
\begin{tikzpicture}[font=\footnotesize,line join=round,line cap=round]
  \foreach \t [count=\j from 0] in {123,124,146,156,135}
    \node[circle,class disk,inner sep=1.6pt] (t\t) at ({90-72*\j}:1.19) {$\t$};
  \draw[complete pair] (t123)--(t124)--(t146)--(t156)--(t135)--(t123);
  \node[circle,draw=sample,fill=sample!8,text=sample,inner sep=1.6pt] (a) at (-2.38,.37) {$345$};
  \draw[sample,line width=1.12pt] (a)--(t135);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.70\linewidth}\centering
\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.23}
\begin{tabular}{@{}*{3}{cc@{\hspace{14pt}}}cc@{}}
\toprule
$T$ & Word & $T$ & Word & $T$ & Word & $T$ & Word\\
\midrule
$123$ & \texttt{*1001} & $125$ & \texttt{11011} & $234$ & \texttt{11000} & $256$ & \texttt{00010}\\
$124$ & \texttt{1*100} & $126$ & \texttt{11110} & $235$ & \texttt{10001} & \textcolor{sample}{$345$} & \textcolor{sample}{\texttt{00001}}\\
$146$ & \texttt{01*10} & $134$ & \texttt{11101} & $236$ & \texttt{10000} & $346$ & \texttt{00100}\\
$156$ & \texttt{001*1} & $136$ & \texttt{10111} & $245$ & \texttt{01000} & $356$ & \texttt{00011}\\
$135$ & \texttt{1001*} & $145$ & \texttt{01111} & $246$ & \texttt{01100} & $456$ & \texttt{00110}\\
\bottomrule
\end{tabular}
\end{minipage}
\caption{Adjacency words in $J(6,3)$, read clockwise from $123$. A star allows either bit. The only neighbor of $345$ on the pentagon is $135$, giving \texttt{00001}.}
\label{fig:johnson}
\end{figure}

For a given pentagon write $f$ for the proportion of incorrect ordered pairs, $z$ for the unassigned proportion and $s$ for the sum of squared deviations of the class proportions from $(1-z)/20$. In an extremal graph of order $n\ge10^{14}$ an eight-vertex flag inequality gives a pentagon with \mbox{$f+0.28z+1.08s<0.000223$}. We sample one representative per class and compare each vertex with the $20$ Johnson neighborhoods. A weighted count over the $2^{20}$ possible patterns controls paths that use a class more than once. Comparing the gains and losses from changing one adjacency then forces all adjacencies between classes.

Let $\mathcal S$ consist of the five-sets inducing $P_5$ in $J(6,3)$. Put $h\coloneqq720/7619$ and $R\coloneqq\sum_i x_i^2$, where $x_i$ are the class proportions. We have $\max_i x_i<0.066$. In this range a polynomial certificate gives
\[
 h\Big(1-\sum_i x_i^5\Big)-5!\sum_{S\in\mathcal S}\prod_{i\in S}x_i
 \ge \frac{(20R-1)(1-R)}{80\,000}.
\]
Adding the paths inside classes gives the upper bound as for $P_6$, since $\sum_i x_i^5\le(0.066)^4$. Comparing the loss from unequal sizes with the rounding error gives the $O(1)$ term in \cref{thm:johnson} and $M_5(n)=6n^5/7619+O(n^3)$. For $n=20^d$ the construction attains the upper bound $6(n^5-n)/7619$.

We will need uniqueness for graphons in \cref{sec:f44}. In a maximizing graphon almost every vertex has rooted path density $h$, and changing the adjacency of almost any sampled pair gives no positive first-order gain. Indeed, adding a small class with any prescribed neighborhood gives rooted density at most $h$, and the average over existing vertices is $h$. Varying the edge probabilities on a symmetric set of pairs gives the second assertion. In a sample of order $n$, bounded differences and a union bound give these comparisons with error $o(1)$ simultaneously for all sampled vertices and pairs. Cut convergence gives the same error uniformly over new neighborhoods, by replacing the six edge or nonedge factors between the four other vertices one at a time.

The strict inequalities in the partition argument allow these errors. Passing to a subsequence on which the proportions and the twenty induced graphons converge gives a Johnson partition with $\max_i x_i\le0.066$. As each class has path density at most $h$, the displayed inequality forces $20R=1$. Thus all classes have equal mass and each is extremal. After $j$ steps only a proportion $20^{-j}$ of the pairs remains undetermined.

\materials{\files{paths/p5}{Five-vertex path}, \files{f44/global/weights}{weight inequality for the Johnson graph}.}

\Needspace{12\baselineskip}
For $P_4$, Bo\.zyk, Kielak and \.Zak improved the lower bound $\frac{1173}{5824}$ of Even-Zohar and Linial~\cite{EL2015} using a $32$-vertex graph with $8800$ induced paths (see~\cite[Section~6.3]{Kielak2023}). Lidick\'y and Volec~\cite[Theorem~6.1]{LV2026} proved $I(P_4)\le0.20332375$. We use their numerical data as a starting point.

\begin{proposition}[with Wanfang Chen]\label{prop:path-four}
We have $\displaystyle\frac{6600}{32767}\le I(P_4)<0.203323591543$.
\end{proposition}

Optimizing vertex weights gives first and second derivative conditions. We combine these with flag squares to score nine-vertex graphs. On ten vertices we average over all deletions and add flag squares with eight roots. The $66$ ten-sets of a twelve-vertex graph cannot all attain the maximum score. To bound their average we need only extend graphs with scores above explicit thresholds. The final step uses $23\,998$ eleven-vertex graphs, counting repetitions.

\materials{\files{paths/p4}{Four-vertex path}.}

\Needspace{13\baselineskip}
\subsection{An isolated vertex and a recursive component}\label{sec:two-components}

In \cref{sec:isolate} the isolated vertex had to lie outside the component containing the other five vertices. For $F_{29}=C_5\sqcup K_1$ and $F_{44}=\overline{P_5}\sqcup K_1$ it may also lie in the same component. How does this change the optimal proportions of the two components?

\subsubsection{A five-cycle and an isolated vertex}\label{sec:pentagon}

For $F_{29}=C_5\sqcup K_1$ the first step differs from all subsequent ones (see \cref{fig:pentagons}). Let $C$ be the iterated balanced blowup of $C_5$. The construction of Zhang~\cite[Section~4]{Zhang2026}, adopted in the revised Conjecture~4.7 of~\cite{BGL+2026}, consists of two disjoint copies of $C$ of proportions $\beta$ and $1-\beta$. Here $\beta\coloneqq(1+\sqrt{1-4\alpha})/2\approx0.832784$, where $\alpha$ is the unique root of $4683\alpha^2-6239\alpha+778=0$ in $(0,\frac14)$.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
  \foreach \x/\sc/\lab in {-1.30/.44810/{1-\beta},1.02/1/{\beta}}{
    \begin{scope}[shift={(\x,0)},scale=\sc]
      \foreach \i in {0,...,4}\coordinate (c\i) at ({90-72*\i}:.88);
      \draw[complete pair] (c0)--(c1)--(c2)--(c3)--(c4)--cycle;
      \foreach \i in {0,...,4}\draw[class disk,fill=ochre!26] (c\i) circle (.204);
      \draw[ink!80,densely dashed] (0,0) circle (1.235);
      \node at (0,{-1.62/\sc}) {$\lab$};
    \end{scope}}
  \draw[forward arc] (2.79,0)--(4.52,0);
  \begin{scope}[shift={(5.67,0)}]
    \draw[class disk,fill=ochre!26] (0,0) circle (.49);
    \node at (0,-1.62) {$1-\beta$};
    \foreach \i in {0,...,4}\coordinate (p\i) at ($(3,0)+({90-72*\i}:1.04)$);
    \draw[complete pair] (p0)--(p1)--(p2)--(p3)--(p4)--cycle;
    \foreach \i in {0,...,4}\draw[class disk,fill=ochre!26] (p\i) circle (.485);
    \node at (3,-1.62) {$\beta/5$ each};
  \end{scope}
\end{tikzpicture}
\caption{For $F_{29}$ the larger component splits into five classes. These and the smaller component each induce the same iterated blowup of $C_5$.}
\label{fig:pentagons}
\end{figure}

\begin{theorem}\label{thm:pentagon-isolate}
We have
\[
    I(C_5\sqcup K_1)=\frac{3(1+778\alpha-1561\alpha^3)}{20306}\approx0.015531139281.
\]
The disjoint union above is the unique extremal graphon. Every asymptotically extremal graph is within $o(n^2)$ edits of this construction with the class sizes rounded at each step.
\end{theorem}

Write $d(H)\coloneqq p(F_{29},H)$ and $q(H)\coloneqq p(C_5,H)$. Balogh, Hu, Lidick\'y, and Pfender~\cite{BHLP2016} proved that $q(H)\le q(C)=1/26$, with equality only for $C$. In $C$ the five-cycle of a copy of $F_{29}$ lies in one class. The isolated vertex lies in that class or in one of the two nonadjacent classes. Thus $d(C)=5^{-5}d(C)+12\cdot5^{-5}q(C)=3/20306$. For two disjoint copies of $C$ of proportions $b$ and $1-b$, the density is
\[
    d(C)\big(b^6+(1-b)^6\big)+6q(C)\big(b^5(1-b)+b(1-b)^5\big).
\]
As a function of $b(1-b)$ this is a strictly concave cubic with maximum at $\alpha$. Denote the maximum by $L$.

Splitting the larger copy of $C$ into its first five classes and keeping the smaller copy intact gives six nearly equal classes. The prescribed pairs form $C_5\sqcup K_1$. We root at an induced $P_4$ in an extremal graphon and assign each further vertex to a class minimizing discrepancies with the roots as in \cref{sec:recursive}. We weight the roots by $(u-1/6)^2$, where $u$ is the probability that a new vertex agrees with one of the five cycle classes on all prescribed pairs to the roots. Two further vertices estimate this square and two more estimate $\Psi$ with $u_i=1/6$. The eight-vertex certificate gives $\min\Psi<0.00049$. For a minimizing partition the vertex and pair comparisons force $e=0$ whenever $\Psi\le0.00055$.

The five-cycle and the isolated vertex may lie in different classes. Thus we must control both $d$ and $q$ inside the classes. Put $\varepsilon\coloneqq I(F_{29})-L$. Replacing the larger copy of $C$ by any graphon $H$ gives
\[
    d(H)-d(C)+\frac{6(1-\beta)}{\beta}\big(q(H)-q(C)\big)\le\frac{\varepsilon}{\beta^6}.
\]
If a class of proportion $x_i$ induces $H$ and the other classes nonadjacent to it have total proportion $y_i$, the contribution from five-cycles in this class is $x_i^6d(H)+6x_i^5y_iq(H)$. Since $q(H)\le q(C)$ and $6y_i/x_i>6(1-\beta)/\beta$, replacing $H$ by $C$ costs at most $x_i^6\varepsilon/\beta^6$. Copies meeting all six classes contribute $6!\prod_i x_i$, independently of the internal graphs. For a fixed proportion $x_6$ of the isolated class, the resulting density is strictly concave in the other five proportions in this range. By cyclic symmetry it is largest when they are equal, so it is at most $L$. The possible gain over $L$ therefore satisfies
\[
 0\le\varepsilon\le \left(\sum_{i=1}^{6}\frac{x_i^6}{\beta^6}\right)\varepsilon.
\]
The multiplier is less than one since all six classes have mass at most $1/6+\sqrt{0.00055}$. Thus $\varepsilon=0$, and equality forces $q(H)=q(C)$ in every class. The same truncation argument gives the edit stability in \cref{thm:pentagon-isolate}.

\materials{\files{f29}{Five-cycle and an isolated vertex}.}

\subsubsection{The house and an isolated vertex}\label{sec:f44}

The \emph{house} is the graph $\overline{P_5}$ obtained by adding a vertex adjacent to the ends of an edge of a four-cycle. For $F_{44}=\overline{P_5}\sqcup K_1$, Bodn\'ar et al.~\cite[Table~3]{BGL+2026} reported the numerical upper bound $0.0408582489$. As for $F_{29}=C_5\sqcup K_1$, we take two disjoint copies of the construction for the connected component.

Let $D$ be the complement of the iterated balanced blowup of $J(6,3)$ in \cref{thm:johnson}. Write $h=p(\overline{P_5},D)=720/7619$ and $g=p(F_{44},D)$. The complement of $F_{44}$ is a $P_5$ with a universal vertex. The Johnson graph contains $720$ such induced subgraphs. Since $P_5$ has no nontrivial modules, a repeated class must contain the entire path. In this case the universal vertex is in that class or one of its nine neighbors. Thus
\[
 20^6g=6!\cdot720+20g+6\cdot20\cdot9h,
 \qquad g=\frac{197523360}{24380792381}.
\]
Let $W_t$ be the disjoint union of two copies of $D$ of proportions $t$ and $1-t$. The isolated vertex may lie in either component, so
\[
 \Phi(t)\coloneqq p(F_{44},W_t)
 =g\big(t^6+(1-t)^6\big)+6h\big(t^5(1-t)+t(1-t)^5\big).
\]
As a function of $q=t(1-t)$ this is a strictly concave cubic. Its maximum occurs at the unique root of $18925656q^2-24776978q+2925661=0$ in $(0,\frac14)$. For this root let $x=(1+\sqrt{1-4q})/2\approx0.844623$.

\begin{theorem}\label{thm:f44}
We have $I(F_{44})=\Phi(x)=0.0408541203371268687\ldots$, with $W_x$ as the unique extremal graphon. For every graphon $W$,
\[
 \delta_1(W,W_x)=O\big((I(F_{44})-p(F_{44},W))^{1/4}\big).
\]
The exponent $\frac14$ is best possible.
\end{theorem}

Two eight-vertex flag inequalities and a comparison of vertex contributions split any maximizer into two components. Write $d$ for the mass of the larger component and $X$ for this component normalized to mass one. We have $x\le d<0.853$ and $p(F_{44},X)+1.069p(\overline{P_5},X)\ge g+1.069h$. Nine rooted inequalities give $0.34<\deg_X(v)<0.76$ almost everywhere. We sample seven vertices in $\overline X$. If the first five induce a pentagon, they identify the twenty Johnson classes as in \cref{fig:johnson}. The last two estimate the same cost as in the proof of \cref{thm:johnson}. Combining the bounds above with $39$ positive semidefinite blocks gives a pentagon with $f+0.28z+1.08s<0.000170$. Comparing gains and losses allows a cost of up to $0.000180$ for the same partition. After reassignment, all pairs between classes agree with $J(6,3)$ in $\overline X$ and each class has relative size less than $0.065$.

Only this first level is needed. Put $\Delta=I(F_{44})-\Phi(x)$. Replacing the larger component of $W_x$ by any graphon can increase the density by at most $\Delta$. Applying this bound inside each of the twenty classes and to the smaller component, the weight inequalities give
\[
 \Delta\le \Phi(d)-\Phi(x)+
 \frac{d^6(0.065)^5+(1-d)^6}{x^6}\,\Delta.
\]
The coefficient of $\Delta$ on the right is less than one, so $\Delta=0$ and $d=x$. Counting copies through a typical vertex of the smaller component now forces house density $h$ in both components. By the uniqueness assertion in \cref{thm:johnson}, the complement of each component is the iterated balanced blowup of $J(6,3)$.

Near $W_x$, comparing vertex neighborhoods and summing the losses over the recursive classes gives the fourth-power bound. Compactness extends it to all graphons since $W_x$ is the unique maximizer and is $\{0,1\}$-valued. For sharpness, stop the recursion in the larger component after $j$ levels and make every remaining class a clique. The edge density increases by $\frac9{19}x^2 20^{-j}$, whereas the deficit is $\Theta(20^{-4j})$.

\materials{\files{f44}{The house and an isolated vertex}, \files{paths/p5}{the five-vertex path}.}

\Needspace{14\baselineskip}
\subsection{Recovering large recursive constructions}\label{sec:large}

How many classes can we distinguish by adjacencies to a few roots? For $F_{45}$, six roots initially distinguish only $21$ groups among $27$ classes. For $F_{46}$, seven roots suffice to distinguish all $28$ classes.

\subsubsection{The complement of the Schl\"afli graph}\label{sec:schlafli}

Attach a leaf to each of two adjacent vertices of $C_4$ to obtain $F_{45}$. Eriksson~\cite[Conjecture~1.1]{ErikssonSchlafli} proposed the iterated balanced blowup of the complement $B$ of the Schl\"afli graph and proved a local form of the conjecture~\cite{ErikssonLocal}. The vertices of $B$ are $a_i,b_i$ for $i\in[6]$ and $c_{ij}$ for $1\le i<j\le6$. Join $a_i$ to $b_j$ for $i\ne j$, each $c_{ij}$ to $a_i,a_j,b_i,b_j$, and two $c$-vertices if their index pairs are disjoint. The matrix for $F_{45}$ in \hyperlink{guide.graphs2.2}{Figure~\ref*{fig:targets}} lists the classes as $a_1,\ldots,a_6,b_1,\ldots,b_6$, followed by the $c_{ij}$ in lexicographic order.

\begin{theorem}\label{thm:schlafli}
We have
\[
    I(F_{45})=\frac{6!\cdot25\,920}{27^6-27}=\frac{345\,600}{7\,174\,453}.
\]
The iterated balanced blowup of $B$ is the unique extremal graphon. Every asymptotically extremal graph is within $o(n^2)$ edits of this construction with class sizes rounded at each step.
\end{theorem}

There are $25\,920$ copies of $F_{45}$ in $B$. As for the Petersen graph, a mixed copy uses six distinct classes. Take the six vertices of the highlighted copy in \hyperlink{guide.graphs2.2}{Figure~\ref*{fig:targets}} as roots. Six pairs of positions agree on every root outside the pair (see \cref{fig:schlafli}). We merge each such pair. An eight-vertex certificate gives an approximate partition of an extremal graphon into $15$ classes of target proportion $\frac1{27}$ and six of target proportion $\frac2{27}$.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,line width=.65pt,
    point/.style={circle,draw=ink,inner sep=0pt,minimum size=19pt},
    seed position/.style={point,fill=ink!12}, extra position/.style={point,fill=ink,text=white}]
  \foreach \i/\x/\y/\t in {0/0/.48/a_2,1/1.28/.48/b_4,2/0/-.78/b_1,3/1.28/-.78/a_3,4/-1.03/1.27/c_{25},5/2.31/1.27/a_1}
    \node[seed position] (r\i) at (\x,\y) {$\t$};
  \draw[ink] (r4)--(r0)--(r1)--(r5) (r0)--(r2)--(r3)--(r1);
  \node[extra position] (s) at (5.2,1.43) {$c_{35}$};
  \node[extra position] (t) at (9.85,1.43) {$a_4$};
  \foreach \x/\a/\b/\m/\u/\v in {
      3.85/a_5/a_2/s/point/seed position, 5.2/c_{26}/c_{25}/s/point/seed position, 6.55/a_3/a_6/s/seed position/point,
      8.5/b_6/b_4/t/point/seed position, 9.85/c_{45}/a_1/t/point/seed position, 11.2/b_1/c_{23}/t/seed position/point}{
    \draw[ink!65,densely dashed,rounded corners=5pt,line width=.48pt] ({\x-.49},.55) rectangle ({\x+.49},-1.31);
    \node[\u] (p) at (\x,.07) {$\a$};
    \node[\v] at (\x,-.83) {$\b$};
    \draw[ink] (\m)--(p);
  }
\end{tikzpicture}
\caption{The six roots in $B$ (left) and the pairs they fail to distinguish (right). Each dark vertex is adjacent to the upper vertex and nonadjacent to the lower vertex in each of the three boxes below it.}
\label{fig:schlafli}
\end{figure}

To separate the pairs despite errors, we use $13$ six-vertex graphs absent from the iterated blowup but created by changing one adjacency in $B$. A ten-vertex certificate bounds the density of $F_{45}$ plus a positive multiple of the sum of their densities. In an extremal graphon this sum is less than $9.442\cdot10^{-8}$.

Choose one representative from each of the $21$ classes and assign vertices to positions in $B$ by their adjacencies to the representatives. An invalid pattern with five suitable representatives, or an erroneous pair with four, induces one of the $13$ graphs. We bound the exceptional all-zero and all-one patterns separately by counting copies through a vertex. Averaging gives a choice for which, after discarding a set of measure less than $0.00030$, two random remaining points form an erroneous pair with probability less than $0.000020$.

To control how each merged class splits, let $L$ be the balanced density and $A(\mathbf x)$ the probability of a mixed copy for class proportions $\mathbf x$. Averaging $19$ rational positive definite quadratic forms weighted by quartic monomials over the automorphisms of $B$ gives
\[
    L\Big(1-\sum_i x_i^6\Big)-A(\mathbf x)
    \ge \frac1{200}\Big(1-\sum_i x_i^2\Big)\Big(27\sum_i x_i^2-1\Big).
\]
The left side is at most the density lost by discarding vertices and correcting errors. Vertex optimality bounds the first loss quadratically in the discarded proportion. Fixing an erroneous pair and a third vertex bounds the second by $\binom62\frac49$ times the error probability. Since each class has proportion below $0.138$, the inequality and Eriksson's local bound~\cite{ErikssonLocal} give a positive lower bound on every class proportion.

With all $27$ class proportions bounded away from zero, we can now choose representatives inducing $B$, one from each class. Keeping the labels fixed, we temporarily remove vertices that disagree with a representative outside their class. Each remaining error has at least $1\,296$ choices of four other classes whose representatives witness it. On these six vertices the error is unique. This sharper count lets us apply the weight bound again. Even after restoring the temporarily removed vertices, all proportions are within $0.00745$ of $\frac1{27}$.

Comparing the counts through a vertex for the $27$ prescribed neighborhoods lets us assign the exceptional vertices. Correcting any remaining errors would increase the density. The weight inequality forces balance, and each class is extremal. Iterating as in \cref{thm:recursive} proves \cref{thm:schlafli}.

\materials{\files{f45}{The complement of the Schl\"afli graph}.}

\Needspace{16\baselineskip}
\subsubsection{The line graph of \texorpdfstring{$K_8$}{K8}}\label{sec:f46}

Attach paths of lengths one and two to distinct vertices of a triangle to obtain $F_{46}$. Bodn\'ar et al.~\cite[Table~3]{BGL+2026} reported the numerical upper bound $0.0602613357$. For the lower bound, Eriksson~\cite[Theorem~4.1]{ErikssonSchlafli} iterated the balanced blowup of $B=L(K_8)$. The vertices of $B$ are the $28$ pairs from $[8]$. Two pairs are adjacent if and only if they intersect.

The six red edges of $K_8$ in \hyperlink{guide.graphs2.2}{Figure~\ref*{fig:targets}} give the red copy of $F_{46}$ in $B$. In any copy, the three edges forming the triangle in $B$ share an endpoint in $K_8$, since no edge meets exactly one edge of a triangle. Thus we count labeled trees with arms of lengths one, two and three. There are $8!$ ways to assign distinct labels from $[8]$ to the seven vertices. Since $F_{46}$ has no nontrivial module, each copy meets one or six classes. Summing over the levels gives the lower bound. We prove Eriksson's conjecture~\cite[Conjecture~1.2]{ErikssonSchlafli}.

\begin{theorem}\label{thm:f46}
We have
\[
 I(F_{46})=\frac{6!\cdot 8!}{28^6-28}=\frac{38\,400}{637\,421}.
\]
The iterated balanced blowup of $L(K_8)$ is the unique extremal graphon. Every asymptotically extremal graph is within $o(n^2)$ edits of a blowup obtained by dividing each class as equally as possible at every step.

For $n\ge6$, the number of six-sets inducing $F_{46}$ in an $n$-vertex graph $G$ is at most
\[
  8!\,\frac{n^6-n}{28^6-28}.
\]
Equality holds precisely when $n=28^k$ and $G$ is the depth-$k$ iterated balanced blowup of $B$.
\end{theorem}

Mark an induced seven-cycle in an extremal graphon $W$ and label its vertices $12,23,\ldots,67,71$. Each pair from $[8]$ gives a pattern of adjacencies to the cycle. For a pair on the cycle the entry at the pair itself is arbitrary. The resulting $35$ patterns are distinct. Assign each further point to the indicated class, choosing a class uniformly at random for any other pattern.

Let $E$ be the probability that two independent points lie in distinct classes and their adjacency disagrees with $B$. Two eight-vertex flag algebra certificates put the edge density $d$ in $(0.3908,0.4735)$. A third uses the independence of an edge and the graph on six other points. Two points outside the marked cycle test for an error. We also count patterns that have no prescribed class. Combining this test with the flag inequalities gives a quadratic in $d$ for each host. Its three Bernstein coefficients on this interval are negative in all $12\,346$ eight-vertex cases and the $50$ additional nine-vertex cases. Averaging gives a cycle with $E<\frac{3}{25\,000}$. A degree bound ensures that no class has mass above $0.99$.

Minimize $E$ subject to this mass constraint. For class masses $\mathbf x=(x_1,\ldots,x_{28})$, let $T(\mathbf x)$ be the probability of a copy on six distinct classes after correcting all errors. Put $\mathbf u\coloneqq(1/28,\ldots,1/28)$ and $L=38\,400/637\,421$. A weighted sum of squares with $197$ rational positive definite matrices gives
\[
 T(\mathbf x)(1+6\|\mathbf x-\mathbf u\|_2^2)\le L\Big(1-\sum_i x_i^6\Big).
\]
This bounds the deviation from balance. Comparing each neighborhood with the rows of $B$ bounds the proportion of errors incident to almost every point. Accounting for multiple errors on the same six vertices shows that correcting all errors increases the density by at least $0.037E$. Thus $E=0$ and
\[
 L\Big(1-\sum_i x_i^6\Big)\le I(F_{46})\Big(1-\sum_i x_i^6\Big)\le T(\mathbf x).
\]
It follows that $I(F_{46})=L$, all classes are equal and each is extremal. After $k$ steps only a fraction $28^{-k}$ of pairs remains undetermined. This gives uniqueness and stability as in \cref{thm:recursive}.

For the finite bound, put the extremal graphon inside each class of a balanced blowup of $G$. If $G$ has $N$ copies, the resulting density is $(6!N+nL)/n^6\le L$. More generally, allow arbitrary positive class masses summing to one. If the density is $L$, each original class is a module of an extremal graphon. Since $B$ has no nontrivial module, each lies in one of the $28$ classes. Repeating inside each class shows that equality holds precisely for trees obtained by repeatedly splitting a leaf into $28$ equal parts joined according to $B$. A leaf at depth $j$ has mass $28^{-j}$. For equal masses $1/n$, all leaves therefore have the same depth.

\materials{\files{f46}{The line graph of $K_8$}.}

\Needspace{14\baselineskip}
\subsection{The inducibility of \texorpdfstring{$F_{35}$}{F35}}\label{sec:cube}

Let $F_{35}$ be obtained from a four-cycle by attaching a leaf to each of two opposite vertices. Zhang~\cite[Section~5.4]{Zhang2026} observed that the balanced blowup of the cube $Q_3$ gives $I(F_{35})\ge135/2048$. The following modification gives the exact value. We change the weights and split the classes of two opposite vertices (\cref{fig:cube}).

Write $Q_3$ as $K_{4,4}$ minus the matching $X_iY_i$, $1\le i\le4$. Replace the vertices by consecutive independent classes. On each side give the first three classes weight $b$ each and the fourth weight $a$, where $3b+a=1/2$. Split $X_4$ and $Y_4$ into $r$ equal parts each and join corresponding parts completely. Keep all other adjacencies unchanged. Denote the resulting graphon by $W_{a,r}$.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round,
    outline/.style={draw=ink,line width=.85pt},
    cube vertex/.style={fill=ink,draw=white,line width=.45pt},
    cube highlight/.style={cube vertex,fill=sea}]
  \begin{scope}[shift={(5.02,1.45)}]
    \foreach \d in {.58,1.23} \draw[outline] (-\d,-\d) rectangle (\d,\d);
    \foreach \x in {-1,1} \foreach \y in {-1,1}{
      \draw[outline] ({.58*\x},{.58*\y})--({1.23*\x},{1.23*\y});
      \foreach \d in {.58,1.23} \draw[cube vertex] ({\d*\x},{\d*\y}) circle (3pt);}
    \draw[cube highlight] (-1.23,-1.23) circle (3.7pt) node[left=2pt,font=\footnotesize] {$X_4$};
    \draw[cube highlight] (.58,.58) circle (3.7pt) node[below left=1pt,font=\footnotesize] {$Y_4$};
  \end{scope}
  \foreach \start/\side/\parts in {7.63/.25/1,11.99/\cubewidth/7}{
    \begin{scope}[shift={(\start,2.90)},x=2.90cm,y=-2.90cm]
      \fill[ink!80] (0,0) rectangle (1,1);
      \foreach \i in {0,1,2}{
        \fill[white] ({\i*\side},{\i*\side}) rectangle ({(\i+1)*\side},{(\i+1)*\side});
        \pgfmathtruncatemacro{\id}{\i+1}
        \node[above,inner sep=2pt,font=\footnotesize] at ({(\i+.5)*\side},0) {$Y_{\id}$};
        \node[left,inner sep=2pt,font=\footnotesize] at (0,{(\i+.5)*\side}) {$X_{\id}$};}
      \pgfmathsetmacro{\cut}{3*\side}
      \fill[white] (\cut,\cut) rectangle (1,1);
      \node[above,inner sep=2pt,font=\footnotesize] at ({(\cut+1)/2},0) {$Y_4$};
      \node[left,inner sep=2pt,font=\footnotesize] at (0,{(\cut+1)/2}) {$X_4$};
      \ifnum\parts=7
        \foreach \i in {0,...,6}{
          \pgfmathsetmacro{\lo}{\cut+\i*(1-\cut)/7}
          \pgfmathsetmacro{\hi}{\cut+(\i+1)*(1-\cut)/7}
          \fill[sea] (\lo,\lo) rectangle (\hi,\hi);
          \draw[ink!22,line width=.25pt] (\lo,\cut)--(\lo,1) (\cut,\lo)--(1,\lo);
          \draw[white,line width=.28pt] (\lo,0)--(\lo,\cut) (0,\lo)--(\cut,\lo);}
      \fi
      \foreach \i in {1,2,3}{
        \draw[white,line width=.62pt] ({\i*\side},0)--({\i*\side},1) (0,{\i*\side})--(1,{\i*\side});}
      \draw[ink!60,line width=.45pt] (0,0) rectangle (1,1);
    \end{scope}}
  \node at (5.02,-.45) {The cube $Q_3$};
  \node at (9.08,-.45) {Balanced blowup};
  \node at (13.44,-.45) {Twenty classes};
\end{tikzpicture}
\caption{Shaded cells are complete pairs. Green cells join corresponding parts of $X_4$ and $Y_4$.}
\label{fig:cube}
\end{figure}

\Needspace{8\baselineskip}
\begin{theorem}\label{thm:cube}
Let $s_*$ be the unique root in $(0.27,0.28)$ of
\[
 8635s^3-20760s^2+15372s-2842=0.
\]
Then $I(F_{35})=p(F_{35},W_{s_*/2,7})=0.06592374733368769\ldots$. Moreover, the balanced blowup of $Q_3$ is not a local maximizer in the $L^1$ metric.
\end{theorem}

The two vertices of degree three in $F_{35}$ must lie on the same side. Fix them in order on the left. Let $c$ be the weight of their common neighborhood and $u,v$ the weights of their respective private neighborhoods. The remaining four vertices contribute $c^2uv$. In particular, the two common neighbors may lie in the same class. With $q=1/r$, the nonzero contributions come from the following pairs.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Classes of the two vertices & Weight of ordered pairs & $c$ & $uv$\\
\midrule
Distinct classes among $X_1,X_2,X_3$ & $6b^2$ & $a+b$ & $b^2$\\
One in $X_4$ and one outside & $6ab$ & $2b+aq$ & $ab(1-q)$\\
Distinct parts of $X_4$ & $a^2(1-q)$ & $3b$ & $a^2q^2$\\
\bottomrule
\end{tabular}
\end{center}
We may swap the two degree-three vertices together with their leaves and independently swap their common neighbors. Thus $F_{35}$ has $6!/4=180$ labelings. Counting both sides gives
\[
 p(F_{35},W_{a,r})=360\bigl(6b^4(a+b)^2+6a^2b^2(2b+aq)^2(1-q)+9a^4b^2q^2(1-q)\bigr).
\]
Here $s=2a$ is the proportion of each side occupied by its fourth class. For $r=7$, differentiating the right-hand side with respect to $s$ gives $5s(s-1)/6174$ times the cubic in \cref{thm:cube}.

To improve on the cube by an arbitrarily small change, set $a=(1+q)b$, so $b=1/(2(4+q))$. Substitution gives
\[
 p(F_{35},W_{a,r})-\frac{135}{2048}
 =\frac{45q^3}{2048(4+q)^6}\bigl(1536-5328q-13896q^2-11523q^3-3840q^4\bigr).
\]
For $r\ge6$, the polynomial in parentheses is at least its value $44429/216>0$ at $q=1/6$. For instance, $r=7$ gives $a=4/29$ and density $\frac{1\,097\,963\,505}{16\,655\,052\,988}$, slightly below the optimum. As $r\to\infty$, both $a$ and $b$ tend to $1/8$ and the added edges have total ordered mass $2a^2/r\to0$.

Why does a bipartite construction suffice for the unrestricted problem? Fix any number of classes at least $20$ and maximize the induced density over their weights and edge probabilities, including those within classes. Varying the weights shows that the probability of completing a given vertex to a copy is the same in all classes of positive weight. Varying the edge probabilities shows that, conditional on a pair being an edge or a nonedge, changing its status cannot increase its probability of extending to a copy.

Suppose the pairs of positive edge probability support a triangle. If every such pair has common neighborhood of weight at most $0.095$, mark a triangle. Otherwise mark a pair of maximum common neighborhood weight. We use two flag algebra calculations on at most seven vertices. One keeps only the first marked vertex and the other keeps all the marks. The first mark and four fresh vertices have the same distribution in both calculations. Thus we may add any function of these five vertices to one expression and subtract it from the other. The resulting bounds exclude both cases.

Two eight-vertex inequalities now give minimum weighted degree greater than $0.31$ and exclude a five-cycle. If a shortest odd cycle has length $k\ge7$, each vertex has at most two neighbors on it. Summing degrees along the cycle gives $0.31k<2$, a contradiction.

In the bipartite problem we sample four or five vertices on each side. The resulting inequalities give four groups on each side as in \cref{fig:cube}, with few missing edges between groups of different indices. We estimate the total cost of these missing edges together with the loss from unequal group sizes.

Why seven parts? Let $h$ be the edge density between the two fourth groups. In our construction $h=1/r$, but for an arbitrary bipartite graph $1/h$ need not be an integer. For $1/8\le h\le1/7$ we bound
\[
 h^4\operatorname{dist}(1/h,\mathbb Z)\le 13.61\Delta+22V,
\]
where $V$ is the mean of the two variances of the relative degrees in this pair and $\Delta$ is the probability that three prescribed edges of a random $2\times2$ submatrix are present and the fourth is absent. Both quantities enter the upper bound as losses. Keeping these terms in the optimization forces $h=1/7$, leaving the one-variable calculation above.

\materials{\files{f35}{The reductions and optimization for $F_{35}$}.}

\Needspace{14\baselineskip}
\section{Inducibility of oriented graphs}\label{sec:oriented}

An \emph{oriented graph} is an orientation of a simple graph. We use $p(D,G)$ and $I(D)$ as in \cref{sec:graphs}. The first two targets in \cref{fig:oriented} are orientations of $K_4$ minus an edge studied by Bo\.zyk, Grzesik and Kielak~\cite{BGK2022}. Their extremal constructions order the vertices cyclically in one case and linearly in the other.

\subsection{A directed four-cycle with a chord}

Let $D$ be the directed cycle $1\to2\to3\to4\to1$ with the chord $1\to3$ and no arc between $2$ and $4$. Bo\.zyk, Grzesik, and Kielak~\cite[Section~3.27]{BGK2022} obtained a lower bound of $\frac{4}{27}$ from a circle of circumference one. For distinct points $x,y$, draw $x\to y$ if the clockwise distance from $x$ to $y$ is less than $\frac{4}{9}$ (see \cref{fig:oriented}). Let $S_n$ be the resulting oriented graph on $n$ equally spaced points. Their six-vertex upper bound exceeds $\frac{4}{27}$ by less than $5.1\cdot10^{-11}$.

\begin{theorem}\label{thm:oriented}
We have $I(D)=\frac{4}{27}$. Moreover, a sequence of $n$-vertex oriented graphs $G_n$ satisfies $p(D,G_n)\to\frac{4}{27}$ if and only if $o(n^2)$ edits suffice to turn $G_n$ into a copy of $S_n$.
\end{theorem}

To count copies of $D$ on the circle, write four independent uniform points as $\frac{a_i+u_i}{9}$, where $a_i\in\{0,\ldots,8\}$ and $0\le u_i<1$. Order them by $u_i$ and rotate by whole sectors so that $a_1=0$. The remaining labels determine all arcs, and $108$ of the $9^3$ equally likely choices give $D$. Rounding to the grid changes a pair or identifies two points with probability $O(1/n)$. Thus $p(D,S_n)\to\frac{4}{27}$, even after $o(n^2)$ edits.

For the upper bound we use the same four root types as Bo\.zyk, Grzesik, and Kielak. The $80$ six-vertex graphs occurring on the circle must be tight. A weighted sum of flag inequalities forces another $126$ equalities. We impose these and three further equalities to round the four matrices over $\mathbb Q$. Adding the resulting flag products to $p(D,H)$ gives at most $\frac{4}{27}$ for each of the $21\,480$ six-vertex oriented graphs $H$, with equality in $209$ cases.

Suppose $p(D,G_n)\to\frac{4}{27}$. For each of the two types on two roots, write the certificate matrix as $Q=EBE^{\mathsf T}$ with $B$ positive definite. For a random ordered pair of roots, let $\mathbf v$ be the flag distribution on adjoining two further vertices, setting $\mathbf v=0$ if the type does not match. Near equality gives $\mathbb E\|E^{\mathsf T}\mathbf v\|^2=o(1)$.

For either root $x$, let $m^+$ and $m^-$ count its out- and in-neighbors, respectively, among the two new vertices. For each type and either sign, the vector with entries $9m^\pm-8$ lies in the column space of $E$. On a pair of this type its inner product with $\mathbf v$ is $18\frac{d^\pm(x)}{n}-8+O(1/n)$. Hence by Cauchy--Schwarz,
\begin{align*}
    \sum_{x\in V(G_n)}\left(\left|d^+(x)-\frac{4n}{9}\right|+\left|d^-(x)-\frac{4n}{9}\right|\right)=o(n^2).
\end{align*}

An oriented graph is \emph{locally transitive} if every out- and in-neighborhood induces a transitive tournament. Of the $126$ flags rooted at an arc, $84$ fail this condition. The corresponding unit vectors are columns of $E$, so the total density of these flags is $o(1)$. Every four-set failing local transitivity contains an arc and thus yields such a flag. Since any failure is witnessed on at most four vertices, the induced removal lemma of Austin and Tao~\cite{AT2010} gives local transitivity after $o(n^2)$ edits.

These edits preserve the degree estimate. All but $o(n)$ vertices have total degree greater than $\frac{n}{2}$ and hence lie in one weak component. By the ordering theorem of Bang-Jensen~\cite{BangJensen1990} (see also Huang~\cite{Huang1999}), it admits a cyclic order in which the out-neighbors of each vertex immediately follow it. Insert the remaining vertices in one gap. By the degree estimate, adjusting each list of successors to length $\lceil\frac{4n}{9}\rceil-1$ costs $o(n^2)$ edits in total, proving \cref{thm:oriented}.

\subsection{An ordered partition into independent sets}

Let $H$ be obtained from the transitive tournament on four vertices by deleting the arc between the two middle vertices. Bo\.zyk, Grzesik, and Kielak~\cite[Section~3.22]{BGK2022} considered ordered partitions into independent sets, called \emph{layers}, with every arc between layers directed forward. They proposed a symmetric construction with geometrically decreasing layer sizes on either side of a central layer.

Represent the layers by disjoint intervals in $[0,1]$ in their given order. An induced copy of $H$ has two vertices in one layer $(s,t)$, one to its left and one to its right. Thus its density is
\[
    12\sum_{(s,t)}s(1-t)(t-s)^2.
\]
This is also the density of the pattern $1324$ in the permutation obtained by ordering the points decreasingly within each layer and increasingly between layers. Schubr~\cite[Theorem~1.1]{Schubr2026} proved that the maximizing partition is unique, crediting an earlier argument of Y.~Zhang for this case. Denote it by $\mathcal L$ and let $L_n$ be the oriented graph obtained by placing $n$ equally spaced midpoints in these layers, assigning boundary points consistently.

\begin{theorem}\label{thm:layers}
The inducibility of $H$ is the packing density of $1324$, namely
\[
    I(H)=12\sum_{(s,t)\in\mathcal L}s(1-t)(t-s)^2
        =0.24405452392942332958\ldots.
\]
If $p(H,G_n)\to I(H)$, then $o(n^2)$ edits suffice to turn $G_n$ into a copy of $L_n$.
\end{theorem}

The partition is symmetric about its central layer (see \cref{fig:oriented}). The central layer and the next two layers on either side have lengths approximately $0.389811$, $0.190251$ and $0.072469$, respectively. Each side has infinitely many layers. The ratio of successive lengths tends to $\frac{\sqrt3-1}{2}$ as we move outwards. Requiring a common ratio on both sides gives density strictly below $0.244054$, as one checks by expanding the difference in the Bernstein basis on subrectangles of the parameter square.

To prove the upper bound, assign weights of total one to the vertices and sample independently, treating repeated draws of a vertex as nonadjacent. Transferring weight between two nonadjacent vertices gives a convex quadratic in the transferred weight. Moving all their weight to the better endpoint preserves or increases the density. Iteration leaves a weighted tournament. Choose a pivot with probability proportional to its weight, place its in-neighbors first and its out-neighbors last, and direct all arcs between the two sets forward. Repeating within each set gives a linear order. Counting the change on triples of parts shows that the expected density does not decrease, and any directed triangle of positive weights gives a strict gain.

For stability, call a triple bad if it induces one arc or a directed path of length two. Suppose a near-extremal sequence has a positive limiting density of bad triples. Maximize the $H$-density plus a positive multiple of the bad triple density over the vertex weights. Taking the multiplier to zero more slowly than the deficit preserves near-extremality and a positive density of bad triples. For an arc $s\to t$ put $B(s,t)=\{v:s\to v\to t\}$. The second derivative of the $H$-density under a weight transfer between nonadjacent $u,v$ is $24$ times the total weight of arcs $s\to t$ for which exactly one of $u,v$ belongs to $B(s,t)$. At the maximum this derivative tends uniformly to zero with the multiplier, since the corresponding derivative for triples is bounded. Blowing up the new weights and applying the induced removal lemma~\cite{AT2010}, we may assume every $B(s,t)$ is a union of components of the graph of nonadjacent pairs.

Each component occurring in some $B(s,t)$ is independent. Choose a random representative from each such component, keep the other vertices separate and orient any remaining missing pairs. Each copy of $H$ has both middle vertices in one such component. The condition on $B(s,t)$ therefore preserves its contribution in expectation. The strict gain on directed triangles forces the parts of positive limiting weight into a linear order. By compactness of the sets of layer endpoints and uniqueness of $\mathcal L$, finitely many such parts cover all but an arbitrarily small fraction of the vertices. We can choose two further parts bracketing them, since $\mathcal L$ has no first or last layer. In a transitive four-set the condition on $B(s,t)$ forces every arc between the two middle components to have the same direction. Thus these parts are already ordered before choosing representatives, contradicting the assumed density of bad triples. Removing the bad triples makes nonadjacent vertices have identical neighborhoods. The ordering argument and uniqueness of $\mathcal L$ now give \cref{thm:layers}.

\Needspace{10\baselineskip}
\subsection{A directed seven-vertex path without transitive triangles}

Write $\vec P_k$ and $\vec C_k$ for the consistently oriented path and cycle on $k$ vertices, and $\vec T_3$ for the transitive triangle. Choi, Lidick\'y, and Pfender~\cite[Conjecture~2]{CLP2020} conjectured that among $n$-vertex $\vec T_3$-free oriented graphs a balanced blowup of $\vec C_{k+1}$ maximizes the number of induced copies of $\vec P_k$. They obtained a numerical upper bound for $k=7$. We prove the asymptotic statement and stability in this case.

\begin{theorem}\label{thm:path}
Among $\vec T_3$-free oriented graphs the inducibility of $\vec P_7$ is $\frac{7!}{8^6}=\frac{315}{16384}$. If $G$ is such a graph of order $n$ with $p(\vec P_7,G)\ge\frac{315}{16384}-\varepsilon$, then $O(\sqrt{\varepsilon+1/n}\,n^2)$ edits suffice to turn $G$ into a balanced blowup of $\vec C_8$.
\end{theorem}

As shown in \cref{fig:oriented}, seven vertices induce a directed path in this blowup precisely when they occupy distinct classes. The seven-vertex certificate has $35$ rational matrices. Among the $16\,350$ admissible graphs, the $163$ tight ones are exactly those occurring in the blowup. The remaining slacks exceed $\frac1{650}$. Thus a random seven-set fails to occur in the blowup with probability $O(\varepsilon+1/n)$.

Fix an induced directed path on seven vertices. If every seven-set in a one-vertex extension occurs in the blowup, the new vertex has exactly eight possible adjacency patterns on the path, one for each class. For two additional vertices the same test determines the relation between them. Averaging over the initial path gives a partition with $O((\varepsilon+1/n)n^2)$ incorrect pairs whenever $\varepsilon$ is small and $n$ is large. After correcting these pairs, the density is $7!$ times the seventh elementary symmetric polynomial in the class proportions, up to $O(1/n)$. Maclaurin's inequality bounds the sum of squared deviations from $\frac18$ by $O(\varepsilon+1/n)$. Moving vertices to balance the classes proves \cref{thm:path}.

\Needspace{10\baselineskip}
\subsection{A directed four-vertex path}

What changes if we allow transitive triangles? For $\vec P_4$, Choi, Lidick\'y and Pfender~\cite[Theorem~3]{CLP2020} proved that the balanced blowup of $\vec C_5$ gives the optimal density $\frac{24}{125}$ when $\vec T_3$ is forbidden. An arc inside a class would form a transitive triangle with any vertex in the next class. Once we allow such triangles, we can repeat the construction inside each class. Write $B_n$ for the resulting iterated balanced blowup on $n$ vertices (see \cref{fig:oriented}).

Choi, Lidick\'y and Pfender~\cite[Conjecture~1]{CLP2020} conjectured that the iterated balanced blowup of $\vec C_{k+1}$ maximizes the number of induced copies of $\vec P_k$. For $k=4$, Bo\.zyk, Grzesik and Kielak~\cite[Section~3.6]{BGK2022} obtained a numerical upper bound of about $0.193552$ using six vertices. We prove the asymptotic form of the conjecture for $k=4$.

\begin{theorem}\label{thm:directed-four}
We have $I(\vec P_4)=\frac6{31}$, and the iterated balanced blowup of $\vec C_5$ is the unique extremal limit. If $G$ is an $n$-vertex oriented graph with $p(\vec P_4,G)\ge\frac6{31}-\varepsilon$, then $O((\varepsilon+1/n)^{1/3}n^2)$ edits suffice to turn $G$ into a copy of $B_n$. The exponent $\frac13$ is best possible.
\end{theorem}

A copy of $\vec P_4$ meeting more than one class must use four distinct classes. Indeed, no two or three vertices of $\vec P_4$ have identical relations to every vertex outside the set. Conversely, choosing one vertex from each of any four classes gives a copy. Thus the limiting density $L$ in $B_n$ satisfies
\[
               L=\frac{5\cdot4!}{5^4}+\frac{L}{5^3},\qquad L=\frac6{31}.
\]

Write $p^*(G)$ for the probability of inducing $\vec P_4$ in four independent draws, counting repetitions as failures. Replacing each vertex by an independent set of the same size preserves $p^*$, so $p^*(G)\le I(\vec P_4)$. Let $d(G,H)$ be the proportion of ordered pairs on which two labeled graphs differ. Given $G$, choose $H$ maximizing $p^*(H)-\eta d(G,H)$ for a small fixed $\eta>0$. Changing the neighborhood of one vertex or the state of one pair in $H$ can increase $p^*$ by at most $\eta$ times the proportion of pairs changed.

For $G$ sufficiently close to optimal, we use these inequalities to find the first five classes of $H$. We check two flag algebra certificates on all $21\,480$ six-vertex oriented graphs up to isomorphism. The first gives a preliminary upper bound. The second finds an induced $\vec P_4$ such that grouping vertices by their relations to the path gives five nearly equal classes with few exceptions and few incorrect pairs between classes.

We refine the partition by counting paths through each vertex. The hardest error to exclude is an arc from class $i$ to class $i+2$ modulo five. The number of paths it creates depends on the in-degree of its tail and the out-degree of its head within their respective classes. Neither degree can be too large, since each vertex must lie on many paths inside its class and needs a nonneighbor in each such path. These estimates allow us to compare the three possible states of each pair and rule out all errors between classes.

Let $w_i$ be the class proportions and $H_i$ the graphs inside the classes. Then
\[
             p^*(G)+\eta d(G,H)\le p^*(H)
               =24\sum_{i<j<k<\ell} w_iw_jw_kw_\ell+\sum_i w_i^4p^*(H_i).
\]
Replace $p^*(H_i)$ by $I(\vec P_4)$. Since the weights are close to $\frac15$, averaging the largest and smallest increases the resulting bound whenever they differ. Taking the supremum gives $I(\vec P_4)\le\frac{24}{125}+\frac1{125}I(\vec P_4)$.

For stability, put $\delta(G)=L-p^*(G)$. The loss from unequal weights is at least a constant times their squared deviation from $\frac15$. Together with the penalty this bounds the fraction of edits needed at the first split by
\[
                 O\biggl(\sqrt{\delta(G)-\sum_i w_i^4\delta(H_i)}\biggr).
\]
In a class of relative size $m$, the density loss scales as $m^4$ and the edit cost as $m^2$. Stop when $m\le t$ or the graph in the class is no longer close to optimal. Small classes cost at most $t$ in total. There are $O(1/t)$ larger classes, since every child has less than half its parent's mass. The losses telescope, so Cauchy--Schwarz gives a total cost of $O(t+\sqrt{\delta(G)/t})$. Take $t=\delta(G)^{1/3}$ and use $p^*(G)=p(\vec P_4,G)+O(1/n)$.

Finally, stopping the balanced construction after $h$ levels and leaving the final classes independent decreases the limiting path density by $L5^{-3h}$ and the proportion of adjacent pairs by $5^{-h}/2$. This proves sharpness.

\Needspace{10\baselineskip}
\subsection{A directed five-vertex path}\label{sec:directed-five}

For $\vec P_5$, Choi, Lidick\'y and Pfender~\cite[Section~4]{CLP2020} obtained the bounds $24/259\le I(\vec P_5)\le 0.092676$. The lower bound comes from the iterated balanced blowup of $\vec C_6$. A copy either meets five distinct classes or lies in one class. Hence the limiting density $L$ satisfies $6^4L=5!+L$.

\begin{theorem}\label{thm:directed-five}
We have $I(\vec P_5)=\frac{24}{259}$. The iterated balanced blowup of $\vec C_6$ is the unique extremal limit. If $G_n$ is an oriented graph of order $n$ and $p(\vec P_5,G_n)\to\frac{24}{259}$, then $o(n^2)$ edits suffice to turn $G_n$ into this construction.
\end{theorem}

How can we recover six classes from a path on four vertices? Place an induced $\vec P_4$ at four consecutive positions of $\vec C_6$. The relations of a point to the four vertices determine at most one position on the cycle, even if we leave its relation to the vertex in its own position unspecified. We check a flag algebra certificate with $45$ matrices on all $21\,480$ six-vertex oriented graphs up to isomorphism. Together with a bound on the number of paths through a point, it gives a choice of $\vec P_4$ in a maximizing limit for which the six classes are nearly equal. The unassigned mass is less than $1/596$, and two independent points lie in distinct assigned classes with an incorrect relation with probability less than $1/4000$.

For each point and each possible position, sample one point from each of the other five classes. Assign the point to a position minimizing the expected number of incorrect relations in this sample. Changing the relations of a single point cannot increase its probability of lying on a path, almost everywhere. Expanding this comparison in the Bernstein basis gives a uniform bound on the mass of incorrect pairs incident with almost every point.

Choose a point $x$ for which this mass is close to its essential supremum. In correcting an incorrect pair $xy$, we must account for a third point $z$ forming another incorrect pair with $x$ or $y$. Such a point can prevent a transversal from inducing a path and can also help the incorrect pair $xy$ lie on a path. Enumerating the positions of $z$ bounds the sum of these two contributions. If the supremum were positive, correcting all incorrect pairs at $x$ would then give a strict gain.

Write $\Lambda=I(\vec P_5)$ and let $w_i$ and $p_i$ denote the mass and internal path density of class $i$. For the fifth elementary symmetric polynomial $e_5$ we obtain
\[
 \Lambda=5!\,e_5(w)+\sum_{i=1}^6 w_i^5p_i
 \le L\left(1-\sum_{i=1}^6 w_i^5\right)+\Lambda\sum_{i=1}^6 w_i^5.
\]
Indeed, group the $6^5-6$ mixed terms of $(\sum_i w_i)^5$ by their exponent patterns. Pad each pattern with zeros to length five. On any five distinct classes the arithmetic mean over all permutations of the exponents is at least the product of the five weights. Averaging over the six choices gives the inequality since $L=6!/(6^5-6)$. As $\Lambda\ge L$, equality must hold throughout. The pattern $(4,1,0,0,0)$ forces all six weights to be equal. Hence $\Lambda=L$ and each class is extremal. After $h$ iterations only a fraction $6^{-h}$ of the pairs remain undetermined. For fixed $h$, cut convergence fixes all but $o(n^2)$ pairs between the classes at depth $h$, which gives edit stability on letting $h$ tend to infinity.

\Needspace{12\baselineskip}
\subsection{A directed six-vertex path}\label{sec:directed-six}

Choi, Lidick\'y and Pfender~\cite[Section~4]{CLP2020} obtained $\frac{120}{2801}\le I(\vec P_6)\le 0.04323$. The lower bound comes from the iterated seven-cycle. For the undirected path the iterated blowup of the pentagonal prism gives a larger value, $I(P_6)=\frac{480}{11111}$ (\cref{thm:prism}).

\begin{theorem}\label{thm:directed-six}
The iterated balanced blowup of $\vec C_7$ attains
\[
 I(\vec P_6)=\frac{6!}{7^5-1}=\frac{120}{2801}.
\]
\end{theorem}

As in \cref{sec:directed-five}, a path meets six distinct classes or lies in one class. This gives $7^5L=6!+L$ for the limiting density $L$ of the construction.

As in \cref{sec:cube}, fix the number of classes and optimize their weights and the probabilities of the three possible relations on each pair. Write $\Lambda$ for the maximum and suppose $\Lambda\ge L$. The first and second variations in the weights show that a fixed vertex extends to a path with probability $\Lambda$ and a fixed pair with probability at most $2\Lambda$. Varying the relation on the pair gives the same bound after conditioning on any relation of positive probability.

A seven-vertex flag algebra inequality with $635$ Gram blocks gives an induced $\vec P_5$ whose vertices we place consecutively on $\vec C_7$. The relations to this path assign almost all points to seven nearly equal classes. Let $e$ be the probability of an incorrect pair between classes and $b$ the unassigned mass. Minimizing $e+0.08b$ among nearby assignments gives a useful dichotomy. Each assigned point has error mass at most $0.04$, whereas an unassigned point would have error mass at least $0.04$ in any position.

We split the count according to the number of unassigned points. With none, we compare the loss of transversals with the gain from incorrect pairs, accounting for pairs sharing an endpoint. With one unassigned point, we fix its position on the path and enumerate the possible classes of the other five points. Paths through two or more unassigned points contribute at most $\binom62 b^2\cdot2\Lambda$. Combining these estimates and checking the resulting polynomial inequalities in the Bernstein basis forces $b=e=0$ and all seven weights to be equal. Hence $7^5\Lambda\le6!+\Lambda$, as required.

\materials{\files{oriented}{Circle}, \files{layers/stability}{ordered layers}, \files{layers/uniqueness}{uniqueness}, \files{layers/geometric}{geometric comparison}, \files{path7}{$\vec P_7$}, \files{path4}{$\vec P_4$}, \files{path5}{$\vec P_5$}, \files{path6}{$\vec P_6$}.}

\Needspace{19\baselineskip}
\subsection{Long directed paths}\label{sec:long-directed-paths}

For $\vec P_k$, Choi, Lidick\'y and Pfender~\cite[Conjectures~1 and~2]{CLP2020} proposed the two constructions illustrated in \cref{fig:oriented}. Both start with a balanced blowup of $\vec C_{k+1}$. In the unrestricted problem we repeat the construction inside each class. Forbidding $\vec T_3$ precludes this step. Write $I(\vec P_k,\vec T_3)$ for the inducibility in the latter case. The table summarizes the density results. In particular, Conjecture~1 holds in the limit for every $4\le k\le8$. The dash indicates a case not covered here.

\begin{center}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
$k$ & Unrestricted (Conjecture~1) & $\vec T_3$-free (Conjecture~2)\\
\midrule
$4$ & \Cref{thm:directed-four} & \cite[Theorem~3]{CLP2020}\\
$5$ & \Cref{thm:directed-five} & \cite[Theorem~16]{CLP2020}\\
$6$ & \Cref{thm:directed-six} & \cite[Theorem~16]{CLP2020}\\
$7$ & \Cref{thm:paths} & \Cref{thm:path}\\
$8$ & \Cref{thm:paths} & ---\\
Sufficiently large & \cite[Theorem~1.2]{LLZ2026} & \cite[Proposition~1.5]{LLZ2026} and the argument below\\
\bottomrule
\end{tabular}
\end{center}

\Needspace{12\baselineskip}
\begin{corollary}\label{cor:directed-paths}
Put $m=k+1$. We have $I(\vec P_7)=I(P_7)=\frac{80}{4161}$ and $I(\vec P_8)=I(P_8)=\frac{5040}{597871}$. For all sufficiently large $k$,
\[
 I(\vec P_k)=I(P_k)=\frac{k!}{m^{k-1}-1}
 \qquad\text{and}\qquad
 I(\vec P_k,\vec T_3)=\frac{k!}{m^{k-1}}.
\]
For these $k$ and every $n\ge1$, each oriented graph on $n$ vertices contains at most $\frac{n^k-n}{m^{k-1}-1}$ induced copies of $\vec P_k$. Equality holds precisely when $n=m^j$ for some integer $j\ge0$ and the graph is the $j$-fold iterated balanced blowup of $\vec C_m$.

There is an absolute constant $C$ such that for all sufficiently large $k$ and all $n\ge Cm^{3/2}$, the extremal $\vec T_3$-free oriented graphs are precisely the balanced blowups of $\vec C_m$.
\end{corollary}

Forgetting orientations gives $I(\vec P_k)\le I(P_k)$. Conversely, orient every cycle consistently in the iterated balanced blowup of $C_{k+1}$. At the first level where an induced $P_k$ meets several classes, it uses $k$ distinct classes (\cref{sec:paths}) and hence is directed. Apply \cref{thm:paths} for $k=7,8$ and~\cite[Theorem~1.2]{LLZ2026} for large $k$.

In the finite case the latter theorem forces $n=m^j$ at equality and determines the underlying graph. Every induced $P_k$ must be directed. Since any three vertices in consecutive classes extend to such a path, all arcs between classes run consistently around the cycle. Repeating this argument inside each class proves uniqueness.

Now let $D$ maximize the number $N$ of induced copies of $\vec P_k$ among $\vec T_3$-free oriented graphs of order $n\ge Cm^{3/2}$. To apply~\cite[Proposition~1.5]{LLZ2026} to the underlying graph $G$, give each vertex weight $\omega=m/n$. Write $F(G)\coloneqq\omega^k N_k(G)/m$ and let $F_v(G)$ be $\omega^{k-1}/m$ times the number of induced copies of $P_k$ through $v$ in $G$.

The balanced blowup of $\vec C_m$ gives $\omega^k N/m\ge 1-m\omega^2\ge 1-C^{-2}$ by~\cite[Section~4.2]{LLZ2026}. To bound the number $N_v$ of directed copies through $v$, replace $v$ by a nonadjacent twin of a uniformly chosen $u\ne v$, copying all arc directions. This preserves $\vec T_3$-freeness. Each copy avoiding $v$ gives a new copy through $v$ whenever $u$ is one of its $k$ vertices. By extremality, $N_v\ge k(N-N_v)/(n-1)$. Hence
\[
 F_v(G)\ge\frac{\omega^{k-1}N_v}{m}
 \ge\frac{k}{m+(k-1)\omega}\,\frac{\omega^kN}{m}\ge 1-c,
\]
where $c$ is as in~\cite[Proposition~1.5]{LLZ2026}. The last inequality holds if we choose $C$ large enough and then take $k$ sufficiently large.

The proposition gives cyclically ordered classes $V_1,\ldots,V_m$ with $0.9\le\omega|V_i|\le1.1$. Form $G^+$ by making consecutive classes complete to one another and deleting all edges between nonconsecutive classes. If $\varepsilon$ is $\omega^2$ times the number of changed pairs, then $F(G^+)-F(G)\ge\varepsilon/2$. This gain comes entirely from paths meeting more than one class.

In $D$ the in- and out-neighborhoods of each vertex are independent, and arcs between them can only go from out-neighbors to in-neighbors. Thus no neighborhood contains a $\vec P_3$. For each copy of $\vec P_k$ inside $V_i$, every vertex of $V_{i+1}$ is therefore nonadjacent to some vertex of the copy, with indices modulo $m$. Each of the $q_i$ missing pairs between these classes accounts for at most $\binom{|V_i|-1}{k-1}$ copies, and each copy is counted at least $|V_{i+1}|$ times. Since $\omega^2\sum_i q_i\le\varepsilon$, the total normalized contribution of internal copies is at most
\[
 \frac{\omega^k}{m}\sum_{i=1}^m \frac{q_i}{|V_{i+1}|}\binom{|V_i|-1}{k-1}
 \le \frac{1.1^{k-1}}{0.9m(k-1)!}\,\varepsilon .
\]

Make each class of $G^+$ independent and orient the cycle consistently. The resulting graph is $\vec T_3$-free. Every induced $P_k$ meeting several classes in $G^+$ uses $k$ distinct classes and becomes directed. Thus the normalized gain in such directed paths is at least $\varepsilon/2$, more than the loss inside classes if $\varepsilon>0$. Hence $\varepsilon=0$, and equality requires every transversal of $k$ classes in $D$ to be directed. As before, the arcs run consistently around the cycle. Any internal arc would form a transitive triangle with a vertex of the next class.

Moving a vertex from a class of size $a$ to one of size $b\le a-2$ increases the number of transversals by $(a-b-1)e_{k-2}>0$, where $e_{k-2}$ is the elementary symmetric polynomial in the remaining sizes. The balanced blowup gives $m(n/m)^k+O_k(n^{k-1})$ copies, as claimed.

\Needspace{13\baselineskip}
\subsection{The Paley tournament on seven vertices}\label{sec:paley}

Let $T$ be the \emph{Paley tournament} on $\mathbb Z/7\mathbb Z$, where $i\to j$ if $j-i\in\{1,2,4\}$. All five-vertex subtournaments of $T$ are isomorphic, as are all six-vertex subtournaments. Besevic~\cite{BesevicFive,BesevicSix} determined their inducibilities to be $\frac{3}{20}$ and $\frac{120}{2801}$, respectively. In both cases the iterated balanced blowup of $T$ is extremal. What happens if we count copies of $T$ itself?

\begin{theorem}\label{thm:paley}
The inducibility of the Paley tournament $T$ is
\[
                       I(T)=\frac{7!}{7^7-7}=\frac{5}{817}.
\]
Every tournament on $n$ vertices with induced $T$-density $\frac{5}{817}+o(1)$ can be made into an iterated balanced blowup of $T$ by reversing $o(n^2)$ arcs.
\end{theorem}

A set of vertices is a \emph{module} if each vertex outside it sends arcs to all or none of its vertices. Since $T$ has no nontrivial module, a copy meeting two or more parts of a blowup must meet all seven. Thus the limiting density $p$ in the iterated balanced blowup satisfies $7^7p=7!+7p$. We may restrict the upper bound to tournaments since orienting missing pairs preserves every copy of $T$.

A seven-vertex flag algebra calculation with $15$ positive semidefinite matrices gives the upper bound. Of the $456$ nonisomorphic tournaments on seven vertices, $152$ are tight, although only $104$ occur in the iterated blowup. How can we find additional equalities? Stop the recursion at a large depth and fill the last parts with random or transitive tournaments. If each such part has measure $t$, the density of $T$ changes by at most $t^6$, the probability that all seven points lie in one of them. A configuration whose probability is of larger order must therefore have zero slack.

Suppose first that every seven-set is tight. Mark a copy of $T$ and record the arcs between a new vertex and the seven marks. Replacing any one mark must still give a tight tournament. Of the $128$ patterns, $14$ agree with a mark on the other six vertices. Only two more pass the test, those in which the new vertex sends arcs to all or none of the marks. Group each mark with the vertices that agree with it. Replacing a mark by a member of its class gives another copy of $T$. For any vertex outside that class only one bit of its pattern can change, and the test rules out this change. Hence all arcs between the seven classes follow $T$ and their union is a module.

These modules are strongly connected, so any two that meet are nested. Indeed, if they overlap without either containing the other, the arcs between their intersection and either difference all go the same way. Take the maximal modules obtained above and repeat within their seven parts. At a split with proportions $x_1,\ldots,x_7$, the arithmetic--geometric mean inequality applied to the products $x_{i_1}\cdots x_{i_7}$ over the nonconstant words in $[7]^7$ gives
\[
                7!\prod_{i=1}^7 x_i\leq \frac{5}{817}\left(1-\sum_{i=1}^7x_i^7\right).
\]
For a nontrivial split equality requires equal parts. Multiply by the seventh power of the mass of each module and sum. Each copy is counted once on the left, and the sum on the right is at most $5/817$ by telescoping. The ratio of the two sides of the displayed inequality tends to zero at each vertex of the simplex. Hence near equality forces all but $o(1)$ of the weight on the right to come from nearly balanced splits. The first such modules along the branches are disjoint, and the seventh powers of their masses sum to $1-o(1)$. One therefore covers almost all vertices. Each of its seven parts is again near extremal, so we can iterate.

In a near-extremal tournament, a random sample of sufficiently slowly growing size $m$ is itself near extremal and has every seven-set tight with high probability. At fixed depth $h$, one mark per final part determines the partition by the replacement test. Bounded differences give concentration of the part sizes and the proportion of incorrectly oriented pairs simultaneously for all $m^{7^h}$ choices of marks. This transfers the partition to the original tournament. After moving $o(n)$ vertices to balance the parts, only a proportion $7^{-h}+o(1)$ of pairs lie inside the final parts. Let $h$ tend to infinity.

\materials{\files{paley7}{The seven-vertex certificate and the $128$ extensions of a marked copy}.}

\section{Packing densities of permutations}\label{sec:permutations}

The patterns $1324$ and $1342$ differ only in their last two entries. For $1324$ we can use the ordered layers of \cref{thm:layers}. For $1342$ the extremal permuton contains a smaller copy of itself in the lower-left corner. For \hyperref[sec:2413]{$2413$} a single path determines infinitely many such copies.

Write $p(\tau,\pi)$ for the probability that a uniform $|\tau|$-subset of positions in $\pi$ induces $\tau$. The \emph{packing density} $p(\tau)$ is the limit of $\max_{\pi\in S_n}p(\tau,\pi)$. Equivalently, we may maximize over \emph{permutons}, probability measures on $[0,1]^2$ with uniform marginals~\cite{HKMRS2013}. We sample $|\tau|$ points independently and read their vertical ranks from left to right.

\subsection{Reading the ordered layers as a permutation}\label{sec:1324}

Associate an oriented graph with a permutation $\pi$ by drawing $i\to j$ exactly when $i<j$ and $\pi(i)<\pi(j)$. A set of four entries has pattern $1324$ precisely when it induces the graph $H$ of \cref{thm:layers}. Indeed, the source precedes and lies below the other three points, the sink follows and lies above them, and the two middle entries form an inversion. Consequently $p(1324)\le I(H)$.

Conversely, take $\mathcal L$ from \cref{thm:layers}. In each square $[s,t]^2$ put mass $t-s$ uniformly on the descending diagonal, as in \cref{fig:perms}. Its points are pairwise incomparable, and all points in an earlier square precede and lie below all points in a later one. Thus the associated orientation has exactly the required layers. The two middle points of a copy are sampled in one layer, giving
\[
 p(1324)=12\sum_{(s,t)\in\mathcal L}s(t-s)^2(1-t)=I(H).
\]
The extremal layers therefore solve both optimization problems, even though most oriented graphs do not arise from permutations.

\subsection{The packing density of \texorpdfstring{$1342$}{1342}}\label{sec:packing}

Slia{\v c}an and Stromquist~\cite[Theorem~4 and Figure~6]{SS2018} proved $0.198836597<p(1342)<0.198837287$. We show that their seven-block construction is optimal.

Let $\sigma=1357642$, indexed from $0$ to $6$. Take seven squares of side lengths $w_0,\ldots,w_6$ from left to right, with vertical ranks $\sigma_i$, where $w_i\ge0$, $\sum_i w_i=1$ and $w_0<1$. Give square $i$ mass $w_i$. Repeat the construction in the first square and put uniform mass on the rising diagonal of each of the next five. Fill the last square from left to right with successively lower increasing segments, each taking a fraction $1-\rho$ of the remaining width, where $\rho=(\sqrt3-1)/2$.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round,
  border/.style={draw=ink!58,line width=.48pt},
  ascending/.style={draw=ink,line width=1.18pt},
  tail segment/.style={draw=ochre!78!black,line width=1.28pt}]
  \newcommand{\markpoint}[2]{\filldraw[fill=sample,draw=white,line width=.45pt] (#1,#2) circle (2.42pt);}
  \begin{scope}[shift={(-5.05,.51)},x=.77cm,y=.77cm]
    \foreach \i in {1,...,4}{
      \draw[ink!18,line width=.38pt] (\i,.65)--(\i,4.35) (.65,\i)--(4.35,\i);
      \node[below,inner sep=2pt] at (\i,.65) {$\i$};
      \node[left,inner sep=2pt] at (.65,\i) {$\i$};}
    \foreach \i/\j in {1/1,2/3,3/4,4/2} {\markpoint{\i}{\j}}
  \end{scope}
  \coordinate (tailtop) at (6.22,3.54); \coordinate (tailbase) at (6.22,.51);
  \begin{scope}[x=4.05cm,y=4.05cm]
    \fill[teal!9] (0,0) rectangle (.217413,.217413);
    \draw[teal!85!black,densely dashed,line width=.6pt] (0,0) rectangle (.217413,.217413);
    % Each smaller copy is wholly inside the first square.
    \foreach \scalelevel in {1,.217413,.047268}{
      \begin{scope}[scale=\scalelevel]
        \foreach \x/\y/\w in {.217413/.272822/.017060,.234473/.366328/.051610,
            .286083/.565928/.434072,.720155/.417938/.147990,.868145/.289882/.076446}{
          \fill[ink!5] (\x,\y) rectangle ++(\w,\w);
          \ifdim\scalelevel pt>.5pt
            \draw[ascending] (\x,\y)--++(\w,\w);
          \else
            \draw[teal!85!black,line width=.75pt] (\x,\y)--++(\w,\w);
          \fi}
        \fill[ochre!17] (.944590,.217413) rectangle (1,.272823);
        \foreach \j in {0,1,2}{
          \pgfmathsetmacro{\len}{.055410*(.3660254^\j)}
          \draw[ochre!78!black,line width=.73pt]
            ({1-\len},{.217413+.3660254*\len})--({1-.3660254*\len},{.217413+\len});}
      \end{scope}}
    \draw[border] (0,0) rectangle (1,1);
    \draw[ochre!85!black,line width=.42pt] (.94459,.217413) rectangle (1,.272823);
    \draw[ink!60,densely dotted] (1,.272823)--(tailtop)
      (1,.217413)--(tailbase);
    \markpoint{.10133}{.16217}
    \markpoint{.40000}{.679845}
    \markpoint{.62000}{.899845}
    \markpoint{.91000}{.331737}
  \end{scope}
  \begin{scope}[shift={(6.22,.51)},x=3.03cm,y=3.03cm]
    \fill[ochre!6] (0,0) rectangle (1,1);
    \draw[border] (0,0) rectangle (1,1);
    \foreach \j in {0,...,5}{
      \pgfmathsetmacro{\len}{.3660254^\j}
      \pgfmathsetmacro{\rem}{.3660254*\len}
      \fill[ochre!15] ({1-\len},\rem) rectangle ({1-\rem},\len);
      \draw[tail segment] ({1-\len},\rem)--({1-\rem},\len);}
    \draw[border] (0,0) rectangle (1,1);
    \draw[ochre!85!black,dashed,line width=.5pt] (.633975,0) rectangle (1,.366025);
    \draw[ink!55,line width=.36pt] (0,1.05)--(0,1.105) (.633975,1.05)--(.633975,1.105)
      (1,1.05)--(1,1.105) (0,1.077)--(1,1.077);
    \node[fill=white,inner sep=1.5pt] at (.317,1.077) {$1-\rho$};
    \node[fill=white,inner sep=1.5pt] at (.817,1.077) {$\rho$};
  \end{scope}
  \node at (-3.12,-.34) {Pattern $1342$};
  \node at (2.025,-.34) {The extremal permuton};
  \node at (7.735,-.34) {The last square};
\end{tikzpicture}
\caption{The two middle points of the red copy of $1342$ lie on the same rising segment. The lower-left square repeats the construction.}
\label{fig:packing}
\end{figure}

Draw four indices independently with probabilities $\mathbf w=(w_0,\ldots,w_6)$ and sort them as $i\le j\le k\le\ell$. Put $Q(\mathbf w)=\Pr(\sigma_i<\sigma_\ell<\sigma_j\le\sigma_k)$.

\Needspace{15\baselineskip}
\begin{theorem}\label{thm:packing}
We have
\[
    p(1342)=\max_{\mathbf w}
    \frac{Q(\mathbf w)+4(2\sqrt3-3)w_0w_6^3}{1-w_0^4}
    =0.198836597027729706\ldots.
\]
This number has degree $144$ over $\mathbb Q$. The maximizing weights are unique and are approximately
\[
   (0.21741,0.01706,0.05161,0.43407,0.14799,0.07645,0.05541).
\]
The resulting permuton is the unique maximizer. Let $\pi_n^*$ be obtained by choosing one interior point of a segment in each of $n$ equal vertical strips of this permuton (\cref{fig:packing}) and reading the ranks. If $\pi_n\in S_n$ and $p(1342,\pi_n)\to p(1342)$, then $\pi_n$ and $\pi_n^*$ disagree on the relative order of only $o(n^2)$ pairs of positions.
\end{theorem}

To see how the formula arises, consider the copies meeting several squares. The polynomial $Q(\mathbf w)$ counts all of them except those with one point in the first square and a copy of $231$ in the last. The latter square has $231$-density $3(1-\rho)^2\rho/(1-\rho^3)=2\sqrt3-3$. Recursion in the first square gives the denominator in \cref{thm:packing}.

The main obstacle to an upper bound is to justify the seven-square description for an arbitrary maximizing permuton. First and second variations give a top increasing segment. A flag algebra certificate with $127$ matrices on all $7!$ permutations of length seven bounds the sum of the densities of $3142$, $3241$, $4132$ and $4213$ by $0.00002126$. Extending certain triples by a point of the top segment gives these patterns. The bound and the variational inequalities force four increasing blocks between a left portion and a tail of successively lower increasing segments.

For each tail segment, consider the mass of the left portion below it. We compare these cuts with their mean weighted by the segment lengths. Sorting the left portion creates copies ending in the tail that offset losses from removing inversions. Two interval calculations force the cuts to coincide. Equality then forces the geometric tail, no inversions across the common cut and an increasing block above it.

The part below the cut comes first. Each copy meeting both this part and its complement uses just one point of this part. Thus the part itself must be extremal. This gives the recursion.

It remains to determine the seven weights. Subdividing the simplex and bounding the Hessian locally gives a unique maximizer. Eliminating the weights from the stationary equations yields a \href{\reportfiles/proofs/pp1342/results/p1342.json}{polynomial of degree $144$} for $p(1342)$. A rational isolating interval identifies the root corresponding to the optimal weights. Reduction modulo $31$ preserves the degree and gives an irreducible polynomial. Hence this is the minimal polynomial over $\mathbb Q$.

After $k$ steps only mass $w_0^k$ remains undetermined. By compactness and uniqueness, $\pi_n$ and $\pi_n^*$ converge to the same permuton. It is concentrated on the graph of a function, so the proportion of pairs ordered differently tends to zero.

\materials{\files{layers/uniqueness}{Layers for $1324$}, \files{pp1342}{blocks, weights and stability for $1342$}.}

\subsection{The packing density of \texorpdfstring{$2413$}{2413}}\label{sec:2413}

Presutti and Stromquist~\cite[Conjecture~10.1]{PS2010} proposed a recursive construction for $2413$ of density $0.1047360252\ldots$. Romman~\cite{Romman2413} disproved their conjecture by giving a construction of density greater than $0.10473637$. For the upper bound, Slia{\v c}an and Stromquist~\cite[Theorem~5]{SS2018} proved $p(2413)<0.104780464$, and Besevic~\cite{Besevic2413} improved the upper bound to $0.104776$.

The extremal permuton has four strips of equal mass. A single path determines how the points of the left and right strips interleave in vertical order and how those of the top and bottom strips interleave in horizontal order (\cref{fig:2413}).

Let $P$ be a continuous path from $(0,0)$ to $(1,1)$ with both coordinates nondecreasing, symmetric about $x+y=1$. Temporarily multiply both coordinates of the permuton and its mass by four. As $(x,y)$ traverses $P$, place the mass in the first column at each of the two points in the same row.
\[
\begin{array}{c@{\qquad}cc}
 \mathrm dx & (x,1+x+y) & (1+x+y,4-x)\\[2pt]
 \mathrm dy & (3+y,1+x+y) & (1+x+y,1-y)
\end{array}
\]
Each maximal horizontal or vertical segment of length $h$ gives two squares of side $h$. Replace the diagonal in each square by a scaled copy of the whole construction. Back in the unit square, each copy has mass $h/4$.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\footnotesize,line cap=round,line join=round]
\foreach \shift/\heading in {2.15/{The pattern $2413$},7.57/{The maximizing path},13/{The extremal permuton}}
  \node[font=\small,text=ink] at (\shift,4.55) {\heading};
\draw[ink,line width=.55pt] (0,4.18)--(15.16,4.18);
\begin{scope}[shift={(.35,.12)},scale=.9]
  \draw[black!45] (0,0) rectangle (4,4);
  \foreach \i/\j in {1/2,2/4,3/1,4/3}{
    \draw[black!17] (\i-.5,0)--(\i-.5,4) (0,\i-.5)--(4,\i-.5);
  }
  \foreach \i/\j in {1/2,2/4,3/1,4/3}
    \filldraw[chosen vertex] (\i-.5,\j-.5) circle(3.2pt);
\end{scope}
\begin{scope}[shift={(5.77,.12)},scale=3.6]
  \draw[black!45] (0,0) rectangle (1,1);
  \draw[black!40,dashed] (0,1)--(1,0);
  \draw[sea,line width=1.15pt] plot[domain=.32955:.98048,samples=55] (\x,{1.703094/(2-\x)-1});
  \draw[sample,line width=1.15pt] (0,0)--(.32916,0)--(.32916,.01954)--(.32955,.01954)
    (.98046,.67045)--(.98046,.67084)--(1,.67084)--(1,1);
  \node[above right,inner sep=3pt] at (0,0) {$0$};
  \node[below left,inner sep=3pt] at (1,1) {$1$};
\end{scope}
\begin{scope}[shift={(11.2,.12)},scale=.9]
  \draw[black!45] (0,0) rectangle (4,4);
  \foreach \i in {1,3} \draw[black!25,dashed] (\i,0)--(\i,4) (0,\i)--(4,\i);
  \foreach \ang in {0,90,180,270}{
    \begin{scope}[rotate around={\ang:(2,2)}]
      \draw[sea,line width=1pt] plot[domain=.32955:.98048,samples=55] (\x,{\x+1.703094/(2-\x)});
      \filldraw[draw=sample,fill=sample!6,line width=.55pt] (0,1) rectangle (.32916,1.32916);
      \fill[sample] (.98046,2.6513) rectangle (1,2.67084);
      \begin{scope}[shift={(0,1)},scale=.08229]
        \foreach \turn in {0,90,180,270}
          \draw[ink,rotate around={\turn:(2,2)},line width=.42pt] plot[domain=.32955:.98048,samples=15] (\x,{\x+1.703094/(2-\x)});
      \end{scope}
    \end{scope}
  }
\end{scope}
\end{tikzpicture}
\caption{The curved part of the path gives four arcs. Each of the four largest recursive squares has mass about $0.08229$. Smaller steps are omitted.}
\label{fig:2413}
\end{figure}

\Needspace{11\baselineskip}
Write $y(x)$ for the height of $P$ at $x$, choosing either endpoint at a jump. Let $A(P)\coloneqq\int_0^1 y(x)\,\mathrm dx$ and let $S(P)$ be the sum of the fourth powers of the lengths of all maximal horizontal and vertical segments of $P$.

\begin{theorem}\label{thm:2413}
Writing $A=A(P)$ and $y=y(x)$, we have
\[
 p(2413)=\max_P
 \frac{3\bigl(1-2A+2A^2+4\int_0^1 xy\,\mathrm dx-2\int_0^1(2-x)y^2\,\mathrm dx\bigr)}
      {32\bigl(1-S(P)/128\bigr)}
 =0.1047399550082001179\ldots.
\]
There is a unique maximizing path. The resulting permuton is the unique maximizer for $2413$. If $\pi_n\in S_n$ and $p(2413,\pi_n)\to p(2413)$, then the empirical measures of $\pi_n$ converge weakly to this permuton.
\end{theorem}

No two or three consecutive entries of $2413$ form a set of consecutive values. Thus a copy either lies in a single recursive square or uses at most one point from each. The probability that all four points fall in the same square is $2\sum_h(h/4)^4=S(P)/128$, where the sum runs over the segments. Counting the other copies by the order in which the strips interleave gives the numerator in \cref{thm:2413} divided by $32$.

The main difficulty is to justify the four strips and their recursive squares without assuming symmetry. At a maximum, the probability that a fixed point and three random points form a copy is constant almost everywhere on the support. Combining this condition with flag inequalities on seven points and on six points with marked positions rules out mass in the central and corner regions. An exchange of two small sets of points then separates the four strips.

Read the left and right strips in increasing order of height. A first block on the left need not occupy a vertical interval, since points from the right might occur between its lowest and highest points. To bound the length of this block, group copies internal to the left strip by their highest point. Compare their contribution with the loss across a random horizontal cut, choosing the distribution of the cut to cancel the linear terms. If the block were too long, the comparison would force so much interleaving that rearranging the points at some cut would increase the density. Once the length is bounded, a second comparison excludes all interleaving. Applying the argument at the other ends and then to the remaining portions gives blocks occupying intervals in both coordinates.

Let $\Lambda=p(2413)$ and let $\lambda$ be the maximum over symmetric paths. In a maximizing permuton let $q$ be the probability that all four points lie in one first-level square and $v$ the probability of a copy not contained in any one square. Replace the contents of every square by the construction attaining $\lambda$. This preserves $v$. Optimizing over the two paths and the four strip widths gives
\[
                  \Lambda\le v+q\Lambda,\qquad v+q\lambda\le\lambda.
\]
Since $q<1$ and $\Lambda\ge\lambda$, equality holds throughout. In the second inequality equality forces equal widths and the same symmetric path in both directions. Linearizing $2A^2$ at the maximum gives the arc $(2-x)(1+y)=\frac32+A$ in the middle of the path. The gain from recursion gives infinitely many steps shrinking towards the arc at either end. The optimal path is unique. By the first equality every square must itself contain a maximizer. At depth $k$ the remaining squares have side at most $4^{-k}$, giving uniqueness and hence weak stability by compactness.

\materials{\files{pp2413}{Packing density of $2413$ and weak stability}.}

\Needspace{11\baselineskip}
\subsection{The pattern \texorpdfstring{$14523$}{14523}}\label{sec:14523}

Slia{\v c}an and Stromquist~\cite[Table~2]{SS2018} gave a recursive construction and a flag algebra upper bound for $14523$. We prove optimality and stability by varying the mass near two points.

Let $a$ be the unique positive root of $4(a+a^2+a^3+a^4)=1$. In $[a,1]^2$ take two increasing segments of equal width, the first above the second. Put a scaled copy of the entire permuton in $[0,a]^2$.

\begin{theorem}\label{thm:14523}
We have $p(14523)=\frac32 a(1-a)^3=0.1536493260\ldots$. The permuton described above is the unique maximizer. Let $\pi_n^*$ be obtained from it as in \cref{thm:packing}. For $\pi_n\in S_n$, we have $p(14523,\pi_n)\to p(14523)$ if and only if $\pi_n$ and $\pi_n^*$ disagree on the relative order of $o(n^2)$ pairs of positions.
\end{theorem}

For a pattern of length $m$, the first variation shows that every support point of a maximizing permuton has the same probability of forming the pattern with $m-1$ random points. For support points $u,v$ sharing neither coordinate, let $q(u,v)$ be the probability of completing them with $m-2$ random points. Let $b(u)$ be the larger completion probability when we duplicate $u$ into two entries consecutive in position and rank, in either order. Then $2q(u,v)\ge b(u)+b(v)$. Indeed, remove equal amounts of mass near $u$ and $v$ and sample a point from the removed mass. Reinsert that mass there as a monotone segment in the better order. Samples using at most one moved point contribute equally in expectation. Comparing second-order terms and shrinking the neighborhoods gives the inequality.

For $14523$, an increasing pair of duplicates can play only $45$ or $23$. Counting the possible roles of a point unable to play $1$ shows that its inversion partners lie on one side and have mass greater than $1/3$. This gives an increasing segment at the top and another on the right. The pair inequality forces points on each segment to have the same inversion partners up to a null set, ruling out gaps. A point forming inversions with both segments would occur in too few copies. Applying the pair inequality again places the remaining mass $x$ southwest of both segments.

Each copy meeting several blocks uses one point from the lower-left square and two from each segment. For segment widths $y,z$ the contribution is $30xy^2z^2$, maximized for fixed $x$ at $y=z$. All other copies lie in the square, where we can repeat the construction. Hence
\[
    p(14523)=\max_{0<x<1}\frac{15x(1-x)^4}{8(1-x^5)}.
\]
Equality forces $x=a$ and recursion in the square. After $j$ steps only mass $a^j$ is undetermined. Stability follows as in \cref{thm:packing}.

\Needspace{16\baselineskip}
\subsection{Four patterns beginning with \texorpdfstring{$231$}{231}}\label{sec:direct-sums}

The four patterns $23154$, $231654$, $231564$ and $231645$ have the form $231\oplus\sigma$, where $\sigma$ is $21$, $321$, $231$ or $312$, respectively. In a \emph{direct sum} the second block follows the first and all its values are larger. Slia{\v c}an and Stromquist~\cite[Table~2]{SS2018} proposed taking optimal constructions for the two blocks in proportion to their lengths. We show that every maximizing permuton has this form.

Put $\eta=2\sqrt3-3$ and $\rho=(\sqrt3-1)/2$. Let $U$ consist of increasing segments, each above the next, of successive widths $(1-\rho)\rho^j$ for $j\ge0$. A copy of $231$ meeting the first segment uses two points of it. Thus $h=p(231,U)$ satisfies $h=3(1-\rho)^2\rho+\rho^3h$, giving $h=\eta$. Reflecting $U$ in the main diagonal gives a permuton $U^{-1}$ with $p(312,U^{-1})=\eta$.

For a target of length $m$ put a scaled copy of $U$ in $[0,3/m]^2$. In $[3/m,1]^2$ put a decreasing segment for $21$ or $321$, a copy of $U$ for $231$ and a copy of $U^{-1}$ for $312$ (see \cref{fig:perms}). A copy of the target must use three points in the first square and the rest in the second.

\begin{theorem}\label{thm:direct-sums}
We have
\[
 p(23154)=\frac{216}{625}\eta,\qquad
 p(231654)=\frac5{16}\eta,\qquad
 p(231564)=p(231645)=\frac5{16}\eta^2.
\]
For each of these patterns $\tau$, the permuton described above is the unique maximizer. Let $\pi_n^*$ be obtained from it as in \cref{thm:packing}. For $\pi_n\in S_n$, we have $p(\tau,\pi_n)\to p(\tau)$ if and only if $\pi_n$ and $\pi_n^*$ disagree on the relative order of $o(n^2)$ pairs of positions.

For $n\ge5$, every $\pi\in S_n$ maximizing $p(23154,\pi)$ ends in $n,n-1,\ldots,r+1$ for some $3\le r\le n-2$.
\end{theorem}

We first explain why the same permuton $U$ occurs in all four problems. For a random point of a permuton $V$, let $A$ be the mass southwest or northeast of it and $B$ the mass southeast of it. Write $p_\alpha=p(\alpha,V)$. Averaging over the six patterns of length three gives
\[
 \eta-p_{231}=\eta\,\mathbb E[(A-\sqrt3 B)^2]+\frac{p_{132}+p_{213}}{\sqrt3}.
\]
At equality $V$ avoids $132$ and $213$. For two increasing support points, almost every point between them in one coordinate is between them in the other. The uniform marginals therefore give equal horizontal and vertical increments. Hence points of an increasing pair have the same value of $y-x$. Each line of slope one carrying positive mass gives a whole segment, since almost every point between two of its points in horizontal order lies on the line. These segments occur in decreasing order. Elsewhere $A=0$, so $B=0$ almost surely and $1-x\le A+B$ rules out any remaining mass. On a segment with horizontal projection $(l,r)$ we have $r-l=\sqrt3(1-r)$. This determines the successive widths and gives $V=U$.

\paragraph{A decreasing final block.}
For $\tau=23154$ or $231654$, apply the two-point inequality from \cref{sec:14523}. Let $E_z$ be the event that duplicating a support point $z$ in decreasing order completes $m-2$ random points to $\tau$. For $23154$ these points must form $231$ southwest of $z$. For $231654$ we also need a fourth point forming an inversion with $z$, with the triple southwest of both.

Take a highest support point $P$ and a support point $z$ strictly to its right and below it. In every completion both play roles in the decreasing block. Replacing either by a duplicate of the other preserves the pattern. Consequently
\[
 \frac{\Pr(E_P)+\Pr(E_z)}2\le q(P,z)\le\Pr(E_P\cap E_z).
\]
Thus $E_P$ and $E_z$ agree up to a null set. The same holds for a rightmost point $R$ and points above it. Taking $z=R$ shows that $E_P$ and $E_R$ agree. Both have positive probability, since each boundary point lies in copies of $\tau$ and we can delete another point of the final block.

Almost surely the first three points of a random copy lie to the left of $P$. Otherwise, deleting one point of the final block and fixing another as $z$ would give a completion in $E_z$ but not in $E_P$. The same argument applies above $R$. The pair inequality rules out increasing pairs in the union of the two regions, since both points would have to lie in the decreasing block. Thus the support there lies to the right of $P$ and above $R$, including the boundary. Uniform marginals force $P=(t,1)$, $R=(1,t)$ and a decreasing segment in $[t,1]^2$ for some $0<t<1$. For finite maximizers of $23154$, deleting one entry and duplicating another in decreasing order gives the analogous comparison by adding the changes in both directions.

Rescale the lower-left square to obtain $V$. Conditioning on the final inversion or decreasing triple gives
\[
 p_\tau\le\binom{m}{3}\frac{\eta}{3}p_{132}\le c(\eta-p_{231}),
 \qquad c=3\ \text{if }m=5,\quad c=6\ \text{if }m=6.
\]
Indeed, if the common southwest region of the final points has mass $v$, the contribution of the first three points is at most $\eta v^3$. Keep two of the final points chosen before sorting. They form an inversion, and their common southwest region has mass at least $v^3$. The probability that they form an inversion with a further random point southwest of both is $p_{132}/3$.

Put $f(t)=\binom m3 t^3(1-t)^{m-3}$ and $M=f(3/m)$. The only possible cut between the two squares is after the third entry, so
\[
 p(\tau)=t^mp_\tau+f(t)p_{231}
 \le f(t)\eta+\bigl(t^m-f(t)/c\bigr)p_\tau.
\]
If the last coefficient is positive, substituting $p_\tau\le p(\tau)$ gives $p(\tau)<M\eta$, a contradiction. Here we use $M(1-t^m)>(1-M/c)f(t)$ for $0\le t<1$. After division by $1-t$ the difference has positive Bernstein coefficients on both intervals obtained by splitting $[0,1]$ at $5/8$ for $m=5$ and at $1/2$ for $m=6$. The coefficient must therefore be nonpositive. Now $f(t)\le M$, with equality only at $t=3/m$. There the coefficient is strictly negative, so $p_\tau=0$ and $p_{231}=\eta$, giving $V=U$.

\paragraph{Two three-point blocks.}
For $\tau=231564$ or $231645$, let $\mathcal B$ consist of direct sums of two permutations each avoiding $132$ and $213$, allowing an empty block. For each target, a flag algebra certificate with $27$ matrices over $\mathbb Q(\sqrt3)$ gives, for every permuton $\mu$,
\[
 p(\tau,\mu)+\frac3{100}\sum_{\alpha\in S_6\setminus\mathcal B}p(\alpha,\mu)
 \le \frac5{16}\eta^2.
\]
The two certificates are tight on the same $107$ permutations in $S_6$, precisely those in $\mathcal B$. Thus every six-point sample from an extremal permuton belongs to $\mathcal B$ almost surely.

Why do six points suffice? Join two positions of a permutation when they form an inversion. The components are intervals in both orders, since a vertex outside a component cannot lie between the endpoints of an inversion in it. Avoiding $132$ and $213$ is equivalent to forbidding an induced $K_2\sqcup K_1$, that is, to the graph being complete multipartite.

In a larger sample each component must be complete multipartite. Otherwise it contains an edge $uv$ and a vertex $w$ adjacent to neither endpoint. A shortest path from $w$ to $\{u,v\}$, together with $uv$, contains an induced $P_4$ or a triangle with a pendant edge. Neither can occur in $\mathcal B$. Since a complete multipartite graph containing an edge is connected, three disjoint edges in three components are impossible, as are two such edges and an isolated vertex. If just one component contains edges, isolated vertices on both sides of it would give $1324$. Each obstruction uses at most six points. Hence every finite sample belongs to $\mathcal B$ almost surely. Take successively larger initial segments of an infinite sample. Their empirical permutons converge to $\mu$ almost surely. A subsequential limit of the cuts gives two blocks of masses $t$ and $1-t$, each avoiding $132$ and $213$.

Neither block contains $\tau$. Thus for their rescaled permutons $V,W$ we have
\[
 p(\tau,\mu)=20t^3(1-t)^3p(231,V)p(\sigma,W)\le\frac5{16}\eta^2.
\]
Equality forces $t=1/2$, $V=U$ and $W=U$ or $U^{-1}$ according as $\sigma=231$ or $312$.

In all four cases the limiting permuton is supported on the graph of a function up to a null set. Pairing the two permutations at each position as in \cref{thm:packing} gives $\sum_i|\pi_n(i)-\pi_n^*(i)|=o(n^2)$ for every near-maximizing sequence. For fixed $\varepsilon>0$, only $o(n)$ positions move by more than $\varepsilon n$ in rank. Among the remaining positions only pairs within $2\varepsilon n$ in rank can change order. The converse follows by sampling $m$ positions.

\materials{\files{pp231654}{Identities for $231654$}, \files{pp231564-231645}{certificates for $231564$ and $231645$}.}

\subsection{The inversion graph of \texorpdfstring{$215634$}{215634}}\label{sec:inversion}

The \emph{inversion graph} $G_\pi$ joins positions $i<j$ if $\pi(i)>\pi(j)$. The inversion graph of a pattern on a set of positions is the subgraph induced by those positions. For $215634$ the edges are $12,35,36,45,46$. Thus $G_{215634}=K_2\sqcup C_4=F_{31}$. Bodn\'ar et al.~\cite[Theorem~3.14]{BGL+2026} proved that $I(F_{31})=10/81$ and established perfect stability for the disjoint union of a clique and a complete bipartite graph. The unique optimal proportions are $(1/3,1/3,1/3)$.

Take three consecutive blocks $A,B,C$ of sizes differing by at most one. Put the smallest values in $A$ in decreasing order, the largest in $B$ in increasing order and the remaining values in $C$ in increasing order. Write $\pi_n^*$ for any such permutation of length $n$.

\begin{corollary}\label{cor:inversion}
We have $p(215634)=10/81$. The three-block permuton in \cref{fig:perms} is the unique maximizer. For $\pi_n\in S_n$, we have $p(215634,\pi_n)\to10/81$ if and only if $\pi_n$ and $\pi_n^*$ disagree on the relative order of $o(n^2)$ pairs of positions. For all sufficiently large $n$, the permutations described above are precisely the maximizers in $S_n$.
\end{corollary}

Every copy of $215634$ induces $F_{31}$, so $p(215634,\pi)\le p(F_{31},G_\pi)$. The inequality can be strict since $341265$ also induces $F_{31}$ (see \cref{fig:inversion}). In $\pi_n^*$ every choice of two positions per block gives $215634$. Thus
\[
   \frac{10}{81}=\frac{6!}{(2!)^3}\left(\frac13\right)^6
   \le p(215634)\le I(F_{31})=\frac{10}{81}.
\]
\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
  \foreach \dx/\word/\p/\s/\q in {0/215634/{2,1,5,6,3,4}/1/3,8.19/341265/{3,4,1,2,6,5}/5/1}{
    \begin{scope}[xshift=\dx cm]
      \foreach \v [count=\i] in \p{
        \pgfmathtruncatemacro{\first}{int((\i==\s)||(\i==\s+1))}
        \ifnum\first=1 \def\col{sample}\else\def\col{ink}\fi
        \fill[\col] (.409*\i,.409*\v) circle (2.65pt);
        \node[font=\scriptsize,text=\col] at (.409*\i,-.01) {$\i$};}
      \draw[ink!50,line width=.4pt] (.16,.236)--(2.708,.236);
      \draw[forward arc] (2.98,1.43)--(3.66,1.43);
      \draw[sample,line width=1.06pt] (4.29,.84)--(4.29,2.02);
      \foreach \i in {0,1}{
        \pgfmathtruncatemacro{\k}{int(\s+\i)}
        \node[circle,draw=sample,fill=sample!8,text=sample,minimum size=12pt,inner sep=0pt] at (4.29,{2.02-1.18*\i}) {$\k$};}
      \draw[complete pair] (5.5,.84) rectangle (6.68,2.02);
      \foreach \i/\x/\y in {0/5.5/2.02,1/6.68/.84,2/6.68/2.02,3/5.5/.84}{
        \pgfmathtruncatemacro{\k}{int(\q+\i)}
        \node[circle,class disk,minimum size=12pt,inner sep=0pt] at (\x,\y) {$\k$};}
      \node at (1.43,-.50) {$\word$};
      \node at (5.50,-.50) {$G_{\word}$};
    \end{scope}}
\end{tikzpicture}
\caption{Both inversion graphs are $K_2\sqcup C_4$. The labels give the positions of the entries.}
\label{fig:inversion}
\end{figure}
Suppose $p(215634,\pi_n)\to10/81$. By graph stability, $o(n^2)$ edits turn $G_{\pi_n}$ into a clique on $A$ disjoint from a complete bipartite graph with parts $B,C$, each class having size $n/3+o(n)$. It remains to recover the order of these classes.

Choose two positions uniformly from each class. With probability $1-o(1)$ they avoid all edited pairs and give $215634$, since only $o(n^6)$ copies of $F_{31}$ fail to give this pattern. The isolated edge forces the two positions of $A$ to come first. The other four must occur in the order $BBCC$ or $CCBB$.

Thus all but $o(n^2)$ pairs between $A$ and $B\cup C$ have the position in $A$ first. Let $r$ be the probability that a random position of $B$ precedes one of $C$. Two independent such comparisons disagree with probability $2r(1-r)$. This is $o(1)$ by the two possible orders above, since repeated positions have probability $O(1/n)$. Exchanging $B$ and $C$ if necessary, we have $r=1-o(1)$.

Cut after $|A|$ and $|A|+|B|$ positions. At either cut, $k$ misplaced positions on each side give $k^2$ pairs in the wrong order. Hence only $o(n)$ positions need to change classes, including the adjustment to balanced sizes. Away from these positions and the edited pairs, $\pi_n$ and $\pi_n^*$ agree in relative order. Conversely, $o(n^2)$ pairs affect only $o(n^6)$ six-sets. More generally, they affect only $o(n^k)$ sets of any fixed size $k\ge2$. Sampling from a maximizing permuton therefore gives the same limiting pattern densities as $\pi_n^*$, proving uniqueness~\cite{HKMRS2013}.

For sufficiently large $n$, perfect stability forces every extremal graph to have the stated form. Its number of induced copies of $F_{31}$ is $\binom{|A|}2\binom{|B|}2\binom{|C|}2>0$. If the largest and smallest sizes differ by at least two, moving one vertex from the largest class to the smallest increases this product. Hence the sizes are balanced. Since $\pi_n^*$ realizes all these copies, every maximizing permutation must give $215634$ on every choice of two positions per class. This forces the three consecutive blocks in the prescribed order.

\section{Clique densities and local triangle counts}\label{sec:counts}

We minimize the density of four-cliques in graphs with no independent set of size four. We then turn to the maximum triangle-degree at a given edge density and its application to tetrahedron coverings (\cref{sec:cover}).

\subsection{Four-cliques with independence number at most three}\label{sec:four}

Erd\H{o}s~\cite{erdos1962} asked for the minimum number of cliques of a given order in a graph with bounded independence number. Write $\alpha(G)$ for the independence number of $G$. In the case of four-cliques, the density is $p_{4,6}(G)$, so for $\alpha(G)\le3$ we seek to determine
\begin{align*}
    c_{4,4}\coloneqq\lim_{n\to\infty}\min\bigl\{p_{4,6}(G)\colon |V(G)|=n,\ \alpha(G)\le3\bigr\}.
\end{align*}
Three disjoint cliques of nearly equal size give $\frac{1}{27}$. Pikhurko and Vaughan~\cite[Conjecture~6.1]{pikhurko2013} proposed the following construction with a smaller limiting density and conjectured that it is optimal.

Let $F$ be the $8$-cycle with vertices $1,\ldots,8$ in cyclic order and two additional edges $15$ and $26$ (see \cref{fig:four}). A \emph{clique expansion} of $F$ replaces each vertex $i$ by a clique $V_i$ and joins $V_i$ and $V_j$ completely if $ij\in F$, leaving them nonadjacent otherwise. Since $\alpha(F)=3$, every such expansion has independence number at most three. Let
\begin{align*}
    a\coloneqq\frac{1}{4(1+\sqrt[3]{2})}
    \qquad\text{and}\qquad
    b\coloneqq\sqrt[3]{2}\,a.
\end{align*}
The prescribed sizes are $an$ for $V_1,V_2,V_5,V_6$ and $bn$ for the other parts, rounded to integers with sum~$n$. We allow extra edges between the cliques $A\coloneqq V_3\cup V_4$ and $B\coloneqq V_7\cup V_8$.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round,
  added edge/.style={draw=sample,line width=1.02pt}]
  \begin{scope}[xshift=.15cm]
    \foreach \i in {1,...,8}\coordinate (v\i) at ({112.5-45*(\i-1)}:1.38);
    \foreach \x/\lab in {-1.275/B,1.275/A}{
      \filldraw[rounded corners=8pt,draw=sea,fill=sea!7] (\x-.42,-.91) rectangle (\x+.42,.91);
      \node[sea] at ({1.52*\x},0) {$\lab$};}
    \draw[complete pair] (v1)--(v2)--(v3)--(v4)--(v5)--(v6)--(v7)--(v8)--(v1)
       (v1)--(v5) (v2)--(v6);
    \foreach \i in {1,2,5,6}\fill[ink] (v\i) circle (6.0pt) node[white,font=\scriptsize] {$\i$};
    \foreach \i in {3,4,7,8}\fill[sea] (v\i) circle (6.74pt) node[white,font=\scriptsize] {$\i$};
    \node at (0,-1.95) {The two cliques $A$ and $B$};
  \end{scope}
  \foreach \d/\type/\lab in {4.47/0/{No new $K_4$},8.17/1/{A $3+1$ clique},11.87/2/{A $2+2$ clique}}{
    \begin{scope}[xshift=\d cm]
      \foreach \y/\l in {.74/A,-.74/B}{
        \draw[draw=ink!52,fill=ink!3,line width=.54pt] (0,\y) ellipse (1.32 and .54);
        \node[text=ink,font=\footnotesize] at (-1.54,\y) {$\l$};}
      \ifcase\type
        \draw[complete pair] (-.83,.65)--(0,1.02)--(.83,.65)--cycle (-.51,-.69)--(.51,-.69);
        \draw[added edge] (-.83,.65)--(-.51,-.69)--(0,1.02)--(.51,-.69)--(.83,.65);
        \foreach \x/\y in {-.83/.65,0/1.02,.83/.65,-.51/-.69,.51/-.69}\fill[ink] (\x,\y) circle(2.35pt);
      \or
        \draw[complete pair] (-.83,.65)--(0,1.02)--(.83,.65)--cycle;
        \foreach \x/\y in {-.83/.65,0/1.02,.83/.65}{
          \draw[added edge] (\x,\y)--(0,-.69);
          \fill[ink] (\x,\y) circle (2.35pt);}
        \fill[ink] (0,-.69) circle (2.35pt);
      \or
        \foreach \y in {-.71,.71}\draw[complete pair] (-.63,\y)--(.63,\y);
        \foreach \x in {-.63,.63}\foreach \y in {-.63,.63}\draw[added edge] (\x,.71)--(\y,-.71);
        \foreach \x in {-.63,.63}\foreach \y in {-.71,.71}\fill[ink] (\x,\y) circle(2.35pt);
      \fi
      \node at (0,-1.95) {\lab};
    \end{scope}}
\end{tikzpicture}
\caption{The added edges between $A$ and $B$ create a four-clique exactly when they contain a three-edge star or a four-cycle.}
\label{fig:four}
\end{figure}

\Needspace{11\baselineskip}
\begin{theorem}\label{thm:four}
We have $c_{4,4}=\frac{14\sqrt[3]{2}-11}{192}$. Let $G$ be an $n$-vertex graph with $\alpha(G)\le3$ and put
\begin{align*}
    \varepsilon\coloneqq\bigl|p_{4,6}(G)-c_{4,4}\bigr|+\frac{1}{n}.
\end{align*}
Then $O(\varepsilon^{1/3}n^2)$ edits suffice to turn $G$ into a clique expansion of $F$ with the prescribed sizes. The exponent~$\frac{1}{3}$ is best possible.

For all sufficiently large $n$, the extremal graphs are precisely those obtained from an $n$-vertex clique expansion of $F$ with the fewest four-cliques by adding between $A$ and $B$ any $C_4$-free bipartite graph of maximum degree at most two.
\end{theorem}

Since $F$ is triangle-free, every four-clique meets at most two parts. Summing over the edges of $F$ and correcting for cliques counted more than once gives the limiting density
\begin{align*}
    4(2a)^4+4(a+b)^4+2(2b)^4-8a^4-4b^4=\frac{14\sqrt[3]{2}-11}{192}.
\end{align*}

To see why the exponent $1/3$ is best possible, add edges independently with probability $p$ between $A$ and $B$. No vertex outside $A\cup B$ has neighbors in both cliques. Thus every new four-clique splits as $3+1$ or $2+2$ between them. The edge density increases by $8b^2p$, whereas the four-clique density increases by $(2b)^4(8p^3+6p^4)$. Since the edge density of a prescribed expansion is fixed up to $O(1/n)$, an increase of order $p$ requires $\Omega(pn^2)$ edits. Taking $n$ large first and then $p$ small proves sharpness of the exponent in \cref{thm:four}. As in \cref{sec:five}, all eight-vertex graphs obtainable with at most two added edges must be tight. We impose the resulting $835$ equalities and verify the lower bound over $\mathbb Q(\sqrt[3]{2})$ by enumerating the $6\,431$ $K_4$-free complements.

Vertex duplication and linear relations among the tight graphs determine the limiting distribution on eight vertices. We then use the reconstruction method of Pikhurko, Slia\v{c}an, and Tyros~\cite{PikhurkoSliacanTyros2019}. In the complement, neighborhoods on four roots inducing two disjoint edges distinguish the eight parts. Vertices far from every prescribed neighborhood lie in too many four-cliques. Replacing them by adjacent twins of a vertex in the fewest four-cliques bounds their number by $O(\varepsilon n)$.

Among the remaining vertices, $\alpha(G)\le3$ forces all required edges. Each extra edge outside the four pairs in \cref{fig:four} creates $\Omega(n^2)$ four-cliques. Counting three-edge stars bounds the number of edges between $A$ and $B$ by $O(\varepsilon^{1/3}n^2)$. Positive definiteness of the Hessian at the prescribed weights bounds the errors in the part proportions by $O(\sqrt\varepsilon)$. For large extremal graphs the same replacement argument excludes all exceptional vertices. The $3+1$ and $2+2$ splits then forbid precisely three-edge stars and four-cycles between $A$ and $B$.

\Needspace{11\baselineskip}
\subsection{The maximum triangle-degree}\label{sec:triangles}

The \emph{triangle-degree} $t_G(v)$ of a vertex $v$ counts the triangles of $G$ containing $v$. Write $t_{\max}(G)$ for its maximum over all vertices. Razborov~\cite{Razborov2008} determined the minimum asymptotic triangle density at a given edge density. For $\rho\in[0,1]$, Falgas-Ravry, Markstr\"om, and Zhao~\cite{FMZ2021} introduced the corresponding function for the maximum triangle-degree, namely
\begin{align*}
    \tau(\rho)\coloneqq\liminf_{n\to\infty}\min\left\{
        \frac{t_{\max}(G)}{\binom{n-1}{2}}\colon |V(G)|=n,\ |G|\ge\rho\binom{n}{2}
    \right\}.
\end{align*}

\begin{theorem}\label{thm:tau}
We have $\tau(19/27)=8/27$.
\end{theorem}

Suppose that $54\mid n$. Following Falgas-Ravry, Markstr\"om and Zhao~\cite{FMZ2021}, take three $n/27$-regular bipartite graphs of order $n/3$ and form their \emph{join}, adding all edges between distinct parts. Every vertex has degree $2n/3+n/27=19n/27$. For a vertex $v$ in the first part, the other two vertices of a triangle can lie in different outside parts, one in the first part and one outside, or together in a single outside part. Thus
\[
 t_G(v)=\left(\frac n3\right)^2+\frac n{27}\frac{2n}3
          +2\cdot\frac12\frac n3\frac n{27}=\frac4{27}n^2.
\]
This upper bound works for any three triangle-free regular graphs of the indicated orders and degrees.

For the lower bound put $d(G)\coloneqq 2|G|/n^2$ and $m(G)\coloneqq 2t_{\max}(G)/n^2$. Given a root $v$, two vertices sampled with replacement complete a triangle with probability $2t_G(v)/n^2$. We multiply its deficit from $\frac{8}{27}$ by a weight depending on a six-vertex flag rooted at $v$. Each of the $544$ weights is at least~$\frac{1}{1000}$. Averaging over eight vertices gives
\begin{align*}
    m(G)\le\frac{8}{27}
    \quad\Longrightarrow\quad
    \frac{19}{27}-d(G)\ge\frac{1}{1000}\left(\frac{8}{27}-m(G)\right).
\end{align*}
Thus $d(G)\ge\frac{19}{27}-o(1)$ implies $m(G)\ge\frac{8}{27}-o(1)$, giving the lower bound on $\tau\bigl(\frac{19}{27}\bigr)$.

With this normalization we can also characterize equality for finite graphs.

\begin{theorem}\label{thm:join}
Let $G$ be a graph of order $n\ge3$. Then $d(G)\ge\frac{19}{27}$ and $m(G)\le\frac{8}{27}$ if and only if $54\mid n$ and $G$ is the join of three $\frac{n}{27}$-regular triangle-free graphs of order $\frac{n}{3}$.

If $d(G)\ge\frac{19}{27}-o(1)$ and $m(G)\le\frac{8}{27}+o(1)$, then $o(n^2)$ edits suffice to obtain a join of three triangle-free graphs whose orders differ by at most one and whose internal degrees are uniformly $\frac{n}{27}+o(n)$. Up to permutation, any two such partitions differ on $o(n)$ vertices.
\end{theorem}

The $682$ tight eight-vertex graphs are exactly the joins of at most three triangle-free graphs. Induced subgraphs of order at most seven detect this property, so the induced removal lemma~\cite{AFKS2000} gives the decomposition up to $o(n^2)$ edits. Two matrices for rooted pairs control the mean square deviation of $\deg_G(v)/n$ from $\frac{19}{27}$. The degree and triangle-degree conditions give $\bigl(z-\frac{1}{3}\bigr)\bigl(z-\frac{5}{9}\bigr)=0$ for each positive limiting part proportion $z$, forcing three equal parts. In the language of graph limits~\cite{Lovasz2012}, the extremal graphons for $\tau\bigl(\frac{19}{27}\bigr)$ are exactly the balanced joins of three triangle-free graphons, each of degree $\frac{1}{9}$ almost everywhere in its own probability space.

For \href{\reportfiles/proofs/triangles/construction/verify_54.py}{$n=54$} the binomial threshold requires $1007$ edges, compared with $1026$ in \cref{thm:join}. At this lower threshold the minimum of $t_{\max}(G)$ is $399$. All minimizers are joins of an independent set of order $16$ with either two $2$-regular graphs of order $19$ or a perfect matching on $18$ vertices and a triangle-free cubic graph on $20$ vertices.

To see this, take a vertex $v$ of maximum degree $D\ge38$ and put $A=N_G(v)$ and $B=V(G)\setminus A$. Summing degrees over $B$ bounds the number of edges meeting $B$ by $D|B|$. Thus
\[
 t_G(v)=|G[A]|\ge1007-D(54-D)\ge399.
\]
Equality forces $D=38$ and $B$ to be an independent set complete to $A$. Suppose $t_{\max}(G)=399$. If a vertex of $A$ also has degree $38$, the same argument gives a second such set disjoint from $B$. The remaining $22$ vertices span $47$ edges. One has at least five neighbors among them and hence lies in at least $16^2+32\cdot5>399$ triangles. Thus $H=G[A]$ is $21$-regular, since its average degree is $21$ and its maximum degree is at most $21$.

It remains to split $H$ into a join. Let $C_x$ be the closed neighborhood of $x$ in $F=\overline H$, so $|C_x|=17$. Since $t_H(x)\le399-16\cdot21=63$ and $t_H(x)=399-17\cdot21+|H[C_x]|$, at most $21$ pairs in $C_x$ are missing from $F$. Hence at most $42$ edges of $F$ leave $C_x$. For $j=|C_x\cap C_y|$ we obtain $j(17-j)\le42+21$ by counting the pairs in $C_y$ across this cut. Thus $j\le5$ or $j\ge12$. The condition $j\ge12$ defines an equivalence relation, since two $12$-subsets of a $17$-set intersect in at least seven points.

Each neighbor of $x$ in $F$ outside its equivalence class sends at least $12$ edges out of $C_x$. There are at most three such neighbors, so each class has at least $14$ vertices. No class is the whole graph since $\sum_y|C_x\cap C_y|=17^2<38\cdot12$. Thus there are two classes. If $k$ neighbors of $x$ lie across the partition, then at least $k(17-k-3)$ pairs in $C_x$ are missing from $F$, so $k\le1$. Suppose an edge of $F$ crosses, with endpoint $x$ in the larger class of size $b$. Its other endpoint misses $15$ vertices in $C_x$. The $16$ vertices of $C_x$ in the larger class span at least $b(b-17)/2-(b-16)^2\ge10$ edges of $H$, since $19\le b\le24$ and the internal degrees in $H$ are between $b-17$ and $b-16$. This contradicts $|H[C_x]|\le21$.

Consequently $H$ is a join, with internal degree $s-17$ in a part of size $s$. Sizes $17,21$ give at least $17\cdot4>63$ triangles through a vertex of the larger part. For sizes $18,20$, a vertex in the larger part already lies in $9+18\cdot3=63$ triangles meeting the smaller part, so the cubic graph must be triangle-free. For sizes $19,19$ the corresponding count is $57$ and at most one further triangle lies inside its part. Both families give $t_{\max}(G)=399$.

\subsection{Unequal parts and a counterexample}\label{sec:unequal}

Falgas-Ravry, Markstr\"om, and Zhao~\cite[Conjecture~1.7]{FMZ2021} conjectured that $\tau(\rho)=2\rho-\frac{10}{9}$ for $\frac{2}{3}\le\rho\le\frac{13}{18}$. The next result disproves this conjecture.

\begin{theorem}\label{thm:interval}
For $\frac{115}{162}\le\rho\le\frac{13}{18}$, we have
\begin{align*}
    \tau(\rho)\le 2\rho-\frac{10}{9}-\frac{1}{8}\left(\rho-\frac{115}{162}\right).
\end{align*}
In particular, $\tau\bigl(\frac{13}{18}\bigr)\le\frac{215}{648}<\frac{1}{3}$.
\end{theorem}

For integers $k\ge1$ and $0\le j\le k$, join regular bipartite graphs of orders $192k,120k,120k$ and degrees $60k+7j,4j,4j$, respectively. The last row of \cref{fig:counts} shows the case $j=k$. All triangle-degrees are equal and
\begin{align*}
    d(G)=\frac{115}{162}+\frac{j}{81k}
    \qquad\text{and}\qquad
    m(G)=\frac{25}{81}+\frac{5j}{216k}.
\end{align*}
Choosing the least $j$ with $d(G)\ge\rho$ and letting $k$ tend to infinity proves \cref{thm:interval}.

At $\rho=13/18$ the difference from the proposed line is $1/648$. More generally the improvement is strict throughout $(115/162,13/18]$. The optimality of the unequal join is left open.

\materials{\files{four}{Four-cliques and finite extremizers}, \files{triangles}{triangle-degrees and joins}.}

\section{Extremal problems for triple systems}\label{sec:triples}

For a vertex $x$ of a triple system $H$, its \emph{link} $L_H(x)$ is the graph on $V(H)\setminus\{x\}$ with edges $uv$ such that $xuv\in H$. A triangle of $L_H(x)$ gives a tetrahedron through $x$ exactly when it is also a triple of $H$.

\subsection{Covering vertices by tetrahedra}\label{sec:cover}

The \emph{tetrahedron} $K_4^{(3)}$ consists of all four triples on four vertices. Let $c_1(N,K_4^{(3)})$ be the largest minimum vertex degree of an $N$-vertex triple system in which some vertex lies in no tetrahedron.

Falgas-Ravry, Markstr\"om, and Zhao~\cite[Theorem~1.3]{FMZ2021} proved that the \emph{vertex-degree covering density}
\begin{align*}
    c_1(K_4^{(3)})\coloneqq\lim_{N\to\infty}\frac{c_1(N,K_4^{(3)})}{\binom{N-1}{2}}
\end{align*}
lies between $\frac{19}{27}$ and $\frac{19}{27}+7.4\cdot10^{-9}$.

\Needspace{7\baselineskip}
\begin{theorem}\label{thm:cover}
We have $c_1(K_4^{(3)})=19/27$. For every integer $n\ge3$,
\[
 c_1(n+1,K_4^{(3)})\le \left\lfloor\frac{19}{54}n^2\right\rfloor.
\]
\end{theorem}

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round,
 vertex/.style={circle,fill=white,draw=ink,inner sep=0pt,minimum size=12pt,font=\footnotesize}]
\foreach \x/\lab in {2.25/{Choose the link $G=L_H(x)$},7.92/{A triangle in $G$},13.49/{Three faces through $x$}}
  \node[ink] at (\x,2.1) {\lab};
\draw[ink,line width=.6pt] (0,1.79)--(15.8,1.79);
\begin{scope}[shift={(2.25,0)}]
 \coordinate (a) at (0,1.08);
 \coordinate (b) at (-1.32,-.80);
 \coordinate (c) at (1.32,-.80);
 \draw[ink!60,line width=2pt] (a)--(b)--(c)--cycle;
 \foreach \p/\dx/\dy in {a/0/-.18,b/.18/.09,c/-.18/.09}{
   \draw[draw=ink,fill=ink!6,line width=.7pt] (\p) circle(.52);
   \fill[ink] ($(\p)+(\dx,\dy)$) circle(2pt);}
 \node[font=\footnotesize,align=center] at (0,-1.95) {Three equal parts\\with internal degree $n/27$};
\end{scope}
\draw[forward arc] (4.35,0)--(5.72,0) node[midway,above=2pt,font=\footnotesize] {select};
\begin{scope}[shift={(7.92,0)}]
 \foreach \i/\px/\py in {a/-1.18/-.79,b/1.18/-.79,c/0/1.14}
   \node[vertex] (\i) at (\px,\py) {$\i$};
 \draw[draw=ink,line width=1.1pt] (a)--(b)--(c)--(a);
 \node[font=\footnotesize,align=center] at (0,-1.95) {$ab,bc,ca\in G$\\so $xab,xbc,xca\in H$};
\end{scope}
\draw[forward arc] (9.77,0)--(11.08,0) node[midway,above=2pt,font=\footnotesize] {add $x$};
\begin{scope}[shift={(13.49,-.01)}]
 \coordinate (a) at (-1.55,-1.07);
 \coordinate (b) at (1.55,-1.07);
 \coordinate (c) at (0,.03);
 \coordinate (x) at (0,1.49);
 \fill[ink!9] (x)--(a)--(b)--cycle;
 \fill[ink!16] (x)--(b)--(c)--cycle;
 \fill[ink!23] (x)--(c)--(a)--cycle;
 \draw[ink,line width=.95pt] (a)--(x)--(b) (x)--(c);
 \filldraw[fill=sample!7,draw=sample,densely dashed,line width=.95pt] (a)--(b)--(c)--cycle;
 \node[sample,font=\footnotesize] at (0,-.68) {$abc\notin H$};
 \foreach \i in {a,b,c}\node[vertex] at (\i) {$\i$};
 \node[vertex,fill=ink,text=white] at (x) {$x$};
 \node[font=\footnotesize,align=center] at (0,-1.94) {Omit the base triangle\\to keep $x$ uncovered.};
\end{scope}
\end{tikzpicture}
\caption{Keeping $x$ uncovered by omitting the triangles of its link.}
\label{fig:cover}
\end{figure}

For the upper bound in \cref{thm:cover}, let $x$ be an uncovered vertex of a triple system $H$ of order $n+1$. Put $G=L_H(x)$. No triangle of $G$ belongs to $H$. By the weighted inequality in \cref{sec:triangles}, if $\deg_H(x)=|G|>\frac{19}{54}n^2$, then $t_G(v)>\frac{4}{27}n^2$ for some $v$, so $\deg_H(v)\le\binom{n}{2}-t_G(v)<\frac{19}{54}n^2$.

Conversely, take the balanced join $G$ from \cref{sec:triangles} on $n$ vertices, with $54\mid n$. As in \cref{fig:cover}, add $x$, use $G$ as its link and take every triple away from $x$ except the triangles of $G$. This leaves $x$ uncovered. For $v\ne x$ the degrees are
\[
 \deg_H(x)=|G|=\frac{19n^2}{54},
 \qquad
 \deg_H(v)=\binom{n-1}{2}+\deg_G(v)-t_G(v)
            =\frac{19n^2}{54}-O(n).
\]
Together with the existence of the covering-density limit this gives the matching lower bound.

\subsection{Two six-vertex forbidden triple systems}\label{sec:bt}

For a triple system $F$, we say that $G$ is \emph{$F$-free} if it contains no copy of $F$ as a subhypergraph. The \emph{Tur\'an density} of $F$ is
\begin{align*}
    \pi(F)\coloneqq\lim_{n\to\infty}\max\left\{\frac{|G|}{\binom{n}{3}}\colon |V(G)|=n,\ G\text{ is $F$-free}\right\}.
\end{align*}

Baber and Talbot~\cite[Theorems~25 and~26]{BT2012} studied ten triple systems in connection with the tetrahedron problem. The last two in their list differ in just one triple. In their notation,
\begin{align*}
    H_9    &\coloneqq \{123,124,134,125,135,245,236,346,356,456\},\\
    H_{10} &\coloneqq \{123,124,134,125,135,245,236,246,346,456\}.
\end{align*}

The classical lower bound $\pi(K_4^{(3)})\ge\frac{5}{9}$ comes from Tur\'an's construction $T_n$. Partition the vertices into three sets $A,B,C$ whose sizes differ by at most one. Take all triples of types $ABC$, $AAB$, $BBC$, and $CCA$, where, for instance, $AAB$ denotes a triple with two vertices in $A$ and one in $B$ (see \cref{fig:triples}).

For $i\in\{9,10\}$, Baber and Talbot proved that forbidding both $K_4^{(3)}$ and $H_i$ gives density $\frac{5}{9}$ and stability with respect to $T_n$. For the individual problems they reported numerical upper bounds of $0.555566$ and $0.55555557$, respectively. We show that the restriction on tetrahedra can be dropped in both cases.

\begin{theorem}\label{thm:bt}
We have $\pi(H_9)=\pi(H_{10})=\frac{5}{9}$. Moreover, for each $i\in\{9,10\}$, if $G_n$ is an $H_i$-free triple system on $n$ vertices with $|G_n|=\bigl(\frac{5}{9}+o(1)\bigr)\binom{n}{3}$, then $o(n^3)$ edits suffice to turn $G_n$ into $T_n$.
\end{theorem}

To prove the common lower bound, suppose that $T_n$ contains one of the two forbidden systems. By cyclic symmetry put vertex $1$ in $A$. Its link has pair types $AB,BC,CC$, so every triangle of this link lies in $B\cup C$ and contains at most one vertex of $B$. The two triangles $234$ and $235$ in the link put $2,3,4,5$ in $B\cup C$. The triple $245$ must have type $BBC$. Since $2$ is adjacent to both $4$ and $5$ in the link, we must have $4,5\in B$ and $2,3\in C$. Now $236$ forces $6\in A$, whereas $456$ forces $6\in C$.

For the upper bound we reduce both problems to the same five-vertex configuration. Let $L_v(H_i)$ denote the link of $v\in\{1,6\}$ on $\{2,3,4,5\}$. The link at $1$ lacks only the pair $45$, which belongs to both links at $6$ (see \cref{fig:turan}). Identifying $1$ and $6$ therefore gives the same five-vertex triple system $J$ in both cases. Write $z$ for the merged vertex. The edges of $J$ are $245$ and the six triples through $z$.
\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
  \foreach \dx/\stage/\lab in {0/1/{L_1(H_i)},4.01/2/{L_6(H_9)},7.89/3/{L_6(H_{10})},12.25/4/{L_z(J)}}{
    \begin{scope}[xshift=\dx cm]
      \foreach \i/\x/\y in {2/-.96/.92,3/.96/.92,4/.96/-.92,5/-.96/-.92}
        \node[circle,class disk,minimum size=13pt,inner sep=0pt] (v\i) at (\x,\y) {$\i$};
      \draw[complete pair] (v2)--(v3)--(v4);
      \ifnum\stage=1
        \draw[ink!45,densely dashed] (v4)--(v5);
      \else
        \draw[sea,line width=1.5pt] (v4)--(v5);
      \fi
      \ifnum\stage=2
        \draw[sample,line width=1.21pt] (v3)--(v5);
      \else\ifnum\stage=3
        \draw[sample,line width=1.21pt] (v2)--(v4);
      \else
        \draw[complete pair] (v2)--(v5) (v2)--(v4) (v3)--(v5);
      \fi\fi
      \node at (0,-1.61) {$\lab$};
    \end{scope}}
  \node at (2.00,0) {$\cup$};
  \node at (5.95,0) {or};
  \node at (10.04,0) {$=$};
  \draw[ink!60,line width=.58pt] (2.53,1.25)--(2.34,1.25)--(2.34,-1.25)--(2.53,-1.25)
        (9.37,1.25)--(9.56,1.25)--(9.56,-1.25)--(9.37,-1.25);
\end{tikzpicture}
\caption{Identifying $1$ and $6$ gives the same link in both cases. The red diagonals already belong to $L_1(H_i)$.}
\label{fig:turan}
\end{figure}
In an $H_i$-free triple system, each ordered quadruple $2,3,4,5$ extends to at most one such $J$, since two choices for the merged vertex would give a copy of $H_i$. Thus a random set of bounded size contains $J$ with probability $O(1/n)$.

Fix $i$ and take an $H_i$-free sequence of density tending to $\pi(H_i)$. Deleting $o(n)$ vertices of low degree leaves a triple system $G$ of order $m=n-o(n)$ with minimum degree at least $\bigl(\frac{5}{9}-o(1)\bigr)\binom{m-1}{2}$. Indeed, for fixed $\delta>0$, each deletion below the threshold $\bigl(\frac{5}{9}-\delta\bigr)\binom{m-1}{2}$ increases the excess over $\pi(H_i)\binom{m}{3}$ by at least $\delta\binom{m-1}{2}$. Since the initial excess is $o(n^3)$ and the excess remains at most $o(n^3)$ while $m\ge\frac{n}{2}$, this permits only $o(n)$ deletions. Now let $\delta$ tend to zero sufficiently slowly.

We use the degree condition as in \cref{sec:triangles}. The certificate need only handle configurations avoiding both $J$ and $H_i$, since the exceptional sets contribute $o(1)$ to the average. For a distinguished root $v$ and two further random vertices $x,y$, we multiply $\mathbf 1_{\{vxy\in G\}}-\frac{5}{9}$ by a nonnegative weight depending on the rooted configuration. These terms have expectation at least $-o(1)$. For $H_{10}$ we work on six vertices. For $H_9$ we average the six-vertex terms over the seven vertex deletions and add the seven-vertex terms. In rounding the latter certificate we impose $25$ equalities. Ten come from $T_n$ and the other fifteen follow from a linear combination of the constraints.

The key to stability is that every admissible configuration containing a tetrahedron has slack greater than $\frac{1}{27}$ for $H_{10}$ and $\frac{1}{200}$ for $H_9$. Thus, for a uniformly chosen four-set $S\subseteq V(G)$, averaging either certificate gives
\begin{align*}
    \frac{|G|}{\binom{m}{3}}+\frac{1}{200}\Pr\bigl(G[S]\cong K_4^{(3)}\bigr)\le\frac{5}{9}+o(1).
\end{align*}
This proves the upper bound and shows that $G$ contains $o(m^4)$ tetrahedra. By the hypergraph removal lemma~\cite{FR2002,Gowers2006}, deleting $o(m^3)$ edges destroys them all. The resulting triple system is still $H_i$-free, so the stability theorem of Baber and Talbot~\cite[Theorem~26]{BT2012} applies. Restoring the deleted vertices and balancing the parts costs $o(n^3)$ further edits, proving \cref{thm:bt}.

\subsection{A strict local minimum for cancellative triple systems}\label{sec:fano}

A triple system $H$ is \emph{cancellative} if no edge contains the symmetric difference of two other distinct edges. Its \emph{shadow} $\partial H$ consists of all pairs contained in its edges. For $|V(H)|=n$, write
\begin{align*}
    d(\partial H)\coloneqq\frac{2|\partial H|}{n^2}
    \qquad\text{and}\qquad
    d(H)\coloneqq\frac{6|H|}{n^3}.
\end{align*}
For $x\in[0,1]$, define the \emph{feasible region function} $g(x)$ as the maximum limiting value of $d(H)$ over sequences of cancellative triple systems with $n\to\infty$ and $d(\partial H)\to x$.

Liu and Mubayi~\cite{LiuMubayi2021} studied this function and gave a family of Fano blowups connecting $\bigl(\frac{2}{3},\frac{2}{9}\bigr)$ and $\bigl(\frac{6}{7},\frac{6}{49}\bigr)$. Liu~\cite{Liu2024} proved that $g$ has infinitely many strict local maxima, including $\frac{2}{3}$ and $\frac{6}{7}$, and asked for an explicit nontrivial local minimum of a feasible region function. We find one between these two maxima.

\begin{theorem}\label{thm:fano}
For every $x\in\bigl[\frac{2}{3},\frac{6}{7}\bigr]\setminus\bigl\{\frac{21}{25}\bigr\}$, we have $g\bigl(\frac{21}{25}\bigr)=\frac{3}{25}<g(x)$.
\end{theorem}

We first construct a family whose density has a unique minimum of $3/25$ at shadow density $21/25$. It then suffices to prove a matching upper bound at this one point.

The \emph{Fano plane} consists of seven points and seven lines of size three, with each pair on a unique line. A \emph{blowup} replaces the points by disjoint classes and takes all triples meeting three classes whose indices form a line. Give each point on one line weight $t\in\bigl[\frac{1}{7},\frac{1}{3}\bigr]$ and each remaining point weight $\frac{1-3t}{4}$. The limiting shadow and triple densities are, respectively,
\begin{align*}
    x(t)\coloneqq 1-3t^2-\frac{(1-3t)^2}{4}
    \qquad\text{and}\qquad
    y(t)\coloneqq 6t^3+\frac{9}{4}\,t(1-3t)^2.
\end{align*}

Indeed, two vertices form a shadow pair precisely when their classes differ. Writing $s=(1-3t)/4$, one line has weight product $t^3$ and each of the six others has weight product $ts^2$. These products account for the two terms of $y(t)$ after multiplying by $3!$.

As $t$ increases, $x(t)$ decreases from $\frac{6}{7}$ to $\frac{2}{3}$. Since
\begin{align*}
    y(t)-\frac{3}{25}=\frac{3}{100}(5t-1)^2(35t-4),
\end{align*}
we have $g\bigl(x(t)\bigr)\ge y(t)>\frac{3}{25}$ except at $t=\frac{1}{5}$, where $x(t)=\frac{21}{25}$ and $y(t)=\frac{3}{25}$ (see \cref{fig:fano}).

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\footnotesize,line cap=round,line join=round,
 axis/.style={draw=black!60,line width=.5pt},
 lower/.style={draw=ink,line width=1.1pt},
 upper/.style={draw=black!55,dash pattern=on 2.6pt off 1.7pt,line width=.78pt}]
\draw[ink,line width=.6pt] (0,4.06)--(15.8,4.06);
\foreach \x/\head in {2.33/{Weighted Fano plane},7.92/{Attainable densities},13.55/{Near the minimum}}
 \node[font=\small,text=ink] at (\x,4.42) {\head};
\begin{scope}[shift={(2.33,.29)}]
  \coordinate (p4) at (0,3.06);
  \coordinate (p5) at (-1.76669,0);
  \coordinate (p6) at (1.76669,0);
  \path (p4)--coordinate[midway] (p1) (p5);
  \path (p4)--coordinate[midway] (p2) (p6);
  \path (p5)--coordinate[midway] (p3) (p6);
  \coordinate (p7) at (0,1.02);
  \draw[ink,line width=.7pt] (p4)--(p5)--(p6)--cycle (p4)--(p3) (p5)--(p2) (p6)--(p1);
  \draw[sample,line width=1.05pt] (p7) circle (1.02);
  \foreach \i in {1,2,3}
   \filldraw[fill=sample!10,draw=sample] (p\i) circle(8.49pt) node[black] {$\i$};
  \foreach \i in {4,5,6,7}
   \filldraw[fill=ink!6,draw=ink] (p\i) circle(6pt) node[black] {$\i$};
  \node at (0,-.84) {\textcolor{sample}{$1/5$ on line $123$},\quad $1/10$ elsewhere};
\end{scope}
\begin{scope}[shift={(5.58,.19)}]
 \draw[axis] (0,3.41)--(0,0)--(4.88,0);
 \foreach \x/\s in {.1817/{2/3},2.1567/{3/4},4.696/{6/7}}
   \draw[axis] (\x,0)--++(0,-.075) node[below=1pt,black] {$\s$};
 \foreach \y/\s in {.203/0.12,1.073/0.15,1.943/0.18,2.813/0.21}
   \draw[axis] (0,\y)--++(-.075,0) node[left=1pt,black] {$\s$};
 \draw[upper] (0.181700,3.167444) .. controls (1.686462,2.553688) and (3.191224,1.589213) .. (4.695986,0.274020);
 \draw[lower] (4.695986,0.274020) .. controls (4.695986,0.274020) and (3.191224,-0.515095) .. (0.181700,3.167444);
 \draw[sea,densely dotted,line width=.75pt] (3.65,.11) rectangle (4.75,.38);
 \filldraw[fill=sample,draw=white] (4.289700,0.203000) circle(2.25pt);
 \draw[upper] (2.08,3.05)--(2.56,3.05) node[right,black] {$x(1-x)$};
 \draw[lower] (2.08,2.59)--(2.56,2.59) node[right,black] {Fano family};
 \node at (2.43,-.77) {Shadow density $x$};
 \node[anchor=south west,inner sep=1pt] at (.03,3.45) {Triple density $y$};
\end{scope}
\begin{scope}[shift={(11.44,.19)}]
 \draw[axis] (0,3.39)--(0,0)--(4.26,0);
 \foreach \x/\s in {.651/{0.82},2.511/{0.84},4.1053/{6/7}}
   \draw[axis] (\x,0)--++(0,-.075) node[below=1pt,black] {$\s$};
 \foreach \y/\s in {.4025/{0.120},2.0125/{0.122}}
   \draw[axis] (0,\y)--++(-.06,0) node[left=1pt,black] {$\s$};
 \draw[black!38,densely dashed] (0,.4025)--(2.511,.4025)--(2.511,0);
 \draw[lower] (4.105286,2.373929) .. controls (4.105286,2.373929) and (2.753318,-2.641435) .. (0.049383,3.326848);
 \filldraw[fill=sample,draw=white,line width=.52pt] (2.511000,0.402500) circle(2.55pt);
 \draw[sample] (2.511,.57)--(2.511,1.49);
 \node[black] at (2.511,1.85) {$\left(\frac{21}{25},\frac3{25}\right)$};
 \node at (2.17,-.77) {Shadow density $x$};
\end{scope}
% The Bezier control polygon goes below the plotted curve.
\pgfresetboundingbox
\path[use as bounding box] (-.01,-.85) rectangle (15.84,4.65);
\end{tikzpicture}
\caption{The circle is the heavy line of the Fano plane. The solid lower bound is magnified on the right. The dashed upper bound is due to Liu and Mubayi~\cite{LiuMubayi2021}.}
\label{fig:fano}
\end{figure}

For the upper bound, sample six vertices independently with replacement and record their shadow pairs and triples. A pair may belong to the shadow even if no sampled triple contains it. Each triple must span a shadow triangle, and $abc,abd\in H$ with $c\ne d$ implies $cd\notin\partial H$. There are $804$ admissible configurations up to isomorphism. Call a sample \emph{good} if it is one of the $19$ configurations arising from a Fano blowup, and let $\eta$ be the probability of a bad sample.

Write $x=d(\partial H)$ and $y=d(H)$. The eight rational positive semidefinite blocks and the two lists of multipliers in the certificate give, after averaging,
\[
 (1+\mathbb E B)(y-3/25)+(\mathbb E A)(x-21/25)
             \le -\eta/5000.
\]
Here $A$ is evaluated on the four positions outside a tested pair, and $B$ on the three outside a tested triple. Independence gives the products above. The finite checks give $|A|<376$, $0\le B\le224$ and slack greater than $1/5000$ on each bad configuration. Dividing by $1+\mathbb E B$ yields
\[
 d(H)+\frac{\eta}{1\,125\,000}\le\frac{3}{25}
                    +376\left|d(\partial H)-\frac{21}{25}\right|.
\]
This proves \cref{thm:fano} and gives $\eta=O(\varepsilon)$ under the next hypotheses.

\begin{theorem}\label{thm:fano-stability}
Let $H$ be cancellative on $n\ge200$ vertices with $\bigl|d(\partial H)-\frac{21}{25}\bigr|\le\varepsilon$ and $d(H)\ge\frac{3}{25}-\varepsilon$, where $\varepsilon\ge0$ is sufficiently small. There is a Fano blowup $H'$ on $V(H)$ with
\begin{align*}
    |H\triangle H'|=O(\varepsilon n^3)
    \qquad\text{and}\qquad
    |\partial H\triangle\partial H'|=O(\varepsilon n^2).
\end{align*}
The class proportions are within $O(\sqrt\varepsilon)$ of $\frac{1}{5}$ on one line and $\frac{1}{10}$ elsewhere.
\end{theorem}

Since $21/25>5/6$, the shadow has seven-clique density bounded away from zero. By a union bound over the six-subsets of ten positions and averaging, we can fix a shadow seven-clique $R$ such that all but an $O(\varepsilon)$ fraction of its ordered three-vertex extensions have every six-subset good. We allow repeated vertices in the extension, treating repetitions as distinct positions with no shadow pair between them.

In a good six-set whose shadow is complete, the six classes are distinct and the triples are the four lines left by deleting one point of the Fano plane. Thus on any shadow seven-clique in such an extension the triples are linear and number $7\cdot4/4=7$. They cover all $21$ pairs, so they form a Fano plane. A shadow eight-clique is impossible, since it would have $8\cdot7/5$ triples by the same deletion count.

Each new position therefore misses a vertex of $R$ in the shadow. It cannot miss two, since nonadjacency on a good six-set means membership in the same class. Assign it to its unique missed vertex, put each root in its own class and distribute exceptional vertices arbitrarily. On any good extension the three new positions together with their representatives occupy at most six positions. Their pairs and triples agree with the blowup on $R$. The proportion of failing extensions bounds both edit counts.

It remains to determine the seven class proportions $z_i$. For each Fano line $L$, put $u_L=\sum_{i\in L}z_i$. The two edit bounds give $\sum z_i^2=4/25+O(\varepsilon)$ and $6\sum_{L}\prod_{i\in L}z_i=3/25+O(\varepsilon)$. Expanding and using that each pair lies on one line gives
\[
 \sum_L u_L=3,\qquad
 \sum_L u_L^2=1+2\sum_i z_i^2=\frac{33}{25}+O(\varepsilon),\qquad
 \sum_L u_L^3=3\sum_i z_i^2+6\sum_L\prod_{i\in L}z_i=\frac35+O(\varepsilon).
\]
For any one line of weight $u$, Cauchy--Schwarz gives $u^2+(3-u)^2/6\le33/25+O(\varepsilon)$ and hence $u\le3/5+O(\varepsilon)$. The moments give
\[
             \sum_L(3/5-u_L)(u_L-2/5)^2=O(\varepsilon).
\]
Each summand is bounded below by $-O(\varepsilon)$, so each line weight is within $O(\sqrt\varepsilon)$ of $2/5$ or $3/5$. Their sum forces exactly one heavy line. Finally $\sum_{L\ni i}u_L=1+2z_i$ gives the claimed proportions. In particular all classes are nonempty, so the prescribed shadow is the shadow of the recovered blowup.

For $10\mid n$ and $|\partial H|=\frac{21}{50}n^2$, only this blowup attains equality in $|H|\le \frac{n^3}{50}$. This follows from \cref{thm:fano-stability} with $\varepsilon=0$, after a uniform blowup if $n<200$.

\materials{\files{triangles}{Coverings}, \files{h9}{$H_9$}, \files{h10}{$H_{10}$}, \files{stability}{stability}, \files{fano}{cancellative systems}.}

\subsection{Forbidding a tetrahedron minus one edge and a tight five-cycle}\label{sec:double-fano}

Let $K_4^-\coloneqq\{123,124,134\}$ and $C_5^{(3)}\coloneqq\{123,234,345,451,512\}$. Write $\pi(K_4^-,C_5^{(3)})$ for the Tur\'an density when both are forbidden as subhypergraphs. Falgas-Ravry and Vaughan~\cite{FV2013} obtained an upper bound of $0.251073$ and conjectured that the density is $\frac14$~\cite[Conjecture~8]{FV2012}. They described two constructions attaining the lower bound. The second uses two Fano planes (see \cref{fig:mixed}).

Let $B_3$ consist of a single triple and let $B_7$ be the union of two edge-disjoint Fano planes on $\mathbb Z/7\mathbb Z$. Its edges are the translates of $\{0,1,3\}$ and $\{0,-1,-3\}$ (\cref{fig:double-fano}). Choose $r\in\{3,7\}$ and split the vertex set into $r$ parts whose sizes differ by at most one. Among the triples meeting more than one part, take exactly those whose three part indices form an edge of $B_r$. Repeat inside each part of size at least two, choosing the template independently at each step. We call the resulting triple systems \emph{balanced mixed blowups}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[line cap=round,line join=round,font=\footnotesize,
  first plane/.style={draw=sea,line width=.88pt},
  second plane/.style={draw=sample,line width=.85pt,dash pattern=on 2.5pt off 1.5pt}]
  \foreach \x/\i/\lab in {0/1/{\{0,1,3\}+t},5.3/2/{\{0,-1,-3\}+t},10.60/3/{B_7}}{
    \begin{scope}[xshift=\x cm]
      \ifnum\i=2\else
        \draw[first plane] (90:1.90)--(210:1.90)--(330:1.90)--cycle (0,0) circle (.95);
        \foreach \a in {90,210,330}\draw[first plane] (\a:1.9)--(\a:-.95);
      \fi
      \ifnum\i=1\else
        \draw[second plane] (0,0) circle (1.90);
        \foreach \a in {0,120,240}{
          \begin{scope}[rotate=\a]
            \draw[second plane] (0,0) arc[start angle=-90,end angle=90,radius=.95];
            \draw[second plane] (0,-.95) arc[start angle=240,end angle=120,radius={.95*sqrt(3)}];
          \end{scope}}
      \fi
      \foreach \j/\a/\r in {0/0/0,3/90/1.90,6/210/1.90,5/330/1.90,1/270/.95,2/30/.95,4/150/.95}
        \filldraw[fill=white,draw=ink,line width=.65pt] (\a:\r) circle (6.36pt) node {$\j$};
      \node[font=\small] at (0,-2.34) {$\lab$};
    \end{scope}}
  \node[font=\large] at (2.65,0) {$\cup$};
  \node[font=\large] at (7.95,0) {$=$};
\end{tikzpicture}
\caption{Two Fano planes on the same seven points and their union $B_7$. Only numbered points are vertices.}
\label{fig:double-fano}
\end{figure}

\begin{theorem}\label{thm:double-fano}
We have $\pi(K_4^-,C_5^{(3)})=\frac14$. A sequence of $\{K_4^-,C_5^{(3)}\}$-free triple systems on $n$ vertices has density tending to $\frac14$ if and only if $o(n^3)$ edits suffice to turn each member into a balanced mixed blowup.

Every $\{K_4^-,C_5^{(3)}\}$-free triple system $G$ on $n\ge1$ vertices satisfies
\[
                         |G|\le\frac{n^3-n}{24}.
\]
Equality holds precisely for the mixed blowups in which every split is into equal parts, all the way down to singletons. Such a triple system exists precisely when $n=3^a7^b$ for nonnegative integers $a,b$.
\end{theorem}

Both templates avoid the forbidden triple systems. A copy using two vertices in the same part would have an edge inside that part, since every pair of the copy lies in an edge. Successive edges sharing a pair would then force the whole copy into that part. Thus the construction remains admissible at every step. Since $24|B_r|=r^3-r$, a balanced first split contributes $(1-r^{-2})/4$ to the limiting density and leaves a proportion $r^{-2}$ of the triples inside the parts. This gives the lower bound for every choice of templates.

To find the first split in an extremal sequence, maximize, over all $r$-colorings, the probability that three independent uniform vertices form an edge whose colors form an edge of $B_r$. Pass to a subsequence on which both maxima converge, say to $T_3$ and $T_7$. The two colorings need not agree. If $T_7\ge0.225$, colored flag inequalities force an asymptotically balanced $B_7$ blowup across the parts. Otherwise eight-vertex inequalities give $T_3>0.205$, and the analogous three-part argument works once $T_3\ge0.219$.

The remaining interval illustrates why it matters which flags we count. For a pair in two different parts, all its neighbors in those two parts might lie on the same side. Counting pairs of neighbors on opposite sides would miss this error entirely. Instead we mark a triple with two vertices in one part and one in another, and sample three more vertices. We also use the fact that recoloring a single vertex cannot increase the number of rainbow edges in a maximizing coloring. If $0.205\le T_3\le0.219$, the resulting score has nonnegative limiting expectation but is strictly negative on all $6\,062$ admissible colored six-vertex configurations.

Let $d$ be the Tur\'an density. In either case the first split gives $d\le(1-r^{-2})/4+d/r^2$, so $d=\frac14$ and each part is near extremal. Iterating for $k$ levels leaves at most a proportion $9^{-k}+o(1)$ of the triples undecided.

For the finite bound, iterate an arbitrary admissible $G$ on $n>1$ vertices with equal parts. Its limiting density is $6|G|/(n^3-n)$. At equality the first split given by stability must respect the $n$ original classes. Indeed, if one class meets two parts in positive limiting proportions, it must contain every part completing this pair to an edge, up to negligible error. Otherwise the template prescribes edges using exactly two vertices of that class. Repeatedly completing pairs in either template reaches every part, a contradiction. Hence $G$ itself splits equally, and counting edges gives equality in every part. Induction proves the classification.

The freedom to mix the two templates in \cref{thm:double-fano} can be detected on just four vertices. Let $q(G)$ be the probability that four independent uniform vertices $x_1,\ldots,x_4$ satisfy $x_1x_2x_3,x_1x_2x_4\in G$. Equivalently, $q(G)$ is the mean square of the normalized codegree, with repeated vertices contributing zero to the edge indicators.

\begin{corollary}\label{cor:codegree-spectrum}
Among $\{K_4^-,C_5^{(3)}\}$-free sequences of density tending to $\frac14$, the set of possible limits of $q(G)$ is the union of exactly $714$ pairwise disjoint nondegenerate closed intervals with rational endpoints.
\end{corollary}

Indeed, $o(n^3)$ edits change $q(G)$ by $o(1)$. If $\bar q$ is the average of the limiting values in the children, conditioning on the parts of $x_1,x_2$ gives
\[
 q=\frac{2+\bar q}{27}\quad\text{for }B_3,\qquad
 q=\frac{24+\bar q}{343}\quad\text{for }B_7.
\]
Start with $[4/57,1/13]$, whose endpoints come from always choosing $B_7$ and always choosing $B_3$, respectively. At each step take all averages of $r$ independently chosen values from the current set and apply the corresponding formula for $r=3,7$. The successive unions have $2,12,190,646,714$ components. Of the last $714$ intervals, $236$ arise from a first split into seven parts and $478$ from a split into three. Exact rational arithmetic shows that the next iteration leaves every endpoint unchanged. Since the effect of all choices below depth $k$ is at most $27^{-k}$, every point in this fixed set is realized by a recursive construction and no other limit is possible.

\materials{\files{k4minus-c5}{Mixed blowups and the $714$ intervals}.}

\Needspace{14\baselineskip}
\subsection{The inducibility of \texorpdfstring{$F_{3,2}$}{F3,2}}\label{sec:f32}

Let $F_{3,2}\coloneqq\{123,124,125,345\}$. Thus three edges share a pair and the remaining three vertices form an edge. Write $I(F_{3,2})$ for the maximum limiting proportion of five-sets inducing $F_{3,2}$ in a triple system.

Falgas-Ravry and Vaughan~\cite{FV2012} proposed the following construction. Split the vertices into $A$ and $B$ in proportions $x$ and $1-x$. Take all triples of types $AAB$ and $BBB$, omit all triples of type $ABB$ and repeat the construction inside $A$. A five-set meeting $B$ induces $F_{3,2}$ precisely when it has two vertices in $A$. Thus the limiting density $p$ satisfies $p=10x^2(1-x)^3+x^5p$.

The following result confirms their \href{https://arxiv.org/pdf/1201.4326\#page=16}{Conjecture~12}.

\begin{theorem}\label{thm:f32}
Let $\xi$ be the unique solution of $3(\xi+\xi^2+\xi^3+\xi^4)=2$ in $(0,1)$. Then
\[
 I(F_{3,2})=\max_{0<x<1}\frac{10x^2(1-x)^3}{1-x^5}
 =\frac{10\xi^2(1-\xi)^3}{1-\xi^5}=0.3493259044627563\ldots .
\]
\end{theorem}

How can we recover the first partition? In this construction take $i,j\in B$ and $k\in A$. Then $ijk$ is a nonedge. For any other vertex $v$, the indicators of $ijv,ikv,jkv$ are $011$ if $v\in A$ and $100$ if $v\in B$. In an extremal triple system we use these two patterns to define tentative classes and leave all other vertices unassigned. A flag algebra inequality with $44$ Gram matrices on seven vertices gives an ordered nonedge for which fewer than $0.043\%$ of the vertices are unassigned and few triples violate the rule.

For each vertex we compare its link with the two choices prescribed by the construction, leaving triples inside $A$ unrestricted. We assign a vertex to $A$ if its link contains at least a fifth of the pairs between the tentative classes, and to $B$ otherwise. Repeating the comparison bounds the number of errors at each vertex. Let $q$ be the largest of the three error rates conditional on types $AAB$, $ABB$ and $BBB$.

Correct all triples meeting $B$. A five-set with two vertices in $A$ now induces a copy with these vertices as its central pair. Before correction, any other copy meeting $B$ requires two errors meeting in one vertex, four errors on a four-set, or three errors forming a triangle in the link of a vertex. Counting these possibilities gives a net gain in induced density of at least $\frac{197}{2500}q-o(1)$. Hence $q=o(1)$. If $a$ is a limiting proportion of $A$, we obtain
\[
 I(F_{3,2})\le 10a^2(1-a)^3+a^5 I(F_{3,2}).
\]
Since $a$ is bounded away from $1$, the result follows by maximizing the quotient above.

\materials{\files{f3-2}{The seven-vertex inequality and the local comparisons for $F_{3,2}$}.}

\Needspace{12\baselineskip}
\subsection{Bipartite links and independent neighborhoods}\label{sec:circle}

What if we forbid $F_{3,2}$ instead of counting it? This amounts to requiring that the neighborhood of every pair be independent. We also require every vertex link to be bipartite.

Frankl and F\"uredi~\cite{FF84} placed the vertices at the corners of a regular polygon and took the triangles containing the center in their interior. For odd $n$ direct an arc from each vertex to the next $(n-1)/2$ vertices clockwise. The triples in the construction are precisely the directed triangles. Each link is bipartite, with the in- and out-neighbors as its parts. The neighborhood of a pair lies in a semicircle and is therefore independent. Counting transitive triples by their sources gives edge density tending to $\frac14$.

Erd\H{o}s and S\'os conjectured that bipartite links alone suffice for the upper bound $\frac14$. Yang~\cite{YangLinks} disproved this conjecture. With independent neighborhoods we obtain both conclusions of \href{https://arxiv.org/pdf/1110.1623\#page=19}{Conjecture~3} of Falgas-Ravry and Vaughan~\cite{FV2013}.

\begin{theorem}\label{thm:circle}
An $n$-vertex triple system with bipartite links and independent neighborhoods has at most $(\frac14+o(1))\binom n3$ edges. Every such system of density $\frac14+o(1)$ differs from the circle construction in $o(n^3)$ triples.
\end{theorem}

Following Teschke~\cite{TeschkeLinks}, fix a bipartition of each link and let $b_{ij}\in\{0,1\}$ be the side of $j$ in the link of $i$. Call a triple \emph{compatible} if at each of its vertices the other two lie on opposite sides. Adding all compatible triples may create an $F_{3,2}$. We therefore record both the bipartitions and the triples present. Six positive semidefinite matrices give the upper bound. The $360$ choices of link bipartitions on five vertices up to relabeling give $1\,184$ cases after we choose the edges. Of these cases $20$ are tight.

Call a triple \emph{bad} if an odd number of its pairs satisfy $b_{ij}=b_{ji}$. This property is unchanged when we interchange the sides of a link. In a tight five-set every compatible triple is present and at most three triples are bad. A positive density of bad triples would give a positive density of four-cycles in their links by two applications of Cauchy--Schwarz, forcing four bad triples on five vertices. Thus almost no triple is bad. Fix a vertex $w$ in $o(n^2)$ bad triples and flip the sides at each $i\ne w$ so that $b_{iw}\ne b_{wi}$. Now all but $o(n^2)$ pairs have opposite bits. Direct $i\to j$ when $b_{ij}=1$ on these pairs and orient the remaining pairs arbitrarily.

The edges of our triple system now agree with the cyclic triangles up to $o(n^3)$ exceptions. Since the cyclic density tends to $\frac14$, counting transitive triples by their sources shows that the normalized outdegrees tend to $\frac12$ in mean square. The tight five-sets also rule out a positive density of cyclic triangles with both a common source and a common sink.

Call a four-set \emph{marked} if it consists of a cyclic triangle and a common source or sink. How can we exclude a positive density of marked sets? For a seven-vertex tournament $H$ consider
\[
          \sum_{x\in V(H)}\ \sum_{i\ne x} W(H-x,i)
                     \bigl(2\mathbf 1_{\{i\to x\}}-1\bigr),
\]
where $W$ assigns an integer to each rooted six-vertex tournament. Near regularity makes the expectation $o(1)$. A check of all $456$ tournaments up to isomorphism shows that, in the absence of the five-vertex obstruction, the sum is nonnegative and is positive if two marked sets meet in at most two vertices. Sampling two four-sets through a common vertex and applying Cauchy--Schwarz shows that the density of marked sets is $o(1)$.

Thus the in- and out-neighborhoods of a typical vertex are almost transitive. Order each neighborhood by repeatedly removing a vertex of maximum outdegree. If its current indegree is $r$, it lies in at least $\binom{r+1}2$ cyclic triangles, by summing the outdegrees of its in-neighbors. Thus $\sum r^2=o(n^3)$ and only $o(n^2)$ arcs go backwards. Put the out-neighbors first and move $o(n)$ vertices to make the halves equal, omitting one vertex if necessary. By near regularity the matrix of arcs from the first half to the second has the row and column sums of $(\mathbf 1_{\{i\ge j\}})_{ij}$ up to total error $o(n^2)$. Weighting entry $(i,j)$ by $i-j$ shows that for each $\varepsilon>0$ only $o(n^2)$ entries with $|i-j|\ge\varepsilon n$ disagree. The remaining band contains $O(\varepsilon n^2)$ entries. Letting $\varepsilon$ tend to zero gives the circular order.

\materials{\files{bipartite-links}{The five-vertex inequality and the seven-vertex balance identity}.}

\Needspace{13\baselineskip}
\section{Generalized Tur\'an densities of triple systems}\label{sec:gt}

Two constructions in \cref{thm:double-fano} have edge density $1/4$. One contains more three-edge stars and the other more copies of a tight five-cycle minus an edge. Can any admissible construction improve on either count?

This question grew out of a joint project with Zian Chen, Jinghua Deng, Jianfeng Hou, Caiyun Hu, Junchi Luo, Yixiao Zhang and Hongbin Zhao. Our survey~\cite[Table~1]{FuzhouGT} considered $160$ generalized Tur\'an densities and gave distinct lower and upper bounds for $63$ of them. Building on the constructions and bounds we obtained together, the author used Codex to determine $36$ of these $63$ densities.

Let $N(Q,G)$ count copies of a triple system $Q$ in $G$, allowing extra edges. For instance, a tetrahedron contains six copies of two triples sharing a pair. Write $\mathrm{ex}(n,Q,\mathcal F)$ for the maximum of $N(Q,G)$ over $\mathcal F$-free triple systems on $n$ vertices. For $s=|V(Q)|$ put
\[
 d_Q(G)\coloneqq\frac{N(Q,G)}{\binom ns},\qquad
 \pi_Q(\mathcal F)\coloneqq\lim_{n\to\infty}\frac{\mathrm{ex}(n,Q,\mathcal F)}{\binom ns}.
\]
We write $\pi_Q(F)$ when $\mathcal F=\{F\}$. Averaging $d_Q(G)$ over subsets gives the existence of the limit. Since $d_Q(G)$ is the expected number of copies on a random $s$-set, it can exceed one.

Let $S_t$ consist of $t\ge2$ triples sharing a pair. Putting $N(xy)\coloneqq\{z\colon xyz\in G\}$, we have
\[
 N(S_t,G)=\sum_{\{x,y\}\subseteq V(G)}\binom{|N(xy)|}{t}.
\]
For brevity put $D\coloneqq K_4^-$, $C\coloneqq C_5^{(3)}$, $M\coloneqq C\setminus\{512\}$ and $I\coloneqq F_{3,2}$ as defined in \cref{sec:f32}. As in \cref{sec:circle}, forbidding $I$ means that every pair has an independent neighborhood.

The $36$ numbered rows of \hyperref[tab:gt]{Table~\ref*{tab:gt}} on pages~\pageref*{tab:gt}--\pageref*{guide:gt-last} give the values and the corresponding constructions. The \href{\gturl/index.csv}{verification table} lists the calculations by forbidden family and target. We exclude from this count \cref{thm:double-fano} and the three values $\pi(D)$~\cite{BLPV26,JPY26}, $\pi(C)$~\cite{Gra26} and $\pi_{S_2}(C)$~\cite{DLPV26} obtained in other work.

\Needspace{14\baselineskip}
\subsection{Two constructions with the same edge density}\label{sec:gt-designs}

Write $H^{(1)}$ for the balanced blowup of $H$ and $H^{(\infty)}$ for its iteration in all classes. The two constructions in \cref{fig:mixed} have different $S_3$- and $M$-densities.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lccc@{}}
\toprule
Construction & Edge & $S_3$ & $M$\\
\midrule
$B_3^{(\infty)}$ & $1/4$ & $1/4$ & $0$\\
$B_7^{(\infty)}$ & $1/4$ & $1/5$ & $3/20$\\
\bottomrule
\end{tabular}
\end{center}

If we allow $C$, the six-point construction of Frankl and F\"uredi~\cite{FF84} becomes available. Let $H_6$ consist of the five triples of $C$ and the triples obtained by adjoining $6$ to the five diagonals of the pentagon. Every link is a five-cycle. Falgas-Ravry and Vaughan~\cite[Conjecture~7]{FV2012} conjectured that $H_6^{(\infty)}$ maximizes the density of $S_2$ among $D$-free systems. Balogh, Clemen and Lidick\'y~\cite{BCL22a} made the equivalent conjecture for the sum of squared codegrees. Indeed, $d_{S_2}(G)=6q(G)+o(1)$ in the notation of Corollary~\ref{cor:codegree-spectrum}.

\begin{theorem}\label{thm:gt-designs}
The following tables give $\pi_Q(\mathcal F)$ for the indicated rows $\mathcal F$ and columns $Q$.
\[
\renewcommand{\arraystretch}{1.42}\begin{array}{c|cc}
 \mathcal F & S_3 & M\\ \hline
 \{D,C\} & \frac14 & \frac3{20}\\
 \{D,C,I\} & \frac{20}{81} & \frac{360}{2401}
\end{array}
\qquad\qquad
\begin{array}{c|ccc}
 \mathcal F & S_2 & M & C\\ \hline
 \{D\} & \frac{24}{43} & \frac{120}{259} &\frac{24}{259}\\
 \{D,I\} & \frac59 & \frac{25}{54} &\frac5{54}
\end{array}
\]
The extremal constructions in the first table use $B_3$ for $S_3$ and $B_7$ for $M$. Those in the second use $H_6$. In both tables, iterated balanced blowups attain the first row and one-level balanced blowups attain the second.
\end{theorem}

The values $20/81$ and $5/9$ were already known~\cite{FuzhouGT,FV2012,BCL22a}. Forbidding $I$ as well as $D$ and $C$ lowers the maximum $M$-density from $3/20$ to $360/2401$.

In a balanced blowup of $B_3$ a crossing star has its center pair in different classes and all three leaves in the remaining class. This gives $\binom52(2/3)(1/3)^3=20/81$. Iteration gives $(20/81)/(1-3^{-4})=1/4$.

Every five-set of $H_6$ spans a tight cycle and hence five copies of $M$. Every five-set of $B_7$ spans one copy of $M$. Identifying two vertices of $M$ in an edge-preserving map forces a copy of $D$, so the five vertices must use distinct classes in a crossing copy. This gives $5!\binom75/7^5=360/2401$ for $B_7^{(1)}$. In the iterated construction the five vertices all fall in one class with probability $7^{-4}$. Dividing by $1-7^{-4}$ gives $3/20$.

For the upper bound on $\pi_M(\{D,C\})$, fix a copy of $M$ and record which of its ten pairs form an edge with a new vertex. In $B_7$ these records distinguish the seven classes. An eight-vertex inequality tests three more vertices and finds a partition with many correctly placed crossing edges. Maximizing their number and comparing the copies gained and lost by correcting the remaining triples gives, for a near maximizer,
\[
 d_M(G)-\frac3{20}\le
 \sum_{i=1}^7 x_i^5\left(d_M(G[V_i])-\frac3{20}\right)+o(1),
 \qquad x_i=\frac{|V_i|}{n}<\frac12 .
\]
If the limiting excess is $\eta$, then $\eta\le\eta/16$ since $\sum_i x_i^5\le1/16$. Hence $\eta=0$. A seven-vertex inequality gives the initial split for $S_3$ and eight-vertex inequalities do so for $H_6$. The same recursion then applies. With $I$ forbidden, an internal edge would lie in a pair neighborhood in these blowups. Seven-vertex certificates give the three one-level cycle bounds.

Do the two constructions have anything in common besides the edge density? In both cases the sum of the $S_3$-density and one third of the $M$-density is $1/4$. This persists under arbitrary mixing.

\begin{corollary}\label{cor:gt-tradeoff}
If $G$ ranges over a sequence of $\{D,C\}$-free triple systems with edge density tending to $1/4$, then
\[
 d_{S_3}(G)+\frac13 d_M(G)\longrightarrow\frac14 .
\]
\end{corollary}

By \cref{thm:double-fano} it suffices to consider balanced mixed blowups, since $o(n^3)$ edits affect only $o(n^5)$ five-sets. For either first split into $r$ parts the crossing contribution to the sum is $(1-r^{-4})/4$. The total weight of the parts in the recursion is $r^{-4}$. After $j$ steps the remaining weight is at most $3^{-4j}$. Letting $j$ tend to infinity proves the corollary.

\gtmaterials{\gtcheck{R02}{Three classes}, \gtcheck{R08}{seven classes}, \gtcheck{H6}{six classes}, \gtcheck{R01}{one-level cycles}, \gtcheck{Flags}{one-level stars}.}

\Needspace{27\baselineskip}
\subsection{Stars with a common pair}\label{sec:gt-stars}

What happens if we forbid $M$ and allow any number of leaves? For two leaves the balanced iterated blowup of a triple is optimal~\cite{BDHLZ25}. The same is true for three leaves. A fourth leaf changes the answer.

Give the three classes weights $x,y,z$ summing to one. Put $m=t+2$. Since the center pair of $S_t$ is unique, the limiting density at the first level is
\[
 P_t(x,y,z)\coloneqq m(m-1)xyz\bigl(x^{t-1}+y^{t-1}+z^{t-1}\bigr).
\]
For instance, the first term counts stars with all leaves in the first class. Iterating in all three classes divides this expression by $1-x^m-y^m-z^m$.

\begin{theorem}\label{thm:gt-stars}
For every $t\ge2$,
\[
 \pi_{S_t}(M)=m(m-1)\max_{r\ge1}
 \frac{r^t+2r}{(r+2)^m-r^m-2}.
\]
The optimal weights for the iterated tripartition are unique up to permutation and proportional to $(r,1,1)$. We have $r=1$ for $t=2,3$ and $r>1$ for $t\ge4$. Moreover,
\[
 \pi_{S_4}(\{M,I\})=\max_{r\ge1}\frac{30(r^4+2r)}{(r+2)^6}.
\]
\end{theorem}

For the first assertion we use a sampling argument. To prove the upper bound we may also forbid $D$. Indeed, for fixed $a,c,d$ at most one $b$ gives all three edges $abc,bcd,bda$, since a second choice $b'$ gives $M$ in the order $a,b,c,d,b'$. Hence a random $\ell$-set contains a $D$ with probability $O_\ell(1/n)$. We can first work on such a set without $D$, then let $n$ and finally $\ell$ tend to infinity.

\Needspace{10\baselineskip}
Give the vertices of a $\{D,M\}$-free system positive weights $w_v$ summing to one. For each edge $abc$ put $A=N(bc)$, $B=N(ca)$ and $Z=N(ab)$, of masses $x,y,z$, respectively. These sets are disjoint since $D$ is forbidden. Different edges may give different partitions of the same sample. The point is that their total contribution satisfies
\[
 \sum_{abc\in G} w_aw_bw_c
 \frac{(x+y+z)^m-x^m-y^m-z^m}{xyz}\le1 .
\]

Sample $m$ positions independently according to the weights. Mark a triple of positions with images $a,b,c$ forming an edge if all sampled vertices lie in $A\cup B\cup Z$. If the three classes of positions have sizes $i,j,k$, give the triple score $1/(ijk)$. To account for the terms involving just two variables, for each pair of positions with images $a,b$ and $N(ab)\ne\emptyset$ draw one auxiliary $c\in N(ab)$ with probability $w_c/z$. Mark the pair if all sampled vertices lie in $A\cup B$ and give it score $1/(ij)$, where $i,j$ are the class sizes.

Each marked set meets each class of every other mark at most once. Otherwise let $u,v$ be the images of two of its positions in $N(bc)$, where we name $b,c$ so that $b$ occurs in the sample. Let $uvw$ be the edge giving this mark. The edges $ubc,vbc,uvw$ force $w\notin\{b,c\}$ since $D$ is forbidden. The partition from $uvw$ covers $b$, so one of $uvb,uwb,vwb$ is an edge. The first gives $D$. In the other cases we may assume $uwb$ is an edge, giving $M$ in the order $v,w,u,b,c$.

By symmetry all marked sets have the same size and are transversals of every resulting partition. If there are $L>0$ marks, each partition therefore has at least $L$ transversals. Each score is at most $1/L$, so the total is at most one.

For the expectation, fix $abc$. The $ijk$ choices of marked positions in three nonempty classes cancel the score $1/(ijk)$. The analogous cancellation for two classes leaves the probability $w_c/z$ of the extra draw. For $i+j+k=m$ and $i+j=m$, respectively, the two contributions are
\[
 \binom{m}{i,j,k}w_aw_bw_c\,x^{i-1}y^{j-1}z^{k-1}
 \quad\text{and}\quad
 \binom{m}{i,j}w_aw_b\,x^{i-1}y^{j-1}\frac{w_c}{z},
\]
where the second term corresponds to the missing class $Z$. Summing over positive class sizes and the three choices of missing class gives exactly the terms in the displayed inequality.

Write $d_{ab}$ for the mass of $N(ab)$, with $d_{aa}=0$. Expanding one factor of $d_{ab}$ gives the expected number of stars on the sampled positions,
\[
 \binom m2\sum_{a,b}w_aw_b d_{ab}^t
 =\sum_{abc\in G} w_aw_bw_c\,\frac{P_t(x,y,z)}{xyz}.
\]
By homogeneity and the bound on the total score, this expectation is at most the maximum of $P_t/(1-x^m-y^m-z^m)$ over positive triples of sum one. For equal weights on $\ell$ vertices the error from repeated positions is $O_t(1/\ell)$.

The iterated tripartition gives the reverse bound. Indeed, if one edge of $M$ crosses the first partition, all four do, since consecutive edges share a pair. But $123$ and $234$ then put $1$ and $4$ in the same part, contrary to the edge $451$. Thus a copy would have to lie in one part at every step.

Why do the two smaller weights agree? Fix $x+y+z=1$ and $p=xyz>0$ and put $s=xy+yz+zx$. Differentiating the identity
\[
 \sum_{j\ge1}\frac{x^j+y^j+z^j}{j}u^j=-\log(1-u+su^2-pu^3)
\]
with respect to $s$ shows that every power sum of degree at least two decreases with $s$. Hence the quotient is largest at the least possible $s$. Unless the two smaller roots of $X^3-X^2+sX-p$ coincide, decreasing $s$ slightly leaves three positive roots, a contradiction.

Substitute weights proportional to $(r,1,1)$. For $t=2,3$ the quotient decreases for $r>1$. For $t\ge4$ the numerator of its derivative has at most three sign changes. It is positive at zero, has a simple zero with positive slope at one and has negative leading coefficient. Descartes' rule of signs therefore gives exactly one zero above one.

For the one-level bound on $S_4$ we correct an eight-vertex certificate over the field generated by the maximizing root of $r^3-3r^2-3r+2$.

\gtmaterials{\gtcheck{R09}{The one-level bound for $S_4$}. The formula for all $t$ uses no certificate.}

\Needspace{16\baselineskip}
\subsection{Cliques and tight cycles}\label{sec:gt-cliques}

Return to Tur\'an's cyclic construction in \cref{fig:triples}. In the balanced construction a random pair has normalized codegree tending to $1/3$ or $2/3$ with probabilities $1/3$ and $2/3$, respectively. Thus $d_{S_2}\to2$ and $d_{S_3}\to170/81$.

\begin{theorem}\label{thm:gt-tetra}
We have $\pi_{S_3}(K_4^{(3)})=170/81$. If a sequence of $K_4^{(3)}$-free triple systems satisfies $d_{S_3}(G)\to170/81$, then $o(n^3)$ edits suffice to obtain a cyclic construction, possibly with unequal classes. Moreover, every $K_4^{(3)}$-free triple system satisfies
\[
 \frac{|G|}{\binom n3}+d_{S_2}(G)\le\frac{23}{9}+o(1).
\]
The balanced cyclic construction attains both bounds in the limit.
\end{theorem}

The joint bound follows from a certificate on $964$ six-vertex systems. For the star density, let $\delta$ be the probability that a random seven-set has no cyclic partition. A sum of $87$ weighted squares gives
\[
 d_{S_3}(G)+\frac{39}{10\,000}\,\delta\le \frac{170}{81}+o(1).
\]
Near equality almost every seven-set therefore admits a cyclic partition. Fix four vertices spanning two edges. Up to a cyclic shift their colors must be $A,A,B,B$, with the common pair in $A$. A further vertex of color $A,B$ or $C$ completes $4,1$ or $5$ of the six pairs to edges, respectively. A positive proportion of seven-sets contain two disjoint edges and hence, when cyclically partitioned, two vertices of each of two colors. Averaging gives a choice of the four vertices for which the test determines the status of all but $o(n^3)$ triples.

Forbidding $K_5^{(3)}$ leads to a bipartition. Take all triples meeting both classes. To forbid $C$ instead, take only triples of type $AAB$ and repeat inside $B$~\cite{MR02}. A tight five-cycle would have an even number of vertices of $A$ in each edge. Its color sequence would have period three, forcing the cycle into $B$.

For $t\ge3$ let $J_t$ be the suspension of $K_t$, obtained by adding a common vertex to every edge of $K_t$.

\begin{theorem}\label{thm:gt-cycles}
The balanced bipartition gives
\[
 \pi_M(K_5^{(3)})=\frac{45}{2},\qquad
 \pi_C(K_5^{(3)})=\frac{15}{4}.
\]
For $Q\in\{S_3,S_4,J_4\}$ we have
\[
 \pi_Q(C)=\max_{0<b\le1}\frac{w_Q(b)}{1-a^{|V(Q)|}},\qquad
 w_{S_t}(b)=\binom{t+2}2\bigl(b^2a^t+2b^{t+1}a\bigr),\qquad
 w_{J_4}(b)=5b^4a,
\]
where $b$ is the weight of $A$ and $a=1-b$.
\end{theorem}

In the balanced bipartition a five-set split $3+2$ contains $36$ copies of $M$ and six of $C$. Indeed, it is missing just one triple, which belongs to half of the twelve cycles and to $24$ of the $60$ copies of $M$. Such a split has limiting probability $5/8$. To recover the cut, fix a tetrahedron and try its three partitions into pairs. A new vertex in the construction completes five of its six pairs, and the missed pair gives its class. A seven-vertex inequality finds a cut with many mixed edges. For a cut maximizing their number, a local inequality shows that completing the cut and deleting all internal triples cannot decrease the count by more than $o(n^5)$.

For the second construction a six-vertex inequality finds the cut and a colored inequality controls the effect of correcting it. A copy meeting both classes uses only $AAB$ edges, since one can pass between its edges by successively sharing pairs. Thus the first level contributes $w_Q(b)$. The remaining copies lie in $B$. Thus, for $\gamma=\pi_Q(C)$ and some $b$ bounded away from zero,
\[
 \gamma\le w_Q(b)+(1-b)^{|V(Q)|}\gamma .
\]
Rearranging gives the upper bound, and repeating the same split in $B$ attains it.

\gtmaterials{\gtcheck{Flags}{The joint bound}, \gtcheck{R03}{cyclic partitions}, \gtcheck{R09}{bipartite cycles}, \gtcheck{R06}{stars}, \gtcheck{R04}{the suspension}.}

\Needspace{19\baselineskip}
\subsection{Projective planes and forbidden suspensions}\label{sec:gt-links}

Forbidding $J_t$ means that every link is $K_t$-free. In the projective plane of order $s$ take the noncollinear triples as edges, as in Bollob\'as, Leader and Malvenuto~\cite{BLM11}. Write $\mathcal P_s$ for this triple system. The $s+1$ lines through a point partition the other points into $s+1$ sets of size $s$. Two points are adjacent in the link precisely when they lie in different sets. Thus $\mathcal P_s^{(\infty)}$ is $J_{s+2}$-free. In particular, $\mathcal P_2$ is the complement of one Fano plane, whereas $B_7$ is the union of two.

In joint work with Wanfang Chen~\cite{ChenLiuStars}, we showed that $\mathcal P_2^{(\infty)}$ and $\mathcal P_3^{(\infty)}$ attain the ordinary Tur\'an densities of $J_4$ and $J_5$, respectively. We now ask how many copies of a given triple system a $J_4$-free or $J_5$-free system can contain.

\begin{theorem}\label{thm:gt-planes}
The rows give $\pi_Q(F)$ for $F=J_4,J_5$, respectively, with $Q$ indexing the columns.
\[
\renewcommand{\arraystretch}{1.42}\begin{array}{c|ccccccccc}
 F & S_2&S_3&S_4&D&K_4^{(3)}&K_5^{(3)}&M&C&J_4\\ \hline
 J_4 &\frac{32}{19}&\frac{8}{5}&\frac{3840}{2801}&\frac{32}{57}&\frac{2}{21}&0&\frac{24}{5}&\frac{3}{5}&0\\
 J_5 &\frac{162}{61}&\frac{729}{238}&\frac{98415}{30941}&\frac{72}{61}&\frac{18}{91}&\frac{1}{26}&\frac{1458}{119}&\frac{216}{119}&\frac{81}{238}
\end{array}
\]
Outside the two clique columns, $\mathcal P_2^{(\infty)}$ and $\mathcal P_3^{(\infty)}$ attain the respective rows. Also $\pi_{K_4^{(3)}}(C)=2/21$.
\end{theorem}

Each pair of the $h=s^2+s+1$ points has $s^2$ neighbors, giving star density $\binom{t+2}2(h-1)s^{2t}/(h^{t+1}-1)$. Fix an edge in $\mathcal P_2$ or a tetrahedron in $\mathcal P_3$. Which pairs of roots does a new vertex complete to an edge? The seven or thirteen possible answers identify its class in the blowup (\cref{fig:completion}). The flag inequalities use these tests to find a partition and to compare the contributions of missing and incorrect triples.
\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round,
  root/.style={circle,draw=ink,fill=ink,text=white,minimum size=14pt,inner sep=1pt},
  test/.style={circle,draw=sea,fill=white,text=sea!85!black,minimum size=14pt,inner sep=1.7pt,font=\footnotesize},
  double test/.style={test,rounded corners=4pt,rectangle,inner sep=3pt}]
  \begin{scope}[shift={(0,-.42)}]
    \foreach \p/\t in {a/90,b/210,c/330}\coordinate (\p) at (\t:2.03);
    \draw[complete pair] (a)--(b)--(c)--(a) (0,0) circle (1.015);
    \foreach \t in {90,210,330}\draw[ink!65] (\t:2.03)--(\t:-1.015);
    \foreach \p in {a,b,c}\node[root] at (\p) {$\p$};
    \foreach \t/\l in {150/ab,30/ac,270/bc}\node[test] at (\t:1.015) {$\l$};
    \node[test] at (0,0) {$\emptyset$};
  \end{scope}
  \begin{scope}[xshift=5.73cm]
    \draw[complete pair] (-1.55,-1.55) rectangle (1.55,1.55)
       (-1.55,1.55)--(1.55,-1.55) (-1.55,-1.55)--(1.55,1.55);
    \foreach \x/\y/\l in {-1/1/a,1/1/b,1/-1/c,-1/-1/d}
      \node[root] at (1.55*\x,1.55*\y) {$\l$};
    \foreach \x/\y/\l in {0/1/ab,1/0/bc,0/-1/cd,-1/0/ad}
      \node[test] at (1.55*\x,1.55*\y) {$\l$};
    \node[double test] at (0,0) {$ac,bd$};
  \end{scope}
  \node at (8.56,0) {\large $+$};
  \draw[ink!65,densely dashed,line width=.82pt] (10.81,1.55)--(10.81,-1.55);
  \foreach \y/\l in {1.55/{ab,cd},.518/{ac},-.518/{bd},-1.55/{ad,bc}}
    \node[double test] at (10.81,\y) {$\l$};
  \node at (0,-2.28) {$\mathrm{PG}(2,2)$};
  \node at (5.73,-2.28) {Affine plane $\mathbb F_3^2$};
  \node at (10.81,-2.28) {Line at infinity};
\end{tikzpicture}
\caption{Filled points are roots. Each other point lists the pairs of roots it fails to complete to an edge. A vertex in a root class fails precisely on the pairs containing that root.}
\label{fig:completion}
\end{figure}
The bounds for $D=J_3$ follow from those for $S_2$. In a $J_t$-free system, the graph induced by $N(xy)$ in the link $L(x)$ is $K_{t-1}$-free. Counting triangles in links and applying Tur\'an's theorem gives
\[
 3N(D,G)=\sum_{x\ne y}e\bigl(L(x)[N(xy)]\bigr)
 \le\frac{t-3}{2(t-2)}\bigl(4N(S_2,G)+6|G|\bigr).
\]
The plane constructions give equality in the limit.

The clique columns require other constructions. Iterating the balanced blowup of $K_s^{(3)}$ gives $s!/(s^s-s)$, which is $2/21$ for $s=4$ and $1/26$ for $s=5$. The former works with either $J_4$ or $C$ forbidden, and the latter with $J_5$ forbidden. In each case the pairs completed by a new vertex on a fixed $(s-1)$-clique identify its class. Six- and seven-vertex inequalities give the corresponding upper bounds. We return to the entry $18/91$ in \cref{sec:gt-affine}.
\Needspace{16\baselineskip}
Now also forbid $I$. Call the vertex common to the six edges of $J_4$ its center. Split the vertex set into $A$ and $B$. For each $a\in A$, choose a partition of $B$ into four sets $B_i(a)$ and take all triples $axy$ for which $x,y$ lie in different sets of this partition. Each pair neighborhood is independent. The links at the centers are complete four-partite on $B$ (row~22 of \hyperlink{guide.gt3.2}{Table~\ref*{tab:gt}}), and the other links are bipartite. Thus
\[
 N(J_4,G)=\sum_{a\in A}\prod_{i=1}^4|B_i(a)|.
\]

\begin{theorem}\label{thm:gt-centers}
For $i=4,5$ we have $\pi_{S_4}(\{J_i,I\})=45/64$. Moreover,
\[
 \pi_{J_4}(\{J_5,I\})=\frac{24}{625},\qquad
 \mathrm{ex}(n,J_4,\{J_5,I\})=k^{5-j}(k+1)^j
\]
whenever $n=5k+j\ge10^8$ and $0\le j<5$. The four-partitions above may be chosen independently at the centers, provided the five sizes differ by at most one.
\end{theorem}

For $S_4$ a balanced blowup of $K_4^{(3)}$ suffices. The seven-vertex inequality for $\{J_5,I\}$ penalizes every system outside the complete four-partite family. For $J_4$ a different inequality locates a set $B$ of size $m>0.784n$. The link estimates leave only triples of type $ABB$ and a bounded number of type $AAB$ in an extremal system. The latter contribute at most $18\,000n^2$ copies. Even one such triple forces a loss of more than $0.013m^3$ four-cliques in a center's link, which exceeds this gain. This leaves the stated product bound.

\gtmaterials{\gtcheck{R03}{Second moments}, \gtcheck{R04}{seven and thirteen points}, \gtcheck{R06}{higher moments and cycles}, \gtcheck{R08}{complete blowups}, \gtcheck{Cone}{centers}.}

\Needspace{33\baselineskip}
\subsection{Tetrahedra in the affine plane}\label{sec:gt-affine}

To maximize the number of tetrahedra with $J_5$ forbidden, delete a line from the projective plane of order three. On the remaining nine points of $\mathbb F_3^2$ take all noncollinear triples. Call this system $H$. Every link is $K_{2,2,2,2}$. Each of the $72$ edges extends to a tetrahedron in three ways, giving $54$ tetrahedra. Let $\mathcal A$ be the family of these four-sets. Iterating the balanced blowup gives
\[
 \frac{4!\cdot54}{9^4-9}=\frac{18}{91}.
\]

Write $W$ for the infinite iteration. A point of $W$ is a sequence of independent uniform points of the affine plane. Three sequences form an edge if the first coordinate at which they are not all equal gives three distinct noncollinear points. Couple a uniform vertex of $G$ with a point of $W$. Let $\delta_1(G,W)$ be the infimum, over such couplings, of the probability that three independent draws disagree on whether they form an edge.

\begin{theorem}\label{thm:gt-affine}
Let $G$ be a $J_5$-free triple system on $n\ge1$ vertices and let $T(G)=N(K_4^{(3)},G)$. Then
\[
 T(G)\le\frac{3(n^4-n)}{364},\qquad
 \delta_1(G,W)=O\left(\sqrt{\frac{18}{91}-\frac{24T(G)}{n^4}}\right).
\]
Equality in the first bound holds precisely when $n=9^k$ and $G$ is the depth-$k$ balanced iteration of $H$. The exponent $1/2$ is best possible.

Write $f(n)=\mathrm{ex}(n,K_4^{(3)},J_5)$. For $n=9b+r\ge280\,000\,000\,000$ with $0\le r<9$ we have
\[
 f(n)=(9-r)f(b)+rf(b+1)
 +\max_{\substack{R\subseteq V(H)\\|R|=r}}
 \sum_{A\in\mathcal A}\prod_{i\in A}\bigl(b+\mathbf1_{\{i\in R\}}\bigr).
\]
All extremal systems arise by taking a maximizing set $R$ of larger classes, using $H$ between classes and an extremal system inside each class.
\end{theorem}

For the upper bound put $c=18/91$ and consider a weighted counterexample of minimum support to the assertion that four independent draws form a tetrahedron with probability at most $c$. Maximize this probability on its support. Fixing the first draw at any vertex then gives the same probability. A seven-vertex inequality finds a tetrahedron whose six pairs almost determine the nine classes. There are three ways to pair the four points into diagonals. Once the diagonals are fixed, the pairs completed by a new vertex distinguish all nine points (the middle panel of \cref{fig:completion}). The probability of an incorrect triple meeting more than one class is less than $10^{-4}$.

Sample one representative from each class independently. For each vertex, choose the point whose link is most likely to agree with its link on the representatives. The gain from restoring missing tetrahedra then covers the loss from deleting incorrect triples. Each class has smaller support, so for class masses $x_i$ the probability after correction is at most
\[
 c\sum_i x_i^4+24\sum_{A\in\mathcal A}\prod_{i\in A}x_i\le c-\frac{81}{182}\Big(\sum_i x_i^2-\frac19\Big)\Big(1-\sum_i x_i^2\Big).
\]
This contradiction proves $\pi_{K_4^{(3)}}(J_5)=18/91$. Replacing each vertex by a copy of $W$ gives $24T(G)/n^4+c/n^3\le c$, proving the finite bound. At equality, iterate $G$ until the system is large enough to apply the same partition argument. Each original vertex must have all its descendants in one class, as in \cref{thm:double-fano}. Equality forces every split to be balanced. For large $n$, moving a single vertex between classes rules out sizes differing by more than one. The recurrence still requires initial values below the stated threshold.

For stability, the gain in tetrahedron density controls the mass of corrected triples. At a recursive step the error in a class of mass $x_i$ has weight $x_i^3$ and its tetrahedron deficit has weight $x_i^4$. Cauchy--Schwarz therefore gives a contraction factor $(\sum_i x_i^2)^{1/2}$. Conversely, transferring mass $u$ between two top classes changes their link densities by order $u$ and the tetrahedron density by only $O(u^2)$.

\gtmaterials{\gtcheck{R18}{The affine plane, stability and the finite recurrence}.}

\section{Tight cycles in 4-uniform hypergraphs}\label{sec:tight-cycles}

For $\ell\ge5$, the \emph{tight cycle} $C_\ell^{(4)}$ has vertex set $\mathbb Z/\ell\mathbb Z$ and all cyclic intervals of length four as edges. Write $D_\ell$ for the $4$-graph obtained by deleting one edge of $C_\ell^{(4)}$. We use the same definition of Tur\'an density as in \cref{sec:bt}, with $\binom{n}{4}$ in the denominator.

For odd $\ell\ge9$, deleting one edge changes both the density and the extremal construction (\cref{fig:cycles}). A \emph{complete odd-bipartite} $4$-graph consists of all four-sets meeting each part of a bipartition in an odd number of vertices. To form $R_n$, split the $n$ vertices as equally as possible, take all four-sets meeting each part twice and repeat inside each part.

\subsection{Full cycles}

Sankar~\cite{Sankar2026} proved that $\pi(C_\ell^{(4)})=\frac12$ for all sufficiently large $\ell$ with $4\nmid\ell$. Chen, Hou, Liu, Zhang and Zhao~\cite[Theorem~1.1]{CHLZZ2026} proved this with stability for $\ell=4k+2$ and $k\ge2$. The following result includes the six-cycle and all odd lengths starting at nine.

\begin{theorem}\label{thm:tight-full}
For $\ell=6$ and for every fixed $\ell\ge9$ with $4\nmid\ell$, we have $\pi(C_\ell^{(4)})=\frac12$. For each such $\ell$, every sequence of $C_\ell^{(4)}$-free $4$-graphs on $n$ vertices of density $\frac12+o(1)$ is within $o(n^4)$ edits of the balanced complete odd-bipartite construction. For the seven-cycle we have
\[
                          \frac12\le\pi(C_7^{(4)})\le 0.515235.
\]
\end{theorem}

Label the two parts of a complete odd-bipartite $4$-graph by $0$ and $1$. If every window of four consecutive vertices has odd sum, subtracting consecutive sums modulo two shows that the labels at distance four agree. For $4\nmid\ell$ the labels then have period one or two, a contradiction. Parts of proportions $x$ and $1-x$ give limiting density $\bigl(1-(1-2x)^4\bigr)/2$, proving the lower bounds.

For the six-cycle we supplement the flag squares by a two-step walk inequality. Fix $a,b$ and a nonempty set $Z$ of other vertices. On a set of possible extensions put $xy$ in an auxiliary graph if $abxy$, $azxy$ and $bzxy$ are all edges for every $z\in Z$. If $x,u,y$ is a walk in this graph, $azxy$ and $bzxy$ cannot both be edges for any $z\in Z$, since $x,a,u,b,y,z$ would form a tight six-cycle.

The number of ordered pairs joined by a two-step walk is at least twice the number of edges of any graph. Indeed, for each nonisolated $x$ the number of endpoints is at least the average degree of its neighbors. Summing over $x$, each edge $xu$ contributes $d(u)/d(x)+d(x)/d(u)\ge2$. Using this inequality with five roots gives a certificate on $1\,175\,070$ seven-vertex $4$-graphs. Only the four odd-bipartite types attain $\frac12$, and all other scores are below $0.4999$.

More precisely, let $\delta\coloneqq\frac12-24|G|/n^4$ for a $C_6^{(4)}$-free $4$-graph $G$. Since every pair of vertices of $C_6^{(4)}$ lies in an edge, sampling with replacement cannot create a six-cycle. The score gap therefore bounds the probability that seven sampled positions fail to induce a complete odd-bipartite $4$-graph by $10^4\delta$. Fix three positions $a,b,c$ for which the conditional failure probability is at most this average. Label each $x$ by the indicator of $abcx\in G$. On a successful sample the sum modulo two of the four remaining labels is exactly the edge indicator. Thus at most $10^4\delta n^4/24$ edits give a complete odd-bipartite $4$-graph, before balancing the parts.

For the longer cycles we use the homomorphism $C_{m+4}^{(4)}\to C_m^{(4)}$ obtained by repeating four consecutive vertices in the cyclic word. If a fixed $4$-graph admitting a homomorphism from the forbidden cycle occurred with positive limiting density, successive cloning would give a blowup containing the cycle. Hence lengths $9,10,11$ suffice.

On six vertices, replace each edge by its complementary pair. Two disjoint pairs correspond to two four-sets sharing a pair. If $I,J$ are the edge indicators of two such random four-sets and $d$ is the edge density, conditioning on their common pair gives $2\mathbb E[IJ]-d\ge d-\frac12-o(1)$. We add flag squares on four and five roots, including $33$ computer-generated sums of squares on five roots. The resulting score is nonpositive on all $311\,537$ seven-vertex types admitting no homomorphism from at least one of the cycles of lengths $9,10,11,13$. The computation includes length $13$ even though the homomorphism to $C_9^{(4)}$ already gives the bound for this length.

Seven types have score zero. Four are odd-bipartite. In each of the others the five-sets spanning an odd number of edges are precisely those containing a fixed pair. On a ten-set all of whose seven-sets have score zero, two disjoint five-sets cannot both be odd. Indeed, starting with an odd five-set, the distinguished pair in a seven-set containing it persists when we exchange one vertex outside the pair, since the four odd five-sets in the overlap determine the pair. Thus every odd five-set contains that pair. Two independent random five-sets are disjoint with probability $1-o(1)$, so near equality the probability of an odd five-set is $o(1)$. Almost every seven-set is therefore odd-bipartite, and fixing three vertices as above gives stability.

For $C_7^{(4)}$ the largest of the $3\,117\,369$ seven-vertex scores exceeds $0.5165$. The improvement comes from averaging the scores of the eight seven-vertex restrictions of a common eight-vertex sample. In a violation the two highest scores, say $s_1\ge s_2$, would satisfy $s_1+7s_2>8\cdot0.515235$. We identify their common six vertices in every possible way and test the $2^{15}$ choices of edges containing both remaining vertices. No admissible completion violates the bound. The expected average dominates the edge density, giving \cref{thm:tight-full}.

\subsection{Odd cycles minus one edge}

Chen, Hou, Liu, Zhang and Zhao~\cite[Table~1]{CHLZZ2026} gave upper bounds for $D_7,D_9,D_{11}$ and suggested that the recursive construction of Sidorenko~\cite{Sidorenko2024} in \cref{fig:cycles} is optimal for odd lengths. We prove this together with stability.

\begin{theorem}\label{thm:tight-minus}
For every fixed odd $\ell\ge7$, we have $\pi(D_\ell)=\frac37$. Every $D_\ell$-free $4$-graph on $n$ vertices of density $\frac37+o(1)$ can be transformed into $R_n$ by editing $o(n^4)$ edges.
\end{theorem}

In a copy of $D_\ell$ in $R_n$, the sum of the labels in every retained window would be even. The omitted window would also have even sum, since each vertex occurs in four windows. As $\ell$ is odd, all labels would agree. Repeating inside that part gives a contradiction. The first split contributes $\frac38$ to the limiting density and leaves a proportion $\frac18$ of the four-sets inside the parts. Thus the density is $\frac38\sum_{j\ge0}8^{-j}=\frac37$.

For the upper bound in \cref{thm:tight-minus}, we use $D_{m+4}\to D_m$ when we repeat the first four letters of the word $1,\ldots,m,1,2$ whose windows are the retained edges. We handle $D_7$ separately and use a common certificate for $D_9$ and $D_{11}$. The two lists of admissible seven-vertex configurations have $100\,349$ and $11\,839$ members, respectively. For the second list we require that at least one of $D_9,D_{11}$ has no homomorphism into the configuration.

First consider a finite $4$-graph in which every sample of seven positions, allowing repetitions, belongs to the relevant list. Choose vertex weights maximizing the probability $\lambda$ that four independent samples form an edge. We may assume $\lambda\ge\frac37$. The flag calculation finds a bipartition with many edges of type $2+2$. We try the neighborhood of a triple as one part. The certificates give a probability greater than $0.36$ for $D_7$ and greater than $\frac13$ for the longer cycles that four independent vertices form such an edge. We then maximize this probability over bipartitions.

Let $M$ be the conditional probability of a missing edge given a $2+2$ split, and let $U,V$ be the conditional edge probabilities for splits $3+1$ and $1+3$, respectively. Rooted flags and the fact that moving a vertex cannot improve the partition give a lower bound on the probability of a $2+2$ edge through each vertex, conditional on the split. Combining this bound with a count of the possible errors on four vertices in each part gives
\[
 U+V\le\frac{15}{11}M\quad\text{for }D_7,\qquad
 U+V\le\frac54 M\quad\text{for }D_9,D_{11}.
\]
At optimal vertex weights all vertices of positive weight have the same degree. Averaging this identity over each part gives a strictly larger lower bound for $U+V$ whenever $M>0$. Thus the parts are balanced, all $2+2$ edges are present and no $3+1$ or $1+3$ edge occurs. Restricting the weights to either part gives edge probability at most $\lambda$, so $\lambda\le\frac38+\frac18\lambda$.

In a sequence avoiding $D_\ell$, a random sample of any fixed size satisfies the seven-position condition with probability $1-o(1)$ by the cloning argument. Letting the sample size tend to infinity gives the upper bound. Near equality, reweighting the vertices shows that almost all normalized degrees are $\frac37+o(1)$. The same inequalities with vanishing errors give a balanced first split up to $o(n^4)$ edits, with both parts near extremal. After $k$ iterations only a proportion $8^{-k}+o(1)$ of the four-sets remain inside the parts, proving stability.

\materials{\href{\cycleurl}{Tight cycles and tight cycles minus one edge}.}

\Needspace{13\baselineskip}
\subsection{Five vertices spanning four edges}\label{sec:five-four}

For $\ell=5$ the tight cycle is $K_5^{(4)}$. Wang~\cite{WangSimplex} proved that its Tur\'an density is $\frac{11}{16}$. How often can five vertices in a $K_5^{(4)}$-free $4$-graph span four edges? Each such five-set gives exactly one copy of $D_5$, so in the notation of \cref{sec:gt} we are asking for $\pi_{D_5}(K_5^{(4)})$.

In Giraud's construction~\cite{Giraud1990,WangSimplex}, split the vertices into two parts and assign a sign to each cross pair. Take all four-sets split $3+1$ and those split $2+2$ for which the four cross signs have negative product. On a five-set split $3+2$ the three rectangle products multiply to $+1$. Thus every five-set spans an even number of edges.

\begin{theorem}\label{thm:five-four}
For $D_5=K_5^{(4)}-e$ we have
\[
                        \pi_{D_5}(K_5^{(4)})=\frac{25}{32}.
\]
Every near-extremal sequence has the same limiting induced densities as Giraud's construction with independent fair choices of parts and cross signs. Moreover, $o(n^4)$ edits suffice to obtain a Giraud construction.
\end{theorem}

A $4+1$ split always gives four edges. A $3+2$ split gives two edges of type $3+1$. Any two of the three rectangle products are independent fair signs, so exactly two are negative with probability $\frac34$. This gives
\[
                       \frac{10}{32}+\frac{20}{32}\cdot\frac34=\frac{25}{32}.
\]

We first imposed the condition that every five-set span an even number of edges. Only $423$ of the $3\,908\,438$ admissible seven-vertex $4$-graphs satisfy it. A certificate for these $423$ graphs has ten tight graphs. Keeping its five positive semidefinite matrices fixed, we assigned vectors to the flags that had not occurred and added the violated inequalities in successive rounds. Only $117$ additional constraints were needed in the search. The final rational certificate was checked on all $3\,908\,438$ graphs.

\Needspace{6\baselineskip}
Write $p_4$ for the proportion of five-sets spanning four edges and $d(v)$ for the density of the link of $v$. Let $b$ be the probability that some five vertices of a random seven-set span an odd number of edges. Each such seven-set has positive slack. Together with the kernel $\langle(5,11)\rangle$ of the one-root matrix this gives
\[
 p_4+\frac{3}{100}\,\mathbb E_v\left(d(v)-\frac{11}{16}\right)^2
     +\frac{29}{100\,000}\,b\leq\frac{25}{32}+O(1/n).
\]

Near equality gives edge density $\frac{11}{16}+o(1)$ and $b=o(1)$. Fix $a$ and give the triples in its link sign $-1$ and all others sign $+1$. Take as edges the four-sets of negative sign product. Each five-set now spans an even number of edges since each triple is counted twice. Four-sets through $a$ are unchanged. A four-set $X$ avoiding $a$ changes precisely when $X\cup\{a\}$ spanned an odd number of edges. Averaging over $a$ gives $o(n^4)$ edits for some choice of $a$. Both structural conclusions follow from Mackey~\cite[Theorems~1.2 and~1.3]{MackeyQuartets}. Switching signs through a pair preserves all four-set products, and changing $o(n^3)$ signs affects only $o(n^4)$ four-sets.

\materials{\files{k5-four-edges}{The rational certificate and two enumerations of the seven-vertex configurations}.}

\section*{Acknowledgements}
The author thanks Levente Bodn\'ar for his help with flag algebras and for valuable discussions in the early stages of some projects.

\phantomsection
\addcontentsline{toc}{section}{References}
\hypersetup{urlcolor=black}
\fontsize{9}{10.2}\selectfont
\let\originalbibliography\thebibliography
\renewcommand{\thebibliography}[1]{%
    \originalbibliography{#1}%
    \setlength{\parskip}{0pt}%
    \setlength{\itemsep}{0pt}}
\bibliographystyle{abbrv}
\bibliography{references}
\end{document}